\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,mathrsfs}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\makeatletter
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.2em}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\GT}{\widehat{\mathrm{GT}}}

\newcommand{\Zh}{\widehat{\mathbf Z}}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}

\newcommand{\ab}{\mathrm{ab}}
\newcommand{\cts}{\mathrm{cts}}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Ad}{Ad}

\title{The arithmetic quotient of the profinite Grothendieck--Teichm\"uller group\\[3pt]
\large On Lochak and Schneps's question, after Ihara}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\enspace--\enspace \textit{mathematics and exposition}\\
\small Claude Opus~5.5 (Anthropic) at effort max\enspace--\enspace \textit{comparisons and editing}\\
\small GPT-6.3 Astra (OpenAI Codex, effort max)\enspace--\enspace \textit{signed frames and finite images}}
\date{\small Generated under the coordination of Floris Alderliefste\\[3pt]December 2026}
\hypersetup{pdftitle={The arithmetic quotient of the profinite Grothendieck--Teichm\"uller group. On Lochak and Schneps's question, after Ihara},pdfsubject={The arithmetic quotient of the cyclotomic kernel and extension of invariant quadratic Galois characters. The vanishing question remains open.},pdfkeywords={Grothendieck-Teichmuller group, GT, profinite groups, abelianization, arithmetic quotient, cyclotomic character, Kummer cocycle, Galois characters, cyclic covers, class field theory, Lochak and Schneps},pdfauthor={GPT-6 Astra (ChatGPT Pro mode) (OpenAI) / Claude Opus 5.5 (effort max) (Anthropic) / GPT-6.3 Astra (OpenAI Codex, effort max)}}
\begin{document}
\maketitle
\begin{abstract}
The kernel of the cyclotomic character on the abelianization of the profinite Grothendieck--Teichm\"uller group $G$ is canonically $N/\overline{[G,N]K}$. Here $N$ is the common kernel of the cyclotomic character and Ihara's Kummer cocycle of $2$, and $K=N\cap G_{\mathbf Q}$. Whether this quotient vanishes is the open question of Lochak and Schneps. We also construct, using cyclic covers of the projective line, a linear map extending every Galois-invariant quadratic character of $K$ to a $G$-invariant character of $N$.
\end{abstract}
\tableofcontents
\section{The arithmetic quotient and invariant restriction}
\label{sec-aq-introduction}

Lochak and Schneps ask whether the multiplier gives the abelianization of the profinite Grothendieck--Teichm\"uller group
\cite[\S1, Question 1.2]{LS2006}. The inclusion of the absolute Galois group and the Kronecker--Weber theorem already provide the cyclotomic quotient. The question concerns the possible additional abelian quotient of full GT. This paper identifies that quotient by invariant characters on a normalized subgroup and determines the full image of quadratic arithmetic restriction.

Write $G=\GT$ and let $H=G_{\Q}\subset G$ be the tangential Galois subgroup. All homomorphisms and cohomology are continuous; commutator subgroups are closed when used in a quotient. The multiplier is
$\lambda:G\to U=\Zh^\times$. We use generators $x,y$ of the free profinite group and the automorphism convention
\[
 \Phi_{(\lambda,f)}(x)=x^\lambda,
 \qquad \Phi_{(\lambda,f)}(y)=f^{-1}y^\lambda f,
 \qquad f_{gg'}=f_g\Phi_g(f_{g'}).
\]
Here $G$ is Drinfeld's group: $\lambda$ is a unit, $f$ lies in the closed commutator subgroup, the induced endomorphism is invertible, and the two-cycle, three-cycle and pentagon identities hold. The precise equivalent forms of the pentagon are recalled in
\cite[\S1, Remark 1.2 and Propositions 1.3--1.4]{Furusho2003}.

Let $\rho_2:G\to\Zh(1)$ be the positive-root Kummer cocycle, so that
\[
 \rho_2(gg')=\rho_2(g)+\lambda(g)\rho_2(g').
\]
The notation records the action $\sigma(2^{1/n})/2^{1/n}=\zeta_n^{\rho_2(\sigma)}$ on coherent positive roots, with coherent roots of unity fixed once. Put
\[
 K_2=\Q(\mu_\infty,2^{1/\infty}),\qquad
 N=\ker\lambda\cap\ker\rho_2,\qquad K=G_{K_2}.
\]
The relation theorem \cite[Theorem 2 and Lemma 7]{H17} gives
\begin{equation}\label{eq-aq-decomposition}
                         G=NH.
\end{equation}
We use it as a proved input. The same source proves the Nakamura--Schneps modular relation (IV), which compares the two elliptic points of the modular curve, in its Theorem 1. These two statements and their exact scope will be the only inputs from that paper in the character construction.

For each prime $p$, define
\[
 X_p=H^1(N,\F_p)^G,
 \qquad Y_p=H^1(K,\F_p)^H,
 \qquad r_p:X_p\longrightarrow Y_p
\]
by restriction. Coefficients in these spaces have trivial action. Define
\[
 B=N/\overline{[G,N]K}.
\]
The product in the denominator means the closed subgroup generated by all displayed commutators and by $K$.

The canonical splitting of the abelianization was already proved in
\cite[Corollary~4.23]{Gentle2026}. The following proposition identifies its
second factor with the quotient of $N$ used here, by the map induced by
$N\hookrightarrow G\twoheadrightarrow G^{\ab}$.

\begin{proposition}[The arithmetic and relative abelian quotients]
\label{prop-aq-main-structural}
The quotient $G/N$ is canonically $\Gal(K_2/\Q)$. The multiplier and the positive-root Kummer coordinate identify it with
\[
 A=\{(u,t)\in U\ltimes\Zh:t\bmod2=\epsilon_8(u)\},
 \qquad (u,t)(v,s)=(uv,t+us),
\]
where $\epsilon_8(u)=(u_2^2-1)/8\bmod2$. There is a canonical topological isomorphism
\[
 G^{\ab}=U\times B
\]
whose first projection is the multiplier. For every prime $p$,
\[
 \ker r_p=\Hom(B,\F_p).
\]
In particular, the multiplier gives the abelianization exactly when these relative character kernels vanish for every prime.
\end{proposition}

Thus Lochak and Schneps's question is expressed by the explicitly marked factor $B$. Proposition~\ref{prop-aq-main-structural} leaves its vanishing open. Its proof gives the maps in both directions, including their topology.

We next specify the quadratic target. For every odd prime $p$, put
\[
 p^*=(-1)^{(p-1)/2}p,\qquad
 \varepsilon_p=\frac{1-(2/p)}2,\qquad
 L_p(d)=\frac{1-(d/p)}2\quad(p\nmid d),
\]
with values in $\F_2$. Let $b,a,c_p\in H^1(U,\F_2)$ correspond to
$\Q(i),\Q(\sqrt2),\Q(\sqrt{p^*})$, respectively. Set $\delta_2=b^2$; let $\delta_p\in H^2(U,\F_2)$ be the class pulled back from the nonsplit cyclic extension of the $2$-primary cyclic quotient of $\Z_p^\times$ by $C_2$. These classes require no choice of generator.

For $n=(1,f)\in N$, let $m_3(n)=[S^2T]f$ in the pro-$2$ Magnus expansion $x=1+S$, $y=1+T$. The cocycles $\rho_p$ are defined precisely in Section~\ref{sec-aq-quadratic-dimension}, including the map between the generator conventions in the literature. Write
\[
 \eta_3=m_3/8\bmod2,\qquad \psi_p=\rho_p/2\bmod2
\]
on $N$ and use the same symbols for their restrictions to $K$.

\begin{theorem}[The complete quadratic target and its section]
\label{thm-aq-main-quadratic}
The expressions $\eta_3$ and $\psi_p$ are integral and define invariant characters. There is a direct sum
\[
 Y_2=\F_2\eta_3\ \oplus\!
 \bigoplus_{p\text{ odd}}\F_2\psi_p\ \oplus\!
 \bigoplus_{p\text{ odd}}\F_2\kappa_{2,p}\ \oplus\!
 \bigoplus_{\substack{p<q\\p,q\text{ odd}}}\F_2\kappa_{p,q}.
\]
Transgression $\operatorname{tr}:Y_2\hookrightarrow H^2(A,\F_2)$ specifies the last two families uniquely by
\begin{align*}
 \operatorname{tr}(\kappa_{2,p})
 &=\operatorname{Inf}_U^A\bigl(ac_p+\varepsilon_p(\delta_2+\delta_p)\bigr),\\
 \operatorname{tr}(\kappa_{p,q})
 &=\operatorname{Inf}_U^A\bigl(c_pc_q+L_p(q^*)\delta_p+L_q(p^*)\delta_q\bigr).
\end{align*}
The restriction $r_2$ is onto. It has the linear section
\[
 \eta_3\longmapsto\eta_3,\quad
 \psi_p\longmapsto\psi_p,\quad
 \kappa_{2,p}\longmapsto\nu_p|_N,\quad
 \kappa_{p,q}\longmapsto\xi_{p,q}|_N\quad(p<q),
\]
where $\nu_p$ is constructed from the integral homology of the degree-$p$ cyclic cover with local monodromies $1,1,-2$, reduced modulo $8$, and $\xi_{p,q}$ from the homology of the same cover with coefficients in $\F_q$. The constructions and their finite normalizer characters are given in Sections~\ref{sec-aq-all-odd-cross-cup-lifts} and~\ref{sec-aq-coefficient-two-cross-cups}. Consequently
\[
 X_2\simeq\Hom(B,\F_2)\oplus Y_2,
 \qquad \dim_{\F_2}X_2=\dim_{\F_2}Y_2=\aleph_0.
\]
The isomorphism uses the displayed section. Moreover, the inflation kernels from $H^2(A,\F_2)$ to $H^2(G,\F_2)$ and to $H^2(H,\F_2)$ are equal.
\end{theorem}

Every invariant quadratic character of the arithmetic kernel therefore extends to $N$. The possible additional invariant characters are exactly the characters of $B$. In particular, infinite dimension of $X_2$ alone supplies no nonzero relative character: the whole countable arithmetic target already has lifts.

At an odd coefficient prime $p$, Section~\ref{sec-aq-odd-galois-target} computes $Y_p$ completely as well. Choose generators of the pro-$p$ cyclic factors in
\[
 U^{(p)}=\Z_p\times\prod_{\ell\equiv1\ (p)}C_{p^{v_p(\ell-1)}}.
\]
Index the first factor by $0$, and the others by rational primes $\ell\equiv1\pmod p$. Let $\gamma_i$ be the degree-one class dual to its chosen generator. For $\ell>0$, let $\delta_\ell$ be the degree-two class of its cyclic extension by $C_p$, with kernel generator fixed by the same choice. Put
$a_\ell=(\ell-1)/p^{v_p(\ell-1)}\bmod p$ and define
\begin{align*}
 D_{\ell m}&=a_\ell^{-1}\gamma_m(\ell)\delta_\ell
              -a_m^{-1}\gamma_\ell(m)\delta_m\quad(0<\ell<m),\\
 D_{0\ell}&=-a_\ell^{-1}\gamma_0(\ell)\delta_\ell.
\end{align*}
Here $\gamma_j(\ell)$ is evaluation on the unit with local Frobenius value $\ell$ in the $j$th cyclotomic factor; only indices distinct from $\ell$ occur.

\begin{theorem}[All odd coefficient targets]
\label{thm-aq-main-odd-target}
For every odd prime $p$, inflation identifies $H^2(U,\F_p)$ with $H^2(A,\F_p)$. Transgression identifies $Y_p$ with the direct sum on the corrected cups
\[
 \gamma_i\smile\gamma_j-D_{ij}\qquad(i<j).
\]
In particular $\dim_{\F_p}Y_p=\aleph_0$.
\end{theorem}

The class-field calculation determines these odd targets and their normalizations. The construction of lifts for their entire basis remains a separate problem; the explicit lifts in Theorem~\ref{thm-aq-main-quadratic} have coefficient two.

\subsection{Normalizations preserving the relative quotient}

For a closed normal subgroup $L$ of $G$, write
\[
 B(L)=L/\overline{[G,L](L\cap H)},\qquad
 B(L)_{\max2}=\text{the maximal pro-two quotient of }B(L).
\]
Thus $B(N)=B$. Let $\Phi_\ell$ be the based action on the free
pro-$\ell$ group on $x,y$, and put
\[
 D=N\cap\bigcap_{p\ {\rm odd}}\ker\rho_p,\qquad
 R_D=D\cap\ker\Phi_2.
\]
The pro-two input is the theorem
$\Phi_2(G)=\Phi_2(H)\cong C_2\mathbin{*_{\!2}}\Z_2$,
with $C_2$ generated by complex conjugation and a generator of
$\Z_2$ having multiplier $5$ modulo eight
\cite[Theorems A--C]{E_IA_00_GT2}. In its arithmetic realization
this group is $\Gal(\Q(2)/\Q)$, where $\Q(2)$ is the maximal
pro-two extension unramified outside two and the real place.

The corrected elliptic homology maps $T,W$ constructed in
Section~\ref{sec-aq-cm-cm-frames} are homomorphisms on
$M=\ker\lambda$ into the adelic norm-one groups for
$\Z[\omega]$, $\omega^2+\omega+1=0$, and $\Z[i]$.
The correction is fixed by the integral modular action and
the tangential path comparison in
\eqref{eq-aq-cm-signed-path-comparison}. Write
$\mathfrak t_2$ for the coefficient-two part of $T$, with target
\[
 \mathcal U=\{u\in1+4\Z_2[\omega]:u\bar u=1\}\cong\Z_2,
\]
and $T_{\rm odd},W_{\rm odd}$ for their maximal pro-odd
quotients. On $D$ also put
\[
 d_{(3)}(g)=
 \bigl(T_{g,\ell}\bmod\mathcal N_{3,\ell}^{\,3}\bigr)_{\ell\ge5},
 \qquad
 \mathcal N_{3,\ell}
   =\{u\in\Z_\ell[\omega]^\times:u\bar u=1\}.
\]
All prime-indexed products and intersections in this paper
have their profinite topology. Define
\begin{equation}
\begin{aligned}
 R_{\rm quad}
   &=R_D\cap\ker\mathfrak t_2
       \cap\bigcap_{p\ge5}\ker\nu_p
       \cap\bigcap_{\substack{p<q\\p,q\ {\rm odd}}}\ker\xi_{p,q},\\
 V_{\rm quad}
   &=R_{\rm quad}\cap\bigcap_\ell\ker\Phi_\ell
       \cap\ker d_{(3)}\cap\ker T_{\rm odd}\cap\ker W_{\rm odd}.
\end{aligned}
\label{eq-aq-intro-residual-groups}
\end{equation}
These definitions use the same lifts as the quadratic section.
Let $\mathcal S\subset X_2$ be their section space, including
$\eta_3$ and every $\psi_p$.

\begin{theorem}[Arithmetic normalization and the relative quotient]
\label{thm-aq-main-normalization}
The groups in \eqref{eq-aq-intro-residual-groups} are closed
and normal in $G$. One has
\[
 G=R_{\rm quad}H,\qquad R_{\rm quad}/V_{\rm quad}\text{ is pro-odd}.
\]
Inclusion induces topological isomorphisms
\[
 B(R_{\rm quad})\xrightarrow{\sim}B,\qquad
 B(V_{\rm quad})_{\max2}\xrightarrow{\sim}B_{\max2}.
\]
The kernels of restriction of $X_2$ to $R_{\rm quad}$ and
$V_{\rm quad}$ are both exactly $\mathcal S$. Their images
are all continuous $G$-invariant quadratic characters
vanishing on the respective arithmetic intersections.
Moreover
\[
 R_D/R_{\rm quad}\cong
 \mathcal U\times\prod_{p\ge5}\F_2
       \times\prod_{\substack{p<q\\p,q\ {\rm odd}}}\F_2,
\]
under the displayed defining coordinates, and every value
is attained by an arithmetic element of $V_D$, where
$V_D$ is the group obtained from $V_{\rm quad}$ before
imposing $\mathfrak t_2,\nu_p,\xi_{p,q}$; explicitly,
\[
 V_D=R_D\cap\bigcap_\ell\ker\Phi_\ell
       \cap\ker d_{(3)}\cap\ker T_{\rm odd}\cap\ker W_{\rm odd}.
\]
\end{theorem}

The first isomorphism preserves the entire relative abelian
quotient. The second explicitly preserves its pro-two
quotient after all primary free-group actions have been
removed. In these coordinates the residual quadratic
question is exactly the character space $X_2/\mathcal S$.
The proof also determines the full odd arithmetic images
of the two corrected elliptic frames in
Theorem~\ref{thm-aq-exact-joint-odd-cm-image}.

\begin{theorem}[Odd targets on the common realization kernel]
\label{thm-aq-main-odd-survival}
Let $B^{\rm ad}_g=1+(X-1)(Y-1)R_g$ be the full adelic
Alexander scalar, with $[f_g]=R_g(X,Y)[x,y]$ in
the commutator module as in
Section~\ref{sec-aq-odd-survival}, and put
\[
 J_B=D\cap\bigcap_r\ker\Phi_r\cap\ker T\cap\ker W
                                      \cap\ker B^{\rm ad}.
\]
For every odd $p$ and each basis index $i<j$ of $Y_p$
there is $w_{ij}\in J_B\cap H$ with
$\kappa_{ab}(w_{ij})=2\delta_{ai}\delta_{bj}$.
Here $\kappa_{ab}$ denotes the corrected-cup basis of
Theorem~\ref{thm-aq-main-odd-target}.
Each witness acts trivially on the integral adelic first
homology of every finite abelian cover of the punctured line.
Restriction $Y_p\to H^1(J_B\cap H,\F_p)$ is injective.
Thus every character in $X_p$ factoring through these joint
realizations has zero arithmetic restriction.
\end{theorem}

The proof in Theorem~\ref{thm-aq-odd-target-common-kernel}
constructs the witnesses from two different rational inertia
groups and complex conjugation. It retains all coefficient
primes in each of the two elliptic frames and in the Alexander
action.

\subsection{Arithmetic images of the cyclic covers}

For a prime $p\ge5$, the compact homology of
$w^p=t(t-1)$ is a rank-one module over
$\mathcal O_p=\Z[\zeta_p]\otimes\Z_2$.
The principal-unit part of its scalar on $M$ defines
$h_p:M\to1+2\mathcal O_p$.
Put $h=(p-1)/2$, choose a primitive residue $g$ modulo $p$,
and let $s(\zeta_p)=\zeta_p^g$ and $c=s^h$. Define
\[
 T_p=\{u\in1+2\mathcal O_p:u\,c(u)=1\},\qquad
 P_p=(s-1)T_p,\qquad \mathcal R_p=\Z_2[s]/(s^h+1).
\]
An operator $s-1$ on units means $u\mapsto s(u)/u$.
Let $\varphi_k$ be one or zero according as the least positive
residue of $g^{-k}$ is at most $h$ or exceeds $h$, with
period $2h$, and set
\[
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k.
\]
This is the integral reflex operator characterized by
$(s-1)\sum_{a=1}^h[a^{-1}]=(c-1)Q_p$.

Here is the finite test specifying the primes in the
general image theorem. Write
\[
\begin{gathered}
 d_p=\operatorname{ord}_p(2),\qquad m_p=(p-1)/d_p,\qquad
 e_p=\begin{cases}m_p,&d_p\text{ even},\\m_p/2,&d_p\text{ odd},\end{cases}\\
 \mathcal D_p=\det(Q_p\mid\mathcal R_p),\quad
 b_p=\deg\gcd(\overline Q_p,X^h-1),\quad
 t_p=\deg\gcd(\overline Q_p,X^{e_p}-1).
\end{gathered}
\]
Let $\mathcal A$ be the set of primes with
$\mathcal D_p\ne0$, $t_p=0$, and
$v_2(\mathcal D_p)=b_p$.
For these primes the first-unit-layer map gives
\[
 \mathscr C_p=P_p/Q_pP_p
   \xrightarrow{\sim}
   \mathscr M_p/\overline Q_p\mathscr M_p,\qquad
 \mathscr M_p=(\mathcal O_p/2\mathcal O_p)^c.
\]
The map is inclusion into $T_p/Q_pT_p$ followed by
$u\mapsto(u-1)/2\bmod2$.
Write $\pi_p:\mathscr M_p\to\mathscr C_p$ for the
resulting quotient map and
$\beta_k=\bar\zeta_p^{\,g^k}+\bar\zeta_p^{-g^k}$.
For $\mathscr E_p=\mathcal O_{K_p^+}^\times$,
$K_p^+=\Q(\zeta_p+\zeta_p^{-1})$, define
\[
 \mathscr K_p:\mathscr C_p^\vee\longrightarrow
       \mathscr E_p/(\{\pm1\}\mathscr E_p^2),\qquad
 \ell\longmapsto
 \left[\prod_{k=0}^{h-1}
  (\zeta_p^{g^k}+\zeta_p^{-g^k})^{\ell(\pi_p\beta_k)}\right].
\]
Thus the target uses square classes in the full group of
real units.

\begin{theorem}[Exact arithmetic CM images]
\label{thm-aq-main-cm}
For $p\in\mathcal A$ put
$W_p=(\ker\mathscr K_p)^\perp\subseteq\mathscr C_p$ and
$J_p=\{u\in P_p:u\bmod Q_pP_p\in W_p\}$.
For every collection $\Lambda$ of primes at least five
not containing $p$, the two images
\[
 h_p\!\left(R_{\rm quad}\cap H\cap
                   \bigcap_{q\in\Lambda}\ker h_q\right),
 \qquad
 h_p\!\left(V_{\rm quad}\cap H\cap
                   \bigcap_{q\in\Lambda}\ker h_q\right)
\]
are both exactly $J_p$. Every such value has an arithmetic
preimage in $V_{\rm quad}$ killed by every character of
$X_2$ and with $h_q=1$ for every $q\ne p$.
In particular
\[
 [P_p:J_p]=2^{\dim\ker\mathscr K_p}.
\]
The three primes $29,113,163$ belong to $\mathcal A$, and
\[
\begin{array}{c|c|c|c}
 p&P_p&P_p/Q_pP_p&J_p\\ \hline
 29&\Z_2^{14}&\F_2^3&P_p\\
 113&\Z_2^{56}\times C_2^3&\F_2^3&P_p\\
 163&\Z_2^{81}&\F_2^2&Q_pP_p.
\end{array}
\]
At $163$ the arithmetic image has index four, and the
cyclotomic-stable lattice pair is
$(P_{163},J_{163})\cong
(\Z_2^2\oplus\Z_2^{79},2\Z_2^2\oplus\Z_2^{79})$.
\end{theorem}

The maps in this theorem measure precisely which CM
scalars survive the rational-radical, primary and quadratic
normalizations. The finite local quotients, the global
real-unit classes and the realized arithmetic scalars are
connected by the displayed maps. Sections
\ref{sec-aq-cm-general}--\ref{sec-aq-cm-examples}
prove the criterion and give explicit polynomial,
Frobenius and real-unit certificates for the three degrees.

\subsection{Simultaneous images and the intrinsic extension problem}

For any set $\mathcal I$ of primes at least five, put
\[
\begin{gathered}
 \mathcal C_p=h_p(R_{\rm quad}),\qquad
 \mathcal C_p^{\rm ar}=h_p(R_{\rm quad}\cap H),\\
 \mathcal C=h_{\mathcal I}(R_{\rm quad}),\qquad
 \mathcal C^{\rm ar}=h_{\mathcal I}(R_{\rm quad}\cap H),\qquad
 J_{\mathcal I}=R_{\rm quad}\cap\bigcap_{p\in\mathcal I}\ker h_p.
\end{gathered}
\]
Let $\mathscr X(J_{\mathcal I})$ be the space of continuous
$G$-invariant characters $J_{\mathcal I}\to\F_2$ zero on
$J_{\mathcal I}\cap H$. For a compact group $C$ and closed
subgroup $A$, $H^2_{\cts}(C,A;\F_2)$ denotes relative continuous
cohomology, computed by the kernel of restriction of cochains
from $C$ to $A$, with trivial coefficients.

\begin{theorem}[Products and the individual-prime obstruction]
\label{thm-aq-main-products-obstruction}
For every $\mathcal I$ one has
\[
 \mathcal C=\prod_{p\in\mathcal I}\mathcal C_p,\qquad
 \mathcal C^{\rm ar}=\prod_{p\in\mathcal I}\mathcal C_p^{\rm ar}.
\]
These are also the full and arithmetic images of
$V_{\rm quad}$. The finite-dimensional local character
modules assemble to a continuous discrete module
\[
 \mathscr U=\bigoplus_{p\in\mathcal I}
      \Hom_{\cts}(\mathcal C_p/\mathcal C_p^{\rm ar},\F_2),
\]
and $H^j_{\cts}(G/R_{\rm quad},\mathscr U)=0$ for every $j\ge0$.
There is a canonical exact sequence
\[
 0\longrightarrow\Hom_{\cts}(B,\F_2)
   \xrightarrow{\mathrm{res}}\mathscr X(J_{\mathcal I})
   \xrightarrow{(o_{2,p})_p}
   \bigoplus_{p\in\mathcal I}
      H^2_{\cts}(\mathcal C_p,\mathcal C_p^{\rm ar};\F_2)^G.
\]
For a nonzero character $\kappa$, the classes are the
coordinate restrictions of the central extension
$R_{\rm quad}/\ker\kappa\to\mathcal C$, with its prescribed
arithmetic splitting; the zero character has zero classes.
They have finite support. Their simultaneous vanishing
is exactly the criterion for extending $\kappa$ to a
character of $G$ zero on $H$, and the extension is unique.

Let $\Pi_{\rm global}=\{p\in\mathcal A:
\mathscr K_p\text{ is injective}\}$ and write
$R_{\rm global}=J_{\Pi_{\rm global}}$,
$V_{\rm global}=V_{\rm quad}\cap R_{\rm global}$.
The joint image at those primes is $\prod P_p$, already
arithmetically, and
\[
 G=R_{\rm global}H,\qquad
 B(R_{\rm global})\xrightarrow{\sim}B,\qquad
 B(V_{\rm global})_{\max2}\xrightarrow{\sim}B_{\max2}.
\]
For all primes put $R_{\rm all}=J_{\{p\ge5\}}$ and
$V_{\rm all}=V_{\rm quad}\cap R_{\rm all}$.
Their original $X_2$ restriction kernels are both $\mathcal S$,
and inclusion induces
\[
 B(V_{\rm all})_{\max2}\xrightarrow{\sim}
 B(R_{\rm all})_{\max2}\twoheadrightarrow B_{\max2}.
\]
\end{theorem}

The sequence specifies both the extension map and its remaining
obstruction. The conjugation cohomology and the mixed-prime
relative classes vanish; the individual relative central
classes are the terms still to be determined. Section
\ref{sec-aq-cm-products} proves these assertions for the
full compact images, including arbitrary infinite sets of
prime degrees.

For reference, the assembled normalization statement
Theorem~\ref{thm-aq-main-normalization} is proved in
Theorem~\ref{thm-aq-quadratic-normalization}, together with
the exact odd-image theorem cited above.
Theorem~\ref{thm-aq-main-cm} follows from
Theorem~\ref{thm-aq-cm-global-image} and the three explicit
calculations in Section~\ref{sec-aq-cm-examples}.
The product, cohomology and extension assertions in
Theorem~\ref{thm-aq-main-products-obstruction} are proved
in Theorems~\ref{thm-aq-cm-exact-products},
\ref{thm-aq-cm-central-obstruction} and
\ref{thm-aq-cm-individual-central-obstructions};
the final normalization assertions follow from
Theorem~\ref{thm-aq-cm-simultaneous-global} and the
restriction argument in the same section.

\subsection{The complete cubic frame}

Let $u,v$ be the positive generators of the signed profinite
three-strand braid group, and put $a=u^2$, $b=v^2$, $r=uv$.
For multiplier one, the pure cubic frame $A_g(a,b)$ is the
unique element of the completed free subgroup
$F=\langle a,b\rangle$ satisfying
$\Phi_g(r)=A_grA_g^{-1}$.
The signed lift has exponent sum zero.
The full Kummer cocycle $\rho_3$ uses the NS coordinates
and the positive-root arithmetic normalization fixed above.

\begin{theorem}[Nonabelian cubic comparison]
\label{thm-aq-main-cubic-frame}
For every $g=(1,f_g)\in G$ with $\rho_3(g)=0$,
\[
 A_g(u^2,v^2)^{-1}=f_g(u^2,uv)
\]
in the signed profinite braid group. In its modular quotient,
\[
 f_g(a,b)=f_g(r,b)f_g(r,a)^{-1}.
\]
\end{theorem}

Section~\ref{sec-aq-cubic-nonabelian-normalized-cubic-identity}
proves this by descending the order-three centralizer on an
eleven-puncture sphere to its five-puncture quotient.
Hoshi--Minamide--Mochizuki's outer-automorphism theorem
identifies the descended parameter, and the distribution
map identifies it with the original $g$.
The two Schreier coefficients and the signed central
exponent then fix the conjugator exactly.
Schneps's earlier special-homomorphism construction and
normalized cubic relation are compared by their actual
forgetting maps and equation~(3.10)
\cite[\S4.3]{SchnepsSpecialLoci}
\cite[Theorem~3.4, p.~667]{Schneps2006Special}.

\subsection{Full duplication and the multiplier-one companion}

The normalized Alexander coefficient has a fixed convention.
Conjugation by $x,y$ acts on the metabelian commutator module
through $X,Y$, and we write
\[
 [f_g]=R_g(X,Y)[x,y],\qquad
 B_g(X,Y)=1+(X-1)(Y-1)R_g(X,Y).
\]
Finite-character evaluations are induced from the full coefficient
algebras $\Z_\ell[[\widehat\Z^2]]$.
For a positive integer $n$ put
\[
 E_{n,g}(X)=
 \frac{\prod_{k=0}^{n-1}B_g(X,X^k)}
      {\prod_{\zeta^n=1}B_g(\zeta,X)}.
\]
Anderson's arithmetic multiplication theorem makes this ratio a
monomial on $H$. Its logarithmic derivative and the cyclic-cover
Fourier coefficient determine its exponent as $-n\rho_n$ in
the positive-root convention used here.

\begin{theorem}[Full duplication and dyadic multiplication]
\label{thm-aq-main-full-duplication}
For every $g\in G$ and every $j\ge1$,
\[
 B_g(X,X)=X^{-2\rho_2(g)}B_g(-1,X),\qquad
 E_{2^j,g}(X)=X^{-2^j\rho_{2^j}(g)}
            =X^{-j2^j\rho_2(g)}.
\]
These are identities at every finite character of the completed
coefficient algebras. Duplication also holds in the one-variable
completed algebra and its formal two-adic quotient.
\end{theorem}

Theorem~\ref{thm-aq-full-duplication} and
Corollary~\ref{cor-aq-dyadic-anderson} prove these assertions.
The first follows from the normalized Fox calculation,
the semilinear beta law and $G=NH$; the second follows by an
explicit composition of the gamma multiplication ratios.
Furusho's Theorem~3.1 gives the earlier connection of duplication
with the modular and distribution relations
\cite[pp.~102--107]{Furusho2003}.
Section~\ref{sec-aq-full-duplication} compares the multiplication
conventions of the literature and computes the exponent from the
defining Fourier coefficient.

For an odd prime $p$, let $V_{p,2}$ be the integral two-adic
homology of the compact cyclic cover $w^p=t(t-1)$.
Its deck centralizer has the invariant companion character
$\chi_b$, where $b(u)=(u-1)/2\bmod2$ on $\Z_2^\times$;
the norm-one and reciprocal-orbit definitions are in
Section~\ref{sec-aq-coefficient-two-cross-cups}.
Let $\widetilde\psi_p$ be its composition with the homology
action on $M$. Put $\psi_p=\rho_{p,2}/2\bmod2$ there.
For the cubic frame write
$\tau=\log\mathfrak t_2/(4(1+2\omega))\bmod2$.

\begin{theorem}[Companion and cubic characters on $M$]
\label{thm-aq-main-full-m-companion}
For every odd prime $p$, $\rho_{p,2}(M)\subseteq2\Z_2$ and
\[
       \widetilde\psi_p=\psi_p\quad\text{on }M,
       \qquad \nu_3=\tau+\psi_3\quad\text{on }M.
\]
\end{theorem}

Theorem~\ref{thm-aq-full-m-companion} and
Corollary~\ref{cor-aq-full-m-cubic-character} prove the result.
The root-of-unity factor in duplication has odd order at this
cover and is killed by the companion character. The remaining
principal layer is the cyclic Fourier coefficient. The cubic
identity uses the explicit isomorphism
$Y^2=4v^3+1\to E_3$, $(v,Y)\mapsto(4^{1/3}v,Y)$;
its order-three twist is killed by the same quadratic character.

Enriquez's full profinite distribution theorem also gives
$\rho_{ab}=\rho_a+\rho_b$ for every pair of positive integers
\cite[Theorem~8.1, equation~(50), and Remark~8.6]{Enriquez2007}.
Section~\ref{sec-aq-full-kummer-distribution} specifies the
cyclic-cover filling maps, proves their composition law, and
identifies each normalized descendant with the original GT pair.

\subsection{Finite cubic residues and the radical--CM kernel}

For $\ell\ge5$, choose a primitive cube root
$\omega\in\overline{\F}_\ell$ and put
$n_\ell=(\ell-\chi_{-3}(\ell))/3$.
The residue of the nontrivial deck eigenvalue defines
$c_{\ell,3}:N\to\F_3$ by
\[
              \omega^{c_{\ell,3}(g)}
                   =B_{g,\ell}(\omega,\omega)^{n_\ell}.
\]
Write $\F_3(1)$ for the module with action by
$\lambda_g\bmod3$.

\begin{theorem}[The cubic residue correction]
\label{thm-aq-main-cubic-tame}
The character $c_{\ell,3}$ is independent of the chosen
primitive cube root, is continuous, and satisfies
\[
 c_{\ell,3}(aga^{-1})=\lambda_a c_{\ell,3}(g),\qquad
 c_{\ell,3}(h)=-\ell\rho_\ell(h)\pmod3
                    \quad(g\in N,\ a\in G,\ h\in N\cap H).
\]
The formula $\Xi_{\ell,3}=c_{\ell,3}+\ell\rho_\ell$ on $N$
has a unique continuous crossed extension $G\to\F_3(1)$
which vanishes on $H$. For the cubic component $d_{(3)}$
of the radical--CM comparison on $D$,
\[
 \ker d_{(3)}
   =\bigcap_{\ell\ge5}\ker(c_{\ell,3}|_D)
   =D\cap\bigcap_{\ell\ge5}\ker\Xi_{\ell,3}.
\]
The same equalities hold after intersection with $R_D$.
\end{theorem}

Theorem~\ref{thm-aq-cubic-tame-cocycles} and
Corollary~\ref{cor-aq-cubic-tame-kernel} prove the claims.
The finite representation is the nontrivial deck line in the
compact homology of $v^3=t(t-1)$. The arithmetic formula
retains the root-of-unity factor in Anderson's multiplication
identity. The kernel calculation includes the two-component
cube automorphism and the proved wild-three cube, as well as
the displayed tame conditions. It determines this subgroup
without assigning a nonzero value to any $\Xi_{\ell,3}$.

\subsection{Harmonic, radical and order-five comparisons}

The harmonic comparison uses its complete integral lattice.
For $g\in M$ let $\beta_g$ be the pure harmonic frame in the signed
three-strand braid group, characterized by
$\Phi_g(uvu)=\beta_g(uvu)\beta_g^{-1}$.

\begin{theorem}[The harmonic word and its integral scalar]
\label{thm-aq-main-harmonic-comparison}
For every $g\in M$,
\[
 \beta_g(u^2,v^2)^{-1}=f_g(u^2,uvu)u^{4\rho_2(g)}
\]
in the signed braid group. For every $g\in N$, one fixed
identification of quadratic orders, at every coefficient
prime, gives
\[
                         W_g=B_g^{\rm ad}(i,-1).
\]
Reversing that identification conjugates all values simultaneously.
\end{theorem}

Theorems~\ref{thm-aq-full-harmonic-primitive}
and~\ref{thm-aq-harmonic-integral-scalar} give the proofs.
The scalar proof constructs a fixed index-two
map of square lattices from a marked double cover. The corrected
Fox action on that source lattice gives the displayed beta value,
and the dyadic congruence fixes the possible order-four rotation.

For the joint arithmetic quotient put $k=\Q^{\rm ab}$,
$K_3=\Q(\sqrt{-3})$, $K_4=\Q(i)$,
$L_{\rm rad}=k(q^{1/n}:q\text{ prime},n\ge1)$ and
$L_{\rm CM}=K_3^{\rm ab}K_4^{\rm ab}$.
Theorem~\ref{thm-aq-radical-cm-intersection} gives
\[
 L_{\rm rad}\cap L_{\rm CM}
 =I=k(q^{1/12}:q\text{ prime},2^{1/8},3^{1/8}),
\]
\[
 C=\Gal(I/k)=(\Z/12)^2_{\{2,3\}}
                  \times\prod_{q\ne2,3}\Z/6,
\]
with coordinates $\rho_q/2$.
The two actual quotient maps restrict to $a,b:G\to\Gal(I/\Q)$.
Their difference $d(g)=a(g)b(g)^{-1}$ is the continuous crossed
map $G\to C$ with law $d(gh)=d(g)+\lambda_gd(h)$ and
$d|_H=0$. We prove $d_2=0$ and $d_3\bmod4=0$.
Theorem~\ref{thm-aq-radical-cm-tame-gate} identifies the remaining
vanishing question with precisely the cubic and square residue
tests on $T_{g,\ell}$ and $W_{g,\ell}$, for $g\in D$ and
$\ell\ge5$. Thus the remaining condition is specified by the
actual map between the radical and CM quotients.

The order-five construction uses the four chain transvections
$t_i$ on a symplectic lattice of rank four. Put
$C_5^0=t_1t_2t_3t_4$; its fifth power is $-I$ and $-C_5^0$
acts as $\zeta_5$. The normalized integral frame $V_g$ and
pure braid conjugator $A_5(g)$ give
\[
 \mathcal C_5(g)=q(A_5(g))^{-1}V_g\in
 U_5=\{u\in\widehat{\Z}[\zeta_5]^\times:u\bar u=1\}.
\]
Both this map and the compact-cover character $\Omega_5$ are
continuous homomorphisms on $M$. The latter is constructed
from $Y^2=X^5-1$ over the punctured line; on $H\cap M$ it is
the full Tate character of its Jacobian. The Schreier coefficient
$\kappa_5:M\to\F_2$ restricts arithmetically to the quadratic
Kummer character of $\zeta_5-1$.
Theorem~\ref{thm-aq-five-relative-comparison} proves the exact
arithmetic identity
\[
 \mathcal C_5(\sigma)=(-1)^{\kappa_5(\sigma)}\Omega_5(\sigma)
                       \quad(\sigma\in H\cap M).
\]
Consequently $(-1)^{\kappa_5}\mathcal C_5\Omega_5^{-1}$ is a specified
relative character on $M$. Its values away from $H\cap M$
remain undetermined.

The associated arithmetic fields also have exact comparisons.
Write $L_3=k(E_3[\mathrm{tors}])$, $L_4=k(E_4[\mathrm{tors}])$
and $L_5=k(J_5[\mathrm{tors}])$, where
$E_3:y^2=x^3+1$, $E_4:y^2=x^3-x$, and
$J_5=\operatorname{Jac}(y^2=x^5-1)$.
Let $M_{35}$ be the fixed field of the order-three subgroup of
$\Gal(\Q(E_3[5])/K_3)=C_{24}$.
Theorem~\ref{thm-aq-fifth-cm-intersections} proves
\[
\begin{aligned}
 L_3\cap L_4&=k(3^{1/4}),&
 L_4\cap L_5&=k(5^{1/4}),\\
 L_3\cap L_5&=kM_{35},&
 L_3\cap L_4\cap L_5&=k.
\end{aligned}
\]
The three quadratic extensions displayed here are jointly
linearly disjoint over $k$. The common elliptic character
therefore has no factorization through the actual $J_5$ Tate
image: its fixed quadratic field has trivial intersection with
$L_5$. The proof constructs the two finite division-field maps,
including a group of order sixteen from $J_5[3]$.

\subsection{A determinant sign and a finite conductor-163 comparison}

Anderson's arithmetic multiplication formula gives a family of
quadratic characters on $G$ which vanish on $H$.
One member is particularly explicit. For $\omega\in\F_{289}$
of order three, Theorem~\ref{thm-aq-anderson-signs} and
Corollary~\ref{cor-aq-anderson-seventeen} give a character
$\Theta_{17,11}:G\to\F_2$ whose restriction to $D$ is
\[
 (-1)^{\Theta_{17,11}(g)}
   =\left(\prod_{\substack{\xi^{11}=1\\\xi\ne1}}
                       B_{g,17}^{\rm ad}(\xi,\omega)\right)^9.
\]
The product is the determinant on the ten-dimensional
$\omega$-eigenspace in the compact homology of
$u^{11}+v^3=1$ over $\F_{289}$.
We give an integral formal gamma unit and a finite symplectic
operator whose corresponding signs are nontrivial, with every
identity they satisfy stated explicitly. Their constructions
supply no element of $G$ realizing that sign. The value of
$\Theta_{17,11}$ on full GT remains open.

For conductor $163$, let
$\mathcal E=P_{163}/Q_{163}P_{163}$.
The exact trace map of
Proposition~\ref{prop-aq-finite-trace-cm-isomorphism} identifies
\[
 \mathcal E\simeq\F_8^0
   =\ker\operatorname{Tr}_{\F_8/\F_2},\qquad
 [2]\cdot z=z^2.
\]
Theorem~\ref{thm-aq-relative163-crossed-character} constructs
the unique continuous crossed character
\[
 z_{163}:G\longrightarrow\mathcal E,
 \qquad z_{163}|_H=0,\qquad
 z_{163}|_{R_{\rm quad}}=\mathfrak d_{163}\circ h_{163}.
\]
The resulting homomorphism
\[
 \pi=(z_{163},\bar\lambda_{163}):G\longrightarrow
        \mathcal E\rtimes C_3\simeq\mathfrak A_4
\]
has image exactly $C_3$ or $\mathfrak A_4$, corresponding to
$h_{163}(R_{\rm quad})=Q_{163}P_{163}$ or $P_{163}$.
The theorem gives the actual permutation isomorphism and
proves uniqueness of the representative zero on $H$.
Selecting which image occurs remains an open value question.

Theorem~\ref{thm-aq-mixed-beta-163} gives a second beta
expression for the same residual scalar. For $r\in R_{\rm quad}$,
put $\zeta=\zeta_{163}$ and
\[
                 k_r=\frac{B_r(\zeta,\zeta)}{B_r(\zeta^2,\zeta)}.
\]
Its principal component $k_r^+$ and the full power
$k_r^{2^{81}+1}$ belong to $P_{163}$, and
\[
 k_r^+\bmod Q_{163}P_{163}
 =k_r^{2^{81}+1}\bmod Q_{163}P_{163}
 =h_{163}(r)\bmod Q_{163}P_{163}.
\]
The proof uses the unique principal gamma function on the finite
cyclic group and compares the two operators on this specified quotient.

The central extension problem at this conductor has a complete
cohomological calculation. Write $P=P_{163}$,
$A=Q_{163}P_{163}$ and $E=P/A$, with the stable decomposition
$P=B_2\oplus L_{79}$, $A=2B_2\oplus L_{79}$.
Here $B_2$ and $L_{79}$ are free $\Z_2$-modules of ranks
$2$ and $79$, respectively, and $W=L_{79}/2L_{79}$.
For a quadratic form $q:E\to\F_2$, its polarization is
$q(v+w)+q(v)+q(w)$. The form which is one on each nonzero
vector of $E$ determines the quaternion extension
$Q_8\to E$. Let $\mathfrak q$ be its pullback to $P$,
with splitting $a\mapsto(a,1)$ on $A$.
In exponents, the quotient $C_3$ is identified with $\Z/3$
by sending the residue class of $2$ to $1$.

\begin{theorem}[The conductor-$163$ central class]
\label{thm-aq-main-relative163-central}
There are cyclotomic-equivariant isomorphisms
\[
\begin{aligned}
 H^1_{\cts}(P,A;\F_2)&=E^\vee,\\
 H^2_{\cts}(P,A;\F_2)&\simeq
 \operatorname{Quad}(E,\F_2)
       \oplus\operatorname{Bil}(E\times W,\F_2).
\end{aligned}
\]
The second space has dimension $161$. For the action of
$t=-[2]$ on $P$, its full module is
\[
 H^2_{\cts}(P,A;\F_2)
       \simeq\F_2[C_{81}]\oplus I,
\]
where $I$ is the augmentation summand; inversion acts trivially.
Its cyclotomic-invariant subspace is $\F_2\mathfrak q$,
and $\mathfrak q$ is fixed by every continuous automorphism
of the pair $(P,A)$.

Put $R=R_{\rm quad}$, $C=h_{163}(R)$ and
$J=\ker(h_{163}|_R)$. Let
\[
 o_2:\mathscr X(J)\longrightarrow H^2_{\cts}(C,A;\F_2)^G
\]
be the relative central-extension map defined above.
Use the marked central quotient
$p:Q_8\rtimes\langle\tau\rangle\to E\rtimes C_3$,
where $\tau^3=1$ cyclically permutes the three nonzero
quaternion quotient vectors. Its source is identified by
explicit matrices with $\operatorname{SL}_2(\F_3)$.
Let $\delta_\pi\in H^2_{\cts}(G,H;\F_2)$ be the
class of the pullback of $p$ along $\pi$, split over $H$
by $a\mapsto(a,\tau^{\bar\lambda_{163}(a)})$.
The following properties are equivalent:
\begin{enumerate}
\item $o_2$ has nonzero image;
\item there is a continuous surjective lift
$\widetilde\pi:G\to\operatorname{SL}_2(\F_3)$ of $\pi$
with $\widetilde\pi(a)=\tau^{\bar\lambda_{163}(a)}$ for $a\in H$;
\item $\pi$ is onto $\mathfrak A_4$ and $\delta_\pi=0$.
\end{enumerate}
The set of such normalized lifts, with surjectivity omitted,
is nonempty exactly when $\delta_\pi=0$; when nonempty it is
a torsor under $\Hom_{\cts}(B,\F_2)$ by central multiplication.
For $C=P$ every normalized lift is onto. For $C=A$ they are
the central twists of $g\mapsto\tau^{\bar\lambda_{163}(g)}$,
with image $C_3$ or $C_2\times C_3$.
\end{theorem}

Theorems~\ref{thm-aq-relative163-cohomology} and
\ref{thm-aq-relative163-binary-lift} prove these assertions.
The proof recovers a relative extension from its square and
commutator coordinates. The normalized binary lift is then
constructed by eliminating an explicit $E^\vee$-valued
conjugation cocycle. This identifies the finite quotient
attached to a nonzero central obstruction; it leaves the
value of that obstruction to be determined.

There is an exact finite evaluation of this same map.
In the group $\mathscr D$ of order $163\cdot4^{162}$ defined
in Section~\ref{sec-aq-finite-detection}, put $n=2^{81}+1$
and $a_j=2^{3j}\bmod163$. Retain its elements $X,Y$ and
$d=\zeta_{163}-1$. For every $r\in R_{\rm quad}$,
\[
 \prod_{j=0}^{26} f_{r^n}(X^{a_j},Y^{a_j})
                     =(2d^{-2}z_{163}(r),1).
\]
Here $r^n$ is the actual group power in $G$.
Theorem~\ref{thm-aq-finite-actual-power-detector} proves the
formula with that group law and with no division by a
possibly vanishing scalar difference.

The finite-shadow comparison is also explicit. Let
$L=\ker(F_2\to(\Z/163)^2)$ and
$\mathcal K_4=\ker(P_4\to(\Z/163)^6)$, and set
\[
 Q_2^{(j)}=F_2/\gamma_{j+1}(L)L^4,\qquad
 N^{(j)}=\gamma_{j+1}(\mathcal K_4)\mathcal K_4^4.
\]
The Fourier word of \eqref{eq-aq-finite-canonical-word}
has nonzero conductor-$163$ trace. It satisfies both cycles
in $Q_2^{(2)}$ and the pentagon modulo $N^{(2)}$, and defines
an isolated charming shadow. Every representative of its
class fails the two-cycle in $Q_2^{(3)}$. The reduction map
\[
 \operatorname{GT}^{\heartsuit}(N^{(3)})\longrightarrow
 \operatorname{GT}^{\heartsuit}(N^{(2)})
\]
therefore misses this specified class.
Theorems~\ref{thm-aq-finite-class-two-pentagon} and
\ref{thm-aq-finite-class-three-obstruction} and
Corollary~\ref{cor-aq-finite-shadow-nonsurjectivity} prove
these assertions by the actual cup and Magnus maps.
Theorem~\ref{thm-aq-finite-corrected-two-cycle} constructs a
second class-two shadow with the same metabelian detector
and with a complete class-three two-cycle. Its proof solves
the norm equation in the entire third Lie layer, retaining
the class-two pentagon. No full class-three pentagon or
realization by $G$ is asserted for that corrected class.

\subsection{Relation to the existing results}

Ihara constructed the Kummer and beta cocycles \cite{Ihara1986,Ihara2000}; Furusho records their definitions and proves a doubling identity from the modular and distribution relations
\cite[\S2.2--\S2.3; Theorem 3.1]{Furusho2003}. Enriquez proves that the distribution relation holds on full profinite GT
\cite[\S8, Theorem 8.1, equation (50)]{Enriquez2007}. The normalized form of Furusho's doubling identity gives the integral measure used here. The finite normalizer extensions then turn the local Hilbert-symbol corrections into characters on full GT. This identifies the maps linking those earlier identities to the restriction theorem.

Marin obtains the Kummer cocycle from rigidity of the
two-dimensional Burau representation
\cite[\S4, pp.~774--776]{Marin2008}.
His matrices $c(r)=\left(\begin{smallmatrix}1&r\\0&1\end{smallmatrix}\right)$
and $d_\lambda=\operatorname{diag}(1,\lambda)$ give
$R\circ g=\operatorname{Ad}(c(\rho(g))^{-1}d_\lambda^{-1})R$.
Multiplication by the scalar $\lambda$ makes the lower-right
entry one:
\[
 \lambda c(\rho(g))^{-1}d_\lambda^{-1}
   =\begin{pmatrix}\lambda&-\rho(g)\\0&1\end{pmatrix}.
\]
Thus his cocycle and the modular frame used here are related
by $\rho(g)=-8\rho_2(g)$. His product, denoted $*_M$, is
\[
 f_{g_1*_M g_2}
 =f_1(f_2x^{\lambda_2}f_2^{-1},y^{\lambda_2})f_2
 =f_2\Phi_{g_2}(f_1)
 \qquad\text{\cite[\S3.2, p.~772]{Marin2008}}.
\]
The second equality follows by conjugating both arguments
of $f_1$ by $f_2$. Hence the identity on pairs is a group
isomorphism $G_M^{\rm op}\to G$.
His law $\rho(g_1*_M g_2)=\lambda(g_2)\rho(g_1)+\rho(g_2)$
becomes exactly the left-action law fixed above under this
isomorphism. These formulas identify the cocycle, its sign
and its action convention.

The relation theorem \cite{H17} gives
\eqref{eq-aq-decomposition} and the modular relation.
The pro-$2$ group theorem \cite[Theorems A--C]{E_IA_00_GT2}
determines the pro-$2$ free-group image and its integral
leading Lie lattices. The public quadratic paper already
contains the canonical splitting
\cite[Corollary~4.23]{Gentle2026}; the inclusion of $N$
identifies its relative factor with $B$ as in
Proposition~\ref{prop-aq-main-structural}. The present
quadratic restriction theorem computes the full target and
its section, and the normalization theorems identify the
same relative factor on the successive subgroups.

For the CM calculation the classical predecessors are
particularly explicit. Ewing's Atiyah--Bott calculation
gives the cyclotomic lattices and the corresponding positive
circular-unit spaces \cite[\S\S3--6]{Ewing1979}.
The operator identity
$Q_p=([2]-2)(1-s)\Theta_p/2$ and the lattice map in
Section~\ref{sec-aq-cm-general} identify its quotient with
the reflex quotient used here. Proposition
\ref{prop-aq-cm-circular-unit-comparison} gives the additional
index reversal and the map from circular units to the full
real-unit square classes. The ranks in degrees $29,113,163$
and the full-unit phenomenon at $163$ therefore carry
Ewing's credit. The arithmetic image theorem uses these
maps together with CM reciprocity and the Jacobi-sum
comparison of Anderson, in Otsubo's homology formulation
\cite[Theorem~8.1 and Remark~8.3]{Otsubo2016}.
Its mixed inertia words realize the resulting images after
the other normalization coordinates have been killed.

The tower and operadic constructions provide compatible
geometric descriptions of the actions used here.
Lochak--Nakamura--Schneps construct the full GT action on
$\widehat\Gamma_{g,0}$ and $\widehat\Gamma_{g,1}$ for
$g>0$ \cite[Theorems~1.1 and~7.1]{LNS2026}.
Their braid-to-Dehn-twist homomorphisms intertwine the
actions \cite[\S4.1 and Proposition~4.3]{LNS2026}.
Robertson--Singh identify the object-fixing endomorphisms
of the profinite cyclic ribbon-braid operad with the GT
monoid, and the group of connected components of its derived
automorphism space with $G$
\cite[Theorems~5.5, 5.8 and Corollary~5.9]{RobertsonSingh2026}.
The comparison to our cyclic-cover representations is
restriction to three strands, passage from $P_3$ to
$P_3/Z(P_3)\cong F_2$ with
$x=A_{12},y=A_{23}$, and then the action on the cover's
homology. The based representative is precisely
$x\mapsto x^\lambda,\ y\mapsto f^{-1}y^\lambda f$.
Basualdo Bonatto--Robertson construct the surface modular
operad $\mathbf S$. Their restriction map on object-fixing
endomorphisms is an isomorphism
\[
 \operatorname{End}_0(\widehat{\mathbf S})
   \xrightarrow{\sim}
 \operatorname{End}_0(\operatorname{tr}_{\leq1}
                            \widehat{\mathbf S})
\]
\cite[Theorem~3.18 and Corollary~4.4]{BasualdoRobertson2026}.
Their Nakamura--Schneps action restricts along
$\widehat\Gamma\hookrightarrow G$ to the same genus-zero
ribbon-braid action \cite[Theorem~4.9]{BasualdoRobertson2026};
Corollary~6.23 gives its comparison with the genus-one
truncation of the profinite homotopy tower.

Hoshi--Mochizuki--Tsujimura characterize the conjugacy class
of $H$ inside $G$ by maximality among the closed subgroups
satisfying their algebraic-ampleness condition
\cite[Theorem~5.17(ii), pp.~97--98]{HMT2025}.
This relates directly to the quotient used here: replacing
$H$ by $gHg^{-1}$ replaces $K$ by $gKg^{-1}$, and
$gkg^{-1}k^{-1}\in[G,N]$ for $k\in K$. Hence the defining
closed subgroup $\overline{[G,N]K}$, and therefore $B$,
is unchanged. This gives the explicit passage from their
conjugacy-class construction to the relative quotient.

\section{Proof overview}
\label{sec-aq-proof-overview}

The decomposition $G=NH$ first reduces the abelianization problem to the conjugation-invariant quotient of $N$ that kills $K$. Its exact splitting follows by writing $g=nh$ and checking that the class of $n$ is independent of the decomposition. Transgression then expresses the character restriction problem as a comparison of inflation kernels over the explicit affine group $A$.

At coefficient two, the affine extension contributes one class beyond the cyclotomic cups. A cubic Magnus coefficient detects it. The normalized beta doubling identity supplies a measure on $\Z_2$ invariant under negation and compatible with doubling. Its odd part has mass zero, and $t^2-1$ is divisible by eight there. This is the integral reason that division of the cubic coefficient by eight is allowed.

For the remaining classes, local and global class field theory computes the exact cyclic correction needed to make each cup vanish on $G_{\Q}$. To lift the corrected class, take the compact homology of a cyclic cover of the thrice-punctured line. Peripheral preservation gives a symplectic similitude whose multiplier is the cyclotomic character. The normalizer of the deck action is an extension of a cyclotomic quotient by a product of tori. An invariant quadratic character of these tori turns that extension into the required corrected cup. The calculation records both the commutator of two lifts and the powers of each lift; the latter determine the cyclic correction terms.

For the classes involving the quadratic character of two, the calculation takes place over $\Z_2$ and factors through reduction modulo eight. The square of a lift of multiplier $-1$ contributes one of the necessary cyclic terms. For two odd-prime indices, finite-field homology suffices. These constructions exhaust the target basis, proving surjectivity and giving the section in the statement. The odd coefficient calculation uses the cyclotomic eigenspace of the global Brauer group and determines its correction coefficients one place at a time.

The normalization argument first identifies the intersection
of the full rational-radical field with the maximal pro-two
extension. The commutator module of $C_2*_{\!2}\Z_2$ is cyclic
over $\Z_2[[\gamma-1]]$; evaluating $\gamma$ at $5$ gives
exactly the radical extension generated by the two-power
roots of two. This yields the arithmetic fiber product.
The elliptic representations then identify the cubic and
harmonic coordinates, including the relation
$\nu_3=\tau+\psi_3$. Coprime quotient arguments remove
the odd actions, and the quadratic section gives the full
arithmetic image of the remaining pro-two coordinates.

For each higher cyclic cover, the reflex norm determines
the local inertia image $Q_pP_p$. Mixed commutators with
inertia at $p$ isolate that coordinate while killing the
other covers and all earlier normalizations. The quotient
$P_p/Q_pP_p$ is tested in the first principal-unit layer.
Jacobi sums identify its arithmetic dual with the indicated
real-unit square classes, giving the exact global image.
The identity $Q_p(1)=\pm1$ then separates individual
coordinates in every simultaneous image. Finally a normal
pro-odd inertia subgroup annihilates the cohomology of the
relative quotient's quadratic character module. Extension
of an intrinsic character is consequently governed by its
relative central class; the product calculation reduces
that class to finitely many individual primes.

\section{The arithmetic quotient}
\label{sec-aq-arithmetic-quotient}

We first identify the quotient through which the multiplier and the Kummer
cocycle of~$2$ factor. Put
\[
 G=\widehat{\mathrm{GT}},\quad H=G_{\mathbb Q},\quad
 N=\ker(\lambda,\rho_2),\quad
 K_2=\mathbb Q(\mu _\infty,2^{1/\infty}),\quad K=G_{K_2},
 \qquad U=\widehat{\mathbb Z}^{\times}.
\]
The embedding of $H$ in $G$ is understood throughout. We use the decomposition
$G=NH$ of \cite[Theorem~2]{H17}, the cocycle identity
\[
 \rho _2(gg')=\rho _2(g)+\lambda(g)\rho _2(g'),
\]
and the fact that $\rho _2$ restricts to the Kummer cocycle of the positive
coherent roots of~$2$; see \cite[Definition~5.1]{NS2000} and
\cite[Lemma~7]{H17}. Define the additive quadratic character
$\epsilon _8:U\to\mathbb F _2$ by
\[
 \epsilon _8(a)=
 \begin{cases}
 0,&a\equiv 1,7\pmod 8,\\
 1,&a\equiv 3,5\pmod 8.
 \end{cases}
\]

\begin{proposition}\label{prop-aq-arithmetic-affine}
The subgroup $N$ is closed and normal in $G$, and $N\cap H=K$.
The map $(\lambda,\rho _2)$ identifies $G/N$ with
\[
 A=\{(a,r)\in U\ltimes\widehat{\mathbb Z}:
                 r\bmod 2=\epsilon _8(a)\},
 \qquad
 (a,r)(b,s)=(ab,r+as).
\]
This identifies $G/N$ canonically with $\operatorname{Gal}(K_2/\mathbb Q)$.
In particular $\rho _2\bmod 2=\epsilon _8\circ\lambda$ on $G$.
\end{proposition}

\begin{proof}
The cocycle identity makes $(\lambda,\rho _2)$ a continuous homomorphism to
the affine semidirect product. Its kernel is $N$, so $N$ is closed and normal.
On $H$ the simultaneous kernel fixes every root of unity and every coherent
root of~$2$, and is consequently $K$.

We need the precise Kummer image over $\mathbb Q^{\mathrm{ab}}
=\mathbb Q(\mu _\infty)$. It is a closed subgroup $J$ of
$\widehat{\mathbb Z}$. For a positive integer $d$, the inclusion
$J\subset d\widehat{\mathbb Z}$ is equivalent to
$2^{1/d}\in\mathbb Q^{\mathrm{ab}}$. This happens exactly for $d=1,2$.
Indeed $X^d-2$ is Eisenstein; if $d>2$, the field generated by its positive
real root is real and misses a nonreal conjugate, so is not normal over
$\mathbb Q$. Every finite subfield of an abelian Galois extension is normal.
Closed subgroups of $\widehat{\mathbb Z}$ have the form
$\prod_p p^{e_p}\mathbb Z_p$ with $e_p\in\mathbb N\cup\{\infty\}$,
and the inclusions in $d\widehat{\mathbb Z}$ determine all the $e_p$.
Thus $J=2\widehat{\mathbb Z}$.

Given $g\in G$, choose $h\in H$ with $\lambda(h)=\lambda(g)$.
The element $gh^{-1}$ has multiplier one, and
\cite[Lemma~7(c)]{H17} gives $\rho _2(gh^{-1})\in2\widehat{\mathbb Z}$.
The cocycle identity therefore gives
$\rho _2(g)\equiv\rho _2(h)\pmod2$. On $H$ this parity is the action
on $\sqrt2=\zeta _8+\zeta _8^{-1}$, namely $\epsilon _8(\lambda(h))$.
For each fixed multiplier, the Kummer values on $H$ fill the corresponding
coset of $2\widehat{\mathbb Z}$, by the preceding calculation. Thus the
image of $H$ is exactly $A$. The decomposition $G=NH$ shows that $G$ has
the same image. Finally the continuous bijection $H/K\to G/N$ is a
homeomorphism, since its source is compact and its target Hausdorff.
\end{proof}

\begin{proposition}\label{prop-aq-arithmetic-commutators}
Let $T=\{(1,2t):t\in\widehat{\mathbb Z}\}\subset A$.
Then
\[
 \overline{[A,A]}=T,\qquad
 \overline{[A,T]}=\{(1,4t):t\in\widehat{\mathbb Z}\}.
\]
Every finite $p$-group quotient of $A$ is abelian when $p$ is odd.
Every finite quotient of $A$ which is a $2$-group of nilpotency class at
most two has commutator subgroup of order at most two.
\end{proposition}

\begin{proof}
The quotient $A/T=U$ is abelian. Choose $a\in U$ whose $2$-adic
component is~$3$ and whose odd-primary components are~$1$.
Then $(a,1)\in A$, and its commutator with $c=(-1,0)$ is $(1,2)$.
The closed subgroup generated by this translation is $T$, proving the first
equality. Conjugation by $(a,r)$ multiplies a translation coordinate by~$a$.
Thus $[A,T]$ consists of coordinates generated by $(a-1)2t$.
They are all divisible by~$4$ at the prime~$2$, and $a=-1$ produces
$(1,-4)$, whose closed cyclic subgroup is $4\widehat{\mathbb Z}$.
This proves the second equality.

The element $c$ has order two and acts on $T$ by inversion. It maps to the
identity in an odd-primary finite group, so the image of $T$ in such a
group has exponent dividing two and is trivial. The quotient is therefore
abelian. A quotient of nilpotency class at most two kills $[A,T]$, and its
commutator subgroup is consequently a quotient of
$T/\overline{[A,T]}\simeq C_2$.
\end{proof}

\section{Characters and the cyclotomic abelianization}
\label{sec-aq-characters-abelianization}

The decomposition $G=NH$ separates the characters obtained from the multiplier
from the characters that could distinguish $G$ from $H$. All characters
in this section are continuous, and all abelianizations are profinite.

\begin{lemma}\label{lem-aq-character-gluing}
Let $G=NH$ be a profinite group with $N$ closed and normal and $H$ closed,
and put $K=N\cap H$. Let $M$ be a finite abelian group with trivial action.
An invariant character $\psi:N\to M$ and a character $\eta:H\to M$
extend to a character of $G$ if and only if $\psi|_K=\eta|_K$.
The extension is unique and is given by
\[
 \chi(nh)=\psi(n)+\eta(h).
\]
\end{lemma}

\begin{proof}
Necessity follows by restriction. If $nh=n'h'$, then
$n'^{-1}n=h'h^{-1}\in K$, so the proposed two values coincide.
The identity
\[
 (n_1h_1)(n_2h_2)=n_1(h_1n_2h_1^{-1})h_1h_2
\]
and invariance of $\psi$ prove additivity. The multiplication map
$N\times H\to G$ is a continuous surjection from a compact space to a
Hausdorff space and hence is a quotient map. The displayed function on
$N\times H$ is continuous and constant on its fibres, proving continuity
on $G$. Uniqueness follows from $G=NH$.
\end{proof}

In our arithmetic situation define
\[
 C_N=\overline{\langle[g,n],k:g\in G,\ n\in N,\ k\in K\rangle},
 \qquad B=N/C_N.
\]
The group $B$ is abelian, since $C_N$ contains $[N,N]$; it is also the
largest quotient of $N$ on which conjugation by $G$ and the image of $K$
are both trivial.

The splitting in \cite[Corollary~4.23]{Gentle2026} has second factor
$K_G=\ker(G^{\ab}\to U)$. We give the exact identification $B\to K_G$
induced by $N\to G^{\ab}$, together with the character restriction map.

\begin{proposition}\label{prop-aq-abelian-splitting}
There is a canonical isomorphism of profinite abelian groups
\[
 G^{\mathrm{ab}}\simeq U\times B
\]
under which the multiplier is the first projection. Moreover
\[
 C_N=N\cap\overline{[G,G]},\qquad
 B\simeq\bigl(G/\overline{\langle\!\langle H\rangle\!\rangle}\bigr)^{\mathrm{ab}}.
\]
For every prime $p$, put
\[
 X_p=H^1(N,\mathbb F_p)^G,
 \qquad r_p:X_p\longrightarrow H^1(K,\mathbb F_p).
\]
Restriction gives canonical identifications
\begin{align*}
 \ker r_p&\simeq\operatorname{Hom}_{\mathrm{cts}}(B,\mathbb F_p),\\
 H^1(G,\mathbb F_p)&\simeq
 \lambda^*H^1(U,\mathbb F_p)\oplus\ker r_p.
\end{align*}
Consequently $\ker r_p=0$ if and only if every continuous
$\mathbb F_p$-character of $G$ factors through the multiplier.
The multiplier identifies $G^{\mathrm{ab}}$ with $U$ if and only if
$N\subset\overline{[G,G]}$, and this holds if and only if $\ker r_p=0$
for every prime~$p$.
\end{proposition}

\begin{proof}
Kronecker--Weber identifies $H^{\mathrm{ab}}$ with $U$ through the
cyclotomic character. Since $K$ fixes $\mathbb Q^{\mathrm{ab}}$, it lies
in $\overline{[H,H]}$ and hence in $\overline{[G,G]}$.
The map $N\to G^{\mathrm{ab}}$ therefore factors through $B$.
Conversely the rule
\[
 nh\longmapsto(\lambda(h),n\bmod C_N)
\]
is well-defined: changing the decomposition changes $n$ by an element of
$K$, which is zero in $B$. It is continuous by the compact quotient
argument of Lemma~\ref{lem-aq-character-gluing}. It is a homomorphism because
conjugation by $H$ is trivial on $B$. The maps
$H^{\mathrm{ab}}=U\to G^{\mathrm{ab}}$ and $B\to G^{\mathrm{ab}}$
give the inverse of the resulting homomorphism
$G^{\mathrm{ab}}\to U\times B$: both composites are the identity on the
images of $N$ and $H$, which generate the relevant groups.
This proves the splitting and the formula for $C_N$.
Killing $H$ and then abelianizing imposes exactly the relations defining
$C_N$, which proves the second description of~$B$.

Apply Lemma~\ref{lem-aq-character-gluing} with $\eta=0$ to identify the
restriction kernel. Every character of $H$ is the pullback of a unique
character of $U$ and vanishes on $K$. Subtracting that pullback from a
character of $G$ gives the asserted direct sum, or it follows directly
from the abelian splitting. Finally a nonzero profinite abelian group has
a nonzero finite abelian quotient, and that quotient has a quotient
$C_p$ for some prime $p$. Thus $B=0$ if and only if it has no character
to $\mathbb F_p$ for any prime~$p$.
\end{proof}

The expression ``the abelianization is $U$'' in this proposition specifies
the multiplier map. The kernel assertion does not follow from an
unmarked abstract isomorphism of profinite abelian groups.

\subsection{The transgression describes the image}

The next proposition places the restriction kernel and the inflation kernel in one exact sequence, with the comparison map given by transgression.
Write
\[
 Y_p=H^1(K,\mathbb F_p)^H.
\]
Restriction $r_p$ lands in $Y_p$, and $A=G/N=H/K$ acts on $K$ through
conjugation by $H$.

\begin{proposition}\label{prop-aq-transgression-comparison}
The transgression
$d_H:Y_p\to H^2(A,\mathbb F_p)$ is injective and identifies $Y_p$ with
\[
 \ker\bigl(H^2(A,\mathbb F_p)\longrightarrow H^2(H,\mathbb F_p)\bigr).
\]
There is an exact sequence
\[
 0\longrightarrow\operatorname{Hom}_{\mathrm{cts}}(B,\mathbb F_p)
 \longrightarrow X_p
 \xrightarrow{\ d_Hr_p\ }
 \ker\bigl(H^2(A,\mathbb F_p)\longrightarrow H^2(G,\mathbb F_p)\bigr)
 \longrightarrow0.
\]
Thus, under the injection $d_H$, the image of restriction is precisely
the inflation kernel for~$G$.
\end{proposition}

\begin{proof}
For completeness, we describe the central-extension form of the
five-term argument. Given a conjugation-invariant character
$\psi:N\to\mathbb F_p$, its pushout extension is
\[
 E_\psi=(\mathbb F_p\times G)/
       \{(-\psi(n),n):n\in N\}.
\]
The subgroup being divided out is closed and normal, by the invariance
of $\psi$. The quotient is a central extension of $A$ by $\mathbb F_p$;
its class is $d_G\psi$, with a consistent choice of the transgression
sign. A splitting of this extension is equivalent to a character of
$G$ extending $\psi$: in one direction subtract the splitting from the
natural lift $g\mapsto[0,g]$, and in the other use the character to
define a splitting independent of the lift from~$A$.

More generally, a central extension of $A$ becomes trivial after
inflation to $G$ if and only if it admits a continuous homomorphism
$G\to E$ lifting $G\to A$. Restricting such a lift to $N$ gives an
invariant character $\psi$, and the map
$[z,g]\mapsto z\,\widetilde g$ identifies its pushout with $E$.
This proves exactness at $X_p$ and identifies the image of $d_G$ with
the indicated inflation kernel. The construction respects sums of
characters and Baer sums of central extensions, so these are linear
maps.

Apply the same argument to $H$ and $K$. A character of $K$ in the
kernel of $d_H$ extends to $H$. Every character of $H$ factors through
$U$ and therefore vanishes on $K$, so $d_H$ is injective. The preceding
lifting argument gives its image. Finally pulling the pushout extension
back from $G/N$ along $H/K$ is the same construction with $\psi|_K$.
Thus $d_G=d_Hr_p$. Proposition~\ref{prop-aq-abelian-splitting} identifies the
kernel of $d_G$, proving the displayed exact sequence.
\end{proof}

\section{The arithmetic invariant characters}
\label{sec-aq-arithmetic-target}

The target allowed by Galois invariance is already infinite dimensional.
Its size does not determine which characters extend across $K\subset N$.

\begin{theorem}\label{thm-aq-arithmetic-target-dimension}
One has
\[
 \dim_{\mathbb F_2}H^1(G_{K_2},\mathbb F_2)^{G_{\mathbb Q}}=\aleph_0.
\]
An explicit independent family is given, for the odd rational
primes $q$, by the quadratic extensions $K_2(q^{1/4})/K_2$.
Equivalently these are the Kummer classes of $\sqrt q$ in
$K_2^\times/(K_2^\times)^2$.
\end{theorem}

\begin{proof}
For an odd prime $q$, the square of the positive fourth root $q^{1/4}$
belongs to $\mathbb Q^{\mathrm{ab}}\subset K_2$. The extension in the
statement is therefore at most quadratic. It is normal over $\mathbb Q$,
because its other conjugates are $i^j q^{1/4}$ and $i\in K_2$.
Its character, if nonzero, is invariant under $H$, because conjugation
acts trivially on a group of order two.

Suppose that a nonempty finite product of these characters is zero.
Let $a$ be the product of the corresponding distinct odd primes. Then
$a^{1/4}\in K_2$. The extension
$\mathbb Q^{\mathrm{ab}}(a^{1/4})/\mathbb Q^{\mathrm{ab}}$ is a
nontrivial quadratic extension. To see nontriviality, $X^4-a$ is
Eisenstein at any prime dividing $a$, and its positive real root
generates a nonnormal real field, which cannot lie in
$\mathbb Q^{\mathrm{ab}}$. By Proposition~\ref{prop-aq-arithmetic-affine},
$\operatorname{Gal}(K_2/\mathbb Q^{\mathrm{ab}})=2\widehat{\mathbb Z}$
has exactly one subgroup of index two. Its quadratic subfield is
$\mathbb Q^{\mathrm{ab}}(2^{1/4})$. The two quadratic fields are
therefore equal, so the product $a^{1/4}2^{1/4}=(2a)^{1/4}$ lies in
$\mathbb Q^{\mathrm{ab}}$: their common nontrivial automorphism negates
both factors. But $X^4-2a$ is Eisenstein at~$2$, and its positive root
again generates a real nonnormal field. This contradiction proves
nontriviality and independence of the whole quadratic family.

Finally the algebraic field $\overline{\mathbb Q}$ is countable.
Every quadratic extension of $K_2$ inside it is generated by
one element, so there are at most countably many such extensions.
Each has finitely many characters. This gives the countable upper
bound, while the preceding arguments give arbitrarily large finite
independent families at coefficient two.
\end{proof}

\section{Infinitely many invariant quadratic characters of the normalized group}
\label{sec-aq-quadratic-dimension}

Ihara's Kummer cocycles give explicit invariant quadratic characters.
We specify the generator convention before comparing them to the modular
frame cocycle used in the definition of~$N$.

Let $d$ be a positive integer and put
\[
 F=\widehat F_2=\langle x,y\rangle,\qquad
 H_d=\ker(F\longrightarrow\mathbb Z/d\mathbb Z),
 \quad x\longmapsto1,\quad y\longmapsto0.
\]
The Schreier basis of $H_d$ consists of $x^d$ and
$y_j=x^jyx^{-j}$ for $0\leq j<d$. Let
$\ell_d:H_d\to\widehat{\mathbb Z}$ send $y_0$ to~$1$ and the other
basis elements to~$0$. For $g=(\lambda,f)\in\GT$ define
\[
 \rho_d(g)=\ell_d(f).
\]
The sign here uses the generators of Nakamura and Schneps.
Their comparison with Ihara's generators is explicit
\cite[\S2, immediately after (2.1), author p.~7]{NS2000}.
Let $J$ invert both free generators and let $C=(-1,1)\in G$.
The product law gives
\[
 C(\lambda,f)C^{-1}=(\lambda,J(f)).
\]
On the abelianization of $H_d$, $J$ sends
$[y_j]$ to $-[y_{-j}]$ and $[x^d]$ to $-[x^d]$.
Thus $\ell_d(J(f))=-\ell_d(f)$.
Furusho's Ihara coordinate is $-\ell_d$ in the inverted generators
\cite[\S2.2, p.~100]{Furusho2003}; its transport to the generators
used here is $+\ell_d$. The corresponding Galois embeddings differ
by conjugation by complex conjugation, which belongs to $H$.
Their subgroup images therefore agree. On the affine quotient the
change of coordinate is the explicit isomorphism
$(u,t)\mapsto(u,-t)$, which preserves the parity condition defining $A$.
For $d=2$, this $+\ell_2$ is the modular frame cocycle
\cite[Definition 5.1 and Proposition 5.3]{NS2000};
\cite[Lemma 7 and Proposition 11]{H17}.
The following verification records the product law in this convention.

\begin{lemma}\label{lem-aq-ihara-cocycle}
For $g,g'\in\GT$,
\[
 \rho_d(gg')=\rho_d(g)+\lambda(g)\rho_d(g').
\]
If $n\in N$, then
\[
 \rho_d(gng^{-1})=\lambda(g)\rho_d(n).
\]
\end{lemma}

\begin{proof}
The automorphism $\Phi_g:x\mapsto x^\lambda$,
$y\mapsto f^{-1}y^\lambda f$ preserves $H_d$. On its abelianization,
\[
 [x^d]\longmapsto\lambda[x^d],\qquad
 [y_j]\longmapsto\lambda[y_{\lambda j\bmod d}].
\]
The two conjugating contributions of $f$ cancel. Replacing an exponent
$\lambda j$ by its residue modulo $d$ only conjugates by a power of
$x^d$, which is also invisible in the abelianization. Since $\lambda$
is a unit modulo $d$, index zero has no preimage other than zero.
Consequently $\ell_d\Phi_g=\lambda\ell_d$.
With the convention $\Phi_{gg'}=\Phi_g\Phi_{g'}$, the second coordinate
is $f_{gg'}=f_g\Phi_g(f_{g'})$. Applying $\ell_d$ proves the first
formula. Applying it twice to $gng^{-1}$, and using $\lambda(n)=1$,
cancels the terms involving $\rho_d(g)$ and proves the second.
\end{proof}

\begin{lemma}\label{lem-aq-cyclic-cover-symmetry}
Let $F=\widehat F_2=\langle x,y\rangle$. Suppose a continuous
automorphism $\phi$ satisfies
\[
 \phi(x)=x,\qquad \phi(y)=f^{-1}yf,\qquad
 f\in\overline{[F,F]},
\]
and $\phi(xy)$ is conjugate to $xy$. For a positive integer $n$, use
the free basis
\[
 X=x^n,\qquad Y_j=x^jyx^{-j}\quad(0\leq j<n)
\]
of $H_n$. If $[f]=a[X]+\sum_{j=0}^{n-1}c_j[Y_j]$ in
$H_n^{\mathrm{ab}}$, then
\[
 a=0,\qquad \sum_{j=0}^{n-1}c_j=0,\qquad
 c_j=c_{-j\bmod n}\quad(0\leq j<n).
\]
\end{lemma}

\begin{proof}
The map $H_n^{\mathrm{ab}}\to F^{\mathrm{ab}}$ takes $[X]$ to
$n[x]$ and every $[Y_j]$ to $[y]$. Hence $na=0$ and $\sum c_j=0$.
Multiplication by $n$ is injective on $\widehat{\mathbb Z}$, so $a=0$.
The automorphism preserves $H_n$, fixes $X$, and sends
\[
 Y_i\longmapsto f_i^{-1}Y_if_i,\qquad f_i=x^ifx^{-i}.
\]
Conjugation by $x$ cyclically permutes the $[Y_j]$ in the abelianization
and fixes $[X]$, so $[f_i]=\sum_jc_{j-i}[Y_j]$, with indices modulo $n$.

The boundary word
\[
 P=Y_0Y_1\cdots Y_{n-1}X=(yx)^n
\]
is a power of a conjugate of $xy$, and therefore
$\phi(P)=tPt^{-1}$ for some $t\in F$. Multiplying $t$ on the right
by a suitable integer power of $yx$ makes $t$ belong to $H_n$ without
changing this equality: $yx$ centralizes $P$ and generates $F/H_n$.

Work in the quotient of $H_n$ of nilpotency class two, and use the
commutator convention $[u,v]=uvu^{-1}v^{-1}$. The commutator pairing
identifies its degree-two group with the exterior square of
$H_n^{\mathrm{ab}}$ over $\widehat{\mathbb Z}$. In particular the
commutators of distinct basis elements are independent. This independence
can also be checked in finite unitriangular $3$-by-$3$ matrix groups:
map one chosen pair of generators to the two elementary generators and
all other generators to the identity, for every finite modulus.
Using the same symbols for degree-one vectors, the boundary identity gives
\[
 \sum_{i=0}^{n-1}[Y_i,[f_i]]
       =\left[[t],X+\sum_{i=0}^{n-1}Y_i\right].
\]
Here each outer bracket is the bilinear commutator pairing; $[f_i]$
and $[t]$ denote degree-one vectors. Write
$[t]=t_XX+\sum_i t_iY_i$. The coefficient of $[X,Y_i]$ on the left
is zero because every $[f_i]$ has zero $X$-coordinate. On the right it
is $t_X-t_i$. Thus every $t_i=t_X$, and the right side is zero.
For $i<j$, the left side has coefficient $c_{j-i}-c_{i-j}$ at
$[Y_i,Y_j]$. Taking $i=0$ gives the asserted symmetry.
\end{proof}

\begin{theorem}\label{thm-aq-all-kummer-parity}
For every positive integer $d$, Ihara's integral Kummer cocycle is even
on the multiplier-one subgroup of the full group:
\[
 \rho_d\bigl(\ker(\lambda:\widehat{\mathrm{GT}}\to U)\bigr)
       \subset2\widehat{\mathbb Z}.
\]
On the whole full group it satisfies
\[
 \rho_d\bmod2=\epsilon_d\circ\lambda,
\]
where $\epsilon_d:U\to\mathbb F_2$ is the additive quadratic
Dirichlet character of $\mathbb Q(\sqrt d)$.
\end{theorem}

\begin{proof}
The two cycle equations at multiplier one give the positive peripheral
preservation in Lemma~\ref{lem-aq-cyclic-cover-symmetry}. Apply that lemma
with $n=2d$. Pairing indices $j$ and $-j$ gives
\[
 0=\sum_{j=0}^{2d-1}c_j
   =c_0+c_d+2\sum_{j=1}^{d-1}c_j.
\]
Under $H_{2d}\subset H_d$, only $Y_0$ and $Y_d$ among these basis
elements have nonzero $y$-coordinate in $H_d^{\mathrm{ab}}$, and that
coordinate is one for each. Indeed $Y_{j+d}=x^dY_jx^{-d}$.
The element $x^{2d}$ has zero $y$-coordinate as well. Consequently
\[
 \rho_d=\ell_d(f)=c_0+c_d\in2\widehat{\mathbb Z}.
\]
For a general full-GT element $g$, choose $h\in G_{\mathbb Q}$ with
$\lambda(h)=\lambda(g)$. The cocycle identity and the first assertion
give $\rho_d(g)\equiv\rho_d(h)\pmod2$. The latter is the action
of $h$ on $\sqrt d$, and hence is $\epsilon_d(\lambda(g))$.
\end{proof}

\begin{theorem}\label{thm-aq-quadratic-dimension}
The vector space of invariant continuous quadratic characters of the
normalized subgroup has dimension
\[
 \dim_{\mathbb F_2}H^1(N,\mathbb F_2)^{\widehat{\mathrm{GT}}}
 =\aleph_0.
\]
For every positive integer $d$ the formula
\[
 \psi_d^N=\frac{\rho_d|_N}{2}\bmod2
\]
defines a continuous invariant quadratic character. For the odd rational
primes $q$, the characters $\psi_q^N$ are linearly independent and
restrict to the characters of $K_2(q^{1/4})/K_2$. Thus
\[
 \dim_{\mathbb F_2}\operatorname{im}r_2=\aleph_0.
\]
More precisely, for distinct odd primes $q_1,\ldots,q_m$, let
$R:N\to\mathbb Z_2^m$ be the vector of the $2$-adic components of
$\rho_{q_1},\ldots,\rho_{q_m}$. Then
\[
 R(K)=R(N)=2\mathbb Z_2^m,
\]
and restriction is injective on the $m$-dimensional character space
obtained by pullback from this lattice.
\end{theorem}

\begin{proof}
Theorem~\ref{thm-aq-all-kummer-parity} permits division by two on $N$.
Since $\lambda=1$ there, the result is a continuous homomorphism.
The conjugation formula of Lemma~\ref{lem-aq-ihara-cocycle} and the fact
that every multiplier is odd make its reduction modulo two invariant.
On $K$, the character $\psi_q^N$ is the ordinary fourth-root Kummer
character because $K$ fixes $\sqrt q$. Independence follows from
Theorem~\ref{thm-aq-arithmetic-target-dimension}.

The vector $R$ is a continuous homomorphism. On $K$ it is the vector of ordinary Kummer
characters of the $q_j$. All their values are even, since $K$ fixes
$\sqrt{q_j}$. Modulo four, half their values are precisely the
independent quadratic characters of
Theorem~\ref{thm-aq-arithmetic-target-dimension}. Thus the image of $R(K)$
modulo $4\mathbb Z_2^m$ is all of
$2\mathbb Z_2^m/4\mathbb Z_2^m$.

A closed additive subgroup of $\mathbb Z_2^m$ is a
$\mathbb Z_2$-submodule, because integer multiplication extends by
continuity to $2$-adic scalar multiplication. A closed submodule
$M\subset2\mathbb Z_2^m$ whose reduction modulo four is onto equals
$2\mathbb Z_2^m$. Explicitly, approximate any vector modulo four by
an element of $M$, then correct the error modulo eight by twice an
element of $M$, and continue. The convergent sum belongs to $M$ by
closedness. Apply this to the compact image $R(K)$.

The parity theorem gives $R(N)\subset2\mathbb Z_2^m$, and the reverse
inclusion follows from $K\subset N$. Hence $R(N)=R(K)$.
Conjugation acts on this lattice by the odd scalar $\lambda(g)$, so
all its quadratic characters are invariant. Its character space has
dimension $m$, and restriction to $K$ is injective because $R(K)=R(N)$.

There is also a countable upper bound. The finitely generated free
profinite group $\widehat F_2$ has a countable base, as there are only
countably many finite quotients with specified generator images.
Thus $U\times\widehat F_2$, its closed subspace $G$, and the closed
subgroup $N$ are compact metrizable spaces. Such a space has countably
many clopen subsets: each is a finite union of members of a countable
base. A continuous function to $\mathbb F_2$ is determined by its
zero fibre. Consequently $H^1(N,\mathbb F_2)$, and hence its invariant
subspace, is countable. The lower bounds for arbitrary $m$ prove the
dimension formula.

The same upper bound applies to the restriction image, while the
independent quartic restrictions give its countably infinite dimension.
\end{proof}

The quartic characters will form one part of the complete arithmetic basis. The cubic coefficient supplies the additional affine class, and cyclic-cover homology supplies the corrected cup-product classes.

\section{The normalized duplication identity}
\label{sec-aq-normalized-duplication}

The normalized duplication identity supplies the integral boundary measure and the comparison between cyclic-cover characters and Kummer coordinates. We prove the identity in the full completed coefficient algebra, using Enriquez's distribution theorem and the modular relation. The group identities follow the framework of Furusho's proof of his Theorem~3.1 \cite[pp.~102--107]{Furusho2003}; we give the Fox calculation explicitly, with its integral chain rule.

For a coefficient prime $\ell$, the full coefficient algebra is
$\Lambda_\ell=\Z_\ell[[\Zh^2]]$, the inverse limit of the finite group algebras with coefficients $\Z/\ell^n$ and finite exponent quotients of $\Zh^2$. The projection $\Zh^2\to\Z_2^2$ induces the formal quotient
$\Lambda_2\to\Z_2[[\Z_2^2]]=\Z_2[[X-1,Y-1]]$.
For a finite-order character, the map instead factors through its finite exponent quotient and then through the corresponding coefficient-ring character. In particular evaluation at an odd root $\zeta$ uses
$\Zh^2\to(\Z/p)^2$ followed by $X,Y\mapsto\zeta$ in the unramified two-adic ring. These are the specified maps from the full algebra; the finite-character evaluation is used directly, with no substitution into the formal quotient. We write $R$ and $B$ for their images under the map under discussion.

For $g=(1,f)\in N$, let $R$ be the image of $f$ in the completed metabelian commutator module, with generator $[x,y]=xyx^{-1}y^{-1}$. In multiplicative variables $X,Y$, put
\[
 B(X,Y)=1+(X-1)(Y-1)R(X,Y).
\]
The abelianized Fox derivatives satisfy
\begin{equation}
 \begin{aligned}
 f_x(X,Y)&=(1-Y)R(X,Y),& f_y(X,Y)&=(X-1)R(X,Y),\\
 B(X,Y)&=1-(X-1)f_x(X,Y).
 \end{aligned}
 \label{eq-aq-beta-fox-coordinate}
\end{equation}
These identities hold first for a commutator and its conjugates, then for products and limits. They fix the coordinate convention throughout the calculation.

\begin{lemma}[Normalized duplication]
\label{lem-aq-normalized-duplication}
For every $g\in N$ and every coefficient prime $\ell$,
\[
 B_g(t,t)=B_g(-1,t)
\]
in the full one-variable completed algebra $\Z_\ell[[\Zh]]$.
Consequently the equality holds at every finite character and in
the formal quotient $\Z_2[[t-1]]$.
\end{lemma}
\begin{proof}
The index-two subgroup of $\widehat F(x,y)$ has free Schreier basis
\[
 W=xyx^{-1},\qquad X=x^2,\qquad Y=y.
\]
Write $F(W,X,Y)$ for $f$ in this subgroup. The equality $\rho_2(g)=0$, together with the vanishing of the two abelian coordinates of $f$, says that all three abelian coordinates of $F$ vanish. Thus $F$ belongs to the closed commutator subgroup of the free rank-three group. Enriquez's distribution identity gives
\begin{equation}
 f(x,y)=F(xyx^{-1},x^2,y)=F(1,x,y).
 \label{eq-aq-duplication-distribution}
\end{equation}
Here the first equality is the Schreier substitution, and the second is Theorem~8.1 and equation~(50) of \cite{Enriquez2007}, with zero Kummer exponent.

We first establish the two word relations used by the calculation. The normalized modular relation gives
\[
 f(x,y^2)f(y,x^2)=1
 \quad\text{in }\widehat F(x,y)/\overline{\langle\!\langle(xy)^2\rangle\!\rangle}.
\]
To check the precise quotient, use the subgroup of the three-strand braid group generated by $u,v^2$ and divide by its central element $(uv^2)^2$. With $x=v^2$ and $y=u$, duality identifies the first factor with $f(u^2,v^2)^{-1}$ and normalized relation $(\mathrm{IV})$ identifies the second with $f(u^2,v^2)$ \cite[Theorem~1]{H17}.

Put $r=xy$ in this quotient. It is the free profinite product on $x$ and $r$, with $r^2=1$. Its index-two subgroup is free on $x,rxr$. Since $y^2=x^{-1}(rxr)^{-1}$, the elements $x,y^2$ are another free basis. Their index-two subgroup is freely generated by $xy^2x^{-1},x^2,y^2$. The induced rank-three substitution is therefore injective. The identity
\[
 yx^2y^{-1}=(x^2)^{-1}(xy^2x^{-1})^{-1}(y^2)^{-1}
\]
now proves the free rank-three relation
\begin{equation}
 F(W,X,Y)F(X^{-1}W^{-1}Y^{-1},Y,X)=1.
 \label{eq-aq-duplication-dihedral}
\end{equation}

There is also a four-cycle. The two cycle relations for $g$ and the three-cycle for $g(-1,1)$ give
\[
 x f(x,z)^{-1}f(y,z)y f(y,z)^{-1}z f(x,z)=1,
 \qquad xyz=1.
\]
Substitute $(x,y,z)=(y^{-1}x^{-1},x,y)$, and put
$A_0=f(x,y)$, $B_0=f(y^{-1}x^{-1},y)$. The resulting equation is
$(xy)^{-1}B_0^{-1}A_0xA_0^{-1}yB_0=1$.
In the Schreier coordinates, with $Z=(WXY)^{-1}$, the dihedral identity gives
\[
 B_0^{-1}=F(X,Y,Z),\quad
 xA_0^{-1}x^{-1}=F(Z,W,X),\quad
 xyB_0(xy)^{-1}=F(Y,Z,W).
\]
Rearranging the preceding equation gives
\begin{equation}
 F(W,X,Y)F(Z,W,X)F(Y,Z,W)F(X,Y,Z)=1.
 \label{eq-aq-duplication-four-cycle}
\end{equation}
These equalities are in the free rank-three group, by the injective Schreier substitution already described.

Let $a,b,c$ denote the abelianized derivatives $F_W,F_X,F_Y$. Every factor $F$ abelianizes to one. The Fox fundamental formula is
\[
 (W-1)a+(X-1)b+(Y-1)c=0.
\]
Differentiating \eqref{eq-aq-duplication-dihedral} gives
\begin{align*}
 a(W,X,Y)&=X^{-1}W^{-1}a(Z,Y,X),\\
 b(W,X,Y)&=X^{-1}a(Z,Y,X)-c(Z,Y,X),\\
 c(W,X,Y)&=Z a(Z,Y,X)-b(Z,Y,X).
\end{align*}
In particular the last term has a minus sign. The substitution in
\eqref{eq-aq-duplication-distribution} gives the chain rule
\begin{equation}
 f_x(x,y)=(1-y)a(y,x^2,y)+(1+x)b(y,x^2,y).
 \label{eq-aq-correct-fox-chain}
\end{equation}
Its factor $1+x$ is the Fox derivative of $x^2$.

Evaluate at
\[
 P=(1,t,t^{-2}),\quad Q=(t,1,t),\quad
 R_0=(t^{-2},t,1),\quad S=(t,t^{-2},t).
\]
Subscripts indicate these evaluations. The dihedral derivatives give
\[
 a_{R_0}=t a_Q,\qquad
 b_{R_0}=t^{-1}a_Q-c_Q,\qquad
 c_P=t a_S-b_S.
\]
In the noncommutative four-cycle the word is
$Z=Y^{-1}X^{-1}W^{-1}$, whose $W$ derivative is $-Z$.
The first argument in the dihedral identity is instead
$X^{-1}W^{-1}Y^{-1}$, whose $W$ derivative is
$-X^{-1}W^{-1}$. These distinct words are retained in the
chain rule. Differentiate the four-cycle with respect to $W$
and evaluate at $Q$. Its four factors give
\[
 0=a_Q+b_{R_0}+c_S-t^{-2}(a_{R_0}+b_S+c_P).
\]
Substituting the preceding three identities yields
\[
                     c_S-t^{-1}a_S=c_Q-a_Q.
\]
The Fox fundamental identity at $S$ is
\[
 (t-1)(a_S+c_S)+(t^{-2}-1)b_S=0.
\]
It follows by addition and multiplication alone that
\begin{align*}
 (t^{-2}-1)c_P
  &=(t^{-2}-1)(t a_S-b_S)\\
  &=(t-1)(c_S-t^{-1}a_S)\\
  &=(t-1)(c_Q-a_Q).
\end{align*}
No factor $t-1$, $t+1$ or $2$ has been cancelled. The $y$
derivatives of the two distribution substitutions are
\[
 f_y(-1,t)=c_Q-a_Q,\qquad f_y(t,t^{-2})=c_P.
\]
Since $B(X,Y)=1+(Y-1)f_y(X,Y)$, we obtain
\[
 B(t,t^{-2})-1=(t^{-2}-1)c_P
             =(t-1)(c_Q-a_Q)=B(-1,t)-1.
\]
All substitutions and operations are defined in the full completed
coefficient algebra, including its finite quotients with zero divisors.

Finally Ihara's beta cocycle and symmetry, in the form of
\cite[\S2.3, p.~101]{Furusho2003}, give
\[
 B(X,Y)B(XY,Z)=B(Y,Z)B(X,YZ),\qquad B(X,Y)=B(Y,X).
\]
The metabelian two and three cycles imply $B(t,t^{-1})=1$. One direct verification is to substitute $Y=1$ and $X=1$ in
\[
 R(X,Y)+(XY)^{-1}R(Y,(XY)^{-1})
       +Y^{-1}R((XY)^{-1},X)=0
\]
and use $R(X,Y)=R(Y,X)$; the result is $(t-1)R(t,t^{-1})=0$. Apply the beta cocycle at $(t,t,t^{-2})$. Its two inverse-pair factors equal one, so $B(t,t)=B(t,t^{-2})$, proving the lemma.
\end{proof}

In Furusho's Fox calculation \cite[pp.~106--107]{Furusho2003}, the factors in \eqref{eq-aq-correct-fox-chain} and the derivative of
\eqref{eq-aq-duplication-dihedral} give the factor $1+x$ in his equations (8) and (10), and the minus sign displayed above for the $F_X$ term of his equation (14). The proof here uses the zero-Kummer specialization, in which the other Kummer-exponent terms vanish.

\section{An integral measure for all odd coefficients}
\label{sec-aq-integral-beta-measure}

The integral boundary measure proves the divisibility needed to define the cubic character, and gives a uniform bound for all odd boundary coefficients.

Put $M=\ker\lambda$ and $N=\ker(\lambda,\rho_2)$.
For $g\in M$ write
\[
 B_g(X,Y)=1+(X-1)(Y-1)R_g(X,Y),\qquad
 q_g(X)=(X-1)R_g(X,1)=\sum_{n\ge1}a_n(g)(X-1)^n,
\]
where $a_n(g)=[S^nT]f_g$. All coefficients lie in $\mathbf Z_2$. The multiplier-one three-cycle in the class-two quotient gives $3a_1(g)=0$, hence $a_1(g)=0$; this uses the torsion-free coefficient ring.
The equality with the single-$T$ Magnus coefficients follows by taking
the metabelian image: the ending-$T$ part of $[x,y]$ is $S$, conjugation
by $x$ multiplies it by $X$, and a product of two commutator terms has
at least two occurrences of $T$.

The beta cocycle and its symmetry follow from Ihara's beta--gamma factorization, in the precise form recorded in
\cite[Section~2.3, p.~101]{Furusho2003}. The boundary reflection is
an elementary consequence of the two cycle relations:
\[
 B(X,Y)B(XY,Z)=B(Y,Z)B(X,YZ),\quad B(X,Y)=B(Y,X),
 \quad q(X^{-1})=q(X).
\]
Here is a direct check of that reflection. The metabelian forms of
relations (I) and (II), at multiplier one, are
\[
 R(X,Y)=R(Y,X),\qquad
 R(X,Y)+(XY)^{-1}R(Y,(XY)^{-1})
       +Y^{-1}R((XY)^{-1},X)=0.
\]
The factors in the second formula are the commutator coefficients
of $[y,(xy)^{-1}]$ and $[(xy)^{-1},x]$, respectively.
Specializing at $Y=1$ and at $X=1$, and using symmetry, gives
$(X-1)R(X,X^{-1})=0$. Since the one-variable power-series ring is
a domain, $R(X,X^{-1})=0$ and $R(X^{-1},1)=-XR(X,1)$.
Multiplication by $X^{-1}-1$ proves $q(X^{-1})=q(X)$.

For $g\in N$, the normalized duplication equation is
\begin{equation}
 B_g(X,X)=B_g(-1,X).\label{eq-aq-measure-duplication}
\end{equation}
This is Lemma~\ref{lem-aq-normalized-duplication}. Its proof uses the full profinite distribution relation of Enriquez and the modular relation, with the integral Fox chain rule written out.

\begin{lemma}[Integral boundary measure]
\label{lem-aq-integral-boundary-measure}
For every $g\in N$ there is an integral $\mathbf Z_2$-valued measure
$\nu_{g,+}$ on $1+4\mathbf Z_2$, of total mass zero, such that
\begin{equation}
 \int t^{2k}\,d\nu_{g,+}(t)
  =(1-2^{2k})\tau_{2k+1}(g)\qquad(k\ge1),
 \label{eq-aq-integral-boundary-moments}
\end{equation}
where the normalization is exactly
\[
 c_{2k+1}(g)=[u^{2k}]q_g(e^u),\qquad
 \tau_{2k+1}(g)=\frac{(2k)!}{2}c_{2k+1}(g).
\]
The same formula defines an integral continuous homomorphism
$\tau_{2k+1}:M\to\mathbf Z_2$ with conjugation weight
$\lambda_2^{2k+1}$. Its value modulo two is independent of $k$:
\[
 \tau_{2k+1}(g)\equiv\tau_3(g)=a_2(g)\pmod2
 \qquad(g\in M).
\]
\end{lemma}
\begin{proof}
The isomorphism
$\mathbf Z_2[[\mathbf Z_2]]\simeq\mathbf Z_2[[X-1]]$ gives an integral
measure $\mu_g$ with transform $q_g(X)=\int X^t\,d\mu_g(t)$.
One can verify the isomorphism directly: the ideals
$(2^r,X^{2^s}-1)$ and $(2^r,(X-1)^n)$ give cofinal topologies.
For fixed $r,n$, the coefficients below degree $n$ of $X^{2^s}-1$
are divisible by $2^r$ for large $s$; conversely,
$(X-1)^{2^s}$ is divisible by two modulo $X^{2^s}-1$.
The finite group-ring coefficients give the measure on residue classes.
Continuous functions are integrated by uniform locally constant
approximation, so pointwise divisibility passes to the integral.

Write $D_Y\log B=B^{-1}Y\partial B/\partial Y$; no analytic
logarithm is intended.  Differentiating the beta cocycle in $Z$ at
$Z=1$ gives
\[
 D_Y\log B(X,Y)=q(XY)-q(Y).
\]
Symmetry gives the analogous $X$ derivative.  Differentiating
\eqref{eq-aq-measure-duplication}, with the chain rule on the diagonal,
therefore gives
\begin{equation}
 q(X)+q(-X)=2q(X^2).\label{eq-aq-boundary-doubling-measure}
\end{equation}
Substitution $X\mapsto-X$ is legitimate: $X-1$ becomes
$-2-(X-1)$, and every resulting coefficient converges $2$-adically.

Boundary reflection makes $\mu_g$ invariant under $t\mapsto-t$.
The transforms $q(-X)$ and $q(X^2)$ correspond respectively to
$(-1)^t\mu_g$ and to the pushforward $[2]_*\mu_g$.
Equation~\eqref{eq-aq-boundary-doubling-measure} and the torsion-freeness
of the measure module imply
\[
 \mu_g|_{2\mathbf Z_2}=[2]_*\mu_g.
\]
If $\nu_g=\mu_g|_{\mathbf Z_2^\times}$ and
$\nu_{g,+}=\mu_g|_{1+4\mathbf Z_2}$, it follows that
\[
 2\int t^{2k}\,d\nu_{g,+}
 =\int t^{2k}\,d\nu_g
 =(1-2^{2k})\int t^{2k}\,d\mu_g.
\]
The first equality uses negation symmetry, which exchanges the two
odd residue classes modulo four.  Expansion of $e^{tu}$ shows that
$\tau_{2k+1}=\tfrac12\int t^{2k}\,d\mu_g$, proving
\eqref{eq-aq-integral-boundary-moments}; its factor $1-2^{2k}$ is a unit.
Also $\mu_g(\mathbf Z_2)=q_g(1)=0$, hence
$\nu_g(\mathbf Z_2^\times)=0$ and $\nu_{g,+}(1+4\mathbf Z_2)=0$.

The integral measure $\mu_g$ and its negation symmetry exist on all
of $M$, using only the integral boundary series and reflection.
Modulo two, the even residue classes contribute zero to
$\int t^{2k}\,d\mu_g$, while the two odd residue classes modulo four
have equal mass. The moment is therefore even, so its half is
integral. Moreover $t^{2k}-t^2$ is divisible by four for every
$t\in\mathbf Z_2$. Taking the integral and dividing by two proves
the asserted congruence; the identity $\tau_3=a_2$ follows from
$a_1=0$. Each moment is a finite rational linear combination of
boundary coefficients, hence is continuous.

On $M$ the beta multipliers multiply.  Their conjugation law is
$B_{hgh^{-1}}(X,Y)=B_g(X^{\lambda_2(h)},Y^{\lambda_2(h)})$,
as follows from the semilinear action on the metabelian commutator
module, with the multipliers of $h$ and $h^{-1}$ cancelling.
Thus $q$ is additive on $M$ and
$q_{hgh^{-1}}(X)=\lambda_2(h)q_g(X^{\lambda_2(h)})$.
The coefficient of $u^{2k}$ has the asserted weight.
\end{proof}

\begin{lemma}[Uniform odd-coordinate upper bound]
\label{lem-aq-uniform-odd-coordinate-bound}
If $g\in N$ and $a_2(g)=a_4(g)=\cdots=a_{2r-2}(g)=0$, then
\[
 a_{2r}(g)\in2^{2r+1}\mathbf Z_2.
\]
\end{lemma}
\begin{proof}
Reflection implies that $q(1+S)$ is a power series in
$S^2/(1+S)$.  This follows recursively by cancelling the first
nonzero even-degree term of a reflection-invariant series; an odd
first degree would have its coefficient equal to its negative.
Consequently the assumed lower even coefficients make $q$ start in
$S^{2r}$.  The measure in Lemma~\ref{lem-aq-integral-boundary-measure}
has zero moments in degrees $0,2,\ldots,2r-2$.
For $t=2z+1$ put
\[
 P_r(t)=\prod_{j=0}^{r-1}\bigl(t^2-(2j+1)^2\bigr)
 =2^{2r}(2r)!\binom{z+r}{2r}.
\]
The binomial polynomial is $\mathbf Z_2$-valued, by continuity from
integers.  Hence
\[
 (1-2^{2r})\tau_{2r+1}
 =\int t^{2r}\,d\nu_{g,+}
 =\int P_r(t)\,d\nu_{g,+}
 \in2^{2r}(2r)!\mathbf Z_2.
\]
As $\tau_{2r+1}=\frac{(2r)!}{2}a_{2r}$, cancellation in
$\mathbf Q_2$ gives the asserted divisibility.
\end{proof}

\subsection{The cubic character and an arithmetic value}

For $g=(1,f)\in M$ put $m_3(g)=[S^2T]f$, where $x=1+S$ and $y=1+T$.
The degree-two part of $f$ is a multiple of $[S,T]$; the three-cycle
identity makes three times that multiple zero. It is therefore zero
over $\Z_2$. In particular $a_1=0$ in the preceding boundary series.
\begin{proposition}[Divisibility and the cubic character]
\label{prop-aq-cubic-magnus-eight}
One has
\[
 m_3(N)\subseteq8\mathbf Z_2.
\]
Consequently
\[
 \eta_3:N\longrightarrow\mathbf F_2,
 \qquad \eta_3(g)=m_3(g)/8\pmod2
\]
is an ordinary continuous $G$-invariant quadratic character.
\end{proposition}

\begin{proof}
Lemma~\ref{lem-aq-uniform-odd-coordinate-bound}, with $r=1$, gives
$m_3(N)\subseteq8\mathbf Z_2$ directly.

On $\ker\lambda$, the cubic Magnus coordinate is additive under the
GT product.  Moreover, for $s\in G$ and $n\in\ker\lambda$,
\begin{equation}\label{eq-aq-cubic-scalar-conjugation}
 m_3(sns^{-1})=\lambda_2(s)^3m_3(n).
\end{equation}
Indeed, a multiplier-one word has no part below degree three; the
GT product adds its degree-three terms, and conjugation acts on that
degree by the cube of the degree-one scalar.  Terms from the
conjugating word start in degree two and cannot change this leading
degree-three term.  These statements may equally be read from the
induced tangential automorphism in degree four.  Continuity follows
from the Magnus coefficient map.  Finally, every $2$-adic unit has
odd cube, so division by eight and reduction modulo two turn
\eqref{eq-aq-cubic-scalar-conjugation} into invariance.
\end{proof}

We next give the arithmetic witness, including the small congruence
which detects its parity.

\begin{lemma}[A boundary parity congruence]
\label{lem-aq-rho2-cubic-modfour}
For every $g\in M$,
\[
 \rho_2(g)\equiv2m_3(g)\pmod4
\]
in the $2$-adic coordinate.
\end{lemma}

\begin{proof}
Use the affine matrix representation
\[
 x\longmapsto D=\begin{pmatrix}-1&0\\0&1\end{pmatrix},\qquad
 y\longmapsto E=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
In the index-two cyclic subgroup, $x^2$ maps to the identity, while
$Y_0=y$ and $Y_1=xyx^{-1}$ have translation coordinates $1$ and $-1$.
Since $f$ has zero total $y$-exponent, its translation is
$2\ell_2(f)=2\rho_2(f)$.

On the Magnus side, $S=D-I=\operatorname{diag}(-2,0)$ and $T=E-I$.
Here $T^2=TS=0$.  Since the first nonzero term of $f$ has degree
three, its translation is
\[
 \sum_{n\ge2}(-2)^n[S^nT]f\equiv4m_3(f)\pmod8.
\]
The series converges $2$-adically.  Comparing translations and
dividing the congruence by $2$ proves the claim.
\end{proof}

\begin{proposition}[A nonzero arithmetic cubic character]
\label{prop-aq-cubic-arithmetic-witness}
The cubic coefficient has image $m_3(K)=m_3(N)=8\Z_2$.
There is an element $k\in K$ for which $\eta_3(k)=1$.
\end{proposition}
\begin{proof}
Proposition~\ref{prop-aq-arithmetic-affine} gives an element
$\sigma\in G_{\Q^{\ab}}$ with $\rho_2(\sigma)=2\in\Zh$.
The boundary congruence shows that $m_3(\sigma)$ is odd.
Choose $h\in H$ with $\lambda_2(h)=3$ and put $t=\lambda(h)$.
Profinite powers of $\sigma$ are defined by the continuous map
$\Zh\to\overline{\langle\sigma\rangle}$ extending integer powers.
Set $k=(h\sigma h^{-1})\sigma^{-t}$.
Both factors have multiplier one. Conjugation and profinite powering
multiply their Kummer coordinate by the same scalar $t$, so
$\rho_2(k)=0$ and $k\in K$. The cubic weight gives
\[
 m_3(k)=(3^3-3)m_3(\sigma)=24m_3(\sigma)\in8\Z_2^\times.
\]
The compact additive image of $K$ under $m_3$ contains a generator
of $8\Z_2$ and is contained in $8\Z_2$ by the divisibility proposition.
It equals $8\Z_2$. The same follows for $N$ by inclusion.
\end{proof}

\section{The complete invariant quadratic arithmetic target}
\label{sec-aq-fr-Y2-target}

Put
\[
 H=G_{\mathbf Q},\qquad
 K_2=\mathbf Q(\mu_\infty,2^{1/\infty}),\qquad
 K=G_{K_2},\qquad
 Y_2=H^1_{\mathrm{cts}}(K,\mathbf F_2)^H.
\]
All cohomology below is continuous, with trivial coefficient module
\(\mathbf F_2\), unless otherwise indicated.
We use the established description
\[
 A=H/K
 =\{(u,t)\in U\ltimes\widehat{\mathbf Z}:
                  t\bmod2=\epsilon_8(u)\},
 \qquad U=\widehat{\mathbf Z}^{\times},
\]
with multiplication
\((u,t)(v,s)=(uv,t+us)\).
Every quadratic character of \(H\) factors through \(U\).
We also use the already established arithmetic characters
\[
 \psi_p=\rho_p/2\bmod2\quad(p\text{ odd prime}),\qquad
 \eta_3=m_3/8\bmod2
\]
on \(K\), their \(H\)-invariance, and the cubic identities recalled
in the proof below.

For an odd prime \(p\), set
\[
 p^*=(-1)^{(p-1)/2}p,\qquad
 \varepsilon_p=\frac{1-(2/p)}2\in\mathbf F_2,
 \qquad
 L_p(d)=\frac{1-(d/p)}2\in\mathbf F_2
 \quad(p\nmid d).
\]
Here \((d/p)\) is the Legendre symbol.
Let \(b,a,c_p\in H^1(U,\mathbf F_2)\) be the quadratic
characters of \(\mathbf Q(i)\), \(\mathbf Q(\sqrt2)\),
and \(\mathbf Q(\sqrt{p^*})\), respectively.
Thus
\[
 b(u)=\frac{u_2-1}{2}\bmod2,\qquad
 a(u)=\frac{u_2^2-1}{8}\bmod2.
\]

For each odd prime \(p\), let
\(k_p=v_2(p-1)\) and let \(\delta_p\in H^2(U,\mathbf F_2)\)
be the pullback of the unique nonzero class of
\[
 H^2(C_{2^{k_p}},\mathbf F_2)
\]
from the maximal \(2\)-primary cyclic quotient of
\(\mathbf Z_p^\times\).
Equivalently, it is the class of
\(C_{2^{k_p+1}}\to C_{2^{k_p}}\) with central kernel \(C_2\).
This class does not depend on a choice of cyclic generator.
Put \(\delta_2=b^2\).

\begin{theorem}\label{thm-aq-fr-Y2-complete}
There is a direct-sum decomposition
\begin{equation}\label{eq-aq-fr-Y2-basis}
 Y_2=
 \mathbf F_2\eta_3
 \ \oplus\!
 \bigoplus_{p\ {\rm odd}}\mathbf F_2\psi_p
 \ \oplus\!
 \bigoplus_{p\ {\rm odd}}\mathbf F_2\kappa_{2,p}
 \ \oplus\!
 \bigoplus_{\substack{p<q\\p,q\ {\rm odd}}}
                     \mathbf F_2\kappa_{p,q}.
\end{equation}
The additional characters are specified uniquely as follows.
The transgression gives an isomorphism
\begin{equation}\label{eq-aq-fr-Y2-transgression}
 \operatorname{tr}:Y_2
 \xrightarrow{\ \sim\ }
 \ker\!\left(H^2(A,\mathbf F_2)
                   \longrightarrow\operatorname{Br}(\mathbf Q)[2]\right).
\end{equation}
Writing \(\operatorname{Inf}_U^A\) for inflation, one has
\begin{align}
 \operatorname{tr}(\kappa_{2,p})
 &=\operatorname{Inf}_U^A
       \left(a c_p+\varepsilon_p(\delta_2+\delta_p)\right),
                                                        \label{eq-aq-fr-Y2-k2p}\\
 \operatorname{tr}(\kappa_{p,q})
 &=\operatorname{Inf}_U^A
       \left(c_pc_q+L_p(q^*)\delta_p
                       +L_q(p^*)\delta_q\right).
                                                        \label{eq-aq-fr-Y2-kpq}
\end{align}
All products in these formulas are cup products.
Every sum in \eqref{eq-aq-fr-Y2-basis} is finite.

In particular the quotient of \(Y_2\) by the known span
\(\mathbf F_2\eta_3+\bigoplus_p\mathbf F_2\psi_p\)
has countably infinite dimension.
Sections~\ref{sec-aq-all-odd-cross-cup-lifts} and~\ref{sec-aq-coefficient-two-cross-cups} construct lifts of these basis characters to $N$.
\end{theorem}

\subsection{Transgression and the affine quotient}

The five-term sequence for \(1\to K\to H\to A\to1\) begins
\[
 0\longrightarrow H^1(A)
 \longrightarrow H^1(H)
 \longrightarrow Y_2
 \xrightarrow{\operatorname{tr}}H^2(A)
 \longrightarrow H^2(H).
\]
The first map is an isomorphism: every character of \(H\) factors
through \(U\), hence through \(A\), and \(H\to A\) is surjective.
Kummer theory and Hilbert 90 identify
\(H^2(H,\mathbf F_2)\) with \(\operatorname{Br}(\mathbf Q)[2]\).
This proves \eqref{eq-aq-fr-Y2-transgression}.

For precision, the cohomological exact sequences used here are
the continuous versions of the Hochschild--Serre sequences.
The original cochain construction and transgression are
\cite[Chapter~II, pp.~118--119; Chapter~III, Theorem~2 and the
remark on pp.~129--130]{HochschildSerre1953}.
Continuous cochains and passage through finite quotients are
\cite[II, \S4, Proposition~4.2, pp.~87--88]{MilneCFT}.
The Brauer identification is
\cite[IV, Theorem~3.14, p.~137]{MilneCFT}, combined
with the Kummer exact sequence.

The kernel of \(A\to U\) is
\[
 T=2\widehat{\mathbf Z}.
\]
It has \(H^1(T,\mathbf F_2)=\mathbf F_2 z\), where
\(z(2s)=s_2\bmod2\), and \(H^j(T,\mathbf F_2)=0\) for \(j\ge2\).
Indeed its pro-odd factor has vanishing positive cohomology
by finite averaging, while \(\mathbf Z_2\) has cohomological
dimension one. The latter also follows from the length-one
resolution over \(\mathbf F_2[[\mathbf Z_2]]=\mathbf F_2[[X]]\)
given by multiplication by \(X\).
The action of \(U\) on \(H^1(T,\mathbf F_2)\) is trivial.

Use the continuous section \(u\mapsto(u,\widetilde a(u))\),
where \(\widetilde a(u)\) is the integer \(0\) or \(1\)
representing \(a(u)\). Its extension cocycle, evaluated by \(z\), is
\[
 \frac{\widetilde a(u)+u\widetilde a(v)
                    -\widetilde a(uv)}2\bmod2
 =a(u)a(v)+b(u)a(v).
\]
The class \(a\) factors through the torsion-free
\(\mathbf Z_2\) factor of \(\mathbf Z_2^\times\), so \(a^2=0\).
Thus
\begin{equation}\label{eq-aq-fr-Y2-extension-class}
                         d_2(z)=ab.
\end{equation}

Modulo pro-odd factors, the cyclotomic group is
\[
 U^{(2)}\cong C_2\times\mathbf Z_2
                   \times\prod_{p\ {\rm odd}} C_{2^{k_p}}.
\]
The first two factors have the specified dual characters
\(b\) and \(a\). Its first cohomology has basis
\(b,a,c_p\). Its second cohomology has basis
\begin{equation}\label{eq-aq-fr-Y2-U2-basis}
 \delta_2,\ \delta_p,\quad
 ab,\quad bc_p,\quad ac_p,\quad c_pc_q\ (p<q).
\end{equation}
For a finite cyclic \(2\)-group,
\[
 c_p^2=
 \begin{cases}
  \delta_p,&p\equiv3\pmod4,\\
  0,&p\equiv1\pmod4.
 \end{cases}
\]
These assertions follow from the cyclic resolution and the
Kunneth formula over \(\mathbf F_2\). An explicit check of the
square relation uses the carry cocycle for
\(C_{2^{k+1}}\to C_{2^k}\): when \(k=1\) it is the square of
the degree-one class; when \(k\ge2\) that square is the
coboundary of \(j\mapsto\lfloor j/2\rfloor\bmod2\).
Only finitely many factors occur in any continuous cohomology
class. Thus the displayed basis is a direct-sum basis,
even though the group itself is a product.

The two-row spectral sequence for \(T\to A\to U\), together
with \eqref{eq-aq-fr-Y2-extension-class}, gives
\begin{equation}\label{eq-aq-fr-Y2-H2A}
 0\longrightarrow H^2(U)/\mathbf F_2ab
 \xrightarrow{\operatorname{Inf}_U^A}H^2(A)
 \xrightarrow{\operatorname{edge}}\mathbf F_2a
 \longrightarrow0.
\end{equation}
Here the edge target is the kernel of
\[
 H^1(U)\longrightarrow H^3(U),\qquad x\longmapsto xab.
\]
That kernel is precisely \(\mathbf F_2a\).
The products \(ab^2\) and \(abc_p\) are nonzero independent
classes by their distinct Kunneth multidegrees, whereas
\(a^2b=0\). There are no higher differentials: only the rows
of fibre degrees zero and one are nonzero.
The differential as cup product with the extension class
is \cite[Chapter~III, \S6, Theorems~3--4,
pp.~132--133]{HochschildSerre1953}; its sign is immaterial over
\(\mathbf F_2\).

\subsection{The cubic character is exactly the extra edge direction}

Choose \(\sigma\in H\cap\ker\lambda\) with
\(\rho_2(\sigma)=2\). Such an element exists by the
given surjection onto the affine group. Put
\(\alpha=m_3(\sigma)\in\mathbf Z_2\).
The established cubic congruence
\(\rho_{2,2}\equiv2m_3\pmod4\) makes \(\alpha\) odd.

The quotient extension determined by \(\operatorname{tr}(\eta_3)\)
splits over \(T\), using the section
\[
             2s\longmapsto \sigma^s\pmod{\ker\eta_3}.
\]
This is a genuine continuous profinite-power section.
For \(h\in H\) with multiplier \(u=\lambda(h)\), its failure
to be equivariant is measured by
\[
 d(h,s)=h\sigma^s h^{-1}\sigma^{-us}\in K.
\]
The full profinite exponent is \(us\); its dyadic component
is used only when evaluating the cubic coordinate.
The Kummer conjugation law proves \(d(h,s)\in K\).
The additive cubic coordinate on the cyclotomic subgroup
and its weight-three conjugation law give
\[
 \eta_3(d(h,s))
 =\frac{u_2^3-u_2}{8}\,\alpha s_2\bmod2
 =a(u)s_2\bmod2.
\]
The last equality holds because \(u_2\) and \(\alpha\) are odd
and \((u_2^2-1)/8\bmod2=a(u)\).
This is the explicit extension-theoretic description of the edge map.
Consequently
\begin{equation}\label{eq-aq-fr-Y2-eta-edge}
       \operatorname{edge}(\operatorname{tr}(\eta_3))=a.
\end{equation}
In particular the cubic character supplies the extra line in
\eqref{eq-aq-fr-Y2-H2A}; it is not a cyclotomic cup class.
Since its transgression inflates to zero on \(H\), subtracting
its appropriate multiple reduces the computation of \(Y_2\)
to the kernel of the Brauer map on \(H^2(U)/\mathbf F_2ab\).

\subsection{The diagonal classes and their exact local invariants}

For every finite rational prime \(v\), the image of \(\delta_v\)
in \(\operatorname{Br}(\mathbf Q)[2]\) is ramified exactly at
\(\{v,\infty\}\). Here ramification means local invariant \(1/2\).

For an odd prime \(p\), the class \(\delta_p\) is the obstruction
to lifting the maximal \(2\)-power cyclotomic character at \(p\)
from \(C_{2^{k_p}}\) to \(C_{2^{k_p+1}}\).
At any finite place other than \(p\), this character is
unramified and lifts through the procyclic unramified quotient.
At \(p\), local reciprocity identifies its restriction to the
torsion units with a primitive character of the cyclic group
of order \(2^{k_p}\). Such a character cannot lift one step:
an element of order at most \(2^{k_p}\) in
\(C_{2^{k_p+1}}\) reduces to an even element.
Thus the local obstruction is nonzero.
At the real place, complex conjugation maps to the unique
element of order two in \(C_{2^{k_p}}\); it likewise has no
order-two lift. This is the other nonzero local obstruction.

For \(\delta_2=b^2\), the same argument uses the quadratic
character of \(\mathbf Q(i)\). It is unramified at all odd
places; at two its value on the torsion unit \(-1\) cannot
lift from \(C_2\) to \(C_4\); the real obstruction is nonzero.
This proves the assertion for all \(v\).

The precise arithmetic inputs are local reciprocity
\cite[I, Theorem~1.1, p.~20]{MilneCFT}, the local
Brauer invariant \cite[III, Theorem~2.1, p.~103]{MilneCFT},
and the global exact sequence
\cite[VIII, Theorem~4.2, p.~241]{MilneCFT}.
The last theorem identifies \(\operatorname{Br}(\mathbf Q)[2]\)
with the finitely supported tuples of local bits of even total sum.
Therefore the classes ramified at \(\{v,\infty\}\), for finite
primes \(v\), form a basis. In particular the diagonal
subspace spanned by the \(\delta_v\) maps isomorphically onto
\(\operatorname{Br}(\mathbf Q)[2]\).

\subsection{The corrected cross cups}

For a quadratic character of a rational number \(d\), cup
product with the character of \(e\) has local Brauer bit
given by the quadratic Hilbert symbol \((d,e)_v\).
This is the cup-product definition and norm criterion in
\cite[III, \S4, pp.~112--115, especially Theorem~4.4]{MilneCFT}.
We compute only the cases needed for the displayed basis.

First, \((-1,2)\) is trivial globally because
\(2=N_{\mathbf Q(i)/\mathbf Q}(1+i)\).
Thus the zero-Brauer cross cup \(ab\) is precisely the class
already killed in passing from \(U\) to \(A\).

For an odd prime \(p\), the cup \(bc_p\) has no finite
invariant except possibly at \(p\), where its bit is
\(L_p(-1)\). There is no invariant at two:
\(p^*\equiv1\pmod4\), so its quadratic extension of
\(\mathbf Q_2\) is split or unramified and every unit is a norm.
Hence the corrected class is
\[
 C_{b,p}=bc_p+L_p(-1)\delta_p.
\]

The cup \(ac_p\) can have finite invariants only at \(2\) and \(p\).
At \(p\) its bit is \(\varepsilon_p\).
Its real invariant is zero, so the product formula gives
the same bit at two. Its corrected class is
\[
 C_{2,p}=ac_p+\varepsilon_p(\delta_2+\delta_p).
\]

Finally, for distinct odd primes \(p,q\), the cup \(c_pc_q\)
has finite bits
\[
 L_p(q^*)\quad\text{at }p,\qquad
 L_q(p^*)\quad\text{at }q,
\]
and zero at every other finite place. At two both parameters
are odd and congruent to one modulo four, so the same
split-or-unramified norm observation applies.
The corrected class is
\[
 C_{p,q}=c_pc_q+L_p(q^*)\delta_p+L_q(p^*)\delta_q.
\]
The real bit is automatically cancelled as well, by the
global sum formula.

For completeness, the odd-prime local calculations just used
are elementary. A quadratic extension defined by a unit is
split or unramified, so a second unit is a norm. A quadratic
extension defined by a parameter of odd valuation is tamely
ramified, and its unit norms have square residues. Thus a
uniformizer against a unit gives the corresponding Legendre
symbol. There are no unlisted finite places.

Adding the uniquely determined diagonal correction to each
cross cup is a triangular change of the basis
\eqref{eq-aq-fr-Y2-U2-basis}. Since the diagonal subspace maps
isomorphically onto the Brauer group, it follows that
\[
 \ker\!\left(H^2(U)\longrightarrow\operatorname{Br}(\mathbf Q)[2]\right)
 =
 \mathbf F_2ab
 \oplus\bigoplus_p\mathbf F_2 C_{b,p}
 \oplus\bigoplus_p\mathbf F_2 C_{2,p}
 \oplus\bigoplus_{p<q}\mathbf F_2 C_{p,q}.
\]
Quotienting by \(ab\), and adjoining the extra cubic line
from \eqref{eq-aq-fr-Y2-eta-edge}, proves the asserted completeness
and independence once the known Kummer coordinates are identified.

\subsection{Identification of the odd-prime Kummer axes}

Let \(\epsilon_p\in H^1(U,\mathbf F_2)\) denote the character
of \(\mathbf Q(\sqrt p)\), with the positive rational prime
as radicand. Then
\[
 \epsilon_p=
 \begin{cases}
 c_p,&p\equiv1\pmod4,\\
 b+c_p,&p\equiv3\pmod4.
 \end{cases}
\]
The mod-four Kummer cocycle of \(p\), whose mod-two value is
\(\epsilon_p\), determines a central quadratic extension over \(A\).
Using its integer-valued parity section, exactly the same carry
calculation as above gives
\[
 \operatorname{tr}(\psi_p)
 =\operatorname{Inf}_U^A(\epsilon_p^2+b\epsilon_p).
\]
If \(p\equiv1\pmod4\), this is \(\operatorname{Inf}(bc_p)\).
If \(p\equiv3\pmod4\), it is
\(\operatorname{Inf}(bc_p+c_p^2)
 =\operatorname{Inf}(bc_p+\delta_p)\).
Both cases give
\[
                  \operatorname{tr}(\psi_p)
                         =\operatorname{Inf}_U^A(C_{b,p}).
\]
This proves every assertion in
Theorem~\ref{thm-aq-fr-Y2-complete}.

\subsection{A completely explicit target outside the known span}

The character \(\kappa_{5,29}\) has a small radical realization.
Put
\[
 \alpha=7+2\sqrt5,\qquad
 L=\mathbf Q(\sqrt5,\sqrt{29},\sqrt\alpha).
\]
Its norm from \(\mathbf Q(\sqrt5)\) is \(29\).
Let \(F=\mathbf Q(\sqrt5)\) and \(E=F(\sqrt{29})\).
Neither \(\alpha\) nor \(\alpha/29\) is a square in \(F\),
because its norm is respectively \(29\) or \(1/29\),
neither a square in \(\mathbf Q\).
An element of \(F\) becomes a square in \(F(\sqrt{29})\)
only if it or its quotient by \(29\) was already a square in \(F\):
expand \((x+y\sqrt{29})^2\) and use \(2xy=0\).
Thus \([L:E]=2\), so \([L:\mathbf Q]=8\).

Write \(c=\sqrt\alpha\), \(d=\sqrt{29}\).
The transformations
\[
 r:\quad \sqrt5\mapsto-\sqrt5,\ d\mapsto d,\ c\mapsto d/c,
 \qquad
 s:\quad \sqrt5\mapsto\sqrt5,\ d\mapsto-d,\ c\mapsto c
\]
are involutions. Their commutator fixes \(E\) and sends
\(c\) to \(-c\). Hence \(L/\mathbf Q\) is dihedral of order
eight, with central quadratic subgroup \(\operatorname{Gal}(L/E)\).

Choose \(u^{(5)},u^{(29)}\in U\) supported at the indicated
coefficient primes, with value \(2\) at that prime and \(1\)
elsewhere. The number \(2\) is a nonsquare modulo both
\(5\) and \(29\). Their dyadic components are one, so
\[
 (u^{(5)},0),\qquad (u^{(29)},0)
\]
are commuting elements of \(A\).
Choose arbitrary lifts \(h_5,h_{29}\in H\).
Then
\[
                         k=[h_5,h_{29}]\in K.
\]
On \(L\), these lifts have the two independent images of
\(r\) and \(s\) modulo the centre. Multiplying a lift by a
central element does not change their commutator.
Consequently \(k\) sends \(c\) to \(-c\).

This proves directly that \(L\not\subset K_2\).
Since \(E\subset\mathbf Q^{\rm ab}\subset K_2\) and
\([L:E]=2\), one has \(L\cap K_2=E\).
The quadratic extension \(K_2L/K_2\) therefore gives a
nonzero \(H\)-invariant character \(\chi_L\in Y_2\),
with \(\chi_L(k)=1\).

Every \(\psi_p\) vanishes on \(k\).
Indeed both lifts have dyadic multiplier one, so each
dyadic Kummer cocycle is a homomorphism on the subgroup
they generate and is zero on their commutator.
Likewise the cubic coordinate is a homomorphism on
\(\ker\lambda_2\): the dyadic degree-two term vanishes
when \(\lambda_2=1\), and the degree-three term is additive
under the GT product. Hence \(m_3(k)=0\) and
\(\eta_3(k)=0\).
Thus
\[
 \chi_L\notin
 \mathbf F_2\eta_3+\bigoplus_p\mathbf F_2\psi_p.
\]

Finally \((5,29)\) is split, because \(29=N_{F/\mathbf Q}(\alpha)\).
The two coordinate involutions in the dihedral presentation
have square one and nontrivial commutator. Its central
extension class is therefore the cross cup \(c_5c_{29}\).
It follows that \(\chi_L=\kappa_{5,29}\) in the normalization
of \eqref{eq-aq-fr-Y2-kpq}. The norm construction of such dihedral
fields is classical; see \cite[Lemma~5.1 and Corollary~5.2,
author pp.~9--10]{StevenhagenRedei2022}.

The following sections construct the lifts of every target basis vector. For this example the degree-five cyclic cover with coefficients modulo $29$ gives the lift $\xi_{5,29}$ of $\kappa_{5,29}$.

\section{Lifting every cross-cup axis indexed by two odd primes}
\label{sec-aq-all-odd-cross-cup-lifts}

Let \(G_0\) act on \(\widehat F(x,y)\) by positive
peripheral automorphisms with common multiplier
\(\lambda\), with \(x\mapsto x^\lambda\),
\(y\mapsto f_g^{-1}y^\lambda f_g\) and \(f_g\in\widehat F(x,y)'\).
Let \(M_0=\ker\lambda\).
For distinct odd primes \(\ell,q\), write
\[
 m=\ell-1,\qquad d=\operatorname{ord}_{\ell}(q),\qquad
 \ell^*=(-1)^{(\ell-1)/2}\ell,\qquad
 q^*=(-1)^{(q-1)/2}q .
\]
Use the cyclotomic quadratic characters \(c_\ell,c_q\)
and the cyclic degree-two classes \(\delta_\ell,\delta_q\).
Write \(h_v(r,s)\) for the additive local Hilbert sign; in
the formulas below \(h_\ell(\ell^*,q^*)=L_\ell(q^*)\)
and \(h_q(\ell^*,q^*)=L_q(\ell^*)\).

\begin{theorem}\label{thm-aq-all-odd-cross-cup-lifts}
For every distinct pair of odd primes \(\ell,q\), there
is a continuous \(G_0\)-invariant homomorphism
\[
                         \xi_{\ell,q}:M_0\to\mathbf F_2
\]
whose transgression on \(\lambda(G_0)\), pulled back from the
finite cyclotomic quotient, is
\begin{equation}
 e_{c_\ell,c_q}
   =c_\ell c_q+
        h_\ell(\ell^*,q^*)\delta_\ell+
        h_q(\ell^*,q^*)\delta_q.                          \label{eq-aq-all-odd-cross-cup-1}
\end{equation}
Thus every such class has zero inflation to full
profinite GT. In the application $G_0=G$, with its specified Galois embedding, the restriction of \(\xi_{\ell,q}\) to
\(G_K\), for \(K=\mathbf Q(\mu_\infty,2^{1/\infty})\),
is exactly the arithmetic basis character
\(\kappa_{\ell,q}\) transgressing to \eqref{eq-aq-all-odd-cross-cup-1}.

In particular all the odd-prime-pair axes of the complete
arithmetic target lie in the image of \(X_2\).
The characters indexed by \(\{a,c_p\}\) are constructed in Section~\ref{sec-aq-coefficient-two-cross-cups}.
\end{theorem}

We give both an explicit beta formula and the complete
finite central extension calculation. The order of the
two primes records which cyclic cover and which
coefficient field are used; no equality between
\(\xi_{\ell,q}\) and \(\xi_{q,\ell}\) on full GT is assumed.

\subsection{The cover and its symplectic representation}

Put
\[
 U_\ell=\ker\bigl(\widehat F(x,y)\to C_\ell,\quad x,y\mapsto1\bigr).
\]
The associated degree-\(\ell\) cover of the oriented
pair of pants has exactly three cusps, since
\(1,1,-2\) are generators of \(C_\ell\).
Its compact genus is \((\ell-1)/2\).
Define \(V\) to be its first homology over \(\mathbf F_q\),
modulo the peripheral homology subspace.
Then
\[
 \dim_{\mathbf F_q}V=m,
\]
and the deck generator \(D\) has each nontrivial
\(\ell\)-th-root character exactly once.

The positive peripheral action gives
\begin{equation}
 \rho_{\ell,q}:G_0\to\operatorname{GSp}(V),\qquad
 \rho_{\ell,q}(g)D\rho_{\ell,q}(g)^{-1}
                  =D^{\lambda_g\bmod\ell},                \label{eq-aq-all-odd-cross-cup-2}
\end{equation}
with similitude multiplier \(\lambda_g\bmod q\).
Here is the algebraic verification of the multiplier,
to include its full scope. The surface presentation is
\[
       \prod_{i=1}^{(\ell-1)/2}[a_i,b_i]\,c_1c_2c_3=1 .
\]
There is one cusp above each original cusp.
A peripheral conjugator in \(\widehat F(x,y)\) can
therefore be moved into \(U_\ell\) by multiplying it by
a suitable power of that original peripheral generator.
Thus each \(c_i\) is sent to a \(U_\ell\)-conjugate of
\(c_i^\lambda\).
In the class-two, exponent-\(q\) quotient, project
commutators to \(\bigwedge^2 V\).
Conjugation changes a peripheral central coordinate
only by a wedge with a peripheral homology class,
which vanishes after projection.
The \(\lambda\)-th power multiplies that projected
coordinate by \(\lambda\bmod q\).
Consequently the symplectic bivector
\(\sum_i a_i\wedge b_i\), and hence its inverse alternating
form, has multiplier \(\lambda\bmod q\).
The deck spectrum follows directly from the chain
complex \(\mathbf F_q[C_\ell]^2\to\mathbf F_q[C_\ell]\):
each nontrivial character has a one-dimensional kernel,
while the two trivial classes are the peripheral subspace.
This proves \eqref{eq-aq-all-odd-cross-cup-2} without an additional covering or filling
equivariance assumption.

Let \(E\) be the normalizer of \(\langle D\rangle\)
in \(\operatorname{GSp}(V)\), and let
\begin{equation}
                 \pi:E\to C_m\times\mathbf F_q^\times
                                                               \label{eq-aq-all-odd-cross-cup-3}
\end{equation}
record the deck exponent and similitude multiplier.
We now describe its kernel \(T\) and an invariant
quadratic character \(\chi:T\to\mathbf F_2\).

\subsection{Even Frobenius order}

Suppose \(d=2s\), and put \(r=m/d\).
The \(r\) Frobenius orbits are self-dual.
Write
\[
 k=\mathbf F_{q^{2s}},\qquad k_0=\mathbf F_{q^s},\qquad
 \bar z=z^{q^s}.
\]
Then \(V=k^r\) as an \(\mathbf F_q\)-space.
Each summand has alternating form
\(\operatorname{Tr}_{k/\mathbf F_q}(d_i z\bar w)\),
where \(\bar d_i=-d_i\).
Rescaling by elements of prescribed \(k/k_0\)-norm
makes all \(d_i\) equal to a common \(d_0\).
Thus
\begin{equation}
 T=\prod_{i=1}^r\ker(N_{k/k_0}:k^\times\to k_0^\times),
 \qquad
 (-1)^{\chi(t)}=\prod_{i=1}^r t_i^{(q^s+1)/2}.            \label{eq-aq-all-odd-cross-cup-4}
\end{equation}
Every factor has even order \(q^s+1\), so \(\chi\ne0\).

Choose a primitive residue \(a\bmod\ell\).
Write \(q=a^{rh}\), with \(\gcd(h,d)=1\), and choose
\(k_1\) modulo \(d\) such that \(a^r=q^{k_1}\).
Then \(\gcd(k_1,d)=1\), so \(k_1\) is odd.
Using orbit representatives \(1,a,\ldots,a^{r-1}\),
a lift of the deck exponent \(a\) cyclically permutes
the \(r\) summands, with a \(q^{k_1}\)-Frobenius twist
on the last passage.

Such a lift can be chosen symplectic.
Indeed, the plain semilinear permutation preserves
the common form on each unwrapped summand.
On the wrapped summand its form coefficient is changed
from \(d_0\) to \(d_0^{q^{-k_1}}\).
Their ratio belongs to \(k_0^\times\).
Multiplying that summand by an element with the
appropriate \(k/k_0\)-norm restores the form, since
the norm map is onto. Denote the resulting symplectic
lift by \(J\).

Choose a generator \(g\) of \(k^\times\), and take
\[
 v=g^{(q^s-1)/(q-1)},\qquad \lambda=Nv.
\]
Then \(\lambda\) generates \(\mathbf F_q^\times\).
The uniform scalar \(L=(v,\ldots,v)\) is a similitude
of multiplier \(\lambda\).
Thus \eqref{eq-aq-all-odd-cross-cup-3} is surjective.

The character \eqref{eq-aq-all-odd-cross-cup-4} is invariant under every permutation
of its factors and every Frobenius automorphism.
Scalar multiplication used in the lift \(J\) commutes
with \(T\). Hence \(\chi\) is \(E\)-invariant.

The scalar correction in \(J\) also commutes with \(L\).
Therefore their commutator is the identity in every
factor except the wrapped one, where it is
\(v^{q^{k_1}-1}\).
This has norm one, and
\begin{equation}
 \begin{split}
 \left(v^{q^{k_1}-1}\right)^{(q^s+1)/2}
 &=g^{\,\frac{q^{2s}-1}{2}
                    \frac{q^{k_1}-1}{q-1}}\\
 &=(-1)^{\,1+q+\cdots+q^{k_1-1}}
 =-1 .
 \end{split}                                               \label{eq-aq-all-odd-cross-cup-5}
\end{equation}
Thus \(\chi([J,L])=1\).
Also
\begin{equation}
                         \chi(L^{q-1})=r\bmod2.            \label{eq-aq-all-odd-cross-cup-6}
\end{equation}

\subsection{Odd Frobenius order}

Suppose \(d\) is odd, and put \(r=m/(2d)\) and
\(k=\mathbf F_{q^d}\).
Frobenius orbits occur in distinct dual pairs.
The representation is a sum of \(r\) hyperbolic
\(k\)-pairs, with form
\[
 \sum_{i=1}^r
 \operatorname{Tr}_{k/\mathbf F_q}(x_i y_i'-y_i x_i').
\]
Rescaling paired coordinates gives this normalization.
The torus and its character are
\begin{equation}
 T=(k^\times)^r,\qquad
 t_i:(x_i,y_i)\mapsto(t_i x_i,t_i^{-1}y_i),\qquad
 (-1)^{\chi(t)}
      =\prod_{i=1}^r t_i^{(q^d-1)/2}.                     \label{eq-aq-all-odd-cross-cup-7}
\end{equation}
Again \(\chi\ne0\).

For a primitive residue \(a\bmod\ell\), the quotient
by \(\langle q,-1\rangle\) has order \(r\), and
\[
                            a^r=-q^{k_1}
\]
for an integer \(k_1\).
Thus the primitive deck multiplier cycles the \(r\)
pairs and on the last passage exchanges the two
dual coordinates with a Frobenius twist.
A sign on one of the two exchanged coordinates
makes this last operation symplectic.
This gives a symplectic lift \(J\).

Take \(L\) on every pair to be
\[
                              (x,y)\mapsto(x,\lambda y),
\]
where \(\lambda\) generates \(\mathbf F_q^\times\).
It is a similitude of multiplier \(\lambda\), proving
surjectivity of \eqref{eq-aq-all-odd-cross-cup-3}.
Permutations, Frobenius twists, and inversion preserve
the sum of quadratic characters in \eqref{eq-aq-all-odd-cross-cup-7}, so \(\chi\)
is invariant under \(E\).

The commutator \([J,L]\) is trivial except on the
wrapped pair, where its torus parameter is
\(\lambda\) or its inverse.
Its quadratic sign in \(k\) is
\begin{equation}
               \lambda^{(q^d-1)/2}=(-1)^d=-1.             \label{eq-aq-all-odd-cross-cup-8}
\end{equation}
Thus the mixed coefficient is again one.
Here \(L^{q-1}=1\), so
\begin{equation}
                              \chi(L^{q-1})=0.             \label{eq-aq-all-odd-cross-cup-9}
\end{equation}

\subsection{The diagonal coefficients and Hilbert corrections}

In both cases \(\ker\chi\) is normal in \(E\), and
\begin{equation}
 1\to C_2\to E/\ker\chi\to C_m\times\mathbf F_q^\times\to1
                                                               \label{eq-aq-all-odd-cross-cup-10}
\end{equation}
is a central extension.
The degree-two cohomology of the base has the three
basis classes \(\delta_\ell,\delta_q,c_\ell c_q\).
Equations \eqref{eq-aq-all-odd-cross-cup-5} and \eqref{eq-aq-all-odd-cross-cup-8} show that the mixed coefficient
is one. Equations \eqref{eq-aq-all-odd-cross-cup-6} and \eqref{eq-aq-all-odd-cross-cup-9} give the coefficient
\(\beta\) of \(\delta_q\):
\begin{equation}
 \beta=
 \begin{cases}
 r\bmod2,&d\text{ even},\\
 0,&d\text{ odd}.
 \end{cases}                                               \label{eq-aq-all-odd-cross-cup-11}
\end{equation}

There is a uniform exact computation of the other
diagonal coefficient. Over an algebraic closure,
\(J\) permutes the \(m\) distinct deck eigenlines
in a single \(m\)-cycle.
Since \(J\) is symplectic, \(\det J=1\).
Since \(m\) is even, the sign of that permutation
is \(-1\). The product of the scalars around the
cycle is therefore \(-1\), and
\begin{equation}
                                J^m=-I.                   \label{eq-aq-all-odd-cross-cup-12}
\end{equation}
In particular one must not replace \(J^m\) by the
identity before applying the central character.
The coefficient \(\alpha\) of \(\delta_\ell\) is
\begin{equation}
 \alpha=\chi(-I)=
 \begin{cases}
 r(q^s+1)/2\bmod2,&d=2s,\\
 r(q^d-1)/2\bmod2,&d\text{ odd}.
 \end{cases}                                               \label{eq-aq-all-odd-cross-cup-13}
\end{equation}
Thus the class of \eqref{eq-aq-all-odd-cross-cup-10} is exactly
\begin{equation}
                     c_\ell c_q+\alpha\delta_\ell+\beta\delta_q.
                                                               \label{eq-aq-all-odd-cross-cup-14}
\end{equation}

Put \(b_\ell=(\ell-1)/2\bmod2\) and
\(b_q=(q-1)/2\bmod2\).
Equations \eqref{eq-aq-all-odd-cross-cup-11}--\eqref{eq-aq-all-odd-cross-cup-13} simplify to
\begin{equation}
 \beta=\frac{1-\left(\frac q\ell\right)}2,\qquad
                         \alpha=\beta+b_\ell b_q.          \label{eq-aq-all-odd-cross-cup-15}
\end{equation}
For the first identity, if \(d\) is odd then \(q\)
is a square modulo \(\ell\).
If \(d=2s\), writing \(q=a^{rh}\) as above gives
\((q/\ell)=(-1)^r\), because \(h\) is odd.
For the second identity, in odd degree
\(b_\ell\equiv r\pmod2\), and
\((q^d-1)/2\equiv b_q\pmod2\).
In even degree, distinguish \(q\equiv1\) or \(3\pmod4\)
and use \(b_\ell\equiv rs\pmod2\).
This gives precisely \eqref{eq-aq-all-odd-cross-cup-15}.

The Hilbert symbol of \((\ell^*,q^*)\) has no finite
ramification outside \(\ell,q\):
both discriminants are odd and one modulo four,
so the symbol at two is also one.
At \(q\), its sign is
\((\ell^*/q)=(q/\ell)\).
At \(\ell\), its sign is
\((q^*/\ell)=(-1)^{b_\ell b_q}(q/\ell)\).
These are the usual odd-prime norm-residue calculations
and quadratic reciprocity
\cite[III, Theorem~4.4, pp.~113--114; Remark~4.7, p.~115]{MilneCFT}.
Thus \(\alpha,\beta\) are exactly the two Hilbert
corrections in \eqref{eq-aq-all-odd-cross-cup-1}.
This identifies the entire extension class directly;
arithmetic Brauer vanishing is not used to infer
vanishing on GT.

\subsection{The resulting characters and their arithmetic restrictions}

Composing \eqref{eq-aq-all-odd-cross-cup-2} with \eqref{eq-aq-all-odd-cross-cup-10} gives a homomorphism from
\(G_0\) lifting its finite cyclotomic quotient
\[
       g\longmapsto
        (\lambda_g\bmod\ell,\lambda_g\bmod q).
\]
Consequently the class \eqref{eq-aq-all-odd-cross-cup-14}, hence \eqref{eq-aq-all-odd-cross-cup-1}, inflates to
zero on \(G_0\).
For \(g\in M_0\), \(\rho_{\ell,q}(g)\in T\), and we set
\[
                       \xi_{\ell,q}(g)=
                                  \chi(\rho_{\ell,q}(g)).
\]
This is continuous, additive, and \(G_0\)-invariant.

Here are explicit formulas in the normalized beta
convention of \cite[\S2.3, p.~101]{Furusho2003}.
Choose a primitive \(\ell\)-th root \(\zeta\) in
\(\mathbf F_{q^d}\).
If \(d=2s\), choose representatives \(a_i\) for
\((\mathbf Z/\ell)^\times/\langle q\rangle\); then
\begin{equation}
 (-1)^{\xi_{\ell,q}(g)}
   =\prod_{i=1}^{r}
       B_g(\zeta^{a_i},\zeta^{a_i})^{(q^s+1)/2}.            \label{eq-aq-all-odd-cross-cup-16}
\end{equation}
Each factor before exponentiation has norm one from
\(\mathbf F_{q^{2s}}\) to \(\mathbf F_{q^s}\).
If \(d\) is odd, choose representatives for
\((\mathbf Z/\ell)^\times/\langle q,-1\rangle\); then
\begin{equation}
 (-1)^{\xi_{\ell,q}(g)}
   =\prod_{i=1}^{r}
       B_g(\zeta^{a_i},\zeta^{a_i})^{(q^d-1)/2}.            \label{eq-aq-all-odd-cross-cup-17}
\end{equation}
In this case the reciprocal deck character has the
inverse scalar.
Changing representatives or the primitive root only
permutes factors and applies Frobenius or inversion,
which preserve the displayed signs.
The commutator class generates each nontrivial
character line of the cyclic cover, so these scalars
are exactly the homology scalars used above.

Naturality of transgression gives \eqref{eq-aq-all-odd-cross-cup-1} on the quotient
\(A=G/N\).
The arithmetic transgression on \(G_K\) is injective,
and its basis character \(\kappa_{\ell,q}\) has that
same class. Hence
\[
                       \xi_{\ell,q}|_{G_K}=\kappa_{\ell,q}.
\]
This completes the proof.

\begin{remark}[Comparing the two ordered constructions]
\label{rem-aq-ordered-cover-comparison}
The characters \(\xi_{\ell,q}|_N\) and
\(\xi_{q,\ell}|_N\) have the same arithmetic restriction,
because their transgression is the symmetric class
\(e_{c_\ell,c_q}\).
Therefore
\[
          \varepsilon_{\ell,q}
             =\left.(\xi_{\ell,q}+\xi_{q,\ell})\right|_N
\]
is \(G\)-invariant and vanishes on \(N\cap H\).
The established factorization \(G=NH\) consequently
gives a unique continuous character \(G\to\mathbf F_2\)
which is \(\varepsilon_{\ell,q}\) on \(N\) and zero on
\(H\): define its value at \(nh\) to be
\(\varepsilon_{\ell,q}(n)\).
Agreement on the intersection makes this well-defined,
and invariance makes it a homomorphism.
This constructs explicit relative characters but does
not prove that any of them is nonzero.
\end{remark}

\section{Lifting the remaining cross-cup axes at coefficient two}
\label{sec-aq-coefficient-two-cross-cups}

Write \(G=\widehat{\mathrm{GT}}\), \(H=G_{\mathbf Q}\),
\(M=\ker\lambda\), and \(N=\ker(\lambda,\rho_2)\).
The arithmetic field fixed by \(N\cap H\) is
\[
 K_2=\mathbf Q(\mu_\infty,2^{1/\infty}),\qquad
 A=\operatorname{Gal}(K_2/\mathbf Q)=G/N.
\]
For an odd prime \(p\), let \(c_p\) be the quadratic
character of \(p^*=(-1)^{(p-1)/2}p\), and let
\(\delta_p\) be the degree-two generator of the cyclic
two-primary quotient of \(\mathbf Z_p^\times\), inflated
to the cyclotomic group and then to \(A\). Put
\[
 \begin{gathered}
 b(u)=\frac{u_2-1}{2}\pmod2,\qquad
 a(u)=\frac{u_2^2-1}{8}\pmod2,\\
 \delta_2=b^2,\qquad A_p=\frac{p^2-1}{8}\pmod2.
 \end{gathered}
\]
All cohomology in this section has trivial coefficient
module \(\mathbf F_2\).

\begin{theorem}\label{thm-aq-coefficient-two-cross-cups}
For every odd prime \(p\), there is a continuous
\(G\)-invariant homomorphism
\[
                     \nu_p:M\longrightarrow\mathbf F_2
\]
whose restriction to \(N\) transgresses to
\begin{equation}
 e_{a,c_p}=a c_p+A_p(\delta_2+\delta_p)
                        \quad\hbox{in }H^2(A,\mathbf F_2).
                                                        \label{eq-aq-coefficient-two-cross-1}
\end{equation}
In particular \eqref{eq-aq-coefficient-two-cross-1} has zero inflation to \(G\), and
\begin{equation}
                       \nu_p|_{G_{K_2}}=\kappa_{2,p},
                                                        \label{eq-aq-coefficient-two-cross-2}
\end{equation}
where \(\kappa_{2,p}\) is the unique arithmetic target
character transgressing to \eqref{eq-aq-coefficient-two-cross-1}.

The character is obtained from the action on compact
homology, modulo eight, of the degree-\(p\) cyclic cover
of the three-punctured sphere with monodromies
\(1,1,-2\). The same construction is defined and invariant
on the multiplier-one subgroup of any group of continuous
positive peripheral automorphisms of \(\widehat F(x,y)\).
The transgression assertion above concerns specifically
the full quotient \(G/N=A\).
\end{theorem}

The proof also constructs a companion character whose
arithmetic restriction is \(\psi_p\). Its correction
terms provide a useful check on the normalization.

\subsection{Integral homology and the multiplier}

Set
\[
 U_p=\ker\bigl(\widehat F(x,y)\longrightarrow C_p,
                         \quad x,y\longmapsto1\bigr),
 \qquad m=p-1.
\]
The cover has three punctures and compact genus
\((p-1)/2\). Let \(V\) be its first homology over
\(\mathbf Z_2\), modulo the peripheral homology submodule.
It is free of rank \(m\), with its unimodular alternating
intersection form. The deck generator \(D\) has each
nontrivial \(p\)-th-root character once.
Indeed, on nontrivial character summands the cellular
boundary map
\[
 \mathbf Z_2[C_p]^2\longrightarrow\mathbf Z_2[C_p],
          \qquad (r,s)\longmapsto(D-1)(r+s)
\]
has a rank-one kernel. Its two trivial summands are
exactly the peripheral homology. The latter assertion
is integral: \(p\) is a unit in \(\mathbf Z_2\).

A positive peripheral automorphism with common multiplier
\(\lambda\) preserves \(U_p\) and gives an integral
similitude
\begin{equation}
 \varrho_{p,2}(g)\in\operatorname{GSp}(V),\qquad
 \varrho_{p,2}(g)D\varrho_{p,2}(g)^{-1}
       =D^{\lambda_g\bmod p},\qquad
 \operatorname{sim}(\varrho_{p,2}(g))=\lambda_{g,2}.
                                                        \label{eq-aq-coefficient-two-cross-3}
\end{equation}
We verify the multiplier at two without passing to an
exponent-two group. A surface presentation is
\begin{equation}
 \prod_{j=1}^{(p-1)/2}[a_j,b_j]c_1c_2c_3=1.
                                                        \label{eq-aq-coefficient-two-cross-4}
\end{equation}
There is one puncture above each original puncture.
The conjugator of a peripheral power can therefore be
moved into \(U_p\) by multiplication by a power of the
corresponding original peripheral generator. Consequently
the automorphism sends each \(c_i\) to a
\(U_p\)-conjugate of \(c_i^\lambda\).

Take the torsion-free class-two pro-two quotient of the
free group on \(a_j,b_j,c_1,c_2\). Its collected
commutator coordinates form a free \(\mathbf Z_2\)-module.
After tensoring with \(\mathbf Q_2\), use the class-two
logarithm and project degree-two coordinates to
\(\bigwedge^2 V\). The logarithms of \(c_1,c_2\), and
their images, have zero projected central coordinate:
conjugation adds a wedge containing a peripheral class.
Equation \eqref{eq-aq-coefficient-two-cross-4} gives projected central coordinate
\(-\sum_j a_j\wedge b_j\) for \(\log c_3\).
The image of \(c_3\) multiplies that coordinate by
\(\lambda_2\). Thus
\[
     (\bigwedge^2\varrho_{p,2}(g))
          \left(\sum_j a_j\wedge b_j\right)
       =\lambda_{g,2}\sum_j a_j\wedge b_j.
\]
Both sides are integral. This is the alternating
similitude identity, proving \eqref{eq-aq-coefficient-two-cross-3}. This argument uses
only the stated peripheral action and the presentation
of the cover.

Let \(E\) be the normalizer of \(\langle D\rangle\)
in \(\operatorname{GSp}(V)\). Its quotient map records
deck exponent and similitude multiplier:
\begin{equation}
 \pi:E\longrightarrow Q_p,
       \qquad Q_p=C_m\times\mathbf Z_2^\times.
                                                        \label{eq-aq-coefficient-two-cross-5}
\end{equation}
We construct two \(E\)-invariant characters of
\(T=\ker\pi\), denoted \(\chi_a,\chi_b\), and compute
their central extensions exactly.

\subsection{A norm-one coinvariant calculation}

\begin{lemma}\label{lem-aq-two-norm-one-coinvariants}
Let \(L/\mathbf Q_2\) be unramified of degree \(2s\),
with integer ring \(O\), arithmetic Frobenius \(\sigma\),
and involution \(\bar z=\sigma^s(z)\). Let \(O_0\)
be the fixed integer ring, and put
\[
             T_s=\{z\in O^\times:z\bar z=1\}.
\]
There is a canonical isomorphism of finite groups
\begin{equation}
 \mathcal D_s:
 \mathbf Z_2^\times/(\mathbf Z_2^\times)^2
       \xrightarrow{\ \sim\ } T_s/(\sigma-1)T_s,
 \qquad
 t\longmapsto\left[\frac{\sigma(v)}v\right],
 \qquad v\bar v=t.
                                                        \label{eq-aq-coefficient-two-cross-6}
\end{equation}
Here \((\sigma-1)T_s=\{\sigma(z)/z:z\in T_s\}\).
Define
\[
        \alpha_s=a\circ\mathcal D_s^{-1},\qquad
        \beta_s=b\circ\mathcal D_s^{-1}.
\]
For \(z\in T_s\cap(1+4O)\),
\begin{equation}
 \alpha_s(z)=
 \operatorname{Tr}_{\mathbf F_{2^s}/\mathbf F_2}
       \left(\frac{\log z}{4}\bmod2\right),
 \qquad \beta_s(z)=0.                                   \label{eq-aq-coefficient-two-cross-7}
\end{equation}
Moreover
\begin{equation}
                  \alpha_s(-1)=1,
       \qquad \beta_s(-1)=s\pmod2.                       \label{eq-aq-coefficient-two-cross-8}
\end{equation}
If \(v\bar v=-1\), then
\begin{equation}
                   \alpha_s(v^2)=1,
              \qquad \beta_s(v^2)=0.                    \label{eq-aq-coefficient-two-cross-9}
\end{equation}
In \eqref{eq-aq-coefficient-two-cross-9}, the square belongs to \(T_s\); the values are
independent of the choice of \(v\).
\end{lemma}

\begin{proof}
The norm on the units of an unramified extension is
surjective, and cyclic norm-one elements are Hilbert
90 quotients; see \cite[II, Corollary~1.23, p.~67;
III, Proposition~1.2, p.~98]{MilneCFT}.
For completeness, surjectivity on units follows by
first lifting the surjective residue-field norm and
then successively correcting each principal-unit
level using the surjective residue-field trace.

Choose \(v\) with \(v\bar v=t\). Replacing \(v\) by
\(vz\), \(z\in T_s\), changes its quotient in \eqref{eq-aq-coefficient-two-cross-6}
by \(\sigma(z)/z\). Products of choices show that \eqref{eq-aq-coefficient-two-cross-6}
is a homomorphism. A square \(t=w^2\), with
\(w\in\mathbf Z_2^\times\), has the choice \(v=w\),
so squares map to one.

Conversely, let \(z\in T_s\). Its full norm to
\(\mathbf Q_2\) is one. Hilbert 90 gives
\(z=\sigma(v)/v\) with \(v\in L^\times\). Multiplying
by a rational power of two makes \(v\) a unit because
the extension is unramified. The relative norm
\(v\bar v\) is fixed by \(\sigma\), hence lies in
\(\mathbf Z_2^\times\). This proves surjectivity.
If \(\sigma(v)/v=\sigma(z)/z\) for \(z\in T_s\),
then \(v/z\) is a rational unit, so \(v\bar v\) is
a square. This proves injectivity. The image of
\(\sigma-1\) is closed by compactness; the quotient
and \eqref{eq-aq-coefficient-two-cross-6} are continuous.

To prove \eqref{eq-aq-coefficient-two-cross-7}, choose \(v\) with
\(z=\sigma(v)/v\). Since \(z\equiv1\pmod4\), the
class of \(v\) modulo four is fixed by Frobenius.
Indeed its residue lies in \(\mathbf F_2^\times=\{1\}\);
write \(v=1+2y\pmod4\). Frobenius invariance then gives
\(y^2=y\pmod2\), so \(v\equiv1\) or \(3\pmod4\). Scaling by a rational
unit therefore makes \(v\equiv1\pmod4\).
Write \(v=\exp(4x)\). Then
\[
 t=v\bar v=\exp(4(x+\bar x))\in1+4\mathbf Z_2,
 \qquad \frac{\log z}{4}=\sigma x-x.
\]
Thus \(b(t)=0\) and \(a(t)=x+\bar x\pmod2\).
The reduction of \(\sigma x-x\) is \(x^2+x\), and
it belongs to \(\mathbf F_{2^s}\) because its relative
trace is zero. Its absolute trace telescopes:
\[
 \operatorname{Tr}_{\mathbf F_{2^s}/\mathbf F_2}(x^2+x)
                       =x^{2^s}+x=\bar x+x.
\]
This proves \eqref{eq-aq-coefficient-two-cross-7}.

For \eqref{eq-aq-coefficient-two-cross-8}, the unramified quadratic subfield contains
\(\delta=1+2\omega\), where \(\omega^2+\omega+1=0\).
It satisfies \(\delta^2=-3\) and
\(\sigma\delta=-\delta\). Its relative norm is
\(3\) for odd \(s\), and \(-3\) for even \(s\).
Hence \(\mathcal D_s(3)=[-1]\) or
\(\mathcal D_s(-3)=[-1]\), respectively.
Now \(a(3)=a(-3)=1\), while
\(b(3)=1\) and \(b(-3)=0\).

For \eqref{eq-aq-coefficient-two-cross-9}, remove the odd-order Teichm\"uller factor of
\(v\). Its relative norm is one, so this operation
preserves the norm \(-1\); its square has zero value
under either quadratic character. We may thus take
\(v=1+2x\). The norm equation gives
\[
                    x+\bar x=1\pmod2,
       \qquad v^2=1+4(x+x^2)\in T_s\cap(1+4O).
\]
Formula \eqref{eq-aq-coefficient-two-cross-7} and the same telescoping trace give
\(\alpha_s(v^2)=1\) and \(\beta_s(v^2)=0\).
Replacing \(v\) by another norm-minus-one unit
multiplies \(v^2\) by a square in \(T_s\), so the
values are independent of the choice.
\end{proof}

There is also a direct unit formula for the inverse square class.
If \(z=w/\bar w\in T_s\), then
\begin{equation}\label{eq-aq-two-hilbert-norm-squareclass}
 \mathcal D_s^{-1}([z])=[N_{L/\mathbf Q_2}(w)].
\end{equation}
Changing \(w\) by a unit of the fixed field changes its absolute
norm by a rational square, so the right side is well-defined.
To prove the formula, write \(z=\sigma(v)/v\) and
\(v\bar v=t\in\mathbf Z_2^\times\), as above. Put
\[
 P=\prod_{j=0}^{s-1}\sigma^j(w),\qquad Z=vP.
\]
Then \(\sigma(Z)/Z=(\sigma(v)/v)(\bar w/w)=1\), so
\(Z\) is a rational unit. Therefore
\[
 N_{L/\mathbf Q_2}(w)=P\bar P=Z^2/t.
\]
The square classes of \(t^{-1}\) and \(t\) coincide, proving
\eqref{eq-aq-two-hilbert-norm-squareclass}. In particular
\[
 \alpha_s(z)=a(N_{L/\mathbf Q_2}w),\qquad
 \beta_s(z)=b(N_{L/\mathbf Q_2}w).
\]
These formulas agree on the entire torus, including its first
principal-unit layer.

\subsection{Even Frobenius order}

Suppose \(d=\operatorname{ord}_p(2)=2s\), and let
\(r=m/d\). Every Frobenius orbit is self-dual. With
\(O\) as in Lemma~\ref{lem-aq-two-norm-one-coinvariants},
we may write \(V=O^r\). On each summand the form is
\[
       (z,w)\longmapsto
       \operatorname{Tr}_{L/\mathbf Q_2}(d_i z\bar w),
       \qquad \bar d_i=-d_i,\quad d_i\in O^\times.
\]
The coefficients are units by unimodularity. Their
ratios lie in \(O_0^\times\); surjectivity of the
relative norm permits a rescaling making all of
them equal. Consequently
\begin{equation}
 T=T_s^r,
 \qquad \chi_a(z_1,\ldots,z_r)=\sum_i\alpha_s(z_i),
 \qquad \chi_b(z_1,\ldots,z_r)=\sum_i\beta_s(z_i).
                                                        \label{eq-aq-coefficient-two-cross-10}
\end{equation}

Fix a primitive residue \(u\bmod p\). Choose the
Frobenius-orbit representatives
\(1,u,\ldots,u^{r-1}\). A lift of deck exponent
\(u\) cycles these summands, with Frobenius twist
\(\sigma^k\) on the last passage, where
\[
                  u^r=2^k\pmod p,
              \qquad \gcd(k,d)=1.
\]
In particular \(k\) is odd. The ratio between the
form coefficients before and after this last twist
lies in \(O_0^\times\); multiplying that summand by
a unit of prescribed relative norm restores the
form. This gives an integral symplectic lift \(J\).

For every \(t\in\mathbf Z_2^\times\), choose a unit
\(v\in O^\times\) with \(v\bar v=t\). Uniform scalar
multiplication by \(v\) gives a lift \(L(t)\) of
\((1,t)\) in \eqref{eq-aq-coefficient-two-cross-5}. Thus \eqref{eq-aq-coefficient-two-cross-5} is onto. These scalar
lifts commute with one another and with \(T\).
Conjugation by \(J\) only permutes factors and applies
Frobenius powers. Formula \eqref{eq-aq-coefficient-two-cross-6} makes both characters
in \eqref{eq-aq-coefficient-two-cross-10} invariant. Hence both are invariant under
all of \(E\).

The scalar correction used to define \(J\) commutes
with \(L(t)\). Their commutator has one nontrivial
component, \(\sigma^k(v)/v\), or its inverse according
to the choice of permutation convention. In the
coinvariant quotient of \eqref{eq-aq-coefficient-two-cross-6}, this component is
\(\mathcal D_s(t)^k=\mathcal D_s(t)\). Therefore
\begin{equation}
             \chi_a([J,L(t)])=a(t),\qquad
             \chi_b([J,L(t)])=b(t).                       \label{eq-aq-coefficient-two-cross-11}
\end{equation}

Over an algebraic closure, \(J\) cycles all \(m\)
deck eigenlines in one cycle. The product of its
scalar entries is \(-1\): the cycle has sign \(-1\)
and \(\det J=1\). Thus, exactly,
\begin{equation}
                             J^m=-I.                    \label{eq-aq-coefficient-two-cross-12}
\end{equation}
Using \eqref{eq-aq-coefficient-two-cross-8},
\begin{equation}
                    \chi_a(J^m)=r\pmod2,
           \qquad \chi_b(J^m)=rs\pmod2.
                                                        \label{eq-aq-coefficient-two-cross-13}
\end{equation}
For the cyclic subgroup generated by the multiplier
\(-1\), \eqref{eq-aq-coefficient-two-cross-9} gives
\begin{equation}
                   \chi_a(L(-1)^2)=r\pmod2,
              \qquad\chi_b(L(-1)^2)=0.                  \label{eq-aq-coefficient-two-cross-14}
\end{equation}
In particular the square of the lift of \(-1\) cannot
be discarded in this calculation.

\subsection{Odd Frobenius order}

Suppose \(d=\operatorname{ord}_p(2)\) is odd, and let
\(r=m/(2d)\). Let \(O\) be the integer ring in the
unramified extension of \(\mathbf Q_2\) of degree
\(d\). Frobenius orbits occur in distinct dual pairs.
The lattice is a sum of \(r\) hyperbolic \(O\)-pairs,
with form
\[
 \sum_i\operatorname{Tr}_{O/\mathbf Z_2}
                         (x_i y_i'-y_i x_i').
\]
Its torus and two characters are
\begin{equation}
 \begin{split}
 T&=(O^\times)^r,
       \quad z_i:(x_i,y_i)\longmapsto(z_i x_i,z_i^{-1}y_i),\\
 \chi_a(z)&=\sum_i a(N_{O/\mathbf Z_2}z_i),
       \qquad
 \chi_b(z)=\sum_i b(N_{O/\mathbf Z_2}z_i).
 \end{split}                                             \label{eq-aq-coefficient-two-cross-15}
\end{equation}
They are invariant under Frobenius, inversion, and
permutation of pairs.

For a primitive residue \(u\), the quotient by
\(\langle2,-1\rangle\) has order \(r\), and
\(u^r=-2^k\) for some \(k\). A symplectic lift \(J\)
cycles the \(r\) pairs and on the final passage
exchanges reciprocal coordinates with a Frobenius
twist and one minus sign. A multiplicative similitude
section is
\[
           L(t):(x_i,y_i)\longmapsto(x_i,t y_i)
              \qquad(t\in\mathbf Z_2^\times).
\]
This proves surjectivity of \eqref{eq-aq-coefficient-two-cross-5} and invariance of \eqref{eq-aq-coefficient-two-cross-15}.
The commutator of \(J\) with \(L(t)\) has torus
parameter \(t\) or \(t^{-1}\) on one pair and one
elsewhere. Its norm is \(t^{\pm d}\). Since \(d\)
is odd, \eqref{eq-aq-coefficient-two-cross-11} holds again. The eigenline-cycle proof
of \eqref{eq-aq-coefficient-two-cross-12} also applies, and now
\begin{equation}
               \chi_a(J^m)=0,\qquad \chi_b(J^m)=r\pmod2.
                                                        \label{eq-aq-coefficient-two-cross-16}
\end{equation}
The multiplicative section gives
\begin{equation}
                     \chi_a(L(-1)^2)
                         =\chi_b(L(-1)^2)=0.              \label{eq-aq-coefficient-two-cross-17}
\end{equation}

\subsection{All central-extension coefficients}

For \(\chi=\chi_a\) or \(\chi_b\), the quotient
\begin{equation}
              1\longrightarrow C_2\longrightarrow
                 E/\ker\chi\longrightarrow Q_p
                    \longrightarrow1                   \label{eq-aq-coefficient-two-cross-18}
\end{equation}
is a continuous central extension. Both characters
are nonzero: this follows from \eqref{eq-aq-coefficient-two-cross-6} in even degree
and surjectivity of the unramified norm in odd degree.

The degree-two cohomology of
\(Q_p=C_m\times\mathbf Z_2^\times\), with
\(\mathbf Z_2^\times=\langle-1\rangle\times
\overline{\langle5\rangle}\), has basis
\begin{equation}
                 \delta_p,\quad b^2,\quad ba,
                         \quad b c_p,\quad a c_p.
                                                        \label{eq-aq-coefficient-two-cross-19}
\end{equation}
This follows from the cyclic cohomology calculation
and the product formula; the procyclic factor
\(\overline{\langle5\rangle}\simeq\mathbf Z_2\)
has cohomological dimension one.

Equation \eqref{eq-aq-coefficient-two-cross-11} gives mixed term \(a c_p\) for
\(\chi_a\) and \(b c_p\) for \(\chi_b\).
The preimage in \(E\) of the multiplier factor
\(\mathbf Z_2^\times\) is abelian in both descriptions,
so the coefficient of \(ba\) is zero.
Equations \eqref{eq-aq-coefficient-two-cross-13}--\eqref{eq-aq-coefficient-two-cross-17} give every other coefficient:
\begin{equation}
 \begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{\chi_a}
 &\multicolumn{2}{c}{\chi_b}\\
 &\delta_p&b^2&\delta_p&b^2\\ \hline
 d=2s &r&r&rs&0\\
 d\text{ odd}&0&0&r&0
 \end{array}                                             \label{eq-aq-coefficient-two-cross-20}
\end{equation}
All entries are reduced modulo two. In both cases
the \(\chi_b\) entry at \(\delta_p\) is
\((p-1)/2\pmod2\).

The \(\chi_a\) entries equal \(A_p\). Indeed, if
\(d\) is odd, two is a square modulo \(p\), so
\(A_p=0\). If \(d\) is even, write
\(2=u^{rh}\), with \(\gcd(h,d)=1\); then \(h\)
is odd and the Legendre symbol \((2/p)=(-1)^r\).
The quadratic reciprocity supplement identifies
this sign with \((-1)^{A_p}\).
Consequently the exact extension classes are
\begin{equation}
 \begin{split}
 [E/\ker\chi_a]&=a c_p+A_p(b^2+\delta_p),\\
 [E/\ker\chi_b]&=b c_p+\frac{p-1}{2}\delta_p.
 \end{split}                                             \label{eq-aq-coefficient-two-cross-21}
\end{equation}

These are exactly the arithmetic Hilbert corrections.
For \((2,p^*)\), the only possible finite ramification
places are \(2,p\), and both Hilbert signs are
\((-1)^{A_p}\). For \((-1,p^*)\), the only finite
sign is at \(p\), with exponent \((p-1)/2\).
The dyadic assertion uses \(p^*\equiv1\pmod4\).
These also follow directly from the explicit dyadic
Hilbert formula in \cite[VIII, \S5, p.~248]{MilneCFT}.
No coefficient in \eqref{eq-aq-coefficient-two-cross-21} is inferred merely from
arithmetic Brauer vanishing.

\subsection{Characters, transgression, and the full target}

For \(g\in M\), \eqref{eq-aq-coefficient-two-cross-3} puts \(\varrho_{p,2}(g)\) in
\(T\). Define
\begin{equation}
               \nu_p(g)=\chi_a(\varrho_{p,2}(g)),
       \qquad \widetilde\psi_p(g)=\chi_b(\varrho_{p,2}(g)).
                                                        \label{eq-aq-coefficient-two-cross-22}
\end{equation}
They are homomorphisms, and invariance of the torus
characters makes them invariant under conjugation
by every positive peripheral automorphism in the
ambient group. They are continuous. More precisely,
\eqref{eq-aq-coefficient-two-cross-7} kills \(T_s\cap(1+8O)\) for \(\alpha_s\) and
\(T_s\cap(1+4O)\) for \(\beta_s\). In odd degree
the same assertions follow from the norm formulas.
Thus the two characters in \eqref{eq-aq-coefficient-two-cross-22} depend only on
compact homology modulo eight and four, respectively.

The representation \(G\to E\), followed by
either quotient in \eqref{eq-aq-coefficient-two-cross-18}, lifts the cyclotomic map
\(G\to Q_p\). Both classes in \eqref{eq-aq-coefficient-two-cross-21} therefore inflate
to zero on \(G\). Naturality of the five-term
sequence for \(1\to N\to G\to A\to1\) says that
the transgressions of the restrictions of \eqref{eq-aq-coefficient-two-cross-22} to
\(N\) are exactly the pullbacks of \eqref{eq-aq-coefficient-two-cross-21} to \(A\).
There is no additional affine component: this
statement comes from the displayed morphism of
extensions and its torus character.

On the arithmetic subgroup, the transgression
\[
 H^1(G_{K_2},\mathbf F_2)^H\longrightarrow H^2(A,\mathbf F_2)
\]
is injective, as in the complete arithmetic target
theorem. Thus \eqref{eq-aq-coefficient-two-cross-21} identifies the restrictions as
\[
           \nu_p|_{G_{K_2}}=\kappa_{2,p},
       \qquad \widetilde\psi_p|_{G_{K_2}}=\psi_p|_{G_{K_2}}.
\]
This proves Theorem~\ref{thm-aq-coefficient-two-cross-cups}.

\begin{corollary}\label{cor-aq-all-arithmetic-quadratic-targets-lift}
The arithmetic restriction map is surjective:
\[
           X_2=H^1(N,\mathbf F_2)^G
              \longrightarrow Y_2=H^1(G_{K_2},\mathbf F_2)^H.
\]
Consequently the established structural sequence becomes
\begin{equation}
 0\longrightarrow\operatorname{Hom}_{\mathrm{cont}}
                         (B,\mathbf F_2)
   \longrightarrow X_2\longrightarrow Y_2\longrightarrow0.
                                                        \label{eq-aq-coefficient-two-cross-23}
\end{equation}
This does not determine the left-hand term.
\end{corollary}

\begin{proof}
The complete target basis consists of \(\eta_3|_{G_{K_2}}\),
the \(\psi_p|_{G_{K_2}}\), the odd-pair characters
\(\kappa_{\ell,q}\), and the characters
\(\kappa_{2,p}\). The first two kinds already lift,
the odd-pair construction lifts the third kind, and
Theorem~\ref{thm-aq-coefficient-two-cross-cups} lifts the
last kind. Every target character is a finite sum of
these basis elements. The kernel identification in
\eqref{eq-aq-coefficient-two-cross-23} is the established relative character theorem
for \(G=NH\).
\end{proof}

\begin{remark}\label{rem-aq-companion-transition}
The normalizer construction specifies the lifts on the entire group $N$. Theorem~\ref{thm-aq-companion-kummer-equality} proves $\widetilde\psi_p=\psi_p$ there. Proposition~\ref{prop-aq-cubic-frame-character} below compares the degree-three lift with the corrected elliptic frame and proves $\nu_3=\tau+\psi_3$ on $N$.
\end{remark}

\section{The companion character is the divided Kummer character}
\label{sec-aq-companion-kummer-equality}

Use the integral compact-homology representation of the degree-\(p\)
cyclic cover and its invariant character \(\widetilde\psi_p\) obtained
from \(b=\epsilon_{-1}\). On the normalized subgroup $N$, this geometric character equals the divided Kummer character.

\begin{theorem}\label{thm-aq-companion-kummer-equality}
For every odd prime \(p\), on the normalized subgroup
\(N\) of full profinite GT one has
\begin{equation}
             \boxed{\quad
             \widetilde\psi_p(g)=\frac{\rho_p(g)}2\pmod2.
             \quad}                                      
\label{eq-aq-companion-kummer-24}
\end{equation}
\end{theorem}

Use the commutator convention \([x,y]=xyx^{-1}y^{-1}\), and write
\begin{equation}
 [f]=R_g(X,Y)[x,y]\quad\hbox{in }F'/F'',\qquad
 B_g(X,Y)=1+(X-1)(Y-1)R_g(X,Y).
\label{eq-aq-companion-kummer-25}
\end{equation}
Write \(\psi_p=\rho_p/2\pmod2\) on \(N\). The coefficient variables record conjugation by \(x,y\). The module
coefficients below are the coefficient-two components. We write
\(\rho_{n,2}\) when the integral cocycle is viewed in \(\mathbf Z_2\);
exponents of roots of unity retain the full profinite cocycle.
Relation \eqref{eq-aq-companion-kummer-25} agrees with the normalized Alexander coefficient on \(M\).

\begin{lemma}\label{lem-aq-companion-first-layer}
Let \(O\) be unramified of degree \(2s\) over \(\mathbf Z_2\),
with Frobenius \(\sigma\), involution \(\bar z=\sigma^s z\),
and norm-one group \(T_s\). The companion character is
\(\beta_s(z)=b(v\bar v)\) when \(z=\sigma(v)/v\);
Hilbert 90 permits a unit \(v\), and its relative norm is rational.
Another such unit differs by a rational unit, changing this norm
by a square, so the value is well-defined.
On the first principal-unit layer it is
\begin{equation}
 \beta_s(z)=\operatorname{Tr}_{\mathbf F_{2^s}/\mathbf F_2}
                   \left(\frac{z-1}{2}\bmod2\right)
       \qquad(z\in T_s\cap(1+2O)).                       
\label{eq-aq-companion-kummer-26}
\end{equation}
For an unramified extension of odd degree \(d\),
\begin{equation}
 b(N_{O/\mathbf Z_2}z)
       =\operatorname{Tr}_{\mathbf F_{2^d}/\mathbf F_2}
                   \left(\frac{z-1}{2}\bmod2\right)
       \qquad(z\in1+2O).                                 
\label{eq-aq-companion-kummer-27}
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{eq-aq-companion-kummer-26}, Hilbert 90 gives \(z=\sigma(v)/v\) with \(v\in O^\times\).
Since \(z\equiv1\pmod2\), the residue of \(v\) is fixed by Frobenius
and therefore equals one. Write \(v=1+2x\), and put
\(t=v\bar v\in\mathbf Z_2^\times\). Then
\[
 b(t)=x+\bar x\pmod2,
 \qquad \frac{z-1}{2}=x^2+x\pmod2.
\]
The norm-one condition places the latter value in
\(\mathbf F_{2^s}\), and its trace telescopes to
\(x^{2^s}+x=\bar x+x\). This is \eqref{eq-aq-companion-kummer-26}, by the definition
of \(\beta_s\) through the coinvariant isomorphism.
For \eqref{eq-aq-companion-kummer-27}, expansion of the product of conjugates gives
\(N(1+2x)\equiv1+2\operatorname{Tr}(x)\pmod4\).
\end{proof}

\begin{lemma}\label{lem-aq-cyclic-kummer-fourier}
Let \(g\in N\). In
\(\mathbf Z_2[C_p]=\mathbf Z_2[X]/(X^p-1)\), put
\[
        C_{p,g}(X)=(X-1)R_g(X,1)=\sum_{j=0}^{p-1}c_jX^j.
\]
Then
\begin{equation}
 C_{p,g}(1)=0,\qquad C_{p,g}(X^{-1})=C_{p,g}(X),
 \qquad \rho_{p,2}(g)=c_0.                            
\label{eq-aq-companion-kummer-28}
\end{equation}
If \(\mathcal S\) contains one representative from each reciprocal
pair of nontrivial \(p\)-th roots of unity, then the sum
\[
                S_{p,g}=\sum_{\zeta\in\mathcal S}C_{p,g}(\zeta)
\]
belongs to \(\mathbf Z_2\), independently of those representatives,
and
\begin{equation}
                 \frac{\rho_{p,2}(g)}2=\frac{S_{p,g}}p.
\label{eq-aq-companion-kummer-29}
\end{equation}
\end{lemma}

\begin{proof}
Use the cyclic \(x\)-cover
\(H_p=\ker(F\to C_p)\), with free basis
\(X_0=x^p\), \(Y_j=x^jyx^{-j}\). The class of \([x,y]\)
in its abelianization is \([Y_1]-[Y_0]\). Conjugation by \(x\)
shifts the indices, and conjugation by \(y\) is trivial.
Consequently \eqref{eq-aq-companion-kummer-25} gives
\[
                    [f]=\sum_j c_j[Y_j]
                  \quad\hbox{in }H_p^{\mathrm{ab}}\otimes\mathbf Z_2.
\]
The zero \(x\)- and \(y\)-exponents of \(f\) give no
\(X_0\)-coordinate and \(\sum_jc_j=0\). By definition
\(\rho_{p,2}=\ell_p(f)_2=c_0\).

Here is the exact boundary symmetry needed for the second identity
in \eqref{eq-aq-companion-kummer-28}. Write \(f_i=x^ifx^{-i}\). Then
\(\phi(Y_i)=f_i^{-1}Y_if_i\), and
\([f_i]=\sum_jc_{j-i}[Y_j]\). The word
\[
                      Y_0Y_1\cdots Y_{p-1}X_0=(yx)^p
\]
is preserved up to conjugation. Its conjugator can be moved into
\(H_p\) by multiplying by a power of \(yx\). In the free class-two
quotient of \(H_p\), comparison of the \([X_0,Y_i]\) coefficients
makes all coordinates of the boundary conjugator equal. The
remaining coefficient at \([Y_i,Y_j]\) is therefore
\(c_{j-i}-c_{i-j}=0\). This proves \(c_j=c_{-j}\) integrally.
It is the cyclic-cover symmetry, and uses no distribution relation.

Fourier inversion over the unramified splitting ring gives
\[
       p c_0=\sum_{\zeta^p=1}C_{p,g}(\zeta)=2S_{p,g}.
\]
The first equality in \eqref{eq-aq-companion-kummer-28} removes the trivial root, and the
reciprocal symmetry gives the second equality. Frobenius permutes
the reciprocal pairs, so \(S_{p,g}\) is an integral rational
two-adic number. Formula \eqref{eq-aq-companion-kummer-29} follows. In particular \(\rho_p\)
is even here without an additional parity assumption.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-aq-companion-kummer-equality}]
The two-cycle relation gives \(R_g(X,Y)=R_g(Y,X)\), and hence
\(B_g(X,Y)=B_g(Y,X)\). The exact duplication identity, in the
completed-group-algebra coordinates used here, is
\begin{equation}
                  B_g(X,X)=B_g(-1,X).
\label{eq-aq-companion-kummer-30}
\end{equation}
This is the normalized identity proved and cited in
Section~\ref{sec-aq-integral-beta-measure}. For a nontrivial $p$th root
$\zeta$, symmetry identifies the homology eigenvalue
$B_g(\zeta,\zeta)$ with
\begin{equation}
 z_\zeta=B_g(\zeta,-1)
           =1-2(\zeta-1)R_g(\zeta,-1)
           \equiv1\pmod2.                               
\label{eq-aq-companion-kummer-31}
\end{equation}
To check the direction of this scalar, use the cellular
chain basis $(x,y)$ of the abelian cover. On $M$, the Fox
matrix of $x\mapsto x,\ y\mapsto f^{-1}yf$ is
\[
 \begin{pmatrix}
  1&(Y-1)f_x\\
  0&1+(Y-1)f_y
 \end{pmatrix},
 \qquad f_x=(1-Y)R_g,\quad f_y=(X-1)R_g.
\]
At $X=Y=\zeta$, its action on the cycle vector $(1,-1)$
is multiplication by $1+(\zeta-1)^2R_g=B_g(\zeta,\zeta)$.
The nontrivial deck-character summand survives
compactification, so this is also the compact-homology
eigenvalue. It lies in the required torus. Reduction modulo two identifies the
evaluation maps at \(Y=-1\) and \(Y=1\). Thus
\begin{equation}
          \frac{z_\zeta-1}{2}
                   =-C_{p,g}(\zeta)\pmod2.               
\label{eq-aq-companion-kummer-32}
\end{equation}

If \(d=\operatorname{ord}_p(2)=2s\), choose one \(\zeta\)
in each Frobenius orbit. Equation \eqref{eq-aq-companion-kummer-28} places
\(C_{p,g}(\zeta)\) in the degree-\(s\) fixed subfield, and
\[
 S_{p,g}=\sum_{\text{Frobenius orbits}}
       \operatorname{Tr}_{O_0/\mathbf Z_2}C_{p,g}(\zeta).
\]
Equations \eqref{eq-aq-companion-kummer-26} and \eqref{eq-aq-companion-kummer-32} show that
\(\widetilde\psi_p(g)=-S_{p,g}\pmod2\).
If \(d\) is odd, choose one orbit from each reciprocal pair.
Now
\[
 S_{p,g}=\sum_{\text{orbit pairs}}
       \operatorname{Tr}_{O/\mathbf Z_2}C_{p,g}(\zeta),
\]
and \eqref{eq-aq-companion-kummer-27} gives the same conclusion. Finally \(p\) is odd,
so \eqref{eq-aq-companion-kummer-29} gives
\[
          -S_{p,g}\equiv\frac{S_{p,g}}p
                    =\frac{\rho_p(g)}2\pmod2.
\]
This proves \eqref{eq-aq-companion-kummer-24} on all of \(N\).
\end{proof}

\section{The complete quadratic restriction map}
\label{sec-aq-complete-restriction}

We now combine the target basis with the homology characters. This also identifies the remaining freedom in the choice of a lift.

\begin{theorem}\label{thm-aq-quadratic-section}
Restriction fits into the split exact sequence of $\F_2$-vector spaces
\[
 0\longrightarrow\Hom(B,\F_2)\longrightarrow X_2
 \xrightarrow{r_2}Y_2\longrightarrow0.
\]
One section sends the basis of Theorem~\ref{thm-aq-fr-Y2-complete} to
\[
 \eta_3,\qquad \psi_p,\qquad \nu_p|_N,
 \qquad \xi_{p,q}|_N\quad(p<q),
\]
respectively. The inflation kernels
\[
 \ker\bigl(H^2(A,\F_2)\to H^2(G,\F_2)\bigr),\qquad
 \ker\bigl(H^2(A,\F_2)\to H^2(H,\F_2)\bigr)
\]
are equal. Every element of the target is a finite sum of the displayed basis vectors, so the section is defined on the entire target.
\end{theorem}

\begin{proof}
Theorem~\ref{thm-aq-all-kummer-parity} and
Proposition~\ref{prop-aq-cubic-magnus-eight} give $\psi_p,\eta_3\in X_2$.
Their restrictions are the basis characters with the same names.
Theorem~\ref{thm-aq-coefficient-two-cross-cups} gives a character $\nu_p$ on $M=\ker\lambda$ and hence on $N$, with restriction $\kappa_{2,p}$.
Theorem~\ref{thm-aq-all-odd-cross-cup-lifts} gives $\xi_{p,q}|_N$ with restriction $\kappa_{p,q}$. These characters are $G$-invariant by their constructions as invariant torus characters of the homology representation.

The basis theorem now proves both surjectivity and the asserted linear section. The kernel is $\Hom(B,\F_2)$ by
Proposition~\ref{prop-aq-abelian-splitting}. Finally
Proposition~\ref{prop-aq-transgression-comparison} identifies the two inflation kernels with $\operatorname{tr}(r_2X_2)$ and $\operatorname{tr}(Y_2)$, respectively. Their equality follows from surjectivity.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop-aq-main-structural} and Theorem~\ref{thm-aq-main-quadratic}]
Proposition~\ref{prop-aq-arithmetic-affine} identifies the arithmetic quotient and its topology. Proposition~\ref{prop-aq-abelian-splitting} supplies the canonical splitting and the kernel formula, proving Proposition~\ref{prop-aq-main-structural}.
Theorem~\ref{thm-aq-fr-Y2-complete} gives every target basis character and its transgression. Theorem~\ref{thm-aq-quadratic-section} supplies its lift and the equality of inflation kernels. The countable dimension of $X_2$ follows from Theorem~\ref{thm-aq-quadratic-dimension}; the explicit basis gives the same dimension for $Y_2$. These statements prove every assertion of Theorem~\ref{thm-aq-main-quadratic}.
\end{proof}

\begin{proposition}[The relative class obtained by reversing a cover]
\label{prop-aq-reversed-cover-character}
For distinct odd primes $p,q$, the character
\[
 \Delta_{p,q}=\xi_{p,q}|_N+\xi_{q,p}|_N
\]
belongs to $\Hom(B,\F_2)$. In particular it extends uniquely to a character of $G$ vanishing on $H$, by the formula
\[
 nh\longmapsto\Delta_{p,q}(n).
\]
\end{proposition}

\begin{proof}
Both homology constructions transgress on $A$ to
\[
 c_pc_q+L_p(q^*)\delta_p+L_q(p^*)\delta_q.
\]
Transgression on the arithmetic subgroup is injective by
Proposition~\ref{prop-aq-transgression-comparison}. Their restrictions to $K$ therefore agree. Their sum lies in $\ker r_2$, which is identified with $\Hom(B,\F_2)$ by Proposition~\ref{prop-aq-abelian-splitting}. The extension formula and continuity are
Lemma~\ref{lem-aq-character-gluing} with the zero character on $H$.
\end{proof}

This gives a concrete family of relative characters. The proof determines the group through which they factor; it does not determine a nonzero value of any $\Delta_{p,q}$.

\section{The full arithmetic target at an odd coefficient prime}
\label{sec-aq-odd-galois-target}

Fix an odd prime \(p\).  All cohomology in this section is
continuous cohomology with the trivial discrete coefficient
module \(\mathbf F_p\), unless a twist is displayed.  Put
\[
 K_2=\mathbf Q(\mu_\infty,2^{1/\infty}),\quad
 A=\operatorname{Gal}(K_2/\mathbf Q),\quad
 U=\widehat{\mathbf Z}^{\times},\quad
 Y_p=H^1(G_{K_2},\mathbf F_p)^{G_{\mathbf Q}}.
\]
The established affine description gives
\begin{equation}\label{eq-aq-odd-target-affine-extension}
 1\longrightarrow 2\widehat{\mathbf Z}(1)
       \longrightarrow A\longrightarrow U\longrightarrow1,
\end{equation}
with conjugation on the translation kernel given by
multiplication by the corresponding unit.

Let \(\mathcal S_p\) be the set of rational primes
\(\ell\equiv1\pmod p\).  Put
\(v_\ell=v_p(\ell-1)\), and choose an isomorphism from
the maximal \(p\)-quotient of \(\mathbf Z_\ell^\times\)
to \(\mathbf Z/p^{v_\ell}\mathbf Z\).
Its reduction modulo \(p\) defines \(\gamma_\ell\).
Choose also a generator
\(\gamma_0\in\operatorname{Hom}(1+p\mathbf Z_p,\mathbf F_p)\),
extended to \(\mathbf Z_p^\times\) by zero on its
prime-to-\(p\) torsion.  Regard all these as characters
of \(U\) by the respective coordinate projections.

Define \(\delta_\ell\in H^2(U,\mathbf F_p)\) by pulling
back the central extension
\begin{equation}\label{eq-aq-odd-target-cyclic-extension}
 0\longrightarrow\mathbf F_p
   \xrightarrow{\ a\mapsto p^{v_\ell}a\ }
   \mathbf Z/p^{v_\ell+1}\mathbf Z
   \longrightarrow\mathbf Z/p^{v_\ell}\mathbf Z
   \longrightarrow0.
\end{equation}
This normalization uses the chosen cyclic coordinate.
When \(v_\ell>1\), it must not be confused with applying
the ordinary length-two Bockstein directly to
\(\gamma_\ell:G\to\mathbf F_p\).

\begin{theorem}\label{thm-aq-odd-full-galois-target}
Inflation gives an isomorphism
\[
                         H^2(U,\mathbf F_p)\simeq H^2(A,\mathbf F_p).
\]
In fact the corresponding inflation is an isomorphism in
every degree.  The arithmetic inflation images of the
\(\delta_\ell\), for \(\ell\in\mathcal S_p\), form a
basis of \(H^2(G_{\mathbf Q},\mathbf F_p)\).

Order \(\{0\}\cup\mathcal S_p\) with zero first.  For
each \(i<j\), there is a unique finite linear combination
\(D_{ij}\) of the \(\delta_\ell\) having the same
arithmetic image as \(\gamma_i\smile\gamma_j\).
The transgression is an isomorphism
\[
 Y_p\simeq
 \ker\bigl(H^2(A,\mathbf F_p)
                  \longrightarrow H^2(G_{\mathbf Q},\mathbf F_p)\bigr),
\]
and the inverse images of
\(\gamma_i\smile\gamma_j-D_{ij}\), identified with
classes of \(A\) by inflation, form a basis of \(Y_p\).
Every linear combination here has finite support.
\end{theorem}

There is also an explicit two-place formula for the
correction.  Set
\[
              a_\ell=\frac{\ell-1}{p^{v_\ell}}\bmod p
                                            \in\mathbf F_p^\times.
\]
For distinct positive indices \(\ell<m\) one has
\begin{equation}\label{eq-aq-odd-target-two-place-correction}
 D_{\ell m}=
       a_\ell^{-1}\gamma_m(\ell)\,\delta_\ell
          -a_m^{-1}\gamma_\ell(m)\,\delta_m,
 \qquad
 D_{0\ell}=-a_\ell^{-1}\gamma_0(\ell)\,\delta_\ell.
\end{equation}
The evaluations use \(\ell\in\mathbf Z_m^\times\),
\(m\in\mathbf Z_\ell^\times\), and
\(\ell\in\mathbf Z_p^\times\), respectively.
Frobenius is normalized to act on residue fields by the
positive power map.  Formula
\eqref{eq-aq-odd-target-two-place-correction} corresponds
to the extension convention
\eqref{eq-aq-odd-target-cyclic-extension}.

\subsection{Cohomology of the unit and affine groups}

The maximal pro-\(p\) quotient of \(U\) is
\[
            U^{(p)}\simeq\mathbf Z_p
                    \times\prod_{\ell\in\mathcal S_p}
                                  C_{p^{v_\ell}}.
\]
The kernel has no finite quotient of order divisible by
\(p\), and hence has no positive-degree
\(\mathbf F_p\)-cohomology: for its finite quotients,
averaging makes invariants exact, and one passes to the
continuous direct limit.  Thus \(U\) and \(U^{(p)}\)
have the same cohomology with these coefficients.

The cyclic resolution gives one generator in degrees
one and two for each finite cyclic \(p\)-group.  The
degree-two generator is its nonsplit cyclic-extension
class.  The square of a degree-one class is zero, since
\(p\) is odd.  For \(\mathbf Z_p\), continuous
cohomology has only degrees zero and one: on passing
from \(C_{p^n}\) to \(C_{p^{n+1}}\), the degree-two
extension class inflates to zero because the quotient
map lifts to \(C_{p^{n+1}}\) itself; cyclic periodicity
then kills every degree at least two in the direct
limit.  The cyclic calculation and the continuous
direct-limit assertion are recalled in
\cite[II, Proposition~3.4, p.~81; Proposition~4.2,
pp.~87--88]{MilneCFT}.

Tensoring the cyclic resolutions for a finite product,
or the usual Kunneth formula over \(\mathbf F_p\), now
gives
\begin{align}
 H^1(U,\mathbf F_p)
   &=\bigoplus_{i\in\{0\}\cup\mathcal S_p}\mathbf F_p\gamma_i,
       \label{eq-aq-odd-target-unit-H1}\\
 H^2(U,\mathbf F_p)
   &=\left(\bigoplus_{\ell\in\mathcal S_p}\mathbf F_p\delta_\ell\right)
       \oplus
       \left(\bigoplus_{i<j}\mathbf F_p
                                  (\gamma_i\smile\gamma_j)\right).
       \label{eq-aq-odd-target-unit-H2}
\end{align}
These are direct sums.  A continuous cochain on a compact
profinite group, with finite discrete values, factors
through a finite quotient.  An open subgroup of the
displayed product contains every factor outside a
finite set.  Thus a cohomology class involves only
finitely many cyclic coordinates and a finite quotient
of the \(\mathbf Z_p\) coordinate.  This proves the
finite-support assertion in these formulas.

Let \(T=2\widehat{\mathbf Z}(1)\) in
\eqref{eq-aq-odd-target-affine-extension}.  Its cohomology
with trivial coefficients is
\[
 H^0(T,\mathbf F_p)=\mathbf F_p,\quad
 H^1(T,\mathbf F_p)=\mathbf F_p(-1),\quad
 H^b(T,\mathbf F_p)=0\quad(b\ge2).
\]
The action in the middle expression is the inverse
cyclotomic action, since a unit acts on translations
by multiplication.  The central order-two subgroup
\(\{1,-1\}\subset U\) acts by \(-1\) on this
one-dimensional module.  Its invariants are zero,
and averaging kills its positive cohomology.  The
Hochschild--Serre spectral sequence for that subgroup
therefore gives
\[
                         H^a(U,\mathbf F_p(-1))=0
                                      \quad\hbox{for every }a\ge0.
\]
In the spectral sequence of
\eqref{eq-aq-odd-target-affine-extension}, only the
row \(b=0\) remains.  Its edge map is inflation,
which proves the asserted isomorphism in all degrees.
The spectral-sequence and five-term conventions used
here are those of
\cite[II, Remark~1.35, p.~72; \S4, pp.~87--88]{MilneCFT}.

\subsection{The global second cohomology, including its support}

We derive the required global statement directly from
the Brauer local-global theorem.  Put
\(L=\mathbf Q(\mu_p)\),
\(\Delta=\operatorname{Gal}(L/\mathbf Q)\), and let
\(\chi:\Delta\to\mathbf F_p^\times\) be the
cyclotomic character.  Since \(|\Delta|=p-1\),
restriction gives
\[
 H^2(G_{\mathbf Q},\mathbf F_p)
                     \simeq H^2(G_L,\mathbf F_p)^\Delta.
\]
Choose \(\zeta_p\) to identify the trivial module over
\(L\) with \(\mu_p\).  Kummer theory, Hilbert 90,
and the cohomological interpretation of the Brauer
group identify \(H^2(G_L,\mu_p)\) with
\(\operatorname{Br}(L)[p]\); see
\cite[II, Proposition~1.22; IV, Theorem~3.14,
p.~137]{MilneCFT}.
The identification by \(\zeta_p\) is not
\(\Delta\)-equivariant: it twists the action by
\(\chi\).  Consequently
\begin{equation}\label{eq-aq-odd-target-brauer-eigenspace}
 H^2(G_{\mathbf Q},\mathbf F_p)
              \simeq\operatorname{Br}(L)[p]^{\chi},
\end{equation}
where \(\delta b=\chi(\delta)b\) defines the
eigenspace on the right.  Indeed if \(c\) has trivial
\(\Delta\)-action before changing coefficients,
then applying \(\delta\) to \(\zeta_p^c\) multiplies
its additive exponent by \(\chi(\delta)\).

The Brauer fundamental exact sequence
\cite[VIII, Theorem~4.2, p.~241]{MilneCFT}, together
with the local invariant isomorphisms, gives
\begin{equation}\label{eq-aq-odd-target-brauer-exact}
 0\longrightarrow\operatorname{Br}(L)[p]
       \longrightarrow\bigoplus_{w\ {\rm finite}}\mathbf F_p
       \xrightarrow{\ \sum\ }\mathbf F_p\longrightarrow0.
\end{equation}
The field \(L\) is totally imaginary.  The group
\(\Delta\) permutes the local summands and acts
trivially on the final sum.  Taking a prescribed
\(\Delta\)-eigenspace is exact, because \(p\) does
not divide \(|\Delta|\).  The nontrivial character
\(\chi\) has zero eigenspace in the final term.
It follows that the \(\chi\)-eigenspace of
\(\operatorname{Br}(L)[p]\) is the direct sum of
the \(\chi\)-eigenspaces of the local permutation
modules.

For a rational prime \(r\) and \(w\mid r\), that
permutation module is \(\mathbf F_p[\Delta/\Delta_w]\).
Its \(\chi\)-eigenspace has dimension one if
\(\chi|_{\Delta_w}=1\), and zero otherwise.
The character \(\chi\) is faithful, so the former
condition is exactly that \(r\) split completely
in \(L\), namely \(r\in\mathcal S_p\).

The same coefficient-change argument over each local
field shows that \(H^2(G_{\mathbf Q_r},\mathbf F_p)\)
is one-dimensional for \(r\in\mathcal S_p\), and
zero otherwise.  At the prime \(p\), the local
decomposition group is all of \(\Delta\), so it
contributes zero.  Real places contribute zero since
their group has order two.  The local invariant
of a Brauer class is unchanged by a field
automorphism, which is the only local equivariance
used here.  Hence localization itself is an
isomorphism
\begin{equation}\label{eq-aq-odd-target-localization-isomorphism}
 H^2(G_{\mathbf Q},\mathbf F_p)
          \xrightarrow{\ \sim\ }
       \bigoplus_{\ell\in\mathcal S_p}
                            H^2(G_{\mathbf Q_\ell},\mathbf F_p).
\end{equation}
In particular the support of every global class is
finite.  There is no residual global sum relation:
the sum target in \eqref{eq-aq-odd-target-brauer-exact}
has trivial character, whereas the coefficient
module here selects the nontrivial \(\chi\)-component.

\subsection{The cyclic classes give the local basis vectors}

For \(r\ne\ell\), the local restriction of the
cyclotomic \(\ell\)-coordinate is unramified.
The restriction of \(\delta_\ell\) therefore factors
through \(G_{\mathbf Q_r}/I_r\simeq\widehat{\mathbf Z}\),
whose second \(\mathbf F_p\)-cohomology is zero.
Thus its only possible support is at \(\ell\).

At \(\ell\), its restriction is nonzero.  To see
this directly, write \(v=v_\ell\).  Local class
field theory identifies the maximal abelian
pro-\(p\) quotient of \(G_{\mathbf Q_\ell}\) with
\[
                             \mathbf Z_p\times C_{p^v}.
\]
The two factors come from the uniformizer and the
\(p\)-primary torsion in \(\mathbf Z_\ell^\times\).
The cyclotomic \(\ell\)-coordinate restricts to an
isomorphism on that torsion factor.  This is the
usual unit action in local cyclotomic reciprocity
\cite[I, Theorem~1.1, p.~20]{MilneCFT}.
If the restricted extension class were zero, this
character into \(C_{p^v}\) would lift to a
homomorphism into \(C_{p^{v+1}}\).
But every homomorphism from the torsion factor
\(C_{p^v}\) into \(C_{p^{v+1}}\) has image in
\(pC_{p^{v+1}}\), whose image modulo \(p^v\)
cannot generate \(C_{p^v}\).  This is impossible.
The restriction is therefore nonzero, and is a
basis of its one-dimensional local cohomology.

Together with
\eqref{eq-aq-odd-target-localization-isomorphism},
this proves that the arithmetic images of the
\(\delta_\ell\) form the claimed global basis.

\subsection{The exact two-place correction}

Let \(\eta_\ell:G_{\mathbf Q_\ell}\to\mathbf F_p\)
be the unramified character taking arithmetic
Frobenius to one.  With the normalization
\eqref{eq-aq-odd-target-cyclic-extension}, one has
\begin{equation}\label{eq-aq-odd-target-local-cyclic-cup}
 \operatorname{loc}_\ell(\delta_\ell)
                   =a_\ell\,\gamma_\ell\smile\eta_\ell.
\end{equation}
We check the sign and the exponent.  Since
\(\mu_{p^v}\subset\mathbf Q_\ell\), write
\[
       \chi_p(g)=1+p^v\tau(g)\pmod{p^{v+1}},
       \qquad \tau=a_\ell\eta_\ell.
\]
Choose the lift of \(\gamma_\ell\) to the cyclic
character with values in \(\mathbf Z/p^v\mathbf Z\),
and choose a cochain lift of it to
\(\mathbf Z/p^{v+1}\mathbf Z\).
The connecting cocycle for trivial coefficients is
\(\delta_\ell\).  If instead the middle coefficient
module has cyclotomic action, its differential
acquires the additional term
\(\tau(g)\gamma_\ell(h)\).
The latter connecting homomorphism is zero: under
the root-of-unity identifications its coefficient
sequence is
\[
                  1\longrightarrow\mu_p
                   \longrightarrow\mu_{p^{v+1}}
                     \xrightarrow{\ z\mapsto z^p\ }\mu_{p^v}
                       \longrightarrow1,
\]
and Kummer theory identifies its map on first
cohomology with the surjection
\(\mathbf Q_\ell^\times/(\mathbf Q_\ell^\times)^{p^{v+1}}
\to\mathbf Q_\ell^\times/(\mathbf Q_\ell^\times)^{p^v}\).
Therefore
\[
       \operatorname{loc}_\ell(\delta_\ell)
             =-\tau\smile\gamma_\ell
             =\gamma_\ell\smile\tau,
\]
where the last equality is graded commutativity
at the odd prime \(p\).  This proves
\eqref{eq-aq-odd-target-local-cyclic-cup}.

For distinct \(\ell,m\in\mathcal S_p\), the
character \(\gamma_m\) at \(\ell\) is unramified,
with Frobenius value \(\gamma_m(\ell)\).  Thus
the local contribution of
\(\gamma_\ell\smile\gamma_m\) at \(\ell\)
is \(\gamma_m(\ell)\gamma_\ell\smile\eta_\ell\).
At \(m\) its contribution is
\(-\gamma_\ell(m)\gamma_m\smile\eta_m\).
All other local contributions vanish: both
characters are unramified there, or the local
second cohomology is zero.  The same argument for
\(\gamma_0\smile\gamma_\ell\) leaves only the
contribution \(-\gamma_0(\ell)
\gamma_\ell\smile\eta_\ell\) at \(\ell\).
Using \eqref{eq-aq-odd-target-local-cyclic-cup} and
the localization isomorphism proves
\eqref{eq-aq-odd-target-two-place-correction}.
It proves uniqueness as well, because the cyclic
classes have independent local supports.

\subsection{Transgression and the basis of the target}

Apply the five-term sequence to
\(1\to G_{K_2}\to G_{\mathbf Q}\to A\to1\):
\[
 0\to H^1(A,\mathbf F_p)\to H^1(G_{\mathbf Q},\mathbf F_p)
       \to Y_p\xrightarrow{\ \operatorname{tr}\ }
           H^2(A,\mathbf F_p)\to H^2(G_{\mathbf Q},\mathbf F_p).
\]
Kronecker--Weber identifies
\(G_{\mathbf Q}^{\rm ab}\) with \(U\)
\cite[I, Theorem~4.16, pp.~49--50]{MilneCFT}.
The already proved degree-one inflation isomorphism
therefore makes the first map in this sequence
an isomorphism.  Transgression is consequently
injective and its image is exactly the kernel
of arithmetic inflation in degree two.

By \eqref{eq-aq-odd-target-unit-H2}, every class in
\(H^2(U,\mathbf F_p)\) has a unique finite
decomposition into cyclic classes and pairwise
cups.  The cyclic summand maps isomorphically
onto \(H^2(G_{\mathbf Q},\mathbf F_p)\).
Subtracting \(D_{ij}\) from each cup gives
a basis for the inflation kernel.  Injectivity
of transgression supplies its unique inverse
basis in \(Y_p\), proving the theorem.

This determines the full arithmetic target.
It makes no assertion that a target basis vector
is the restriction of a character of full GT.

\begin{proof}[Proof of Theorem~\ref{thm-aq-main-odd-target}]
The inflation isomorphism, basis and correction formulas are
Theorem~\ref{thm-aq-odd-full-galois-target} and
equation~\eqref{eq-aq-odd-target-two-place-correction}.
There are infinitely many primes $\ell\equiv1\pmod p$:
given a finite set of such primes, take an integer $n$ divisible by
them and by $p$. Every prime divisor $q$ of
$1+n+\cdots+n^{p-1}$ is outside that set and differs from $p$.
The residue of $n$ has order $p$ modulo $q$, since order one would
force $q\mid p$. Hence $q\equiv1\pmod p$.
The pairs $(0,\ell)$ therefore give infinitely many basis vectors.
The set of all pairs is countable, proving the dimension assertion.
\end{proof}

\section{Rational radicals and the pro-two action}
\label{sec-aq-radical-normalization}

The joint rational Kummer map and the pro-two action have their entire image on the arithmetic subgroup. We compute their common quotient and use it to identify a smaller presentation of the relative abelian group $B$.

Let $\mathcal P$ be the set of rational primes, and put
\[
 L_{\rm rad}=\Q(\mu_\infty,q^{1/n}:q\in\mathcal P,\ n\geq1),
 \qquad D=\ker\lambda\cap\bigcap_{q\in\mathcal P}\ker\rho_q.
\]
All radicals are positive real roots, with the convention for $\rho_q$ fixed above. For $u\in\Zh^\times$, let $\epsilon_q(u)$ denote its action on $\sqrt q$, as a bit in $\F_2$.

\begin{lemma}[Joint rational Kummer image]
\label{lem-aq-joint-rational-kummer}
The joint image of $G_{\Q^{\rm ab}}$ on the positive roots of all rational primes is $\prod_{q\in\mathcal P}2\Zh$. The map
\[
 (\lambda,(\rho_q)_q):G\longrightarrow
 A_{\rm rad}:=\{(u,(t_q)_q):t_q\equiv\epsilon_q(u)\pmod2\}
\]
has image $A_{\rm rad}$ already on $H$, where the multiplication is
$(u,t)(v,s)=(uv,t+us)$. Consequently $G=DH$ and
$G/D\cong\Gal(L_{\rm rad}/\Q)$ through the displayed map.
\end{lemma}
\begin{proof}
First fix distinct primes $q_1,\ldots,q_m$. A continuous character of $\Zh^m$ has the form
$(t_i)\mapsto n^{-1}\sum a_it_i\pmod\Z$.
It kills the arithmetic Kummer image precisely when the positive real number $\alpha=\prod q_i^{a_i/n}$ belongs to $\Q^{\rm ab}$. The field $\Q(\alpha)$ is then real and Galois over $\Q$. Its conjugates are real roots of $X^n-\alpha^n$, so every conjugate is $\alpha$ or $-\alpha$, and $\alpha^2\in\Q$. Unique prime factorization gives $2a_i/n\in\Z$ for every $i$. Conversely these conditions make $\alpha$ a rational square root, which belongs to $\Q^{\rm ab}$ by Kronecker--Weber.

The annihilator of the compact Kummer image is therefore exactly the annihilator of $2\Zh^m$. Characters of finite quotients separate closed subgroups of a profinite abelian group, so the two images agree. The image on all primes is compact and has every finite-coordinate projection surjective; it is thus the whole product.

The full-GT parity theorem, Theorem~\ref{thm-aq-all-kummer-parity}, places the full joint image in $A_{\rm rad}$. For a fixed multiplier choose an arithmetic lift, using Kronecker--Weber. Multiplying it by elements of $G_{\Q^{\rm ab}}$ changes the translation vector by an arbitrary element of $\prod_q2\Zh$. This gives every point of $A_{\rm rad}$ and proves the image assertion. Matching the joint coordinates of $g\in G$ by $h\in H$ gives $gh^{-1}\in D$, hence $G=DH$. On $H$ the kernel is exactly $G_{L_{\rm rad}}$, which proves the quotient identification.
\end{proof}

The arithmetic affine image is the positive-root form of the
classical rational-radical entanglement calculation
\cite[Theorem~3.1 and Example~3.4, pp.~47--48]{Palenstijn2014}.
To give the precise comparison, identify an automorphism of
the multiplicative radical group fixing $\Q^\times$ with
$(u,(t_q)_q)\in\Zh^\times\ltimes\prod_q\Zh$ by its action on
roots of unity and the coherent positive roots of each prime.
For odd $p$, its entanglement component is
\[
 (-1)^{t_p+\delta_p(u_2-1)/2}\left(\frac{u_p}{p}\right),
 \qquad \delta_p=(p-1)/2\pmod2;
\]
the component at two is $(-1)^{t_2}(u/2)$.
These formulas follow from
$\sqrt{p^*}=i^{\delta_p}\sqrt p$.
Their common kernel is exactly $A_{\rm rad}$.
The lemma supplies the direct character proof of this
coordinate description used in the subsequent field intersection.

We use the pro-two theorem in the following precise form \cite[Theorems A--C]{E_IA_00_GT2}. The action on the free pro-two group gives a surjection
\[
 \Phi_2:G\longrightarrow E,\qquad
 E=C_2*_{\rm pro\text{-}2}\Z_2
   \cong\Gal(\Q(2)/\Q),
\]
where $\Q(2)$ is the maximal pro-two extension unramified outside two and infinity. Complex conjugation generates the $C_2$ factor; any element with multiplier congruent to five modulo eight generates a complementary $\Z_2$ factor. The arithmetic map has the same image, and $E^{\rm ab}=\Z_2^\times$ through the multiplier. Compatibility of the free-group action with the index-two Schreier quotient identifies the two affine coordinates with $(\lambda_2,\rho_{2,2})$.

\begin{lemma}[The radical intersection]
\label{lem-aq-radical-protwo-intersection}
There is an equality of fields
\[
 L_{\rm rad}\cap\Q(2)=L_2,
 \qquad L_2=\Q(\mu_{2^\infty},2^{1/2^\infty}).
\]
\end{lemma}
\begin{proof}
Write $F=L_{\rm rad}\cap\Q(2)$ and $J=\Gal(F/\Q)$. The field $L_2$ lies in $F$: its finite subextensions are pro-two and unramified outside two and infinity. Its Galois group is the affine group
\[
 D_2=\{(u,t)\in\Z_2^\times\ltimes\Z_2:
                     t\equiv\epsilon_2(u)\pmod2\}.
\]
Choose the free-product generators $c,h$ of $E$ mapping to $(-1,0)$ and $(5,1)$ in $D_2$. Such an $h$ exists by the arithmetic affine image, and its multiplier satisfies the theorem's generator criterion.

The maximal abelian subfield of $\Q(2)$ is $\Q(\mu_{2^\infty})$, by the stated abelianization of $E$. Hence
$F\cap\Q^{\rm ab}=\Q(\mu_{2^\infty})$. Restriction from
$\Gal(L_{\rm rad}/\Q^{\rm ab})$ maps onto $J'$, the kernel of $J\to\Z_2^\times$. The joint Kummer image proves that this kernel is abelian, and that conjugation on it is scalar multiplication by the two-adic multiplier. In particular $h$ acts by five and $c$ by minus one.

We compute the exact quotient of $E$ with that action. Put $b=[c,h]$ and $\Lambda=\Z_2[[\gamma-1]]$, with $\gamma$ denoting conjugation by $h$. Then
\begin{equation}
 (E')^{\rm ab}=\Lambda b,
 \qquad c\cdot b=-b.
 \label{eq-aq-alexander-module}
\end{equation}
Here is a Schreier verification. The kernel of $E\to C_2$ is the free pro-two group on $h$ and $d=chc$. Its map to the $\Z_2$ factor of $E^{\rm ab}$ sends both generators to one. The kernel is $E'$. Replacing $d$ by $bh$ is an invertible change of free generators. Thus $E'$ is the closed normal subgroup generated by $b$ in the free pro-two group on $h,b$. Its abelianization is generated as a completed $\Lambda$-module by the conjugates of $b$, giving a surjection $\Lambda b\to(E')^{\rm ab}$. To prove injectivity, map the free group to the pro-two semidirect product $\Lambda\rtimes\Z_2$ by $h\mapsto(0,\gamma)$ and $b\mapsto(1,1)$. The restriction to $E'$ factors through its abelianization and takes $\gamma^j b$ to $\gamma^j$. It is a left inverse to the module surjection. This proves the claimed free-module identity. Finally $cbc=b^{-1}$, proving the displayed action of $c$; its action on the other conjugates is the same after abelianization.

Because $J'$ is abelian and $h$ acts by five, its map from \eqref{eq-aq-alexander-module} factors through
$\Lambda/(\gamma-5)b=\Z_2b$. The explicit map $E\to D_2$ sends $b$ to translation $-2$. It maps this last module injectively to $2\Z_2$ and induces the identity on the abelian quotient $\Z_2^\times$. Thus its kernel is exactly the inverse image of $(\gamma-5)\Lambda b$ together with $E''$. Every quotient $J$ with the abelian-kernel action just proved factors through this same $D_2$. Applied to $\Gal(F/\Q)$, this gives $F\subseteq L_2$. The reverse inclusion was proved at the beginning.
\end{proof}

For every closed subgroup $L\triangleleft G$ contained in $N$, write
\[
 B(L)=L/\overline{[G,L](L\cap H)}.
\]
The following comparison specifies the map between these relative quotients.

\begin{lemma}[Replacement of the normal factor]
\label{lem-aq-relative-normal-factor}
Let $L\subseteq N$ be closed and normal in $G$, with $G=LH$. Inclusion induces a topological isomorphism $B(L)\to B$. It also identifies
\[
 \ker\bigl(X_p\to H^1(L,\F_p)\bigr)
 \xrightarrow{\ \sim\ }
 \ker\bigl(Y_p\to H^1(L\cap H,\F_p)\bigr)
\]
by arithmetic restriction, for every prime $p$.
\end{lemma}
\begin{proof}
The factorization gives $N=LK$, and $K/(L\cap H)\to N/L$ is an isomorphism induced by inclusion. Put $C=\overline{[G,L]}$. In $G/C$ the image of $L$ is central. Since $G=LH$, commutators with $K$ remain in the image of $K$. It follows that
$\overline{[G,N]K}=CK$. The product is closed because it is the compact image of $C\times K$. Inclusion of $L$ is therefore onto $B$, with kernel
$C(L\cap K)=\overline{[G,L](L\cap H)}$. The inverse sends $n=lk$ to the class of $l$; the intersection condition makes it independent of the decomposition. Compactness proves continuity of the inverse.

For the character assertion use $K/(L\cap H)\cong N/L$. Conjugation by $L$ is trivial on $N/L$, and $G=LH$, so invariance under $H$ is exactly invariance under $G$ on this quotient. The two kernels are thus the same invariant character space through the inclusion-induced isomorphism.
\end{proof}

Put
\[
 R_D=D\cap\ker\Phi_2,
 \qquad E_0=\ker(E\to D_2),\qquad
 \Sigma_0=\F_2\eta_3\oplus\bigoplus_{q\ {\rm odd}}\F_2\psi_q.
\]

\begin{theorem}[Joint arithmetic saturation]
\label{thm-aq-joint-radical-saturation}
The joint full-GT and arithmetic images of $(\Phi_2,\lambda,(\rho_q)_q)$ are both
\[
 E\mathop{\times}_{D_2}A_{\rm rad}.
\]
Consequently $G=R_DH$, and inclusion induces $B(R_D)\cong B$. The map
\[
 N/R_D\longrightarrow E_0\times\prod_{q\ {\rm odd}}2\Zh,
 \qquad n\longmapsto(\Phi_2(n),(\rho_q(n))_q)
\]
is an isomorphism. The restriction kernel of $X_2$ on $R_D$ is exactly $\Sigma_0$; for every odd prime $p$, restriction of $X_p$ to $R_D$ is injective.
\end{theorem}
\begin{proof}
The field intersection in Lemma~\ref{lem-aq-radical-protwo-intersection} identifies the arithmetic image on the compositum with the displayed fiber product. The compatibility of $(\lambda_2,\rho_{2,2})$ with pro-two completion puts the full-GT image in that product, so the arithmetic image fills it. Its kernel is $R_D$, proving $G=R_DH$. Lemma~\ref{lem-aq-relative-normal-factor} gives the relative quotient isomorphism. Imposing $\lambda=1$ and $\rho_2=0$ in the fiber product leaves exactly $E_0\times\prod_{q\ {\rm odd}}2\Zh$, proving the quotient statement with its specified map.

The invariant quadratic character space of $E_0$ is one-dimensional. Indeed $H^1(D_2,\F_2)\to H^1(E,\F_2)$ is an isomorphism, and the five-term sequence identifies it with
\[
 \ker\bigl(H^2(D_2,\F_2)\to H^2(E,\F_2)\bigr).
\]
For completeness, write $\Z_2^\times=C_2\times\Z_2$ with quadratic coordinates $b,a$. The extension $2\Z_2\to D_2\to\Z_2^\times$ has transgression $ab$. Its spectral sequence therefore gives a two-dimensional $H^2(D_2,\F_2)$: one class is $b^2$, and the other is the surviving edge class with base coordinate $a$. The only other candidate, with base coordinate $b$, has differential $ab^2\ne0$. For the free pro-two product $E=C_2*\Z_2$, a central extension splits over the free $\Z_2$ factor; choosing those lifts reduces its class to its restriction on $C_2$. Thus $H^2(E,\F_2)=\F_2b^2$. The map on $b^2$ is nonzero, proving the one-dimensional kernel assertion.

The character $\eta_3$ generates that space. It depends only on the pro-two action. Its integrality on $E_0$ follows by lifting to $N$ through the proved fiber product. To see it is nonzero, retain $b_0=[c,h]$ from the intersection proof. Its affine translation is $-2$, so the boundary congruence $\rho_{2,2}\equiv2m_3\pmod4$ makes $m_3(b_0)$ odd. The element
\[
 e=h b_0h^{-1}b_0^{-5}\in E_0
\]
has $m_3(e)=(5^3-5)m_3(b_0)=120m_3(b_0)$, hence $\eta_3(e)=1$.

The translation factors in $N/R_D$ have exactly the finite sums of $t_q/2\bmod2$ as their quadratic characters. These are $\psi_q$, and every multiplier acts trivially on them. Together with the preceding calculation they give exactly $\Sigma_0$.

At an odd coefficient prime $p$, the pro-two group $E_0$ has no nonzero continuous character to $\F_p$. Complex conjugation acts on each translation factor by minus one, so an invariant $\F_p$ character on that product is also zero. Thus $H^1(N/R_D,\F_p)^G=0$, which is precisely the asserted injectivity.
\end{proof}

\section{The full adelic image of the two elliptic frames}
\label{sec-aq-cm-cm-frames}

The two corrected elliptic frames detect no further relative abelian
characters on the profinite Grothendieck--Teichm\"uller group.  The
reason is an equality of full adelic images: the multiplier-one
subgroup and the cyclotomic Galois subgroup have the same image in the
product of the two CM tori.  We prove the integral comparison, identify
the one quadratic entanglement between the division fields, and obtain
a second normalization of the main character problem.

\subsection{Corrected frames and their integral targets}

Continue with $G=\widehat{\mathrm{GT}}$, $M=\ker\lambda$ and $H^{\mathrm{cyc}}=G_{\Q^{\mathrm{ab}}}$. We recall the normalization of the frames.  In the profinite braid
group put
\[
 \widehat B_3=\langle u,v\mid uvu=vuv\rangle,\qquad
 c=(uv)^3,\qquad s=uvu,\quad r=uv,
\]
\[
 \Gamma=\widehat B_3/\overline{\langle c\rangle}
             =\langle s,r\mid s^2=r^3=1\rangle.
\]
The free pure subgroup is
$F=\ker(\Gamma\to S_3)=\widehat F(x,y)$, where
$x=u^2$ and $y=v^2$.  The subgroup generated by these two elements
in $\widehat B_3$ identifies with $F$.  For $g\in G$ its
braid action is
\[
 \Phi_g(u)=u^{\lambda_g},\qquad
 \Phi_g(v)=f_g^{-1}v^{\lambda_g}f_g,\qquad
 \Phi_g(c)=c^{\lambda_g},\qquad f_g\in F'.
\]
For $g\in G$ let $\beta_g\in F$ be the harmonic frame and, for $g\in M$,
let $A_g\in F$ be the cubic frame of \cite[Lemma~5]{H17}. They are the
unique elements of $F$ with
\[
 \Phi_g(s)=\beta_gs\beta_g^{-1}\quad(g\in G),\qquad
 \Phi_g(r)=A_grA_g^{-1}\quad(g\in M)
\]
in $\Gamma$. By \cite[Lemmas~5 and~7]{H17},
\begin{equation}
 \begin{gathered}
 \beta_{gh}=\Phi_g(\beta_h)\beta_g\quad(g,h\in G),\qquad
 A_{gh}=\Phi_g(A_h)A_g\quad(g,h\in M),\\
 [\beta_g^{-1}]=(\rho_2(g),\rho_2(g)).
 \end{gathered}
 \label{eq-aq-cm-frame-cocycles}
\end{equation}
For $g\in M$ both conjugacies also hold in $\widehat B_3$, as the proof of
Lemma~\ref{lem-aq-cm-corrected-frames} shows. For general $g\in G$ the two
sides of the first one differ there by $c^e$ with $2e=\lambda_g-1$: squaring
gives $c^{\lambda_g}=c^{1+2e}$, and $c$ has exponent sum $6$, so $e$ is
determined \cite[Chapter~6, ``A scope correction'']{TomeIIIA}.
The parity result gives $\rho_2(M)\subset2\widehat{\mathbb Z}$.

Set
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
Let $\widetilde q:\widehat B_3\to
\operatorname{SL}_2(\widehat{\mathbb Z})$ send $u,v$ to $U,L$,
and let $q$ be its restriction to $F$.  There is a unique normalized integral intertwiner of the form
\begin{equation}
 D_g=\begin{pmatrix}\lambda_g&b_g\\0&1\end{pmatrix},\qquad
 \widetilde q\Phi_g=\operatorname{Ad}(D_g)\widetilde q,\qquad
 D_{gh}=D_gD_h.
 \label{eq-aq-cm-frame-intertwiner}
\end{equation}
Here all entries are adelic.  Its existence can also be seen directly,
prime by prime: if
$\widetilde q(\Phi_g(v))=\left(\begin{smallmatrix}
 a&b\\d&2-a\end{smallmatrix}\right)$, the braid equation gives
$d(1+\lambda_gd)=0$.  The zero possibility would make the two
braid images commute, contrary to their surjectivity onto
$\operatorname{SL}_2(\mathbb Z_\ell)$.  Thus
$d=-\lambda_g^{-1}$, $b=\lambda_g(a-1)^2$, and
$D_g=\left(\begin{smallmatrix}\lambda_g&\lambda_g(1-a)\\0&1
\end{smallmatrix}\right)$.  Its normalization makes it unique.

\begin{lemma}\label{lem-aq-cm-explicit-intertwiner}
For every \(g\in G\), the normalized intertwiner is
\[
 D_g=\begin{pmatrix}\lambda_g&8\rho_2(g)\\0&1\end{pmatrix}.
\]
In particular \(D_g=I\) whenever \(\lambda_g=1\) and
\(\rho_2(g)=0\).
\end{lemma}

\begin{proof}
We evaluate relation~\((\mathrm{IV})\) to determine
its upper-right entry, including its sign at two. Write
\(F_g=q(f_g)\) and \(b=b_g\), \(\lambda=\lambda_g\).
Conjugation by \(S\) exchanges \(U^2,L^2\), so duality gives
\(F_gSF_g=S\). The determinant-one identity
\(F_gSF_g^{\mathsf t}=S\) then makes \(F_g\) symmetric.
The intertwining relation at \(v\) is
\[
 (F_gD_g)L=L^\lambda(F_gD_g).
\]
Solving it with symmetry and determinant one gives
\[
 F_g=\frac{e}{\lambda}
 \begin{pmatrix}1&-b\\-b&\lambda^2+b^2\end{pmatrix},
 \qquad e\in\widehat\Z^\times,\quad e^2=1.
\]
Here \(e\) may have independent signs at different primes;
no global-sign assumption is made.

In the finite adeles let \(J=\operatorname{diag}(1,2)\).
Since \(JU^2J^{-1}=U\) and \(JL^2J^{-1}=L^4\),
relation~\((\mathrm{IV})\), already established for full GT
\cite[Theorem~1]{H17}, gives
\[
 JF_gJ^{-1}=L^{8\rho_2(g)}F_gU^{4\rho_2(g)}.
\]
The central factor has image
\((-I)^{-2\rho_2(g)}=I\). Comparing upper-right entries and
cancelling \(e\) yields
\[
 -\frac{b}{2\lambda}
       =\frac{4\rho_2(g)-b}{\lambda},
 \qquad b=8\rho_2(g).
\]
Both sides are integral, so the equality holds in
\(\widehat\Z\), including its component at two.
\end{proof}

Put $O_3=\mathbb Z[\omega]$, where $\omega^2+\omega+1=0$,
and $O_4=\mathbb Z[i]$.  Embed these rings in matrices by
$\omega\mapsto R$ and $i\mapsto S$.  A bar denotes their quadratic
involution.  Define
\begin{equation}
 N_j=\{a\in(O_j\otimes\widehat{\mathbb Z})^{\times}:
                                      a\bar a=1\},\qquad
 N_j(4)=\{a\in N_j:a_2\equiv1\pmod4\}.
 \label{eq-aq-cm-cm-targets}
\end{equation}
The subscript $2$ in this formula means the component at the prime two.

\begin{lemma}\label{lem-aq-cm-corrected-frames}
The formulas
\begin{equation}
 T_g=q(A_g)^{-1}D_g,\qquad
 W_g=q(\beta_g)^{-1}D_g\qquad(g\in M)
 \label{eq-aq-cm-corrected-frames}
\end{equation}
define continuous homomorphisms
$T:M\to N_3(4)$ and $W:M\to N_4(4)$.
\end{lemma}

\begin{proof}
The centralizations are signed equalities.  Indeed the two lifts of
$\Phi_g(s)=\beta_gs\beta_g^{-1}$ in $\widehat B_3$ differ by
$c^e$.  Squaring, and using $s^2=c$ and $\Phi_g(c)=c$, gives
$2e=0$ in $\widehat{\mathbb Z}$, hence $e=0$.  Cubing the
corresponding identity for $r$, with $r^3=c$, similarly gives
$3e=0$.  Thus $T_g$ commutes with $R$ and $W_g$ commutes with $S$
as integral matrices, without a scalar ambiguity.

The centralizer rings of $R$ and $S$ in
$\operatorname{Mat}_2(\widehat{\mathbb Z})$ are respectively
$\widehat{\mathbb Z}[R]$ and $\widehat{\mathbb Z}[S]$.
For example $aI+bR$ has determinant $a^2-ab+b^2$, and
$aI+bS$ has determinant $a^2+b^2$.  Since $\det D_g=1$ on
$M$, this places $T_g,W_g$ in $N_3,N_4$.
Using \eqref{eq-aq-cm-frame-cocycles} and
\eqref{eq-aq-cm-frame-intertwiner} gives, with the order fixed,
\[
 q(A_{gh})^{-1}D_{gh}
 =q(A_g)^{-1}D_gq(A_h)^{-1}D_h=T_gT_h;
\]
the same calculation applies to $W$.

Modulo four the image of $F$ is the abelian four-group
\[
 V_4=\{I,U^2,L^2,U^2L^2\}.
\]
Consequently $q_4(f_g)=1$.  The braid covariance at $v$ makes
$D_g\bmod4$ commute with $L$, which forces the upper-right entry
of $D_g$ to be zero modulo four.  Since $q_4(A_g)\in V_4$
commutes with $R$ and $C_{V_4}(R)=\{I\}$, one has
$T_g\equiv I\pmod4$.  Finally the two abelian coordinates of
$\beta_g$ are $-\rho_2(g)$, both even.  The map $q_4$ factors
through their reductions modulo two, so $q_4(\beta_g)=I$ and
$W_g\equiv I\pmod4$ as well.  All maps used are continuous.
\end{proof}

\begin{lemma}\label{lem-aq-cm-kernel-normality}
The joint kernel of $T,W$ in $M$ is normal in $G$.
\end{lemma}

\begin{proof}
The formula $q(\beta_g)^{-1}D_g$ defines a homomorphism to
$\operatorname{GL}_2(\widehat{\mathbb Z})$ for every $g\in G$:
the calculation in the preceding proof uses the beta cocycle,
which is valid for every multiplier.  Thus its kernel is normal.

For the cubic frame, fix $g\in G$, $h\in M$, and
$\eta=ghg^{-1}$.  Put $\epsilon\in\{1,-1\}$ equal to
$\lambda_g$ modulo three.  The torsion theorem gives a conjugator
$\gamma_g$ with
$\Phi_g(r)=\gamma_g r^\epsilon\gamma_g^{-1}$.
Because $\Phi_g$ induces the identity on $S_3$, this conjugator
may be chosen as $\gamma_g=B_gs^e$ with $B_g\in F$ and
$e\in\{0,1\}$.  Comparing
$\Phi_\eta\Phi_g(r)$ with $\Phi_g\Phi_h(r)$ and using the
uniqueness of the pure frame gives
\[
 A_\eta=\Phi_\eta(\gamma_g)^{-1}\Phi_g(A_h)\gamma_g.
\]
Lift $\gamma_g$ to $\widetilde\gamma_g=B_g(uvu)^e$ in
$\widehat B_3$.  Since $\lambda_\eta=1$, the equality
$\Phi_\eta(uvu)=\beta_\eta(uvu)\beta_\eta^{-1}$ is signed,
by the squaring argument above.  Also $uvu$ normalizes the embedded
free group.  Consequently the displayed expression, formed with
these braid lifts, belongs to that free group and is its unique
lift of $A_\eta$.  Writing
$Q_g=\widetilde q(\widetilde\gamma_g)$, covariance therefore yields
\[
 q(A_\eta)=D_\eta Q_g^{-1}D_\eta^{-1}
                 D_gq(A_h)D_g^{-1}Q_g.
\]
As $D_\eta=D_gD_hD_g^{-1}$, inversion and multiplication by
$D_\eta$ give
\begin{equation}
 T_\eta=(Q_g^{-1}D_g)\,T_h\,(Q_g^{-1}D_g)^{-1}.
 \label{eq-aq-cm-cubic-kernel-conjugation}
\end{equation}
Thus the kernel of $T$ in $M$ is also stable under every
conjugation by $G$.  Intersecting the two kernels proves
the assertion.
\end{proof}

There are two parity maps on the target.  Let
$\pi_3=\sqrt{-3}$, an associate of $1-\omega$.  For $t\in N_3(4)$
and $w\in N_4(4)$ define
\begin{equation}
 (-1)^{\epsilon_3(t)}=t_3\bmod\pi_3\in\mathbb F_3^{\times},\qquad
 w_3\bmod3=S^a\quad\Longrightarrow\quad
 \epsilon_4(w)=a\bmod2.
 \label{eq-aq-cm-parities}
\end{equation}
The latter is well defined because the norm-one group in
$(O_4/3)^{\times}=\mathbb F_9^{\times}$ is cyclic of order four.
Both maps are surjective.  Write
\begin{equation}
 \mathcal E=\{(t,w)\in N_3(4)\times N_4(4):
                       \epsilon_3(t)=\epsilon_4(w)\}.
 \label{eq-aq-cm-equal-parity}
\end{equation}

\subsection{The CM division fields and the normalized images}

Let $K_j=O_j\otimes\mathbb Q$, and consider
\[
 E_3:Y^2=X^3+1,\qquad E_4:Y^2=X^3-X.
\]
Their adelic Tate representations are denoted $\varrho_3,\varrho_4$.
Over $K_j$ they take values in $(O_j\otimes\widehat{\mathbb Z})^
\times$.  We use the following precise CM input: the torsion
reciprocity theorem identifies the action modulo geometric
automorphisms with the ray class action
\cite[Theorem~12.27, printed p.~124]{MilneMF110}.
Since both rings have class number one, the ray class exact sequence
identifies the inverse limit with
$(O_j\otimes\widehat{\mathbb Z})^\times/O_j^\times$.
The action on the Tate module is abelian over $K_j$
\cite[Remark~12.12 and Proposition~12.13, printed p.~119]{MilneMF110}.

Put $\alpha=3^{1/4}$ and $r_0=(3/4)^{1/4}$, with positive real
roots, and define on $H^{\mathrm{cyc}}$
\[
 \kappa(\sigma)=\frac{\sigma(r_0)}{r_0}
               =\frac{\sigma(\alpha)}{\alpha}\in\{1,-1\}.
\]
The equality follows from $r_0=\alpha/\sqrt2$.

\begin{proposition}\label{prop-aq-cm-cm-images}
The full division fields are
\[
 \mathbb Q(E_j[\mathrm{tors}])=K_j^{\mathrm{ab}}.
\]
On $H^{\mathrm{cyc}}$, one has
\begin{equation}
 \varrho_4(H^{\mathrm{cyc}})=N_4(4),\qquad
 \varrho_3^{\circ}(H^{\mathrm{cyc}})=N_3(4),\qquad
 \varrho_3^{\circ}=\kappa\varrho_3.
 \label{eq-aq-cm-arithmetic-projections}
\end{equation}
The representations $\varrho_3^{\circ}$ and $\varrho_3$ have the same
kernel on $H^{\mathrm{cyc}}$.
\end{proposition}

\begin{proof}
First determine the images over the CM fields.  Put $\pi_4=1+i$.
The eight points of $E_4[\pi_4^3]$ are rational over $K_4$:
besides the four points of $E_4[2]$, they have coordinates
\[
 (i,\pm(1-i)),\qquad(-i,\pm(1+i)).
\]
For instance, with $[i](X,Y)=(-X,iY)$, the addition law gives
$(1+i)(i,1-i)=(1,0)$, then $(1+i)(1,0)=(0,0)$, and then zero.
The other three points give the same conclusion.  The eight points
exhaust the kernel because the endomorphism has degree eight.
The four roots of unity map bijectively to
$(O_4/\pi_4^3)^{\times}$.  Hence
\[
 C_4=\{u\in\widehat O_4^{\times}:u\equiv1\pmod{\pi_4^3}\}
       \longrightarrow\widehat O_4^{\times}/\mu_4
\]
is an isomorphism.  Rationality puts $\varrho_4(G_{K_4})$ inside
$C_4$, and CM reciprocity makes its image modulo $\mu_4$ full.
Thus $\varrho_4(G_{K_4})=C_4$.

For $E_3$, the two-torsion abscissae are
$-1,-\omega,-\omega^2$, and
$E_3[1-\omega]=\{O,(0,1),(0,-1)\}$.  These coprime kernels
make $E_3[2\pi_3]$ rational over $K_3$.
The reduction of $\mu_6$ is an isomorphism onto
\[
 (O_3/(2\pi_3))^{\times}
              \simeq\mathbb F_4^{\times}\times\mathbb F_3^{\times}.
\]
The same argument gives
\[
 \varrho_3(G_{K_3})=C_3
       =\{u\in\widehat O_3^{\times}:u\equiv1\pmod{2\pi_3}\}.
\]

The CM theorem implies that the action on torsion points modulo
geometric automorphisms already cuts out $K_j^{\mathrm{ab}}$.
Since the full torsion action is
abelian over $K_j$, the full division field over $K_j$ is the same
field.  Moreover $K_3$ occurs among the two-torsion coordinates,
and $K_4$ occurs by the Weil pairing on four-torsion.  This proves
the displayed division-field identities over $\mathbb Q$.

Complex conjugation acts on $C_j$ by $u\mapsto\bar u$ and has
order two.  Thus the closed derived subgroup of the full Galois
image is $\{u/\bar u:u\in C_j\}$; this is already closed, as
the image of a compact group.  Kronecker--Weber identifies
$H^{\mathrm{cyc}}$ with the closed derived subgroup of $H$.
Consequently
\begin{equation}
 \varrho_j(H^{\mathrm{cyc}})=\{u/\bar u:u\in C_j\}.
 \label{eq-aq-cm-ratio-image}
\end{equation}

At split primes the ratio map on units is
$(a,b)\mapsto(a/b,b/a)$ and is onto the local norm-one group.
At an unramified quadratic prime, Hilbert~90 supplies a preimage;
multiplication by a rational uniformizer power makes it a unit.
At the inert prime two for $K_3$, a norm-one unit $v\equiv1\pmod2$
has a unit preimage whose residue is fixed by the residue-field
involution.  Its residue therefore belongs to
$\mathbb F_2^\times=\{1\}$, so the preimage is also one modulo two.
At the ramified prime three, a Hilbert--90 preimage of a norm-one
unit $v\equiv1\pmod{\pi_3}$ has even $\pi_3$-valuation:
an odd valuation contributes the residue
$\pi_3/\bar\pi_3=-1$.  Multiplying by a rational power of three
and then by a sign makes it a unit congruent to one modulo $\pi_3$.
The converses follow by reduction.  Thus
\begin{equation}
 \varrho_3(H^{\mathrm{cyc}})
 =\{v\in N_3:v_2\equiv1\pmod2,\quad
                     v_3\equiv1\pmod{\pi_3}\}=:M_3.
 \label{eq-aq-cm-unnormalized-cubic-image}
\end{equation}

For $K_4$ at two, a unit $u=a+bi\equiv1\pmod{\pi_4^3}$ has
$b$ even, so $u/\bar u\equiv1\pmod4$.  Conversely if
$v\bar v=1$ and $v\equiv1\pmod4$, then
$b_0=(1+v)/2$ is a unit congruent to one modulo two and
$b_0/\bar b_0=v$.  The two unit classes modulo $\pi_4^3$ that
are one modulo two are $1$ and $-1$.  Hence one of $b_0,-b_0$
belongs to $1+\pi_4^3O_{4,2}$.  Together with the other local
calculations, this proves $\varrho_4(H^{\mathrm{cyc}})=N_4(4)$.

We now determine the cubic normalization without an unspecified
four-division comparison.  The norm-one units modulo four in
$O_3/4$ that are one modulo two are exactly $1,-1$:
write a unit as $1+2a$, and use
$\operatorname{Tr}_{\mathbb F_4/\mathbb F_2}(a)=0$.
Let $k=\mathbb Q^{\mathrm{ab}}$.  If
$Y^2=\prod_{i=1}^3(X-e_i)$ has all its roots in $k$, the halves
of $(e_i,0)$ are obtained from
\[
 a^2=e_i-e_j,\quad b^2=e_i-e_k,\qquad
 (X,Y)=(e_i+ab,\,ab(a+b)),
\]
with the possible signs.  Conversely the ratios $Y/(X-e_i)$
for the choices $(a,b)$ and $(-a,b)$ recover $a+b$ and $b-a$,
and hence $a,b$.  Thus its four-division field over $k$ is
generated by the square roots of the root differences.
For $E_3$ every nonzero root difference is a root of unity times
$\sqrt{-3}$.  Since $k$ contains every root of unity,
\begin{equation}
 k(E_3[4])=k(3^{1/4}).
 \label{eq-aq-cm-cubic-four-division}
\end{equation}
This extension is nontrivial: the real field
$\mathbb Q(3^{1/4})$ misses the nonreal conjugates of its
Eisenstein polynomial $X^4-3$, so it cannot lie in an abelian
extension of $\mathbb Q$.
It follows that the modulo-four sign of $\varrho_3(\sigma)$ is
exactly $\kappa(\sigma)$.

Multiplication by this sign gives an isomorphism
$M_3\to N_3(4)$.  Its inverse sends $w\in N_3(4)$ to
$\varepsilon(w_3)w$, where
$\varepsilon(w_3)\in\{1,-1\}$ is its residue modulo $\pi_3$.
Indeed this makes the three-component one modulo $\pi_3$, while
the modulo-four sign at two becomes $\varepsilon(w_3)$.
The two maps are inverse homomorphisms.  This proves both the
normalized cubic image and the equality of kernels.
\end{proof}

\begin{lemma}\label{lem-aq-cm-cm-entanglement}
The intersection of the two full division fields is
\begin{equation}
 K_3^{\mathrm{ab}}\cap K_4^{\mathrm{ab}}
       =\mathbb Q^{\mathrm{ab}}(3^{1/4}).
 \label{eq-aq-cm-cm-intersection}
\end{equation}
In the representations of Proposition~\ref{prop-aq-cm-cm-images},
the joint image of $H^{\mathrm{cyc}}$ is exactly $\mathcal E$.
\end{lemma}

\begin{proof}
Put $L=K_3^{\mathrm{ab}}\cap K_4^{\mathrm{ab}}$.
It contains $\mathbb Q^{\mathrm{ab}}$ and is Galois over
$\mathbb Q$.  In $J=\operatorname{Gal}(L/\mathbb Q)$, the two
distinct index-two subgroups
$J_3=\operatorname{Gal}(L/K_3)$ and
$J_4=\operatorname{Gal}(L/K_4)$ are abelian.
Their intersection $Z$ is central, since $J_3,J_4$ generate $J$.
Choose $a\in J_3\setminus Z$ and $b\in J_4\setminus Z$.
Then $J=\langle Z,a,b\rangle$, $a^2,b^2\in Z$, and
$J'$ is generated by the central commutator $[a,b]$.
The identity $[a^2,b]=[a,b]^2=1$ makes $|J'|\leq2$.
Since $L$ contains the maximal abelian extension of $\mathbb Q$,
this proves $[L:\mathbb Q^{\mathrm{ab}}]\leq2$.

The splitting field $\mathbb Q(i,\alpha)$ of $X^4-3$ has dihedral
group of order eight.  Its subgroup over $\mathbb Q(i)$ is cyclic
of order four; its subgroup over $\mathbb Q(\sqrt{-3})$ is a
four-group.  It is therefore contained in both $K_j^{\mathrm{ab}}$.
The nontrivial extension in
\eqref{eq-aq-cm-cubic-four-division} gives the reverse bound and
proves \eqref{eq-aq-cm-cm-intersection}.

It remains to identify the common quadratic quotient in the stated
matrix coordinates.  By
\eqref{eq-aq-cm-unnormalized-cubic-image},
$\varrho_3(\sigma)$ is one modulo $\pi_3$; hence
\[
 (-1)^{\epsilon_3(\varrho_3^{\circ}(\sigma))}
                      =\kappa(\sigma).
\]
For $E_4$ its three-division polynomial is
$3X^4-6X^2-1$.  Choose a root $x$ with
$x^2=1+2\sqrt3/3$.  Then
\[
 \frac{x^2}{\sqrt3}=\frac{2+\sqrt3}{3}
     =\left(\frac{\sqrt6+\sqrt2}{2\sqrt3}\right)^2.
\]
Thus $3^{1/4}\in k(E_4[3])$.  The latter extension over $k$ is
cyclic of order four, since the reduction of $N_4(4)$ modulo
three is $\langle S\rangle$.  Its unique quadratic subextension
is consequently $k(3^{1/4})$, and
\[
 (-1)^{\epsilon_4(\varrho_4(\sigma))}=\kappa(\sigma).
\]
The joint image of two Galois representations is the fibre product
of their separate images over the Galois group of the intersection
of their fields.  The separate images are full by
Proposition~\ref{prop-aq-cm-cm-images}; the intersection has order
two and the two quotient maps have just been computed.  The fibre
product is exactly \eqref{eq-aq-cm-equal-parity}.
\end{proof}

\subsection{A signed comparison on the Legendre family}

\begin{proposition}\label{prop-aq-cm-signed-path-comparison}
Choose the Tate-module bases by transport along paths to the
harmonic and equianharmonic fibres of the Legendre family.  For
$\sigma\in H^{\mathrm{cyc}}$ one then has the exact integral
identities
\begin{equation}
 W_\sigma=\varrho_4(\sigma),\qquad
 T_\sigma=\varrho_3^{\circ}(\sigma)
                       =\kappa(\sigma)\varrho_3(\sigma).
 \label{eq-aq-cm-signed-path-comparison}
\end{equation}
In particular $(T,W)(H^{\mathrm{cyc}})=\mathcal E$.
\end{proposition}

\begin{proof}
Let $Y=\mathbb P^1\setminus\{0,1,\infty\}$ and consider the
Legendre family
\[
 \mathcal L_t:\quad Y_1^2=X_1(X_1-1)(X_1-t)
\]
with tangential base point at $t=0$ towards $1$.
Choose the integral vanishing-cycle basis in the peripheral
convention fixed by $x,y$.  The two local monodromies are
$U^2,L^2$: a loop about either collision of two ordered branch
points lifts to the square of the corresponding Dehn twist, and
the two vanishing cycles have intersection of absolute value one.
This identifies the geometric Tate-module representation with $q$
on $F$, at every prime.

At zero the special cubic is $Y_1^2=X_1^2(X_1-1)$, whose two
branches at the node have slopes $i,-i$.  Over
$\mathbb Q(i)((t))$ the reduction is split multiplicative.
Tate uniformization supplies a primitive cyclotomic line and a
free rank-one quotient in every integral Tate module; the only
additional character over $\mathbb Q((t))$ is the splitting
character of $\mathbb Q(i)$.
For an explicit uniformization over an arbitrary complete
nonarchimedean field, including the Galois compatibility and the
split multiplicative criterion, see
\cite[\S2, Theorem~2.2 and pp.~3--4]{PapikianTate}.
The integral filtration follows directly: in
$\overline K^{\times}/Q^{\mathbb Z}$, the $n$-torsion has kernel
$\mu_n$ and quotient $\mathbb Z/n$ under
$[z]\mapsto m\bmod n$ for $z^n=Q^m$.
The characteristic is zero, so this argument applies to every
prime, including two.

Both characters on the two graded pieces are trivial on
$H^{\mathrm{cyc}}$.  The tangential arithmetic matrix
$V_\sigma$ is therefore upper unipotent with both diagonal
entries one.  Functoriality gives
$q\Phi_\sigma=\operatorname{Ad}(V_\sigma)q$ on $F$.
Equation~\eqref{eq-aq-cm-frame-intertwiner} gives the same
covariance for $D_\sigma$.
An upper unipotent matrix commuting with $U^2$ and $L^2$ is the
identity: the second commutation gives twice its upper-right
entry equal to zero in each $\mathbb Z_\ell$.
Consequently
\begin{equation}
 V_\sigma=D_\sigma.
 \label{eq-aq-cm-tangential-matrix}
\end{equation}
This uniqueness uses the primitive integral filtration, so it
does not leave a sign undetermined at the prime two.

The geometric fundamental group of the quotient orbifold
$[Y/S_3]$ is $\Gamma$, with pure subgroup $F$.
The arithmetic action induced by the image of the chosen
tangential base point restricts to the tangential action in the fixed generator convention
on $F$.  It is exactly $\Phi_\sigma$ on $\Gamma$.
Indeed two automorphisms of $\Gamma$ agreeing on $F$ differ,
on each group element, by an element of $C_\Gamma(F)$, and this
centralizer is trivial.  For an explicit argument, if $z$ centralizes
$F$, then $z^6\in F$ and $z^6$ lies in the centre of the nonabelian
free profinite group $F$, which is trivial.  Thus $z$ has finite
order.  A nontrivial torsion element of $\Gamma$ is conjugate into
one of its two finite factors, and its centralizer lies in that
factor \cite{HerfortRibes1985}.  Such a finite centralizer cannot
contain $F$, so $z=1$.

The transposition $t\mapsto1-t$ fixes $p_4=1/2$.
Choose an ordinary geometric path $\xi_4$ in $Y$ from the
tangential base point to $p_4$ so that its transported orbifold
isotropy is $s$.  Such a choice exists: every order-two subgroup
is conjugate into the order-two factor, and a conjugator preserving
the specified transposition in $S_3$ belongs to $F\langle s\rangle$.
It can therefore be replaced by a pure conjugator.
For the order-three isotropy use one of
$p_3=(1\pm\sqrt{-3})/2$ and choose an ordinary path $\xi_3$
whose transported positive generator is $r$.
The two points give the two possible pure conjugacy classes;
choose the one corresponding to $r$.  The same conjugator
argument, with centralizer $\langle r\rangle$ in $S_3$, then
makes the path adjustment pure.  Both chosen points and their
coordinate-permutation isotropies are fixed by $H^{\mathrm{cyc}}$.

Paths are composed as maps of fibre functors.  If $\xi$ is either
chosen path, set
\[
 c_\sigma=(\sigma\xi)^{-1}\xi\in F.
\]
For the isotropy $s_p$ at its endpoint, the identity
$s=\xi^{-1}s_p\xi$ gives
\[
 \Phi_\sigma(s)=(\sigma\xi)^{-1}s_p(\sigma\xi)
                        =c_\sigma s c_\sigma^{-1}.
\]
The analogous formula holds for $r$.  Uniqueness of the pure
frames yields $c_\sigma=\beta_\sigma$ or $A_\sigma$.

Now use the Tate sheaf on $Y$, where the Legendre family itself
is defined.  If $\varrho_p(\sigma)$ is its matrix at the ordinary
point $p$, functoriality of parallel transport gives
\[
 q(\sigma\xi)=\varrho_p(\sigma)q(\xi)D_\sigma^{-1}.
\]
In the transported basis put
$M_p(\sigma)=q(\xi)^{-1}\varrho_p(\sigma)q(\xi)$.
Taking the inverse in the preceding formula and multiplying by
$q(\xi)$ proves
\begin{equation}
 q(c_\sigma)=D_\sigma M_p(\sigma)^{-1},\qquad
 q(c_\sigma)^{-1}D_\sigma=M_p(\sigma).
 \label{eq-aq-cm-path-order}
\end{equation}
The signed representation here is the one already fixed on $F$.
The calculation applies on every finite torsion sheaf, with
compatible transition maps.  It therefore proves an integral
adelic identity.  No descent of the signed Tate sheaf to
$[Y/S_3]$ is needed.

It remains to identify the two ordinary fibres.  At $p_4=1/2$,
the substitution $X_1=X+1/2$ gives
$Y_1^2=X^3-X/4$.  This is the quadratic twist of $E_4$ by
$1/2$, whose square root lies in $\mathbb Q^{\mathrm{ab}}$.
Its representation on $H^{\mathrm{cyc}}$ is therefore $\varrho_4$.
At $p_3=(1+\sqrt{-3})/2$, substituting
$X_1=X+(1+p_3)/3$ gives
\[
 Y_1^2=X^3+\frac{\sqrt{-3}}9
             =X^3+\left(\frac1{\sqrt{-3}}\right)^3.
\]
This is the quadratic twist of $E_3$ by
$d=1/\sqrt{-3}$.  The quotient of a square root of $d$ by $r_0$
lies in $\mathbb Q^{\mathrm{ab}}$; its square is $-2i/3$, and
one may take $\sqrt{2/3}\,\zeta_8^{-1}$.
Its twisting character on $H^{\mathrm{cyc}}$ is consequently
$\kappa$.  The conjugate equianharmonic point changes $d$ by
$-1$ and gives the same character.

The transported CM algebras are the centralizers of $S$ and $R$
already computed in Lemma~\ref{lem-aq-cm-corrected-frames}.
Indeed Proposition~\ref{prop-aq-cm-cm-images} makes each local
arithmetic image open in its one-dimensional CM torus, so its
commutant over $\mathbb Q_\ell$ is the corresponding quadratic
algebra.  The matrices $S$ and $R$, which commute with that image,
generate its full quadratic integer ring.
At a prime, interchanging the two CM embeddings changes a unit
to its conjugate; it preserves the norm-one groups, their level-four
subgroups, and both parity maps.  Thus the CM image calculations
apply in these transported integral bases.
Equation~\eqref{eq-aq-cm-path-order} now gives
\eqref{eq-aq-cm-signed-path-comparison}, and
Lemma~\ref{lem-aq-cm-cm-entanglement} identifies the joint image.
\end{proof}

\subsection{Eliminating the entire adelic frame contribution}

On $N$ the two frame parities agree, by the normalized frame theorem \cite[Theorem~3]{H17}. In the present coordinates this says that the parity of $q(A_g)$ at the cubic elliptic point equals the parity of $q(\beta_g)$ at the harmonic elliptic point. We use this equality together with the arithmetic image just computed.

\begin{theorem}\label{thm-aq-cm-frame-elimination}
The full and arithmetic images agree:
\begin{equation}
 (T,W)(M)=(T,W)(H^{\mathrm{cyc}})=\mathcal E.
 \label{eq-aq-cm-gt-arithmetic-image}
\end{equation}
In particular, the closed normal subgroup
\begin{equation}
 C_{\mathrm{CM}}=
 \ker\bigl((T,W):M\longrightarrow N_3(4)\times N_4(4)\bigr)
 \label{eq-aq-cm-cm-kernel}
\end{equation}
satisfies
\begin{equation}
 G=C_{\mathrm{CM}}H,\qquad
 C_{\mathrm{CM}}\cap H=
 G_{K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}}.
 \label{eq-aq-cm-cm-normalization}
\end{equation}
The inclusion of $H$ induces the canonical isomorphism
\begin{equation}
 G/C_{\mathrm{CM}}\simeq
 \operatorname{Gal}(K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}/\mathbb Q).
 \label{eq-aq-cm-cm-arithmetic-quotient}
\end{equation}
Every continuous abelian character of $G$ that is zero on $H$
and whose restriction to $M$ factors through $(T,W)$ is zero.
\end{theorem}

\begin{proof}
On $N$ the matrix $D_g$ is the identity by Lemma~\ref{lem-aq-cm-explicit-intertwiner}. Thus the two target parities are exactly the two frame parities of \cite[Theorem~3]{H17}; inversion of a frame preserves each parity. They agree on $N$.

The affine arithmetic image gives $M=NH^{\mathrm{cyc}}$: the values of $\rho_2$ on $M$ are even, and its values on $H^{\mathrm{cyc}}$ fill $2\Zh$. On $H^{\mathrm{cyc}}$ the two parities agree by Proposition~\ref{prop-aq-cm-signed-path-comparison}. Their sum is a homomorphism on $M$, so it vanishes on all of $M$.

The image of $M$ therefore lies in $\mathcal E$.
It contains the image of $H^{\mathrm{cyc}}$, which is already
all of $\mathcal E$.  This proves
\eqref{eq-aq-cm-gt-arithmetic-image}.

For $g\in G$, first choose $\sigma\in H$ with
$\lambda_\sigma=\lambda_g$.  Then $g\sigma^{-1}\in M$.
By \eqref{eq-aq-cm-gt-arithmetic-image}, choose
$h\in H^{\mathrm{cyc}}$ with the same corrected frame pair.
It follows that $g\sigma^{-1}h^{-1}\in C_{\mathrm{CM}}$, proving
$G=C_{\mathrm{CM}}H$.
The intersection formula follows from the exact signed comparison,
the equality of the normalized and unnormalized cubic kernels,
and the two full division-field identities.
Normality follows from Lemma~\ref{lem-aq-cm-kernel-normality}.
The compact surjection $H\to G/C_{\mathrm{CM}}$ has exactly the
kernel in \eqref{eq-aq-cm-cm-normalization}, proving
\eqref{eq-aq-cm-cm-arithmetic-quotient}.

Finally let $\chi$ be a character as in the statement.
Its restriction to $M$ is a character of the image
$\mathcal E$, and it is zero there because
$H^{\mathrm{cyc}}$ maps onto that image.  Thus $\chi|_{M}=0$.
Matching a multiplier by an element of $H$ then gives $\chi=0$
on $G$.
\end{proof}

The relative quotient here is compared through
\[
 Q=G/\overline{[G,G]H}.
\]
For any closed normal factor $L$ with $G=LH$, inclusion induces
$L/\overline{[G,L](L\cap H)}\to Q$. Its inverse sends the class of $lh$ to the class of $l$: the intersection condition proves well-definedness, quotienting by $[G,L]$ proves multiplicativity, and the compact map $L\times H\to G$ proves continuity. Applying this first to $L=N$ and then to $L=C_{\mathrm{CM}}$ gives the canonical isomorphism
\[
 B\cong C_{\mathrm{CM}}/
       \overline{[G,C_{\mathrm{CM}}]\,
                 G_{K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}}}.
\]
Its finite $\F_p$-characters are exactly the $G$-invariant characters of $C_{\mathrm{CM}}$ vanishing on the displayed arithmetic intersection.

\section{The odd target on a common realization kernel}
\label{sec-aq-odd-survival}

The arithmetic basis at an odd coefficient prime can be detected
after imposing all the radical, primewise and elliptic kernels
used above. The assertion includes the complete Alexander action.
We first specify that action and its relation to integral homology.

Put
\[
 \Lambda^{\rm ad}
   =\varprojlim_d\widehat{\Z}[(\Z/d\Z)^2].
\]
The variables $X,Y$ are the images of the positive generators
$x,y$. For every $g=(\lambda_g,f)\in G$, define the coefficient
$R_f$ and the scalar $B_g^{\rm ad}$ by the abelianized Fox formulas
\[
 f_x=(1-Y)R_f,\qquad f_y=(X-1)R_f,\qquad
 B_g^{\rm ad}=1+(X-1)(Y-1)R_f.
\]
These formulas use the full completed group algebra. The
coefficient-prime components specialize to the coordinates
already used in Section~\ref{sec-aq-companion-kummer-equality}.
For $g\in M$, the Fox matrix
\[
 \begin{pmatrix}
  1&(Y-1)f_x\\
  0&1+(Y-1)f_y
 \end{pmatrix}
\]
acts on the cycle $(1-Y,X-1)$ by $B_g^{\rm ad}$.
The semilinear cocycle law is
\begin{equation}\label{eq-aq-full-alexander-cocycle}
 B_{gh}^{\rm ad}(X,Y)
   =B_g^{\rm ad}(X,Y)
       B_h^{\rm ad}(X^{\lambda_g},Y^{\lambda_g}).
\end{equation}
For arbitrary multiplier, put
$P_\lambda(X)=(X^\lambda-1)/(X-1)$, interpreted as the
continuous geometric-sum element of the completed group algebra.
The full semilinear chain multiplier on the cycle module is
$P_{\lambda_g}(X)P_{\lambda_g}(Y)B_g^{\rm ad}$.
The identity
$P_{\lambda\mu}(X)=P_\lambda(X)P_\mu(X^\lambda)$
shows that these factors satisfy their own semilinear cocycle
law. They are units for $\lambda\in\widehat{\Z}^{\times}$,
with inverse $P_{\lambda^{-1}}(X^\lambda)$.
The Fox chain rule and cancellation of these units prove
\eqref{eq-aq-full-alexander-cocycle} on all of $G$.
For multiplier one both factors are one. In particular $B^{\rm ad}$
is a homomorphism on $M$. The coefficient convention agrees
with \cite[\S2.3, p.~101]{Furusho2003}.

\begin{lemma}\label{lem-aq-full-alexander-unitarity}
For every $g\in M$ one has
\[
 B_g^{\rm ad}(X,Y)B_g^{\rm ad}(X^{-1},Y^{-1})=1.
\]
For complex conjugation $c\in H$ and $z\in M$, this gives
$B_{zczc^{-1}}^{\rm ad}=1$.
\end{lemma}

\begin{proof}
Fix $d$, a coefficient prime $r$, and a splitting field
$L/\Q_r$ for the characters of $(\Z/d\Z)^2$.
The subgroup
$F_d=\ker(\widehat F_2\to(\Z/d\Z)^2)$
is the fundamental group of the punctured Fermat cover.
The action of $g$ preserves this subgroup, fixes its deck
group, and preserves the conjugacy classes of its positive
peripheral generators.

For a nontrivial deck character $(a,b)$, the cellular
complex has differential $(a-1,b-1):L^2\to L$.
Its kernel is one-dimensional and the Fox matrix above
acts on it by $B_g^{\rm ad}(a,b)$.
The boundary characters are exactly the nontrivial
characters with $a=1$, $b=1$, or $ab=1$. Their scalar is one,
as we now check with the peripheral conjugators.
The conjugator of $x$ is one, and that of $y$ is $f\in F'$.
Put $z_0=(xy)^{-1}$ and write
$\Phi_g(z_0)=k^{-1}z_0k$. If $[k]=(u,v)\in\widehat\Z^2$,
then $u=v$: $\Phi_g$ is the identity modulo $\gamma_3F$,
and in that quotient $[k,z_0]=1$ gives $u-v=0$
in the free degree-two commutator coordinate.
Thus the corresponding boundary scalar at $ab=1$ is
$a^ub^v=(ab)^u=1$. At the trivial character the defining
formula gives $B_g^{\rm ad}(1,1)=1$.

The compactified cover has a nondegenerate alternating
intersection form. Its form on homology is preserved by
this profinite action with multiplier one. Here this
assertion follows directly from a surface presentation:
write its punctured relation as
$\prod_j[A_j,B_j]\prod_t C_t=1$ with positive boundary
generators $C_t$. Compare its image under the automorphism
modulo the third lower central group, and then quotient
degree-one homology by the boundary classes. The
conjugations of the $C_t$ contribute wedges with boundary
classes and disappear in this quotient. Every $C_t$ has
exponent one in its image. The surviving equality preserves
$\sum_j[A_j,B_j]$, which is precisely the intersection
form. This calculation takes place over $\Z_r$ and applies
to the profinite completion.

The deck group preserves the same form. Therefore the
$(a,b)$ and $(a^{-1},b^{-1})$ lines pair nondegenerately
when $a,b,ab\ne1$, and their scalar product is one.
The boundary calculation proves that product identity
for every other character. Character separation proves
it in $L[(\Z/d\Z)^2]$. The integral group algebra
$\Z_r[(\Z/d\Z)^2]$ injects into this algebra, including
when $r$ divides $d$, so the identity holds integrally.
Taking all $r$ and then the inverse limit over $d$ proves
the first formula.

Commutativity of the coefficient algebra and
\eqref{eq-aq-full-alexander-cocycle} give, for $z\in M$,
\[
 B_{aza^{-1}}^{\rm ad}(X,Y)
       =B_z^{\rm ad}(X^{\lambda_a},Y^{\lambda_a}).
\]
For $a=c$ this substitutes $X^{-1},Y^{-1}$.
Multiplication by $B_z^{\rm ad}$ proves the second assertion.
\end{proof}

Use the complete signed frames $T,W$ of
Section~\ref{sec-aq-cm-cm-frames}, with every coefficient
prime retained. Define
\begin{equation}\label{eq-aq-odd-common-kernel}
 J_B=D\cap\bigcap_r\ker\Phi_r
           \cap\ker T\cap\ker W\cap\ker B^{\rm ad}.
\end{equation}
Fix an odd prime $p$. In the target basis of
Theorem~\ref{thm-aq-odd-full-galois-target}, write
$\kappa_{ij}$ for the inverse transgression of
$\gamma_i\smile\gamma_j-D_{ij}$, with $i<j$ in
$\{0\}\cup\mathcal S_p$. We fix the transgression
convention by taking the central extension obtained by
pushout along the invariant character.

\begin{theorem}\label{thm-aq-odd-target-common-kernel}
For every pair $i<j$ there is $w_{ij}\in J_B\cap H$ with
\begin{equation}\label{eq-aq-odd-common-evaluation}
 \kappa_{ab}(w_{ij})=2\delta_{ai}\delta_{bj}
       \qquad(a<b).
\end{equation}
Each $w_{ij}$ acts as the identity on the integral adelic
first homology of every finite abelian cover of
$\mathbf P^1\setminus\{0,1,\infty\}$.
Consequently restriction
$Y_p\to H^1(J_B\cap H,\F_p)$ is injective.
Every character in $X_p$ factoring through the joint
realizations defining \eqref{eq-aq-odd-common-kernel}
has zero arithmetic restriction.
\end{theorem}

\begin{proof}
First extend the target character to $H^{\rm cyc}=H\cap M$.
The arithmetic inflation of
$\zeta_{ab}=\gamma_a\smile\gamma_b-D_{ab}$ is zero.
Represent this class by a central extension
$1\to\F_p\to E_{ab}\to U\to1$.
Its pullback along $\lambda:H\to U$ splits, giving a
continuous lift $H\to E_{ab}$. Restriction to $H^{\rm cyc}$
gives an $H$-invariant character
$\widetilde\kappa_{ab}$. Two lifts differ by a character
of $H$, which factors through $H^{\rm ab}=U$ by
Kronecker--Weber; hence this restriction is independent
of the lift. Naturality and injectivity of transgression
identify its restriction to $K$ with $\kappa_{ab}$.

In a central extension of an abelian group with cocycle
$e$, the central coordinate of the commutator of two
lifts is $e(u,v)-e(v,u)$. The cyclic extension classes
in $D_{ab}$ have zero alternating form. Therefore
\begin{equation}\label{eq-aq-odd-commutator-evaluation}
 \widetilde\kappa_{ab}([h,h'])
   =\gamma_a(\lambda h)\gamma_b(\lambda h')
       -\gamma_a(\lambda h')\gamma_b(\lambda h).
\end{equation}

Choose inertia groups $I_\ell\subset H$ at rational
primes. Their cyclotomic images are supported at
the coordinate $\ell$ and are all of $\Z_\ell^\times$;
this is the totally ramified local cyclotomic tower,
or local reciprocity
\cite[I, Theorem~1.1, p.~20]{MilneCFT}.
Choose $h_0\in I_p$ with $\lambda_p(h_0)\in1+p\Z_p$
and $\gamma_0(h_0)=1$. For $\ell\in\mathcal S_p$ choose
$h_\ell\in I_\ell$ with $\gamma_\ell(h_\ell)=1$.
Then $\gamma_a(\lambda h_i)=\delta_{ai}$.
The rational inertia primes for distinct indices are
distinct, since $p\notin\mathcal S_p$.

All these choices fix $\Q(i,\sqrt{-3})$.
The primes in $\mathcal S_p$ are different from $2,3$.
For $p\ne3$, inertia at $p$ fixes the two CM fields;
for $p=3$, the imposed condition
$\lambda_3(h_0)\equiv1\pmod3$ also fixes $\mu_3$.
The two elliptic Tate images over their CM fields are
abelian, since their modules have rank one over the
completed CM orders. Thus, for $z_{ij}=[h_i,h_j]$,
\[
 \rho_{E_3}(z_{ij})=\rho_{E_4}(z_{ij})=1.
\]
For every coefficient prime $r$ the based tangential
pro-$r$ action is unramified outside $r$:
$\Phi_r(I_\ell)=1$ for $\ell\ne r$.
This is the action into $\operatorname{Aut}$ with
tangent vector $\overrightarrow{01}$ in
\cite[\S8.5, pp.~151--152]{HainMatsumoto2003}.
At least one of $h_i,h_j$ is in such an inertia group,
so $\Phi_r(z_{ij})=1$ for every $r$.

Take complex conjugation $c\in H$ and set
$w_{ij}=z_{ij}cz_{ij}c^{-1}$.
The multiplier of $z_{ij}$ is one. Each rational Kummer
cocycle is additive on $M$, and conjugation by $c$
negates it. Hence $w_{ij}\in D\cap H$.
Normality of each based action kernel gives
$\Phi_r(w_{ij})=1$ for every $r$.
Both elliptic Tate images of $w_{ij}$ are also one.
The signed arithmetic comparison
\eqref{eq-aq-cm-signed-path-comparison} is
$W=\rho_{E_4}$ and
$T=\kappa_{3^{1/4}}\rho_{E_3}$ on $H^{\rm cyc}$;
the quartic Kummer factor is one on $D\cap H$.
Thus $T(w_{ij})=W(w_{ij})=1$.
Lemma~\ref{lem-aq-full-alexander-unitarity} gives
$B_{w_{ij}}^{\rm ad}=1$, proving membership in $J_B$.

The character $\widetilde\kappa_{ab}$ is invariant
under conjugation by $c$. Formula
\eqref{eq-aq-odd-commutator-evaluation} therefore gives
\[
 \kappa_{ab}(w_{ij})
   =2(\delta_{ai}\delta_{bj}-\delta_{aj}\delta_{bi}).
\]
For ordered pairs $a<b$ and $i<j$ the second term is
zero. The diagonal entry $2$ is nonzero in $\F_p$.
Every target character has finite support, so these
evaluations prove the asserted injectivity.

For a square cover $F_d$, every nontrivial character
line has scalar $B_{w_{ij}}^{\rm ad}=1$.
Its deck-invariant subspace over $\Q_r$ is the transfer
of $H_1(F,\Q_r)$ and is fixed since the multiplier is one.
The entire rational homology is therefore fixed.
The integral $\Z_r$ homology is torsion-free and injects
into it, so is fixed as well. Any finite abelian cover
is dominated by one of these square covers. Transfer
from its homology into that of the dominating cover
is injective over $\Q_r$ and equivariant. This proves
the same assertion there, first rationally and then
integrally, for every coefficient prime.

Finally a character factoring through the joint
realizations is zero on $J_B$. Its arithmetic
restriction is consequently zero on $J_B\cap H$;
the injectivity just proved makes it zero on $K$.
\end{proof}

Theorem~\ref{thm-aq-odd-target-common-kernel} gives
an explicit test for a proposed odd-coefficient lift.
For example, the targets $\kappa_{0,7}$ and
$\kappa_{7,13}$ at coefficient three have witnesses
with all the displayed realizations trivial and value
two in their corresponding coordinate. The extension
problem for $r_p:X_p\to Y_p$ remains the inflation
problem in Proposition~\ref{prop-aq-transgression-comparison}.

\section{The cubic frame and the quadratic section}
\label{sec-aq-cubic-comparison}

The degree-three homology character and the corrected cubic frame define the same quadratic lift after an explicit Kummer correction. We prove this on $N$, using the integral homology map in the hexagonal comparison.

Put
\[
 O=\Z_2[\omega],\qquad \delta=1+2\omega,\qquad \delta^2=-3,
 \qquad \mathcal U=\{z\in1+4O:z\bar z=1\},
\]
and let $\mathfrak t_2:M\to\mathcal U$ be the coefficient-two component of $T$.

\begin{lemma}[The cubic logarithmic character]
\label{lem-aq-cubic-logarithmic-character}
Logarithm induces an isomorphism $\mathcal U\to4\delta\Z_2$. The formula
\[
 \tau(g)=\frac{\log\mathfrak t_2(g)}{4\delta}\pmod2
 \qquad(g\in M)
\]
defines a continuous $G$-invariant homomorphism, and
$\mathfrak t_2(g)\equiv(1+4\tau(g))I\pmod8$.
An element of $\mathcal U$ with $\tau=1$ topologically generates $\mathcal U$.
\end{lemma}
\begin{proof}
The integral logarithm and exponential are inverse on $1+4O$ and $4O$. Norm one becomes trace zero. Since
$\operatorname{Tr}(a+b\omega)=2a-b$, the trace-zero lattice is exactly $\delta\Z_2$. This proves the isomorphism, and division by $4\delta$ identifies its nonzero parity with the units of $\Z_2$. Such units generate its additive group topologically.

Modulo eight, exponential is $x\mapsto1+x$, and $\delta\equiv1\pmod2$. This proves the scalar-matrix formula. The frame is a homomorphism on $M$. Its conjugation law \eqref{eq-aq-cm-cubic-kernel-conjugation} is integral similarity by a matrix depending on the conjugator. Similarity fixes scalar matrices modulo eight, so $\tau$ is $G$-invariant. The same formula proves that $\ker\mathfrak t_2$ in $M$ is $G$-normal.
\end{proof}

For $g\in N$, let $z_g=B_g(\omega,\omega)$ in the full adelic cubic coefficient ring. Each component is obtained by the finite-character map from the completed coefficient algebra described in Section~\ref{sec-aq-normalized-duplication}. In the triangle quotient this is the scalar on its integral hexagonal translation lattice: write $\zeta=1+\omega$ and send
\[
 u\longmapsto(0,\zeta),\qquad v\longmapsto(1,\zeta)
 \quad\text{in }\Zh[\omega]\rtimes\mu_6.
\]
Then $x=u^2$ maps to $(0,\omega)$, $y=v^2$ to $(2+\omega,\omega)$, and $[x,y]$ to translation $-3$. The image of the metabelian commutator generator therefore identifies the scalar with $B_g(\omega,\omega)$ exactly: multiplication by three is injective in $\Zh[\omega]$, including its component at three.

\begin{proposition}[Integral frame comparison]
\label{prop-aq-cubic-frame-character}
For each $g\in N$, the integral quadratic-order identification in the hexagonal comparison gives
\[
 T_g=(-1)^{\psi_3(g)}z_g
 \quad\text{or}\quad
 T_g=(-1)^{\psi_3(g)}\bar z_g.
\]
The identification may depend on $g$; both displayed conclusions are invariant under interchanging its two embeddings. In particular the two specified quadratic characters satisfy the equality of functions on $N$
\[
 \nu_3=\tau+\psi_3.
\]
On $D$ the sign in the scalar comparison is one.
\end{proposition}
\begin{proof}
We state the geometric input with its maps. Set
\[
 \Gamma=B_3/\langle(uv)^3\rangle,\quad
 \Gamma_{1,1}=B_3/\langle(uv)^6\rangle,\quad
 \Gamma_{1,2}=B_4/\langle(abc)^4\rangle.
\]
The forgetting map on completed groups sends $(a,b,c)$ to $(u,v,u)$. Its kernel $\widehat\Pi$ is free on
\[
 \xi_1=ca^{-1},\qquad \xi_2=abac^{-1}b^{-1}a^{-1}.
\]
On $\widehat\Pi^{\rm ab}=\Zh^2$, the elements $a,c$ act by $U$ and $b$ by $L$. For $g=(1,f_g)$ the braid action is
\[
 \mathcal A_g(a)=a,\quad
 \mathcal A_g(b)=f_g(a^2,b^2)^{-1}b f_g(a^2,b^2),\quad
 \mathcal A_g(c)=P_g^{-1}cP_g,
 \quad P_g=f_g(ba^2b,c^2).
\]
Put $\widetilde A_g=A_g(a^2,b^2)$ and
$\Psi_g=\operatorname{Ad}(\widetilde A_g^{-1})\mathcal A_g$.
Proposition~18 of \cite{H17} gives, for each normalized $g$, an isomorphism
\[
 \varphi_g:\widehat\Gamma\longrightarrow
 J_3:=\operatorname{forg}^{-1}(\langle uv\rangle),
 \qquad \varphi_g(\overline{\Gamma'})=\widehat\Pi,
\]
induced by a discrete isomorphism, and an element $h_g\in J_3$, such that
\[
 \Psi_g\varphi_g=\operatorname{Ad}(h_g)\varphi_g\Phi_g.
\]
The full integral homology of this equality is used below.

Let $M_g$ be the action of $\mathcal A_g$ on $\widehat\Pi^{\rm ab}$. The forgetting map is equivariant, and $D_g=I$ on $N$ by Lemma~\ref{lem-aq-cm-explicit-intertwiner}. Hence $M_g$ commutes with the two elementary matrices $U,L$. Solving the two commutation equations makes $M_g$ scalar. The element $P_g$ lies in $\widehat\Pi$: after forgetting its two arguments become $(uv)^3u^{-2}$ and $u^2$, which commute, so their image under the commutator word $f_g$ is one. Also $P_g$ commutes with $a$, since $ba^2b=(ab)^3a^{-2}$ and $c^2$ commute with $a$. Therefore
\[
 \mathcal A_g(ca^{-1})=P_g^{-1}(ca^{-1})P_g.
\]
The scalar $M_g$ fixes the primitive class of $\xi_1$, so $M_g=I$. The corrected action on this entire integral homology is consequently $q(A_g)^{-1}=T_g$.

On the hexagonal side the scalar is $z_g$. The discrete lattice isomorphism induced by $\varphi_g$ carries the order-six rotation to $R_+=UL$ or to $R_+^{-1}$. The extra inner conjugation by $h_g$ acts on homology by $R_+^j$ for some $j\in\Z/6$. Put $a_2(g)=\epsilon_4(W_g)$, the harmonic frame parity defined in \eqref{eq-aq-cm-parities}. Lemma~15 of \cite{H17} gives $z_g\equiv(-1)^{a_2(g)}\pmod4$ in that lattice. Since $T_g\equiv I\pmod4$ and $R_+$ has exact order six modulo four, $j=3a_2(g)\pmod6$. The two embeddings of the quadratic order replace $z_g$ by its conjugate, so
$T_g=(-1)^{a_2(g)}z_g$ or $(-1)^{a_2(g)}\bar z_g$.

It remains to identify the bit in the notation of this paper. At coefficient two, the degree-three cover homology is rank one over $O$, with scalar $z_g$. The characters constructed in Section~\ref{sec-aq-coefficient-two-cross-cups} are
\[
 \nu_3(g)=\alpha_1(z_g),\qquad
 \widetilde\psi_3(g)=\beta_1(z_g).
\]
Lemma~\ref{lem-aq-two-norm-one-coinvariants} gives
$\alpha_1(-1)=\beta_1(-1)=1$,
$\beta_1|_{\mathcal U}=0$ and
$\alpha_1|_{\mathcal U}=\tau$.
The modulo-four sign of $z_g$ is therefore $\beta_1(z_g)=a_2(g)$.
Theorem~\ref{thm-aq-companion-kummer-equality} proves
$\widetilde\psi_3=\psi_3$ on $N$. This identifies the sign exactly.

Quadratic characters are invariant under inversion, and conjugation in the norm-one torus is inversion. The sum $\alpha_1+\beta_1$ also kills $-1$. Thus
\[
 \nu_3(g)+\psi_3(g)
 = (\alpha_1+\beta_1)(z_g)
 = (\alpha_1+\beta_1)(T_g)
 =\tau(g).
\]
Finally $\psi_3=\rho_3/2\bmod2$ vanishes on $D$, proving the last assertion.
\end{proof}

\section{Full duplication and the multiplier-one companion}
\label{sec-aq-full-duplication}

We extend the normalized duplication identity to every element of
$G$, retaining its exact Kummer exponent. The same calculation
identifies the companion character on all of $M=\ker\lambda$.
The arithmetic input is the monomial assertion in Anderson's
multiplication theorem. Its exponent will be computed from the
coefficient and the marked cyclic cover used in this paper.

\subsection{The multiplication exponent in the fixed coordinates}

Write $B_g=B_g^{\rm ad}$ and
\[
 [f_g]=R_g(X,Y)[x,y],\qquad
 B_g(X,Y)=1+(X-1)(Y-1)R_g(X,Y).
\]
These are the normalized coefficients for every multiplier, as
specified before \eqref{eq-aq-full-alexander-cocycle}. At a
coefficient prime $\ell$ all specializations below are maps from
the full completed coefficient algebra. A root of unity $\zeta$
and a formal variable $t$ at $1$ are combined by the continuous
substitution $X\mapsto\zeta t$ into the corresponding integral
coefficient ring and its formal series ring. The computation can
therefore be made in characteristic zero even when $\ell$ divides
the order of $\zeta$.

For $n\geq1$ define the multiplication ratio
\begin{equation}
 \mathcal E_{n,g}(X)=
 \frac{\displaystyle\prod_{k=0}^{n-1}B_g(X,X^k)}
      {\displaystyle\prod_{\zeta^n=1}B_g(\zeta,X)}.
 \label{eq-aq-arithmetic-multiplication-ratio}
\end{equation}
It is the same ratio denoted $E_{n,g}$ in
\eqref{eq-aq-full-multiplication-ratio}. All its factors are units.

\begin{proposition}[The arithmetic multiplication constant]
\label{prop-aq-arithmetic-multiplication-constant}
For every $h\in H$ and every positive integer $n$,
\begin{equation}
                  \mathcal E_{n,h}(X)=X^{-n\rho_n(h)}.
 \label{eq-aq-arithmetic-multiplication-constant}
\end{equation}
The exponent is the positive-root cocycle
$\rho_n=\ell_n(f_h)$ in the NS embedding fixed above.
The equality holds at every finite character, and in the
corresponding one-variable completed coefficient algebra.
\end{proposition}

\begin{proof}
Put $q_g(X)=(X-1)R_g(X,1)$. The beta cocycle and symmetry
are identities for the normalized coefficient on full $G$;
they follow, for example, from Ihara's gamma factorization
in \cite[\S2.3, p.~101]{Furusho2003}.
Let $D_X=X\partial_X$, and use $D\log U=U^{-1}DU$,
which involves no choice of an analytic logarithm.
Differentiating
\[
 B_g(X,Y)B_g(XY,Z)=B_g(Y,Z)B_g(X,YZ)
\]
in $Z$ at $1$, and using $B_g(X,1)=1$, gives
\[
 D_Y\log B_g(X,Y)=q_g(XY)-q_g(Y).
\]
Symmetry gives the analogous $X$ derivative. Consequently
\[
 D_X\log B_g(X,X^k)
       =(k+1)q_g(X^{k+1})-q_g(X)-kq_g(X^k).
\]
Summing these identities and subtracting the logarithmic
derivatives of the denominator in
\eqref{eq-aq-arithmetic-multiplication-ratio} proves
\begin{equation}
 D_X\log\mathcal E_{n,g}(X)
      =nq_g(X^n)-\sum_{\zeta^n=1}q_g(\zeta X).
 \label{eq-aq-multiplication-log-derivative}
\end{equation}

Here is the integral map determining its value at $1$.
Reduce $q_g$ in $\Z_\ell[C_n]$ to
$\sum_{j=0}^{n-1}c_jX^j$. In the cyclic $x$-cover, with
Schreier basis $x^n,Y_j=x^jyx^{-j}$, the commutator
$[x,y]$ has class $[Y_1]-[Y_0]$. Conjugation by $x$
shifts these indices and conjugation by $y$ is trivial.
Thus $[f_g]=\sum_jc_j[Y_j]$ in this abelianization,
and $c_0=\rho_{n,\ell}(g)$. Fourier summation in a
characteristic-zero splitting field gives
\[
 \sum_{\zeta^n=1}q_g(\zeta)=n\rho_{n,\ell}(g),
 \qquad q_g(1)=0.
\]
There is no division by $n$ in this equality. In particular
\begin{equation}
       (D_X\log\mathcal E_{n,g})(1)
                         =-n\rho_{n,\ell}(g).
 \label{eq-aq-multiplication-exponent-derivative}
\end{equation}

Anderson's arithmetic multiplication theorem makes the ratio
\eqref{eq-aq-arithmetic-multiplication-ratio} a monomial.
We use its explicit beta formulation in
\cite[\S2.3 and Remark~2.4, p.~101]{Furusho2003},
where it is attributed to
\cite[Corollary~8.6.3]{Anderson1989}.
For a monomial $X^e$, the last logarithmic derivative is
$e_\ell$. Equation~\eqref{eq-aq-multiplication-exponent-derivative}
therefore determines every component of $e$ and gives
$e=-n\rho_n(h)$.

For completeness, this use of arithmetic monomiality is compatible
with the exact change of embedding. Set $C=(-1,1)$ and
$\iota(g)=CgC$. Its automorphism of the free group is
$J(x)=x^{-1},J(y)=y^{-1}$. Direct commutator calculation gives
\[
 J([x,y])=X^{-1}Y^{-1}[x,y]\quad\text{in }F'/F'',
 \qquad
 R_{Jf}(X,Y)=X^{-1}Y^{-1}R_f(X^{-1},Y^{-1}).
\]
Thus
\begin{equation}
 B_{\iota(g)}(X,Y)=B_g(X^{-1},Y^{-1}),\qquad
 \mathcal E_{n,\iota(g)}(X)=\mathcal E_{n,g}(X^{-1}).
 \label{eq-aq-multiplication-involution}
\end{equation}
The second equality reindexes the roots by inversion.
In the Schreier abelianization, $J$ sends $[Y_0]$ to
$-[Y_0]$ and permutes the other indices with a minus sign;
hence $\ell_n(Jf)=-\ell_n(f)$. The map
$j_{\rm NS}=\iota j_I$ therefore changes both the
Kummer coordinate and the monomial exponent by the stated
sign. It introduces no additional inversion of $B$.

Finally finite characters separate each finite group algebra
after embedding it in its characteristic-zero splitting
algebra. The integral group algebra injects there. Taking
the inverse limit gives the asserted completed identity.
\end{proof}

Formula~\eqref{eq-aq-arithmetic-multiplication-constant} uses the exponent
$e=-n\rho_n$ proved above. At $n=2$ it can be read off in the
multiplicative variables of \cite[\S2.2--2.3, author p.~4]{NT2006Harmonic},
where $B(t,t)=1+O((t-1)^2)$ and $B(-1,t)=1+2\rho_2(t-1)+O((t-1)^2)$,
so that their ratio has derivative $-2\rho_2$; it agrees with
Furusho's group-algebra formula
$B\{x,x\}=x^{-2\Psi_2^{(0)}}B\{-1,x\}$, where $\Psi_2^{(0)}=\ell_2$
\cite[p.~102]{Furusho2003}.

\subsection{Duplication on full GT}

\begin{theorem}[Full duplication]
\label{thm-aq-full-duplication}
For every $g\in G$,
\begin{equation}
                   B_g(X,X)=X^{-2\rho_2(g)}B_g(-1,X).
 \label{eq-aq-full-duplication}
\end{equation}
This is an equality in every one-variable completed coefficient
algebra and at every finite-character specialization. It also
holds in the formal quotient $\Z_2[[X-1]]$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem-aq-normalized-duplication} proves the normalized
identity directly in every full completed coefficient algebra. Its
Fox calculation cancels no nonunit, so it already includes every
finite character and the formal two-adic quotient.

The exact semilinear law
\eqref{eq-aq-full-alexander-cocycle} gives
\[
 \mathcal E_{2,gh}(X)
      =\mathcal E_{2,g}(X)
                         \mathcal E_{2,h}(X^{\lambda_g}).
\]
Indeed exponentiation by $\lambda_g$ permutes the two
roots $1,-1$ in the denominator of the ratio. The map
$g\mapsto X^{-2\rho_2(g)}$ has the identical crossed
law, since $\rho_2(gh)=\rho_2(g)+\lambda_g\rho_2(h)$.
Their quotient is one on $N$ by the preceding calculation
and one on $H$ by
Proposition~\ref{prop-aq-arithmetic-multiplication-constant}.
Write $g=nh$ using the proved factorization $G=NH$.
The crossed law makes the quotient one at $g$.
This proves \eqref{eq-aq-full-duplication}. Passing to
the formal two-adic quotient proves the last assertion.
\end{proof}

\subsection{Companion characters on the full multiplier-one group}

\begin{theorem}
\label{thm-aq-full-m-companion}
For every odd prime $p$, the compact-cover companion character
on $M$ satisfies
\begin{equation}
              \widetilde\psi_p(g)=\frac{\rho_{p,2}(g)}2\pmod2
                          \qquad(g\in M).
 \label{eq-aq-full-m-companion}
\end{equation}
In particular the right side is defined on all of $M$.
\end{theorem}

\begin{proof}
The cyclic-cover boundary calculation in
Lemma~\ref{lem-aq-cyclic-kummer-fourier} uses the equality
$\lambda_g=1$, the zero exponent sums of $f_g$, and
preservation of the peripheral product. It never uses
$\rho_2(g)=0$. Applying its class-two comparison to
$g\in M$ therefore gives, in $\Z_2[C_p]$,
\[
 C_{p,g}(X)=(X-1)R_g(X,1),\qquad
 C_{p,g}(1)=0,\qquad C_{p,g}(X^{-1})=C_{p,g}(X).
\]
Its coefficient at $X^0$ is $\rho_{p,2}(g)$ by the
same Schreier map. With one root from each reciprocal
pair put $S_{p,g}=\sum C_{p,g}(\zeta)$. Fourier
summation gives
\begin{equation}
        p\rho_{p,2}(g)=2S_{p,g},\qquad S_{p,g}\in\Z_2.
 \label{eq-aq-full-m-companion-fourier}
\end{equation}
This proves evenness of $\rho_{p,2}$ on $M$.

The exact compact-homology scalar at a nontrivial $p$th
root is $B_g(\zeta,\zeta)$, by the Fox matrix in the
proof of Theorem~\ref{thm-aq-companion-kummer-equality}.
Full duplication and symmetry give
\[
 B_g(\zeta,\zeta)
   =\zeta^{-2\rho_2(g)}z_\zeta,\qquad
 z_\zeta=B_g(\zeta,-1)
   =1-2(\zeta-1)R_g(\zeta,-1).
\]
The first factor has odd order. The companion homomorphism
to $\F_2$ kills it in the actual torus, so the character
has the same value on the tuple $(z_\zeta)$.
Reduction modulo two gives
\[
                  (z_\zeta-1)/2=-C_{p,g}(\zeta)\pmod2.
\]
Lemma~\ref{lem-aq-companion-first-layer}, summed over
Frobenius orbits when $\operatorname{ord}_p(2)$ is even
and over reciprocal pairs of orbits when it is odd,
therefore gives $\widetilde\psi_p(g)=-S_{p,g}\pmod2$.
Since $p$ is odd, this is $S_{p,g}/p$ modulo two.
Equation~\eqref{eq-aq-full-m-companion-fourier} proves
\eqref{eq-aq-full-m-companion}.
\end{proof}

\begin{corollary}
\label{cor-aq-full-m-cubic-character}
The two specified quadratic lifts satisfy
\[
                           \nu_3=\tau+\psi_3
                                      \quad\text{on }M.
\]
\end{corollary}

\begin{proof}
All three functions are continuous homomorphisms on $M$.
Proposition~\ref{prop-aq-cubic-frame-character} proves
their equality on $N$. It remains to check $H\cap M$,
because $M=N(H\cap M)$.

We specify the arithmetic comparison of the two curves.
The compact degree-three cover is
$C_3:Y^2=4v^3+1$, with $Y=2t-1$. Choose $a^3=4$ and
let
\[
 F_a:C_3\longrightarrow E_3,\qquad(v,Y)\longmapsto(av,Y).
\]
For $\sigma\in H\cap M$, put
$\xi_\sigma=\sigma(a)/a\in\mu_3$ and
$d_\xi(X,Y)=(\xi X,Y)$. Then
$\sigma(F_a)=d_{\xi_\sigma}F_a$. Covariant integral
homology gives the exact equality
\[
 (F_a)_*\varrho_{C_3}(\sigma)(F_a)_*^{-1}
             =d_{\xi_\sigma,*}^{-1}\varrho_3(\sigma).
\]
The character $\alpha_1$ kills the order-three scalar
$d_{\xi_\sigma,*}$. Hence the defining homology
character $\nu_3(\sigma)$ is
$\alpha_1(\varrho_3(\sigma))$.
The transport $j_{\rm NS}=Cj_IC^{-1}$ leaves this
character unchanged by its proved $G$-invariance on $M$;
equivalently, the induced conjugation or inversion of
the scalar preserves the quadratic character $\alpha_1$.

The signed path identity
\eqref{eq-aq-cm-signed-path-comparison} is
$T_\sigma=\kappa(\sigma)\varrho_3(\sigma)$, where
$\kappa(\sigma)=(-1)^{\psi_3(\sigma)}$.
Lemma~\ref{lem-aq-two-norm-one-coinvariants} gives
$\alpha_1(-1)=1$ and $\alpha_1(T_\sigma)=\tau(\sigma)$
on the corrected subgroup $1+4O$.
Applying $\alpha_1$ proves
$\tau(\sigma)=\psi_3(\sigma)+\nu_3(\sigma)$.
The factorization of $M$ now proves the corollary.
\end{proof}

\section{The harmonic word and its integral square lattice}
\label{sec-aq-harmonic-comparison}

The harmonic frame has a direct nonabelian description on
$N=\ker(\lambda,\rho_2)$. We first prove that identity in the
signed braid group. We then construct the marked finite cover which
identifies its complete integral homology with a specialization of the
Alexander action. The construction fixes one choice of Gaussian
embedding for every element and every coefficient prime.

The arithmetic matrix comparison was proved by Nakamura and
Tsunogai \cite[Theorem~5.5, author p.~12]{NT2006Harmonic}.
Here is the exact relation of parameters and specializations.
Their harmonic parameter $g^{\rm NT}$ is $\beta^{-1}$:
their defining equation
$f=g^{\rm NT}(y,x)^{-1}g^{\rm NT}(x,y)$ becomes
$f=\beta(y,x)\beta(x,y)^{-1}$, and uniqueness of the
pure frame gives the identification. With $u\mapsto U$,
$v\mapsto L$ and $i\mapsto S=ULU$, their theorem on
$H\cap N$ reads $q(\beta^{-1})=B(S,S)$.
In the same integral Gaussian ring,
\[
 B(i,i)=B(i,-1).
\]
To check the last equality at every coefficient prime,
the metabelian two- and three-cycle relations give
$(X-1)R(X,X^{-1})=0$. At $X=i,-1$, multiplication by
$X-1$ is injective on the torsion-free integral order,
so $B(i,-i)=B(-1,-1)=1$. Apply the beta cocycle identity
to $(X,Y,Z)=(i,i,-1)$. It gives the displayed equality.
Since $D_g=I$ on $N$, the corrected frame $W$ restricts
to exactly this published arithmetic matrix.
The proof below supplies the fixed marked-cover comparison
for each element of $N$. The full-GT action on the
square-torus quotient itself is also the action of
\cite[Proposition~3.3, author pp.~6--7]{NT2006Harmonic}.

\subsection{The normalized harmonic word}

For $g\in N$, use the rank-three word $F_g(W,X,Y)$ of
Section~\ref{sec-aq-normalized-duplication}, so that
\[
 f_g(x,y)=F_g(xyx^{-1},x^2,y).
\]
All its exponent sums vanish. The identities
\eqref{eq-aq-duplication-distribution},
\eqref{eq-aq-duplication-dihedral}, and
\eqref{eq-aq-duplication-four-cycle} are identities of profinite
words. We use them before taking any homology.

\begin{theorem}\label{thm-aq-harmonic-word}
For every $g\in N$,
\[
 \beta_g(a,b)=F_g(b,1,a)\quad\text{in }\widehat F(a,b),
\]
and in the full signed profinite braid group
$\widehat B_3=\langle u,v\mid uvu=vuv\rangle$,
\begin{equation}
 \beta_g(u^2,v^2)^{-1}=f_g(u^2,uvu).
 \label{eq-aq-harmonic-word}
\end{equation}
\end{theorem}
\begin{proof}
Suppress $g$ and put $h(a,b)=F(a,1,b)$. For $abc=1$, the
four-cycle identity at $(W,X,Y,Z)=(1,b,c,a)$ is
\[
 F(1,b,c)F(a,1,b)F(c,a,1)F(b,c,a)=1.
\]
The distribution identity gives its first factor as $f(b,c)$.
The dihedral identity, first at $(b,1,a)$ and then at $(b,c,a)$,
gives
\[
 F(c,a,1)=h(b,a)^{-1},\qquad
 F(b,c,a)=f(a,c)^{-1}=f(c,a).
\]
Thus
\[
 h(a,b)h(b,a)^{-1}=f(b,c)^{-1}f(c,a)^{-1}=f(a,b);
\]
the last equality is the three-cycle relation, in its displayed
order.

Let $\theta$ interchange $a,b$. The map
$\gamma\mapsto\theta(\gamma)\gamma^{-1}$ on $\widehat F(a,b)$
is injective. Indeed equality of its values at $\gamma_1,\gamma_2$,
with $\gamma_2=\gamma_1k$, gives $\theta(k)=k$.
The semidirect product for this interchange is
\[
 \widehat F(a,b)\rtimes C_2
   =\widehat{\Z}\amalg C_2,\qquad
 b=sas^{-1},\quad s^2=1.
\]
The centralizer of $s$ is its $C_2$ factor
\cite[Theorem~B, p.~155; Theorem~B$'$, p.~159]{HerfortRibes1985}.
Its intersection with $\widehat F(a,b)$ is trivial, hence $k=1$.
Since the harmonic frame satisfies
$f=\theta(\beta)\beta^{-1}$, the preceding word calculation proves
$\beta(a,b)=h(b,a)$.

Now put $s=uvu$ and $c=(uv)^3$. The braid relation gives
$su^2s^{-1}=v^2$, $s^2=c$, with $c$ central. Therefore
\[
 f(s,u^2)=F(v^2,c,u^2)=F(v^2,1,u^2)=\beta(u^2,v^2).
\]
In the middle equality a central argument contributes its total
exponent, which is zero. This assertion for profinite words follows
from the corresponding word calculation and continuity. Applying
the two-cycle relation proves \eqref{eq-aq-harmonic-word}.
\end{proof}

\subsection{A marked comparison of the square lattices}

Let $\Gamma_{g,[n]}$ denote the mixed mapping class group, with
permutations of the $n$ labels allowed; subgroups fixing specified
labels will always be indicated. We use the mixed genus-one action,
its forgetting maps, and its point-pushing action from
\cite[Lemmas~16--17]{H17}.
For the two-point pure group retain the presentation
\[
 \Gamma_{1,2}=B_4/\langle(abc)^4\rangle,
 \qquad
 \operatorname{forg}:\Gamma_{1,2}\longrightarrow\Gamma_{1,1},
 \qquad(a,b,c)\longmapsto(u,v,u).
\]
Its kernel $K$ is the fundamental group of a once-punctured torus.
The induced homology action of $a,c$ is $U$ and that of $b$ is $L$,
as in Section~\ref{sec-aq-cubic-comparison}.

\begin{lemma}\label{lem-aq-harmonic-marked-cover}
There is a fixed discrete index-two injection
\[
 \varphi_4:R_0=\langle x,s\mid s^2=1\rangle
       \longrightarrow
 G_4=\operatorname{forg}^{-1}(\langle uvu\rangle)
       \subset\Gamma_{1,2},
\]
where $x=u^2$ and $s$ is the order-two image of $uvu$ in the
modular group. Both inclusions retain their full profinite topologies.
The rotation character on the source is
\[
 x\longmapsto i,\qquad s\longmapsto-1,
\]
or its simultaneous complex conjugate. Its kernel is a
twice-punctured torus group; after filling the two punctures,
its homology maps to $K^{\rm ab}$ as an index-two integral
square lattice.

For every $g\in N$, let $\mathcal A_g$ be the braid action on
$\widehat\Gamma_{1,2}$ and set
\[
 \widetilde\beta_g=\beta_g(a^2,b^2),\qquad
 \Psi_{4,g}=\Ad(\widetilde\beta_g^{-1})\mathcal A_g.
\]
There is $h_g\in\widehat G_4$ such that
\begin{equation}
 \Psi_{4,g}\varphi_4
   =\Ad(h_g)\varphi_4\Phi_g|_{\widehat R_0}.
 \label{eq-aq-harmonic-equivariant-cover}
\end{equation}
The map $\varphi_4$ and its integral lattice identification
are fixed independently of $g$.
\end{lemma}
\begin{proof}
We give the marked construction and then check equivariance.
On the torus $\mathbb T=\mathbf R^2/\mathbf Z^2$, mark all points of
$\mathbb T[4]$. Its translations form
$A=\mathbb T[4]\simeq(\Z/4)^2$ in $\Gamma_{1,[16]}$.
Fix a nonzero $t_0\in\mathbb T[2]$. Quotienting by the involution
$\iota=-1$ gives a sphere with ten marked points: the four branch
points $b_0,b_1,b_2,b_3$, and six points from the nonfixed pairs
$\{t,-t\}$. Retain $b_0$ and the following four points: the images
of the two nonzero two-torsion points other than $t_0$, and the two
pairs with $2t=t_0$. Form the double cover branched at these four
points, marking the two points over $b_0$ individually.

The construction is explicit over the moduli space of an elliptic
curve with a nonzero two-torsion point. Write it as
\[
 E:y^2=x(x^2+Ax+B),\qquad t_0=(0,0).
\]
The two other two-torsion abscissae are the roots of $x^2+Ax+B$;
the halves of $t_0$ have abscissae $\pm\sqrt B$, by duplication.
The new curve is consequently
\[
 E':z^2=(x^2+Ax+B)(x^2-B)=x^4+Ax^3-ABx-B^2.
\]
The substitutions
\[
 X=2z+2x^2+Ax,\qquad
 Y=2Xx-\frac{A^2}{2}x+\frac A2X-AB
\]
give
\begin{equation}
 Y^2=X^3-B(A^2-4B)X,\qquad
 P=\left(\frac{A^2}{4},\frac{A(8B-A^2)}8\right).
 \label{eq-aq-harmonic-quartic-model}
\end{equation}
Here one infinity point is the origin and the other is $P$.
They are ordered globally by $z/x^2=+1,-1$. The coordinate changes
preserving the chosen two-torsion point scale $x,y,z$ by
$c^2,c^3,c^4$, so this order is preserved.

The quotient of $E_4:y^2=x^3-x$ by its order-four automorphisms
has coordinate $w=x^2$, orbifold orders four at $0$ and two at
$1$, and a puncture at infinity. With $t=A^2/B$, the point in
\eqref{eq-aq-harmonic-quartic-model} gives
\begin{equation}
                 w=\frac{t^2}{16(t-4)}.
 \label{eq-aq-harmonic-orbifold-map}
\end{equation}
This degree-two map is ramified at $t=0,8$ above $w=0,1$.
Its two cusps are $t=4,\infty$, both unramified. The source
orbifold thus has an order-two point and two cusps. Its group
is $R_0=C_2*\Z$; the target group is
$G_4=C_4*C_2$. This supplies the fixed injection $\varphi_4$.
Choose the conjugate of $R_0$ for which its width-two cusp at
$t=\infty$ is $x=u^2$ and its order-two point is $s$.
The rotations are then $i,-1$, or their conjugates. Filling
the cusps in the induced covers gives an unramified double
cover of compact square tori, proving the integral index-two
lattice assertion.

For the topology assertion, $K$ is a point-pushing kernel and has
the full induced topology. It has index four in $G_4$.
The quotient $G_4/K$ is detected injectively by signed reduction
modulo four. For any finite-index subgroup of $G_4$, choose an
ambient open subgroup whose intersection with $K$ lies in it,
and intersect with this congruence kernel. Its intersection
with $G_4$ then lies in the prescribed subgroup. Thus $G_4$,
and its finite-index subgroup $\varphi_4(R_0)$, have the asserted
topologies.

It remains to show that this specific construction intertwines
the GT actions. Let $\alpha$ be the mixed action of $g$ on the
sixteen-point torus. By the finite-two-subgroup theorem
\cite[Theorem~A(i),(iii), p.~3; Theorem~6.2, pp.~16--17]{CubicBZ},
$\alpha(A)$ is conjugate to a discrete finite subgroup.
The conjugation can be made pure: apply the theorem in the
inverse image of the translation permutation group $A$, and
remove its permutation by a discrete translation. Its permutation
on the sixteen labels is therefore still the specified one.
The normalized homology action of $g$ is the identity, so the
discrete finite subgroup acts trivially on closed-torus homology.
Nielsen realization for the punctured torus
\cite[\S4, pp.~255--256]{CubicKerckhoff}
realizes it by translations of another torus. It acts simply
transitively on the sixteen marked points.

We check that the resulting labelled marking can be chosen
orientation preserving. The labelled translation identification
is in $\mathrm{GL}_2(\Z/4)$ and lifts to $\mathrm{GL}_2(\Z)$:
the determinant-one matrices lift from $\mathrm{SL}_2(\Z/4)$,
and a reflection represents the other determinant class.
Let its orientation be $\varepsilon\in\{1,-1\}$.
Add a seventeenth point. The compatible point-pushing action
in \cite[Lemma~16(b),(c)]{H17} gives an automorphism $\eta$ of
\[
 \widehat\Pi=\widehat{\pi_1(\mathbb T\setminus\mathbb T[4])}
\]
which conjugates the outer deck action to the one induced by
$\alpha$. Denote the pure profinite correction by $e$ and the
discrete labelled marking by $r$, so that
$\alpha(a)=er a r^{-1}e^{-1}$ for $a\in A$.
The outer class of $\eta^{-1}er$ centralizes the deck action
of $A$ and sends a positive puncture loop to its
$\varepsilon$-th power up to conjugacy.

The quotient is a once-punctured torus, with free group $F_0$
of rank two and
$\widehat\Pi=\ker(\widehat F_0\to(\Z/4)^2)$.
Conjugation identifies $\widehat F_0$ with the full inverse
image of the outer deck group in $\Aut(\widehat\Pi)$:
the kernel is $\operatorname{Inn}(\widehat\Pi)$, and the
centralizer of this open nonabelian free subgroup is trivial.
Conjugating this inverse image by a representative of
$\eta^{-1}er$ therefore gives an automorphism $\Theta$ of
$\widehat F_0$, acting trivially on $(\Z/4)^2$.
A positive boundary loop is the commutator of a free basis;
the degree-two quotient gives
$\det\Theta^{\rm ab}=\varepsilon$.
The identity action modulo four forces $\varepsilon=1$.
We have obtained a pure correction $\alpha'$ with
\begin{equation}
                         \alpha'|_A=\mathrm{id}_A.
 \label{eq-aq-harmonic-translation-fixed}
\end{equation}

The discrete normalizer of $A$ is $A\rtimes\mathrm{SL}_2(\Z)$.
Its subgroup fixing the labelled origin is
$N_0=\mathrm{SL}_2(\Z)$. The normalizer part of
\cite[Theorem~6.2(iii)]{CubicBZ}, together with forgetting
compatibility, gives
\begin{equation}
 \alpha'|_{\widehat N_0}=\Ad(c_2)\Phi_g
       \quad(c_2\in\widehat\Gamma_{1,1}).
 \label{eq-aq-harmonic-source-inner}
\end{equation}
Here $c_2$ is pure modulo two. Indeed both actions are
trivial on the congruence quotient modulo four, by
\eqref{eq-aq-harmonic-translation-fixed} and $D_g=I$.
Thus $c_2\bmod2$ centralizes
$\mathrm{SL}_2(\F_2)$, whose center is trivial.

The central involution of $N_0$ is fixed. In the subgroup fixing
the labelled origin, its discrete centralizer, modulo that
involution, is the mixed ten-point sphere group allowing the
permutations $\mathfrak S_3\times\mathfrak S_6$ of the other
branch points and the nonbranch pairs. We justify both the discrete
quotient and its completion. Choose a conformal structure in
which $\iota$ is conformal. The unique extremal representative
of a centralizing class commutes with $\iota$: its two
composites with $\iota$ are extremal representatives of the
same class. The finite-type existence and uniqueness statements
are \cite[\S5, Theorem~1; \S8, Theorem~6]{AQGardinerHu2009}.
Every permitted sphere class lifts, since the double-cover
monodromy is one at the four branch punctures and zero at
the other six. The lifts differ by $\iota$. The unbranched
fiber-isotopy theorem \cite[Theorem~1, p.~424]{CubicBH}
makes descent independent of the commuting representative.
The authors' erratum to \cite{CubicBH} leaves this theorem unchanged.

The downstairs punctured sphere group and the upstairs
punctured torus group are an open pair of nonabelian free
groups. Asada's faithfulness theorem
\cite[Introduction Theorem (i)--(ii), p.~3]{AQAsada2001}
gives the full profinite topology for the pure downstairs
mapping class group; peripheral classes also detect its
mixed permutation quotient. Restriction to the open upstairs
group remains faithful modulo the deck group. In fact an
automorphism trivial on an open free subgroup is trivial:
the discrepancy on any element centralizes that subgroup.
The deck involution is itself visible on the twelve nonfixed
labels. It follows that the completed discrete centralizer
embeds in the ambient completed group. The centralizer
part of \cite[Theorem~6.2(iii)]{CubicBZ} identifies this
image with the entire profinite centralizer. Thus $\alpha'$
induces an automorphism $\delta_{10}$ of the mixed sphere group.

On its open pure group, the precise genus-zero rigidity theorem
\cite[Definition~2.7 and Corollary~2.8(i), pp.~31--32]{CubicHMM}
gives
\[
 [\delta_{10}]=(g',\sigma)\in
 \widehat{\mathrm{GT}}\times\mathfrak S_{10}.
\]
The action on $\mathfrak S_3\times\mathfrak S_6$ is the identity,
because the correction was pure. Its centralizer in
$\mathfrak S_{10}$ is trivial: its three orbits have distinct
sizes $1,3,6$, and the centers of $\mathfrak S_3,\mathfrak S_6$
are trivial. Hence $\sigma=1$.
Retain the four branch points and one nonbranch pair. The
five-point quotient is the two-point genus-one description of
\cite[Lemma~17(b)]{H17}; its outer action is that of $g$.
The GT factor acts faithfully on this pure five-point group,
so $g'=g$. Every labelled forgetting map in the construction
therefore has the standard action of $g$, up to a pure inner
automorphism. Equality on the mixed group follows from equality
on its open pure group and its trivial centralizer.

Finally restrict to the stabilizer of $t_0$ and apply the exact
five-point construction \eqref{eq-aq-harmonic-orbifold-map}.
Write its target action as
$\delta_5=\Ad(c_3)\mathcal A_g$, with $c_3$ pure.
Let $\bar c_2\in\widehat R_0$ be the image of $c_2$
in the stabilizer's quotient by the central involution;
the marked construction factors through this quotient.
Equation \eqref{eq-aq-harmonic-source-inner} gives
\[
 \delta_5\varphi_4
   =\Ad(\varphi_4(\bar c_2))\varphi_4\Phi_g|_{R_0}.
\]
The source element $c_2$ is in this stabilizer because it is pure
modulo two; the target pure correction has its actual lift to
$\widehat\Gamma_{1,2}$. Consequently
\[
 h_g=\widetilde\beta_g^{-1}c_3^{-1}\varphi_4(\bar c_2)
\]
gives \eqref{eq-aq-harmonic-equivariant-cover}.
Theorem~\ref{thm-aq-harmonic-word} identifies the source action as
$x\mapsto x,\ s\mapsto f_g(x,s)^{-1}s f_g(x,s)$.
It preserves the rotation character, while $\Psi_{4,g}$ fixes
the target rotation $uvu$. Projecting the equivariance identity
therefore puts $\operatorname{forg}(h_g)$ in the centralizer of
$uvu$. Its image in $C_2\amalg C_3$ centralizes the order-two
factor and hence lies in it, by the same profinite centralizer
theorem used above. Lifting its central order-two kernel gives
$\operatorname{forg}(h_g)\in\langle uvu\rangle$.
Thus $h_g\in\widehat G_4$, as asserted.
\end{proof}

\begin{theorem}\label{thm-aq-harmonic-integral-scalar}
There is a single integral identification of the harmonic quadratic
order with $\widehat{\Z}[i]$ under which, for every $g\in N$,
\begin{equation}
                     W_g=B_g^{\rm ad}(i,-1).
 \label{eq-aq-harmonic-integral-scalar}
\end{equation}
The choice opposite to this identification conjugates every value
simultaneously. In particular every odd coefficient-prime harmonic
square class is the square class of this finite-character value.
\end{theorem}
\begin{proof}
At each coefficient prime $\ell$, evaluation at $(i,-1)$ is
the continuous finite-character map from $\Lambda^{\rm ad}$
to $\Z_\ell[i]$. Thus the right side is defined at every prime,
including the split factors.

The action $\mathcal A_g$ on $\widehat K^{\rm ab}$ is the identity.
Here is the integral calculation already used in the cubic comparison.
Its matrix commutes with $U,L$, since $D_g=I$, and so is scalar.
It fixes the primitive class $ca^{-1}$: the braid formula is
\[
 \mathcal A_g(c)=P_g^{-1}cP_g,\qquad
 P_g=f_g(ba^2b,c^2).
\]
The two arguments commute after forgetting, so $P_g\in\widehat K$;
they both commute with $a$, since $ba^2b=(ab)^3a^{-2}$.
Hence $\mathcal A_g(ca^{-1})=P_g^{-1}(ca^{-1})P_g$.
The scalar is one. The corrected target action on this entire
homology is therefore $q(\beta_g)^{-1}=W_g$.

We compute the source action on its square translation lattice.
Filling its two cusps imposes $x^4=(xs)^4=1$ on $C_2*\Z$.
The peripheral action preserves these two normal closures.
In the resulting Euclidean group write
\[
 x=(a,i),\qquad s=(b,-1),\qquad
 [x,s]=(c_0,1),\quad c_0=2a+(i-1)b\ne0.
\]
This $c_0$ spans a nonzero finite-index ideal of the lattice.
The Alexander formula evaluates $f_g(x,s)$ as
$(R_g(i,-1)c_0,1)$. Write $\nu$ for the scalar on translations.
Over the rational quadratic algebra, its crossed translation
part is a change of origin by some $d$: the element $1-i$ is
invertible there. The image of $x$ and the prescribed conjugation
of $s$ give
\[
 (\nu-1)a=(i-1)d,\qquad
 (\nu-1)b+2d=-2R_g(i,-1)c_0.
\]
Eliminating $d$ and cancelling $c_0$ gives
\[
 \nu=1-2(i-1)R_g(i,-1)=B_g^{\rm ad}(i,-1).
\]
The calculation holds in every integral component because the
lattice embeds in its rational quadratic algebra.

The fixed index-two lattice map in
Lemma~\ref{lem-aq-harmonic-marked-cover} intertwines the order-four
rotations, with one choice of Gaussian embedding. Its extra inner
automorphism $h_g$ acts on $K^{\rm ab}$ by $S^j$, $j\in\Z/4$.
Hence that lemma gives
\[
 W_g=S^j\jmath(\nu),\qquad
 \jmath\in\{\mathrm{id},\text{quadratic conjugation}\},
\]
where the two choices are the two fixed embeddings of the quadratic
order. Both nonrotation factors are one modulo four at two.
This is already known for $W_g$. For $\nu$, the class-two
three-cycle relation gives $R_g(1,1)=0$. With $\pi=i-1$,
the values $i-1$ and $-1-1$ lie in $(\pi)$ and $(\pi^2)$,
so $R_g(i,-1)\in\pi\Z_2[i]$. The displayed formula for $\nu$
then gives $\nu\equiv1\pmod{\pi^4}=\pmod4$.
The matrix $S$ has order four modulo four; therefore $j=0$.
This proves the integral identity with one embedding throughout.

The norm-one residue group at an odd $\ell$ is cyclic of order
$\ell-\chi_{-4}(\ell)$, and the kernel of reduction is pro-$\ell$.
Squaring is bijective on that kernel. Thus its square-class test is
precisely
\[
 B_{g,\ell}^{\rm ad}(i,-1)^{
                  (\ell-\chi_{-4}(\ell))/2}=1
\]
in the residue group. Conjugation is inversion there, so the test
is independent of the embedding choice.
\end{proof}

\section{The harmonic primitive on the full multiplier-one subgroup}
\label{sec-aq-full-harmonic}

The harmonic word of Theorem~\ref{thm-aq-harmonic-word}
extends to \(M=\ker\lambda\) with an explicit Kummer factor.
The frame cocycle determines the order of its factors.
We then transport the identity through two specified maps
of modular subgroups to obtain the corresponding braid
and order-three formulas.

Retain
\[
 \widehat B_3=\langle u,v\mid uvu=vuv\rangle,\qquad
 c=(uv)^3,\quad s=uvu,\quad r=uv,
\]
and write
\[
 \Gamma=\widehat B_3/\overline{\langle c\rangle}
             =C_2\amalg C_3.
\]
In \(\Gamma\), put \(a=u=r^{-1}s\), \(x=a^2\),
and \(y=v^2=sxs\). Thus \(\tau=sr=a^{-1}\).
The pure subgroup \(F=\widehat F(x,y)\) is the
kernel of the permutation map to \(\mathfrak S_3\).
In particular \(R_0=\langle x,s\rangle\) has index
three in \(\Gamma\) and presentation
\(\widehat{\Z}\amalg C_2\).
All these open subgroups carry their full induced
profinite topologies.

\begin{theorem}
\label{thm-aq-full-harmonic-primitive}
For every \(g\in M\), the actual pure harmonic frame satisfies
\begin{equation}
 \beta_g(u^2,v^2)^{-1}
       =f_g(u^2,uvu)\,u^{4\rho_2(g)}
                 \qquad\text{in }\widehat B_3.
 \label{eq-aq-full-harmonic-braid}
\end{equation}
Its image in \(\Gamma\) is
\begin{equation}
                \beta_g^{-1}
                    =f_g(x,s)x^{2\rho_2(g)}
                    =f_g(x,s)(\tau^{-1})^{4\rho_2(g)}.
 \label{eq-aq-full-harmonic-primitive}
\end{equation}
\end{theorem}

\begin{proof}
First work in \(\Gamma\). Put
\[
 C_g=\beta_g^{-1},\qquad D_g=f_g(x,s),\qquad
 \rho_g=\rho_2(g).
\]
Let \(\Psi_g\) be the automorphism of \(R_0\) fixing \(x\)
and sending \(s\) to \(D_g^{-1}sD_g\).
It is the quotient of the standard free action under
\[
 \widehat F(X,Y)\longrightarrow R_0,\qquad
                         X\longmapsto x,\quad Y\longmapsto s.
\]
The action preserves the normal closure of \(Y^2\);
its inverse is supplied by \(g^{-1}\).
Evaluating the GT product law through this map gives
\begin{equation}
                       D_{gh}=D_g\Psi_g(D_h).
 \label{eq-aq-full-harmonic-word-cocycle}
\end{equation}

The actual braid action \(\Phi_g\) fixes \(x\) and has
\(\Phi_g(s)=C_g^{-1}sC_g\).
Uniqueness of its pure frame gives the inverse-frame
cocycle
\begin{equation}
                       C_{gh}=C_g\Phi_g(C_h).
 \label{eq-aq-full-harmonic-frame-cocycle}
\end{equation}
For an element satisfying
\(C_g=D_gx^{2\rho_g}\), comparison on \(x,s\) gives
\[
                \Phi_g|_{R_0}
                   =\operatorname{Ad}(x^{-2\rho_g})\Psi_g.
\]
Consequently, when the formula holds for \(g,h\),
\[
\begin{aligned}
 C_{gh}
 &=D_gx^{2\rho_g}
       \bigl(x^{-2\rho_g}
             \Psi_g(D_hx^{2\rho_h})x^{2\rho_g}\bigr)\\
 &=D_g\Psi_g(D_h)x^{2(\rho_g+\rho_h)}
  =D_{gh}x^{2\rho_{gh}}.
\end{aligned}
\]
Here \(\Psi_g\) fixes \(x\), and \(\rho_2\) is additive
on \(M\).

On \(N\) the formula is
Theorem~\ref{thm-aq-harmonic-word}.
On \(H\cap M\), it is the arithmetic identity
\((\mathrm{GF}_1)\) of
\cite[author p.~2]{NT2006Harmonic}.
Its parameter identification is exact:
the defining equation
\[
 f_g=g^{\rm NT}(y,x)^{-1}g^{\rm NT}(x,y)
\]
is the pure-frame equation
\(f_g=\beta_g(y,x)\beta_g(x,y)^{-1}\)
with \(g^{\rm NT}=\beta_g^{-1}\).
Uniqueness of the pure factorization proves the
identification, and the coordinate in that formula is
the Kummer cocycle of the positive root of \(2\).

Every \(g\in M\) can be written \(g=nh\) with
\(n\in N\) and \(h\in H\cap M\): use \(G=NH\),
and then \(\lambda(n)=\lambda(g)=1\).
The product calculation proves
\eqref{eq-aq-full-harmonic-primitive}.

Lift this equality to \(\widehat B_3\).
Its discrepancy is a power \(c^e\).
The retained abelian frame coordinate is
\[
                    [C_g]=(\rho_g,\rho_g)
                       \quad\text{in }F^{\rm ab}.
\]
Thus its braid abelianization is \(4\rho_g\).
The word \(f_g(u^2,uvu)\) has exponent zero,
and \(u^{4\rho_g}\) has exponent \(4\rho_g\).
The discrepancy therefore has exponent \(6e=0\).
Multiplication by \(6\) is injective on
\(\widehat{\Z}\), so \(e=0\). This proves
\eqref{eq-aq-full-harmonic-braid}.
\end{proof}

\begin{proposition}
\label{prop-aq-full-harmonic-braid-refinement}
For every \(g\in M\), write \(\rho=\rho_2(g)\).
Then
\begin{equation}
 f_g(u,v^2)
    =v^{4\rho}f_g(u^2,v^2)u^{2\rho}(uv^2)^{-2\rho}
                         \quad\text{in }\widehat B_3.
 \label{eq-aq-full-harmonic-braid-refinement}
\end{equation}
With \(a=\tau^{-1}=r^{-1}s\) in \(\Gamma\), one has
\begin{equation}
                f_g(a,r)
                   =r^{-\rho}f_g(a^2,r)a^{2\rho}.
 \label{eq-aq-full-harmonic-modular-refinement}
\end{equation}
\end{proposition}

\begin{proof}
We first record the exact cycle calculation.
For \(XYZ=1\), put
\[
 A=f_g(X,Y),\qquad B=f_g(Y,Z),\qquad C=f_g(Z,X).
\]
The three-cycle for \(g\) gives \(CBA=1\).
The GT element \(g(-1,1)\) has multiplier \(-1\)
and the same word \(f_g\). Its three-cycle gives
\[
                  CZ^{-1}BY^{-1}AX^{-1}=1.
\]
Substituting \(A=B^{-1}C^{-1}\), inverting, and
using the two-cycle yields
\begin{equation}
 Xf_g(X,Z)^{-1}f_g(Y,Z)
 Yf_g(Y,Z)^{-1}Zf_g(X,Z)=1.
 \label{eq-aq-full-harmonic-reflected-cycle}
\end{equation}

In a free group on \(a,b\), put \(d=ab\) and
\[
 F_1=f_g(a,b),\qquad E=f_g(b,d^{-1}),\qquad
 H_1=f_g(a,d^{-1}).
\]
The ordinary three-cycle gives \(H_1=EF_1\).
Equation~\eqref{eq-aq-full-harmonic-reflected-cycle}
therefore gives
\begin{equation}
                    F_1aF_1^{-1}b=E^{-1}dE.
 \label{eq-aq-full-harmonic-cycle-transport}
\end{equation}
It follows that the standard action fixing \(a\)
and conjugating \(b\) by \(F_1\) preserves the
normal closure of \(d^2\).
On the quotient \(d^2=1\), its conjugate by \(F_1\)
fixes \(b\) and sends \(d\) to
\(f_g(b,d)^{-1}df_g(b,d)\).

Now work in the actual modular group and put
\[
 a=u,\qquad b=v^2,\qquad d=ab=uv^2,\qquad
 f_0=f_g(u^2,v^2).
\]
The braid relation gives \((uv^2)^2=c\), so
\(d^2=1\) in \(\Gamma\).
Conjugation by \(r\) is the explicit isomorphism
\begin{equation}
 j:R_0\xrightarrow{\ \sim\ }T_0=\langle a,b\rangle,
             \qquad j(x)=b,\quad j(s)=d.
 \label{eq-aq-full-harmonic-conjugate-subgroup}
\end{equation}
Indeed \(rxr^{-1}=y=b\) and
\(rsr^{-1}=uv^2=d\).
Hence
\[
 T_0=\langle b,d\mid d^2=1\rangle
     =\langle a,d\mid d^2=1\rangle,
                         \qquad a=db^{-1}.
\]

The modular frame equation also reads
\(\Phi_g(s)=sf_0\).
Since \(r=sa^{-1}\) and \(\Phi_g(a)=a\),
\[
             \Phi_g(r)r^{-1}=sf_0s^{-1}=f_0^{-1};
\]
the second equality is the two-cycle after \(s\)
interchanges \(u^2,v^2\).
Transporting the action from the preceding theorem
through \eqref{eq-aq-full-harmonic-conjugate-subgroup}
therefore gives
\begin{equation}
 \Phi_g|_{T_0}
    =\operatorname{Ad}(f_0^{-1}b^{-2\rho})\Psi_g^T,
 \label{eq-aq-full-harmonic-conjugate-action}
\end{equation}
where \(\Psi_g^T\) fixes \(b\) and conjugates \(d\)
by \(f_g(b,d)\).

By \eqref{eq-aq-full-harmonic-cycle-transport},
this same \(\Psi_g^T\) is the standard action on
\(\langle a,b\rangle\), conjugated by
\(F_1=f_g(a,b)\).
By \eqref{eq-aq-full-harmonic-conjugate-action}, it is
the actual action conjugated by \(b^{2\rho}f_0\).
Both underlying actions fix \(a\). Comparison at \(a\)
gives
\[
 F_1aF_1^{-1}
       =(b^{2\rho}f_0)a(b^{2\rho}f_0)^{-1}.
\]
Thus \(F_1^{-1}b^{2\rho}f_0\) centralizes \(a\).
The free-factor centralizer theorem
\cite[Theorem~B, p.~155; Theorem~B', p.~159]{HerfortRibes1985}
in \(T_0=\langle a\rangle\amalg C_2\) makes it
\(a^k\) for a unique \(k\in\widehat{\Z}\).
Apply the abelian character \(a\mapsto1,d\mapsto0\).
It sends \(b=a^{-1}d\) to \(-1\), and sends
\(F_1,f_0\) to zero. Hence \(k=-2\rho\), proving
\begin{equation}
                 f_g(a,b)
                    =b^{2\rho}f_g(a^2,b)a^{2\rho}
                         \quad\text{in }T_0.
 \label{eq-aq-full-harmonic-mixed-quotient}
\end{equation}

The subgroup \(T=\langle u,v^2\rangle\) of
\(\widehat B_3\) contains \(c=(uv^2)^2\) and maps
onto \(T_0\), with kernel \(\overline{\langle c\rangle}\).
Equation~\eqref{eq-aq-full-harmonic-braid-refinement}
maps to \eqref{eq-aq-full-harmonic-mixed-quotient},
since its last factor is \(c^{-\rho}\).
Both its sides have braid exponent zero: on the right
the total is \(4\rho+2\rho-6\rho\).
A central discrepancy consequently has exponent
\(6e=0\), so it is trivial. This proves the braid
identity with its stated central factor.

Finally define the continuous quotient homomorphism
\[
 T_0=\langle a,b\mid(ab)^2=1\rangle
       \longrightarrow\Gamma,\qquad
                         a\longmapsto a,\quad b\longmapsto r.
\]
It is well defined because
\(ar=r^{-1}sr\) has order two, and it is onto because
\(a,r\) generate \(\Gamma\).
Applying it to \eqref{eq-aq-full-harmonic-mixed-quotient}
gives
\[
                 f_g(a,r)=r^{2\rho}f_g(a^2,r)a^{2\rho}.
\]
The equality \(r^3=1\) changes \(r^{2\rho}\) to
\(r^{-\rho}\), proving
\eqref{eq-aq-full-harmonic-modular-refinement}.
\end{proof}

\section{The nonabelian cubic comparison}
\label{sec-aq-cubic-nonabelian-normalized-cubic-identity}

The cubic frame also admits an exact comparison before passage to
homology. We prove it by identifying the GT parameter on a cyclic
quotient of a punctured sphere and then on its other branch filling.
The conclusion is Schneps's normalized cubic relation, on full GT
with multiplier one and zero cubic Kummer coordinate.

Schneps constructed the relevant special homomorphisms from cyclic
automorphisms of punctured spheres in
\cite[\S4.3, Theorems~4.3.1--4.3.2, author pp.~54--58]
{SchnepsSpecialLoci}. Her subsequent subgroup
$\widehat{\mathrm{GS}}^1_{0,0}$ is defined by two such
compatibilities, and satisfies the cubic relation
\cite[Definition~1.2, p.~658; Theorems~3.1 and~3.4,
pp.~665 and~667]{Schneps2006Special}.
Nakamura, Tsunogai and Yasuda give the arithmetic
braid and matrix comparisons in
\cite[Propositions~4.11 and~4.13, Theorem~4.16,
pp.~444--446]{NTY2010}. Their Ferrari kernel generators
\[
 \xi_1=\tau_3\tau_1^{-1},\qquad
 \xi_2=\tau_1\tau_2\tau_1\tau_3^{-1}\tau_2^{-1}\tau_1^{-1}
\]
are exactly the generators used here under
$(\tau_1,\tau_2,\tau_3)=(a,b,c)$.
Their Mordell curve $Y^2=X^4-X$ maps to $E_3$ by
\[
 (X,Y)\longmapsto(-1/X,Y/X^2),
 \qquad (Y/X^2)^2=(-1/X)^3+1.
\]
This birational map extends to the smooth compact curves.
On the arithmetic subgroup with $\lambda=1$ and
$\rho_3=0$, their formula (HF$_1$) identifies their
parameter $h$ with $f(u^2,uv)$; the theorem below identifies
this word with $A^{-1}$ on that same subgroup and on the
specified subgroup of full GT. Their corrected monodromy
formula (4.15) is used with the same signed generators;
the correction to the earlier printed formula is recorded
in their \S5. The positive-root coordinate convention is
also verified directly in
\cite[Appendix, Proposition~A1 and Lemma~A7,
author pp.~13--14]{NT2006Harmonic}.

The parameter comparison below uses the later rigidity theorem
of Hoshi, Minamide and Mochizuki:
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-1}
 \operatorname{Out}(\widehat\Gamma_{0,n})
       =\widehat{\mathrm{GT}}\times\mathfrak S_n
                         \qquad(n\ge5).
\end{equation}
Here $\Gamma_{0,n}$ is the pure mapping class group, all primes
are used in the completion, and the factors act by the usual
GT action and label permutations
\cite[Definition~2.7 and Corollary~2.8(i), author pp.~31--32]
{CubicHMM}.

Fix $g=(1,f_g)\in G$. Its standard genus-zero action
\cite[equation~(1.3), p.~657]{Schneps2006Special} has a
representative $\alpha_g$ on each completed mixed mapping class
group. It fixes the finite permutation quotient and the
abelianization of the pure subgroup. Labelled forgetting is
compatible up to a pure inner automorphism. This last assertion
can be checked on the standard braid formulas: for forgetting
strands after the first $k$, the surviving generator formulas
are exactly those in $B_k$, and each disappearing generator
maps to a conjugate of its disappearing power. For another
labelled subset, conjugate by a braid $b$; the discrepancy
$\alpha_g(b)b^{-1}$ is pure because the permutation quotient
is fixed. We keep every resulting pure inner correction below.
On the four-point pure group the outer action is represented by
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-2}
 \phi_g(x)=x,\qquad \phi_g(y)=f_g(x,y)^{-1}y f_g(x,y).
\end{equation}
Brackets around a set of labels mean that their permutations
are allowed.

\subsection{The completed cyclic centralizer}

Choose a primitive cube root $\omega$ and mark on the sphere
$0,\infty$ and the three free orbits
\[
 D_{i,j}=\omega^jt_i\quad(1\le i\le3,\ j\in\Z/3),
 \qquad t_i\ne0,\quad t_i^3\ne t_k^3\quad(i\ne k).
\]
Let $h(z)=\omega z$ and $\mathcal H=\langle h\rangle$.
Let $\mathcal G$ consist of the mixed mapping classes whose
permutations fix $0,\infty$ individually and commute with the
permutation of $h$. Set $\mathcal N=C_{\mathcal G}(\mathcal H)$.
The quotient coordinate is $w=z^3$. The discrete descent map
fits in the exact sequence
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-3}
 1\longrightarrow\mathcal H\longrightarrow\mathcal N
   \longrightarrow Q_3\longrightarrow1,
 \qquad Q_3=\Gamma_{0,\{0\},\{\infty\},[3]}.
\end{equation}
Indeed, after deleting the marked points the monodromy of the
threefold unbranched cover is $1,-1,0,0,0$ on the five
positive peripheral classes. Every element of $Q_3$ preserves
this character pointwise and hence lifts to a class commuting
with $h$. The three lifts differ by $\mathcal H$.
Descent and its isotopy independence are the Birman--Hilden
sequence for this cover
\cite[Theorem~1, p.~424]{CubicBH}; equivalently, apply the
centralizer sequence in \cite[\S2.1, equation~(3)]{Boggi2026Symmetric}
to the same monodromy. Its kernel is precisely the deck group.
This proves the displayed sequence with its marked maps.
The argument applies also to two free orbits.

The centralizer has the full induced profinite topology.
To see this using the current congruence theorem, apply
\cite[Theorem~A and Corollary~B]{Boggi2026Symmetric}
to the punctured sphere and its cyclic action. Its quotient
has genus zero. The full completed centralizer therefore
acts faithfully on the profinite fundamental group of the
upstairs punctured sphere. The subgroup $\mathcal N$ has
finite index in that centralizer, since its additional
conditions concern a finite label permutation group.
It inherits the same faithful completed action. That action
factors through $\widehat{\mathcal G}$, proving that
$\widehat{\mathcal N}\to\widehat{\mathcal G}$ is injective.
The finite deck group is separated by the permutation of
the punctures. Right exactness of profinite completion in
\eqref{eq-aq-cubic-nonabelian-cubic-normalizer-3} thus gives
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-4}
 \overline{\mathcal N}=\widehat{\mathcal N},\qquad
 \widehat{\mathcal N}/\mathcal H=\widehat Q_3.
\end{equation}
Finally
$C_{\widehat{\mathcal G}}(\mathcal H)=\widehat{\mathcal N}$
by the finite-$3$-subgroup theorem
\cite[Theorem~A(iii), p.~3; \S6.1 and Theorem~6.2(iii),
pp.~16--17]{CubicBZ}. The genus-zero group is residually
finite and good of finite virtual cohomological type by
that section. These properties pass to the finite-index
subgroup $\mathcal G$, with the cohomology comparison
obtained by Shapiro's lemma. Only the prime-three case
of the centralizer theorem is used.

\subsection{Correction and identification of the parameter}

Let $P=\Gamma_{0,11}$ and let
$\mathcal G_{\mathrm{cyc}}=P \mathcal H$ be the inverse image of the cyclic permutation
subgroup generated by $h$. Since $\alpha_g$ is the identity
on label permutations, $\alpha_g(\mathcal H)\subset\widehat{\mathcal G}_{\mathrm{cyc}}$.
The Boggi--Zalesskii finite-$3$-subgroup theorem
\cite[Theorem~A(i), p.~3; Theorem~6.2(i), p.~17]{CubicBZ}
applied to $\mathcal G_{\mathrm{cyc}}$ conjugates $\alpha_g(\mathcal H)$ into $\mathcal G_{\mathrm{cyc}}$.
The conjugator can be taken pure: write an initial conjugator
as $h^j p$ with $p\in\widehat P$, and absorb $h^j$ by
conjugating the resulting discrete subgroup. The resulting
generator has the same permutation of all eleven labels as
$h$, since the permutation quotient of $\mathcal G_{\mathrm{cyc}}$ is abelian.

Nielsen realization realizes this finite cyclic group by
conformal transformations of a punctured sphere. The required
finite-type, punctured scope is included in Kerckhoff's
extension to finitely generated Fuchsian groups with cusps
\cite[Section~4, pp.~255--256]{CubicKerckhoff}.
Putting its fixed points at $0,\infty$, the generator is
$z\mapsto\omega z$ or $z\mapsto\omega^{-1}z$.
In the first case its labelled configurations form the
connected space
\[
 \{(t_1,t_2,t_3)\in(\mathbb C^\times)^3:
                         t_i^3\ne t_k^3\text{ for }i\ne k\}.
\]
In the second case exchange the two fixed-point labels first.
It follows that there is an $e$ which is pure, or pure
followed by a transposition of $0,\infty$, and which fixes
every free-orbit label, such that
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-5}
\alpha'=\operatorname{Ad}(e^{-1})\alpha_g
       \quad\text{fixes }\mathcal H\text{ pointwise}.
\end{equation}
Here the assertion about the labels concerns the permutation
of $e$; its pure factor need not fix points pointwise as a
homeomorphism.

We verify invariance of the mixed groups before taking
outer classes. The permutation of $e$ is either the identity
or the single transposition $(0\ \infty)$; it fixes all nine
free labels. Either permutation centralizes the permutation
subgroup defining $\mathcal G$. Since $\alpha_g$ induces the identity
on permutations, $\alpha'$ preserves $\widehat{\mathcal G}$ and
induces the identity on its permutation quotient. Since it
fixes $\mathcal H$ pointwise, it preserves
$C_{\widehat{\mathcal G}}(\mathcal H)=\widehat{\mathcal N}$. Equation \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-4} therefore
gives an automorphism $\delta_3$ of $\widehat Q_3$.
It preserves its pure subgroup
$P_5=\widehat\Gamma_{0,5}$ and induces the identity on
$\widehat Q_3/P_5=\mathfrak S_3$.

Write $\vartheta=[\delta_3|_{P_5}]=(g',\sigma)$ by \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-1}.
For each $\pi\in\mathfrak S_3$, choose $z_\pi\in
\widehat Q_3$ over $\pi$. Conjugation by $z_\pi$ on
$P_5$ has outer class $(1,\pi)$ in \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-1}. As
$\delta_3(z_\pi)$ has the same permutation, the identity
\[
 \delta_3\operatorname{Ad}(z_\pi)\delta_3^{-1}
       =\operatorname{Ad}(\delta_3(z_\pi))
\]
restricted to $P_5$ gives
$\vartheta(1,\pi)\vartheta^{-1}=(1,\pi)$.
Hence $\sigma\pi\sigma^{-1}=\pi$ for every $\pi$.
The centralizer in $\mathfrak S_5$ of the full symmetric
group on the three orbit labels consists exactly of the
identity and the transposition of the other two labels.
Thus
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-6}
\sigma=1\quad\text{or}\quad\sigma=(0\ \infty).
\end{equation}
To forget the third orbit, first restrict $\widehat{\mathcal N}$
to the subgroup $\widehat{\mathcal N}^{\rm orb}$ fixing each free
orbit as a set; its quotient by $\mathcal H$ is $P_5$. This subgroup
is preserved by $\alpha'$, as just proved. Ambient forgetting
of all three labels in the third orbit maps it onto the
two-orbit centralizer $\widehat{\mathcal N}_2^{\rm orb}$.
On quotients by $\mathcal H$ this is the usual surjection
$P_5\to P_4=\widehat\Gamma_{0,4}$, and it is the
identity on $\mathcal H$. These facts prove surjectivity upstairs too.

Here are the inner corrections in this step. Choose standard
GT and permutation representatives on $P_5$. By definition
of an outer class, $\delta_3|_{P_5}$ is their product
followed by $\operatorname{Ad}(a_3)$ with $a_3\in P_5$.
Both possible $\sigma$ fix the deleted orbit label.
The standard representatives therefore preserve the
forgetting kernel, and so does $\delta_3$; the correction
becomes the image of $a_3$ in $P_4$. Thus the
induced automorphism $\delta_2$ has outer class
$(g',\sigma)$ on $P_4$.
On the ambient mixed group the same conclusion follows from
labelled forgetting compatibility. If a choice of based
representatives introduces a pure correction $c$, the
forgotten action is
$\operatorname{Ad}(\bar e^{-1}c)\alpha_g$.
Its effective conjugator $c^{-1}\bar e$ still fixes every
remaining free label and has exactly the same possible
branch transposition as $e$. Thus the label and homology
arguments below are unchanged. This notation also covers
all later forgetting maps: every extra based correction is
pure in its own target.

We make the resulting two-orbit calculation explicit. Scale
the first orbit to $\{1,\omega,\omega^2\}$, write the
second as $\{t,\omega t,\omega^2t\}$, and put $w=t^3$.
Then
\[
 \mathcal N_2^{\mathrm{orb}}/\mathcal H\cong\pi_1(\mathbb P^1_w\setminus\{0,1,\infty\})
       =F(x,y).
\]
The subgroup $\mathcal N_2^0\subset\mathcal N_2^{\mathrm{orb}}$
fixing the chosen representatives $1,t$
fixes all six free-orbit labels and intersects $\mathcal H$ trivially.
Its image is
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-7}
H_3=\ker(F(x,y)\longrightarrow C_3),\qquad x\mapsto1,
 \quad y\mapsto0.
\end{equation}
It has basis $X=x^3$, $y_j=x^jyx^{-j}$, $j=0,1,2$.
The element $y_j$ is the positive simultaneous collision
multitwist pairing the three points of one free orbit with
the three points of the other, with relative offset $j$.
It is pure. Its abelian class $v_j$ in the ambient pure
eight-point group is fixed by $\alpha'$: $\alpha_g$ acts
as the identity on this abelianization and the only possible
permutation of $e$ exchanges $0,\infty$, fixing all the
paired labels.

The three $v_j$ are distinguished integrally by forgetting
maps. Retain $0,\infty$ and just one pair with offset $j$.
The class $v_j$ maps to the positive generator around their
collision in the four-point group, whereas the other two
classes map to zero. In particular it is nonzero and
primitive in this test quotient.

Put $\lambda'=\lambda(g')$. In \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-7}, an automorphism of
outer class $(g',\sigma)$ takes the conjugacy class of $y_j$
to that of
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-8}
y_{\varepsilon\lambda'j+c}^{\lambda'},
 \qquad \varepsilon=1\text{ if }\sigma=1,
 \quad\varepsilon=-1\text{ otherwise},
\end{equation}
with subscripts modulo three and a common offset $c$.
For the GT factor this follows directly from
$x\mapsto x^{\lambda'}$, $y\mapsto f_{g'}^{-1}y^{\lambda'}f_{g'}$;
the interchange of $0,\infty$ lifts to $t\mapsto1/t$ and
reflects the three collision points, and an inner correction
adds a common offset. Once the subscript in \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-8} has been
chosen, its conjugating element is in $\widehat H_3$, hence
is pure upstairs.
The preceding three abelian tests therefore give
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-9}
v_j=\lambda'v_{\varepsilon\lambda'j+c}
 \quad(j=0,1,2),\qquad
 \lambda'=1,\quad c=0,\quad\varepsilon=1.
\end{equation}
Thus $\sigma=1$. Moreover the two-orbit quotient
automorphism has the form
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-10}
\delta_2=\operatorname{Ad}(a)\phi_{g'},
                  \qquad a\in\widehat H_3,
\end{equation}
because its common offset is now the image of $a$ in $C_3$.

Forget all but $0,\infty,1,t$ upstairs. The resulting map
on \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-7} is exactly the standard cyclic-cover filling
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-11}
d_3:\widehat H_3\longrightarrow\widehat F(x,y),
 \qquad X\mapsto x,\quad y_0\mapsto y,
 \quad y_1,y_2\mapsto1.
\end{equation}
The exact $(K_3)$ identity says
$d_3(f_{g'})=y^{c_3(g')}f_{g'}$. In the automorphism formula
this extra power commutes with $y$, so
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-12}
d_3\phi_{g'}|_{\widehat H_3}=\phi_{g'}d_3.
\end{equation}
For clarity, \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-12} is checked on the four free generators:
on $X$ both sides give $x$; on $y_0$ both give
$f_{g'}^{-1}yf_{g'}$; and on $y_j$ for $j=1,2$ use
\[
 \phi_{g'}(y_j)=(x^j f_{g'}^{-1}x^{-j})\,y_j\,
                         (x^j f_{g'}x^{-j}),
\]
whose image under $d_3$ is one. The conjugating factors
belong to $H_3$ because $f_{g'}$ is a commutator.
Equation \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-10} now contributes the inner automorphism
$\operatorname{Ad}(d_3(a))$ in the target. Thus
\eqref{eq-aq-cubic-nonabelian-cubic-normalizer-10}--\eqref{eq-aq-cubic-nonabelian-cubic-normalizer-12} make the induced outer action downstairs
equal to that of $g'$. On the other hand, the ambient
forgetting compatibility and \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-5} make it the action of $g$,
possibly composed with the transposition of the chosen
labels $0,\infty$. That permutation is a single transposition on the
four chosen labels: the two free labels are individually
fixed. It is not a double transposition in the Klein four
kernel of the four-point permutation action. Equivalently,
in the coordinate $t$ it is $t\mapsto1/t$, which exchanges
the peripheral classes at zero and infinity. Both GT
factors and all pure inner corrections preserve the three
peripheral classes individually. The branch transposition
is therefore absent. Thus $e$ is pure and $g'=g$.

For completeness, the usual GT embedding into the outer
automorphism group of $\widehat F(x,y)$ is injective in this
comparison. An inner conjugation equating two standard
representatives with the same multiplier must centralize
$x$, so is a power of $x$. Comparing the conjugators of
$y$ and then taking their exponent sums makes that power
and the possible power of $y$ zero; the two commutator
parameters are equal.

\begin{lemma}[The other cubic filling]\label{lem-aq-cubic-nonabelian-cubic-branch-filling}
Let $g=(1,f_g)\in\widehat{\mathrm{GT}}$.
Fill the punctures $0,\infty$ in the threefold cyclic cover
$\mathbb P^1_t\setminus\{0,\infty,1,\omega,\omega^2\}$.
The restriction of the standard action $\phi_g$ on the
base group, followed by this filling, induces on
$\pi_1(\mathbb P^1_t\setminus\{1,\omega,\omega^2\})$
the outer class of the same $g$.
\end{lemma}
\begin{proof}
Retain the three points $1,\omega,\omega^2$ of the first
orbit and the chosen point $t$ of the second, forgetting
$0,\infty$ and the other two points of the second orbit.
On $\mathcal N_2^0=H_3$ this is precisely the displayed branch
filling. The parameter comparison above gives
$\delta_2=\operatorname{Ad}(a)\phi_g$ with
$a\in\widehat H_3$, and the correction $e$ is pure.
Both corrections therefore become inner automorphisms in
the target four-point group. Ambient forgetting supplies
the standard outer action of $g$ there, proving the claim.
\end{proof}

\subsection{The exact cubic conjugator}

Let $\Gamma=\widehat{C_2*C_3}$ be the modular quotient of
the signed braid group on $u,v$, and put $r=uv$,
$a=u^2$, $b=v^2$. The subgroup $\mathcal E=\langle r,a\rangle$
has presentation
\[
 \mathcal E=\langle r,a\mid r^3=(ra)^3=1\rangle
       \cong C_3\amalg C_3.
\]
Its index-three subgroup $F=\langle a,b\rangle$ is free;
conjugation by $r$ cyclically permutes $a,b,(ab)^{-1}$.
It is the filled cover in Lemma~\ref{lem-aq-cubic-nonabelian-cubic-branch-filling},
with $x\mapsto r$, $y\mapsto a$. These choices fix the
orientation and the order of the three peripheral loops.
The signs can also be seen directly. Send the distinguished
point $t$ of $\{1,\omega,\omega^2,t\}$ to infinity and make an
affine change of coordinates. The three moving points become
\[
 Z_i(t)=\omega^{2i}+t\omega^i\quad(0\leq i<3),
 \qquad Z^3-3tZ-(1+t^3)=0.
\]
A positive loop of $w=t^3$ around zero ends at $\omega t$;
the endpoint configuration is $\omega^2$ times the initial
one. Closing by a positive one-third rotation gives $uv=r$.
At $w=1$, the difference
$Z_1(t)-Z_2(t)=(\omega^2-\omega)(1-t)$ makes a positive
full turn, giving $u^2=a$. A full-rotation ambiguity is central
and disappears in the modular quotient.

\begin{proposition}\label{prop-aq-cubic-nonabelian-normalized-HF1-from-normalizer}
For every $g=(1,f_g)\in\widehat{\mathrm{GT}}$ with
$\rho_3(g)=0$, its pure cubic conjugator satisfies
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-13}
\boxed{\quad A_g(u^2,v^2)^{-1}=f_g(u^2,uv)\quad}
\end{equation}
in the full signed profinite braid group.
\end{proposition}
\begin{proof}
The standard action $\phi_g$ descends to $\mathcal E$: it preserves
the two finite peripheral relations because it sends each
peripheral generator to a conjugate of itself. Denote this
action by $\psi$. Put $H_g=f_g(a,r)$. The two-cycle relation
gives
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-14}
\psi(r)=r,\qquad\psi(a)=H_g aH_g^{-1}.
\end{equation}
The braid action $\Phi_g$ preserves $\mathcal E$ and has
$\Phi_g(a)=a$, $\Phi_g(r)=A_g rA_g^{-1}$.
Lemma~\ref{lem-aq-cubic-nonabelian-cubic-branch-filling} says that on the open
free subgroup $F$ one has
\begin{equation}\label{eq-aq-cubic-nonabelian-cubic-normalizer-15}
\psi|_F=\operatorname{Ad}(k)\Phi_g|_F
                  \quad\text{for some }k\in F.
\end{equation}
The inner correction is in $F$, since the target four-point
group is pure and all corrections in the preceding lemma
were pure. Two automorphisms of $\mathcal E$ agreeing on $F$ agree
everywhere: their quotient fixes $F$ pointwise, and comparison
of conjugation on $F$ shows that its discrepancy at every
element centralizes $F$, whose centralizer is trivial.
Thus \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-15} holds on $\mathcal E$.

Applying it to $r$ gives $kA_g\in C_\mathcal E(r)=\langle r\rangle$.
Since $k,A_g\in F$ and $F\cap\langle r\rangle=1$, this
forces $k=A_g^{-1}$. Applying \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-15} to $a$ now gives
$A_gH_g\in C_F(a)=\overline{\langle a\rangle}$.
Write $A_gH_g=a^t$ with $t\in\widehat{\mathbb Z}$.

The factor $A_g$ has abelianization zero. We verify the
frame identity used here. On $F$, let $R=\operatorname{Ad}(r)$
and $\vartheta=\operatorname{Ad}(uvu)$; thus
$\operatorname{Ad}(u)=R^{-1}\vartheta$.
The two-cycle gives $\vartheta(f_g)=f_g^{-1}$ and the
three-cycle gives $R^2(f_g)R(f_g)f_g=1$. Hence
\[
 \Phi_g(r)=u f_g^{-1}v f_g
   =R^2(f_g)R(f_g)r=f_g^{-1}r.
\]
Comparison with $\Phi_g(r)=A_grA_g^{-1}$ proves
$f_g=R(A_g)A_g^{-1}$. On $F^{\rm ab}$
the order-three rotation minus the identity has determinant
three, and multiplication by three on $\widehat{\mathbb Z}$
is injective, so that rotation has no fixed vector.
Write the class of $f_g(x,y)$ in the full Schreier
abelianization of $H_3$ as
\[
 (0,\psi_0,\psi_1,\psi_2),\qquad
 \psi_0+\psi_1+\psi_2=0.
\]
The first coordinate and the displayed sum vanish because
$f_g$ is a commutator.
In the NS coordinates fixed throughout this paper,
$\rho_3(g)=\psi_0$. To specify the transport, write $C=(-1,1)$
and $J(x)=x^{-1}$, $J(y)=y^{-1}$. The change from Ihara's
embedding to the NS embedding is
$j_{\rm NS}(\sigma)=Cj_I(\sigma)C$
\cite[\S2, immediately after (2.1), pp.~510--511]{NS2000}.
On the index-three Schreier abelianization it sends
$[y_j]$ to $-[y_{-j}]$, so its zero coefficient changes
from $\psi_0^I$ to $-\psi_0^I$. Ihara's positive-root
cocycle is $-\psi_0^I$
\cite[\S2.2, p.~100]{Furusho2003}.
Thus the transported coordinate is exactly $\rho_3=\psi_0$.
In particular the current hypothesis $\rho_3(g)=0$
means $\psi_0=0$.
Branch filling sends $y_0,y_1,y_2$ to $a,b,(ab)^{-1}$.
The two-cycle relation therefore gives
\[
 [H_g]=(-\psi_0+\psi_2,-\psi_1+\psi_2)=(t,0).
\]
The second coordinate gives $\psi_1=\psi_2$, while
$\rho_3(g)=0$ gives $\psi_0=0$. Their sum is zero and
multiplication by two on $\widehat{\mathbb Z}$ is injective;
hence all three coordinates vanish and $t=0$.
This proves \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-13} in
the modular quotient.

Finally both sides of \eqref{eq-aq-cubic-nonabelian-cubic-normalizer-13} have exponent sum zero in the
signed braid group: $A_g\in F'$ and $f_g$ is a commutator
word. The kernel of the modular quotient is generated
topologically by $(uv)^3$, whose exponent sum is six.
Multiplication by six on $\widehat{\mathbb Z}$ is injective,
so the possible central discrepancy is zero. This proves
the signed identity exactly.
\end{proof}

In the modular quotient the identity also gives the explicit
normalized cubic relation
\[
 f_g(a,b)=f_g(r,b)f_g(r,a)^{-1}.
\]
Indeed $f_g(a,b)=\operatorname{Ad}(r)(A_g)A_g^{-1}$ and
$\operatorname{Ad}(r)(a)=b$. Substituting
$A_g^{-1}=f_g(a,r)$ and using the two-cycle identity proves
the displayed formula. Its inverse is equation~(3.10) of
\cite[p.~667]{Schneps2006Special}; that source derives it on
$\widehat{\mathrm{GS}}^1_{0,0}$ by forgetting two strands.

\section{The joint radical and complete CM quotient}
\label{sec-aq-radical-cm-compatibility}

The radical quotient and the product of the two elliptic quotients
have a concrete common arithmetic field. We compute this field,
identify the resulting crossed compatibility map on $G$, and remove
its exceptional coordinates at two and three by the actual signed
frames. The remaining condition is a pair of finite residue tests at
each coefficient prime at least five.

Put
\[
 k=\Q^{\rm ab}=\Q(\mu_\infty),\quad
 K_3=\Q(\sqrt{-3}),\quad K_4=\Q(i),\quad
 F_{12}=K_3K_4,
\]
\[
 L_{\rm rad}=k(q^{1/n}:q\text{ prime},\ n\ge1),\qquad
 L_{\rm CM}=K_3^{\rm ab}K_4^{\rm ab}.
\]
All rational radicals are the positive real choices. Recall that
the maps proved earlier give
\[
 G/D\simeq\Gal(L_{\rm rad}/\Q),\qquad
 G/C_{\rm CM}\simeq\Gal(L_{\rm CM}/\Q),\qquad
 G=DH=C_{\rm CM}H.
\]
Both identifications are induced by the actual arithmetic inclusion.

\subsection{The common field}

\begin{theorem}\label{thm-aq-radical-cm-intersection}
One has
\begin{equation}
 L_{\rm rad}\cap L_{\rm CM}
 =L_{\rm rad}\cap F_{12}^{\rm ab}
 =I:=k(q^{1/12}:q\text{ prime},2^{1/8},3^{1/8}).
 \label{eq-aq-radical-cm-intersection}
\end{equation}
In the positive radical coordinates,
\begin{equation}
 C:=\Gal(I/k)
   \simeq(\Z/12)_{\{2,3\}}^2
          \times\prod_{q\ne2,3}\Z/6.
 \label{eq-aq-radical-cm-common-group}
\end{equation}
The coordinates are $\rho_q/2$ modulo the indicated orders.
Conjugation on $C$ is multiplication by the cyclotomic character.
\end{theorem}
\begin{proof}
Use the already proved simultaneous affine quotient
\[
 A_{\rm rad}
  =\{(u,(t_q)_q):t_q\bmod2=\epsilon_q(u)\},\qquad
 (u,t)(v,s)=(uv,t+us),
\]
where $\epsilon_q$ is the character of $\Q(\sqrt q)$.
The subgroup over $k$ is $T=\prod_q2\Zh$.
Let $A_{12}$ be the inverse image of
$U_{12}=\{u:u\equiv1\pmod{12}\}$ and let
$C_{12}=\overline{[A_{12},A_{12}]}$. Direct multiplication gives
\begin{equation}
 [(u,t),(v,s)]=(1,(1-v)t+(u-1)s).
 \label{eq-aq-radical-cm-commutator}
\end{equation}
We will prove the simultaneous equality
\begin{equation}
 C_{12}=(24\Zh)_{\{2,3\}}^2
                     \times\prod_{q\ne2,3}12\Zh.
 \label{eq-aq-radical-cm-derived}
\end{equation}
Here $q$ indexes rational radicals, whereas the local coefficient
prime in the next calculation is denoted $\ell$.

A closed subgroup of the profinite abelian group $T$ is stable
under $\Zh$-multiplication, by approximation by integers.
Its coefficient-prime projections are therefore realized by
the idempotents of $\Zh$. Commuting a multiplier lift with
a translation gives $(u-1)T$. For $\ell\ge5$ choose $u_\ell=2$
and all other local components one. This gives
$C_{12,\ell}=\prod_q\Z_\ell$.
For $\ell=3$ the choice $u_3=4$ gives $\prod_q3\Z_3$,
and \eqref{eq-aq-radical-cm-commutator} gives the reverse
inclusion. At $\ell=2$, $u_2=5$ supplies $\prod_q8\Z_2$.

For $u\in U_{12}$ the value $(u_2-1)/4\bmod2$ is
$\epsilon_2(u)$, whereas $\epsilon_3(u)=0$ since
$\sqrt3\in F_{12}$. Modulo eight the $q$-coordinate of
\eqref{eq-aq-radical-cm-commutator} is
\[
 4\bigl(\epsilon_2(u)\epsilon_q(v)
              -\epsilon_2(v)\epsilon_q(u)\bigr).
\]
It is zero at $q=2,3$. For the reverse inclusion in all other
coordinates at once, the characters
$\epsilon_q|_{U_{12}}$, $q\ne3$, are jointly independent.
A finite relation would say that a positive squarefree
product of those primes has its quadratic field in $F_{12}$.
The three quadratic subfields of $F_{12}$ have squareclasses
$-1,-3,3$, so no such relation exists. Finite evaluation
surjectivity and compactness give surjectivity onto the full
product of their $\F_2$ values.

Choose $u$ with $\epsilon_2(u)=1$. For any family
$(b_q)_{q\ne2,3}$ choose $v$ with $\epsilon_2(v)=0$ and
$\epsilon_q(v)=b_q$. The displayed commutator has exactly
the family $4b_q$ modulo eight. Together with $\prod_q8\Z_2$
this proves
\[
 C_{12,2}=(8\Z_2)_{\{2,3\}}^2
                      \times\prod_{q\ne2,3}4\Z_2.
\]
The coefficient-prime decompositions give
\eqref{eq-aq-radical-cm-derived}; no independence of projections
has been substituted for the simultaneous image calculation.

Its fixed field is $L_{\rm rad}\cap F_{12}^{\rm ab}$.
The two exceptional coordinates fix the twenty-fourth roots
of $2,3$, and the other coordinates fix the twelfth roots.
The equality $q^{1/24}=q^{1/8}/q^{1/12}$ identifies this
field with $I$. Dividing the translation coordinates by two
gives \eqref{eq-aq-radical-cm-common-group} and its conjugation
action.

Each $K_j^{\rm ab}/F_{12}$ is abelian, so
$L_{\rm CM}\subset F_{12}^{\rm ab}$. To prove the opposite
inclusion for the proposed common field, rational cube roots
belong to $K_3^{\rm ab}$ and rational fourth roots belong to
$K_4^{\rm ab}$. Let $\alpha=2^{1/8}$. The field
$\Q(i,\alpha)$ contains $\zeta_8=(1+i)/\alpha^4$ and is
the splitting field of $X^8-2$. Its automorphisms fixing $i$
are indexed by $a\bmod8$, with
\[
 \alpha\longmapsto\zeta_8^a\alpha,\qquad
 \zeta_8\longmapsto\zeta_8^{1+4a}.
\]
Their composition has index $a+b+4ab$, a commutative law.
Thus $2^{1/8}\in K_4^{\rm ab}$.

For the other eighth root put $v=(2+\sqrt3)^{1/4}$.
The field $\Q(i,v)$ contains $F_{12}$ and all the conjugates
$i^av^{\pm1}$. Its automorphisms fixing $\sqrt{-3}$ have
the form
\[
 i\longmapsto i^\varepsilon,\qquad
 v\longmapsto i^av^\varepsilon.
\]
Composition sends $(a,\varepsilon),(b,\eta)$ to
$(a\eta+\varepsilon b,\varepsilon\eta)$, again commutatively.
Consequently $v\in K_3^{\rm ab}$.
On $E_4:y^2=x^3-x$, choose a three-torsion point with
$x^2=1+2\sqrt3/3$. Its ordinate satisfies
\[
 y^4=\frac49\sqrt3(2+\sqrt3).
\]
The complete Tate image over $K_4$ commutes with the rank-one
CM action, so $y\in K_4^{\rm ab}$
\cite[Proposition~12.13, p.~119]{MilneMF110}.
The element
\begin{equation}
                    z=\frac{y}{\sqrt{2/3}\,v}
 \label{eq-aq-radical-cm-eighth-three}
\end{equation}
has $z^4=\sqrt3$ and $z^8=3$. Since $k$ contains $\mu_8$,
this proves $3^{1/8}\in L_{\rm CM}$ and completes the proof.
\end{proof}

\begin{proposition}\label{prop-aq-radical-cm-gate}
Restrict the two actual arithmetic quotient maps to $I$, obtaining
$a,b:G\to A_I=\Gal(I/\Q)$. Then
\[
 d(g)=a(g)b(g)^{-1}\in C
\]
is continuous and satisfies
\begin{equation}
 d(gh)=d(g)+\lambda_gd(h),\qquad d|_H=0.
 \label{eq-aq-radical-cm-defect}
\end{equation}
The equality $d=0$ is equivalent both to equality of the joint
radical--CM images of $G$ and $H$, and to
$G=(D\cap C_{\rm CM})H$.
For $g\in M$, its $q$-coordinate is exactly
\[
 d_q(g)=\rho_q(g)/2-\eta_q(g)\pmod{n_q},\qquad
 n_2=n_3=12,\quad n_q=6\ (q\ne2,3),
\]
where $\eta_q$ is the restriction of the CM quotient to the
coordinate in \eqref{eq-aq-radical-cm-common-group}.
\end{proposition}
\begin{proof}
Both maps agree on $H$ and on the cyclotomic quotient.
Write $a(g)=d(g)b(g)$. Their multiplication and the
cyclotomic action on $C$ give
\eqref{eq-aq-radical-cm-defect}. The joint arithmetic image is
the actual fiber product
$A_{\rm rad}\times_{A_I}A_{\rm CM}$, by
Theorem~\ref{thm-aq-radical-cm-intersection}.
The joint image of $G$ contains it. It is contained in it
exactly when $a=b$. Taking the common kernel gives the
factorization assertion. The coordinate formula follows
from the positive-root affine coordinates; it introduces
no new choice of Kummer sign.
\end{proof}

\subsection{The complete coordinate of two}

\begin{lemma}\label{lem-aq-gaussian-two-division}
For $n=2,4,8$, the extension $\Q(i,2^{1/n})/K_4$ is cyclic
of degree $n$ and has conductor $(1+i)^4,(1+i)^6,(1+i)^8$,
respectively. Moreover
\[
 k(E_4[8])=k(2^{1/4}),\qquad
 k(E_4[16])=k(2^{1/8}).
\]
\end{lemma}
\begin{proof}
For $n=2,4$ the required roots of unity already lie in $K_4$.
For $n=8$ the commutative automorphism law just proved is
cyclic: the index $1$ has successive powers
$1,6,7,4,5,2,3,0$. The degree is $n$, since $X^n-2$
is Eisenstein over $\Q$ and $\Q(2^{1/n})$ is real.

Here is an explicit discriminant calculation. Write $n=2^r$,
$\alpha=2^{1/n}$, and $F_n=\Q(\alpha)$.
At two, $\alpha$ is a uniformizer in a totally ramified
extension; thus its Eisenstein polynomial generates the
integer ring. Away from two its polynomial discriminant is a
unit. Therefore
\[
 |\operatorname{disc}(F_n/\Q)|=n^n2^{n-1}.
\]
For $n=2,4,8$ use, respectively,
\[
 a_n=1+\alpha,\qquad
 1+\alpha^2+\alpha^3,\qquad
 1+\alpha^4+\alpha^6+\alpha^7.
\]
With $v(\alpha)=1$, expansion gives
$v(a_n^2+1)=2n-1$. The element
$b_n=(i+a_n)/\alpha^{n-1}$ satisfies
\[
 b_n^2-a_n\alpha b_n+
                  \frac{a_n^2+1}{\alpha^{2n-2}}=0.
\]
This is Eisenstein quadratic. Its discriminant has valuation
two, since the valuations of the two terms in that
discriminant are $2$ and $2n+1$.
The discriminant tower formula now gives
\[
 \operatorname{disc}(\Q(i,\alpha)/K_4)=(1+i)^{2nr}.
\]
If $c_n$ is the conductor exponent of a faithful character,
the conductor--discriminant formula
\cite[V, Theorem~3.27 and Remark~3.28]{MilneCFT} gives
\[
 c_2=4,\qquad c_2+2c_4=16,\qquad
 c_2+2c_4+4c_8=48.
\]
This proves $(c_2,c_4,c_8)=(4,6,8)$.
The torsion reciprocity theorem
\cite[Theorem~12.27, p.~124]{MilneMF110}
places the ray fields of moduli $(8)$ and $(16)$ in
$K_4(E_4[8])$ and $K_4(E_4[16])$, so the asserted
radical extensions are contained there.

To compare degrees over $k$, use the full arithmetic image
$N_{4,2}(4)$. Write its elements as $1+4s+4ti$.
The norm equation is $s+2(s^2+t^2)=0$, which implies
$s\equiv2t\pmod4$. Thus modulo sixteen
\[
 w\equiv1+8t+4ti.
\]
Every $t\bmod4$ occurs, as shown by
$(1+2ti)/(1-2ti)$. The image modulo sixteen has order four,
and that modulo eight has order two.
The two radical degrees over $k$ are respectively four and
two by the exact Kummer quotient. The inclusions therefore
are equalities.
\end{proof}

\begin{theorem}\label{thm-aq-complete-two-coordinate}
There is a homomorphism
$\nu_{2,\rm CM}:N_3(4)\times N_4(4)\to\Z/12$
with the following exact arithmetic normalization:
\[
 \nu_{2,\rm CM}(T_\sigma,W_\sigma)
        =\rho_2(\sigma)/2\pmod{12}\qquad(\sigma\in H\cap M).
\]
It satisfies the same formula for every $g\in M$.
Consequently $d_2=0$ on $G$.
\end{theorem}
\begin{proof}
First define $\nu_2:N_4(4)\to\Z/4$ by
Lemma~\ref{lem-aq-gaussian-two-division}: arithmetically it is
the action on $2^{1/8}$, with even Kummer exponent divided by
two. Its kernel is $w_2\equiv1\pmod{16}$.

For $g\in N$ the harmonic word $\beta_g$ belongs to
$\gamma_3F$. Indeed the multiplier-one three-cycle makes
the degree-two coefficient of $f_g$ zero: three times that
coefficient is zero in the torsion-free group $\Zh$.
The frame already belongs to $F'$, and
$f_g=\theta(\beta_g)\beta_g^{-1}$ makes twice its degree-two
coefficient zero. Thus that coefficient is also zero.
Modulo sixteen,
\[
 [U^2,L^2]=
 \begin{pmatrix}13&8\\8&5\end{pmatrix}=C_0,\qquad
 C_0^2=9I,\quad C_0^4=I.
\]
This commutator centralizes both generators. Their entire
commutator subgroup is therefore the central group
$\langle C_0\rangle$, and $q_{16}(\gamma_3F)=1$.
Since $D_g=I$ on $N$, we obtain
\begin{equation}
                       W_{g,2}\equiv I\pmod{16}
                       \qquad(g\in N).
 \label{eq-aq-harmonic-mod-sixteen}
\end{equation}
Matching the Kummer coordinate of any $g\in M$ by an
element of $H\cap M$ gives $M=N(H\cap M)$. The frame
homomorphism then proves
$\nu_2(W_g)=\rho_2(g)/2\bmod4$.

For the cubic component, first note $A_g\in F'$ for every
$g\in M$. In $\Gamma/F'$ the identity
$\Phi_g(s)\Phi_g(r)=sr$ gives
\[
 (1-s)[\beta_g]+s(1-r)[A_g]=0.
\]
The first term is zero because
$[\beta_g]=-\rho_2(g)([x]+[y])$ and $s$ interchanges $x,y$.
The action of $r$ on $F^{\rm ab}$ is
$\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)$.
The determinant of $1-r$ is three, so the adjugate identity
and torsion-freeness make $1-r$ injective. Hence $[A_g]=0$.

The abelianization of $\mathrm{SL}_2(\F_3)$ is $\Z/3$,
with quotient $\ell(U)=\ell(L)=1$. Its derived subgroup is
the quaternion group generated by $S$ and $USU^{-1}$:
these elements square to $-I$, anticommute, and are
cyclically permuted by conjugation by $U$. Their commutators
with $U$ generate that quaternion group.
In particular $\ell(R)=2$. The centralizer of $R$ is
$\{\pm R^j:j\in\Z/3\}$; define $j_3(t)=j$ on this reduction.
Since $A_g\in F'$ and $D_g$ has upper entry $8\rho_2(g)$,
\[
 2j_3(T_g)=\ell(T_g)=8\rho_2(g)=2\rho_2(g)\pmod3.
\]
Thus $j_3(T_g)=\rho_2(g)\bmod3$.
The three-division polynomial of $E_3$ is $3X(X^3+4)$;
its other ordinates have square $-3$. Hence
$k(E_3[3])=k(2^{1/3})$. The signed Tate correction is a
central sign, killed by $j_3$, so this is precisely its
positive Kummer exponent on arithmetic elements.

Define $\nu_{2,\rm CM}$ by the two congruences
\[
 \nu_{2,\rm CM}(t,w)\equiv\nu_2(w)\pmod4,\qquad
 \nu_{2,\rm CM}(t,w)\equiv2j_3(t)\pmod3.
\]
The Chinese remainder theorem proves the claimed formula.
It is the action on $k(2^{1/24})$, since the eighth and
cubic radical fields have coprime degrees four and three
over $k$. Thus $d_2=0$ on $M$. Matching an arbitrary
multiplier by an arithmetic element in
\eqref{eq-aq-radical-cm-defect} proves the assertion on $G$.
\end{proof}

\subsection{The exceptional eighth root of three}

\begin{lemma}\label{lem-aq-cubic-eight-field}
Put $\alpha=3^{1/4}$ and $v=(2+\sqrt3)^{1/4}$. Then
\[
 k(E_3[8])=k(\alpha,v),\qquad [k(\alpha,v):k]=4.
\]
The scalar automorphism $[-1]$ fixes $v$. If
$T_{\sigma,2}\equiv(1+4\tau(\sigma))I\bmod8$ for
$\sigma\in H\cap M$, then
$\sigma(v)/v=(-1)^{\tau(\sigma)}$.
\end{lemma}
\begin{proof}
Write the two-torsion abscissae as $e_j=-\omega^j$.
The non-two-torsion abscissae in $E_3[4]$ are
$\omega^j(-1\pm\sqrt3)$, and
$k(E_3[4])=k(\alpha)$ by \eqref{eq-aq-cm-cubic-four-division}.
For a point $P$, its halves are defined by the square roots
of $x_P-e_j$ with the usual prescribed product $-y_P$.
Both directions of this criterion follow from the addition
law. Explicitly, if $2Q=P$, then
\[
 x_P-e_j=
 \left(
 \frac{(x_Q-e_j)^2-(e_j-e_{j+1})(e_j-e_{j+2})}{2y_Q}
 \right)^2.
\]
For $x_P=-1+\sqrt3$, direct multiplication gives
\[
 \sqrt3-1+\omega=\zeta_{24}^{\,5}\sqrt3\,v^{-2},
 \qquad
 \sqrt{\sqrt3-1+\omega}=\zeta_{48}^{\,5}\alpha/v
\]
up to the square-root sign. This puts $v$ in $k(E_3[8])$.
For the other sign use
$-\sqrt3-1+\omega=\zeta_{24}^{\,11}\sqrt3\,v^2$.
Conjugation and multiplication by roots of unity show that
every needed square root is a root of unity times
$\alpha,\alpha/v$, or $\alpha v$. The halving criterion
therefore proves the reverse inclusion.

We also verify that the two quadratic generators are independent.
Their squares lie in $k$, with
$v^2=(\sqrt6+\sqrt2)/2$.
The real numbers $\alpha,v,v/\alpha$ each have a nonreal
conjugate: reverse $\sqrt3$ for $\alpha$, and reverse
$\sqrt2$ while fixing $\sqrt3$ for the other two squared
expressions. These base-field automorphisms extend to the
algebraic closure and negate the indicated positive squares.
A real element of an abelian extension of $\Q$ has only
real conjugates. None of the three numbers lies in $k$,
so the degree is four.

Under $[-1]$, the four-torsion ordinate changes sign, so
$\alpha$ changes sign. The square root recovered in the
displayed duplication formula also changes sign. Their
quotient $v$ is fixed. The norm-one cubic units modulo
eight which are one modulo two are exactly the four
scalar classes $1,3,5,7$. The scalar $5$ is the nontrivial
automorphism fixing $E_3[4]$ and hence reverses $v$.
The sign correction from the Tate action to $T$ fixes $v$,
and its normalized image is $\{I,5I\}$ modulo eight.
This proves the final statement.
\end{proof}

\begin{lemma}\label{lem-aq-finite-frame-interchange}
Let $X=U^2\bmod8$ and
$P=\langle X,R\bmod8\rangle\subset\mathrm{SL}_2(\Z/8)$.
There is a surjection
\[
 \kappa:P\longrightarrow\mathrm{SL}_2(\F_3),\qquad
 X\longmapsto-S,\quad R\longmapsto U,\quad5I\longmapsto-I.
\]
Its source has order $192$ and its kernel has order eight.
For every two-cycle commutator word $f$,
$\kappa(f(X,R))=f(U,S)^{-1}$.
\end{lemma}
\begin{proof}
Put $Y=L^2$, $C_0=5I$, $Z_0=-I$ modulo eight.
The matrices satisfy
\[
 [X,Y]=C_0,\quad X^4=Y^4=C_0^2=Z_0^2=1,
\]
and $X^2,Y^2,C_0,Z_0$ are central in
$N_0=\langle X,Y,Z_0\rangle$.
Its $64$ forms $X^aY^bC_0^eZ_0^d$
($0\le a,b<4$, $e,d\in\{0,1\}$) are distinct:
the off-diagonal entries force $a=b=0$ for an identity,
and then $5^e7^d=1\bmod8$ forces $e=d=0$.
Thus these relations present $N_0$.
Conjugation by $R$ sends
\[
 X\longmapsto Y,\qquad
 Y\longmapsto Z_0(XY)^{-1},\qquad
 C_0\longmapsto C_0,\quad Z_0\longmapsto Z_0.
\]
It has order three and is detected modulo two.
Also $Y=RXR^{-1}$ and $Z_0=(RYR^{-1})XY$.
Hence $P=N_0\rtimes\langle R\rangle$, of order $192$.

In $\mathrm{SL}_2(\F_3)$ put
$i_0=-S$, $t_0=U$, and
$j_0=t_0i_0t_0^{-1}
=\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)$.
Then $i_0^2=j_0^2=[i_0,j_0]=-I$ and
$t_0j_0t_0^{-1}=i_0j_0$.
The assignments $X\mapsto i_0$, $Y\mapsto j_0$,
$C_0,Z_0\mapsto-I$ respect the presentation of $N_0$
and its order-three action. They extend with $R\mapsto t_0$
to the asserted surjection onto $Q_8\rtimes C_3$.
The kernel order follows. Finally a central sign in an input
does not affect a commutator word. Thus
$\kappa(f(X,R))=f(S,U)=f(U,S)^{-1}$.
\end{proof}

\begin{theorem}\label{thm-aq-eighth-three-compatibility}
For $g\in D$, write
\[
 W_{g,3}\bmod3=(-I)^{w(g)},\qquad
 T_{g,2}\bmod8=(1+4\tau(g))I.
\]
Then $w(g)=\tau(g)$. The modulo-four coordinate
$d_3\bmod4$ of the common radical--CM field is zero on $G$.
\end{theorem}
\begin{proof}
The first sign is defined because
$\epsilon_4(W_g)=\psi_3(g)=0$ on $D$; the second is defined
by the local norm-one calculation on $N_3(4)$.
We first identify a common finite word sign.
In the degree-three cyclic cover the coefficients of $f_g$
at $y_j=x^jyx^{-j}$ are
$(\rho_3,-\rho_3/2,-\rho_3/2)$.
All vanish on $D$. With $[f_g]=R_g(X,Y)[x,y]$, this gives
\[
 (\omega-1)R_g(\omega,1)=0,\qquad
 R_g(1,\omega)=R_g(\omega,1)=0.
\]
At coefficient two, $\omega-1$ is a unit.
The quotient of $\mathrm{SL}_2(\F_3)$ by its center is
$\F_4\rtimes C_3$. There $S$ acts trivially on the
translation subgroup and $U$ acts by $\omega$ or its
inverse. The Alexander formula consequently makes
$f_g(S,U)$ trivial in this quotient. Duality gives
\[
                     f_g(U,S)=(-I)^{\eta(g)}
\]
for a well-defined sign.

Let $J=\operatorname{diag}(-1,1)$ over $\F_3$.
Then $JUJ^{-1}=U^2$ and $JSJ^{-1}=-S$.
Central signs do not change a commutator-word evaluation,
so $f_g(U^2,S)=(-I)^{\eta(g)}$.
Theorem~\ref{thm-aq-harmonic-word} identifies this with
$q_3(\beta_g)^{-1}=(-I)^{w(g)}$.
The normalized cubic identity
of Proposition~\ref{prop-aq-cubic-nonabelian-normalized-HF1-from-normalizer}
gives
$q_8(A_g)^{-1}=f_g(U^2,-R)=f_g(X,R)$.
Applying Lemma~\ref{lem-aq-finite-frame-interchange} identifies
its image both with $(-I)^{\tau(g)}$ and with
$f_g(U,S)^{-1}=(-I)^{\eta(g)}$. Hence $w=\eta=\tau$.

We verify which field coordinate this equality removes.
The element $z$ of \eqref{eq-aq-radical-cm-eighth-three}
is an eighth root of three. Choose $\sigma\in H\cap M$
with $T_\sigma=T_g$ and $W_\sigma=W_g$, using the proved
complete arithmetic image of the pair. Then $b(g)$ is
the restriction of this $\sigma$ to $I$. Its action on the
numerator $y$ is $(-1)^{w(g)}$, because $W=\varrho_4$ and
$y$ is an ordinate of $E_4[3]$. Its action on the denominator
factor $v$ is $(-1)^{\tau(g)}$ by
Lemma~\ref{lem-aq-cubic-eight-field}; the scalar sign used
to correct the cubic Tate action fixes $v$.
It fixes $\sqrt{2/3}\in k$. Consequently $b(g)$ fixes $z$
by $w=\tau$. The radical restriction also fixes $z$, since
$g\in D$. This proves $d_3\bmod4=0$ on $D$.
Since $G=DH$ and $d|_H=0$,
the crossed identity \eqref{eq-aq-radical-cm-defect} extends
this vanishing to all of $G$.
\end{proof}

\subsection{The exact remaining tame condition}

\begin{lemma}\label{lem-aq-cm-low-exponent-fields}
The maximal exponent-three subextension of $K_3^{\rm ab}/k$
is $k(q^{1/3}:q\text{ prime})$. The maximal elementary-two
subextension of $K_4^{\rm ab}/k$ is
$k(q^{1/4}:q\text{ prime})$.
\end{lemma}
\begin{proof}
Let $A_3=\Gal(K_3^{\rm ab}/K_3)$, with complex conjugation
acting by $c$. The closed derived subgroup of
$A_3\rtimes\langle c\rangle$ is $(c-1)A_3
=\Gal(K_3^{\rm ab}/k)$. On its pro-three part the
idempotents $(1\pm c)/2$ apply. Every cubic character of
the minus part therefore extends to $A_3$, with $c$
acting by inversion on its quotient.
Kummer theory represents it by a conjugation-fixed class
$[\alpha]\in K_3^\times/(K_3^\times)^3$, since conjugation
already inverts $\mu_3$. Its norm has class $[\alpha]^2$;
the square of that norm recovers $[\alpha]$ in this
exponent-three group. Thus its class comes from $\Q$.
Conversely every rational cube root gives such an extension.
Continuous character separation proves the first assertion.

For $K_4$, class number one and the primary-unit representatives
give
\[
 \Gal(K_4^{\rm ab}/K_4)
 \simeq\{u\in\widehat O_4^\times:
                       u_2\equiv1\pmod{(1+i)^3}\}.
\]
Its derived image over $\Q$ is $N_4(4)$.
The two-component has logarithm $4i\Z_2$ and one quadratic
character. Each odd component has one quadratic character,
because its residue norm-one group is cyclic and its
principal kernel is pro-odd.
The character of $2^{1/4}$ is supported at two and is
nontrivial. For an odd $q$, the extension $K_4(q^{1/4})$
is ramified only at two and $q$, and its tame character
at $q$ has order four. On a norm-one element $u/\bar u$
its value is the square of this tame character:
conjugation inverts the Kummer character of the rational
radicand. The local ratio map is onto, so this is precisely
the nontrivial quadratic character at $q$, with a possible
two-component character. These characters, together with
that of $2^{1/4}$, span all finite-support characters of
the product. Character separation proves the second assertion.
\end{proof}

\begin{lemma}\label{lem-aq-wild-three-cube}
For every $g\in D$, the three-adic component of $T_g$ is a
cube in the local norm-one group.
\end{lemma}
\begin{proof}
Put $\pi=\omega-1$ and $z_g=B_g^{\rm ad}(\omega,\omega)$.
The integral cubic comparison gives $T_g=z_g$ or its
quadratic conjugate in an integral order identification,
because $\psi_3(g)=0$. Both are norm one.
The exact degree-three cyclic-cover calculation gives
$\pi R_g(\omega,1)=0$. Multiplication by $\pi$ is injective
in $\Z_3[\omega]$, so $R_g(\omega,1)=0$; symmetry also
gives $R_g(1,\omega)=0$. In addition $R_g(1,1)=0$.
The mixed finite difference in its integral augmentation
power series is divisible by $(X-1)(Y-1)$. Hence
\[
 R_g(\omega,\omega)\in\pi^2\Z_3[\omega],\qquad
 z_g=1+\pi^2R_g(\omega,\omega)\in1+9\Z_3[\omega].
\]
The three-adic logarithm converges on $1+3\Z_3[\omega]$.
The element $\log(z_g)/3$ lies in $3\Z_3[\omega]$ and
has trace zero. Exponentiating gives a norm-one cube root.
Conjugation preserves this property, proving the assertion.
\end{proof}

\begin{theorem}\label{thm-aq-radical-cm-tame-gate}
The actual map $d$ in \eqref{eq-aq-radical-cm-defect} is zero
exactly when, for all $g\in D$ and all primes $\ell\ge5$,
\begin{align}
 \overline{T_{g,\ell}}^{\,(\ell-\chi_{-3}(\ell))/3}&=1,
 \label{eq-aq-tame-cubic-gate}\\
 \overline{W_{g,\ell}}^{\,(\ell-\chi_{-4}(\ell))/2}&=1.
 \label{eq-aq-tame-harmonic-gate}
\end{align}
The bars denote reduction in the corresponding norm-one residue
tori. Through the actual integral comparisons these are precisely
the same tests on $B_{g,\ell}^{\rm ad}(\omega,\omega)$ and
$B_{g,\ell}^{\rm ad}(i,-1)$, respectively.
\end{theorem}
\begin{proof}
Since $G=DH$ and $d|_H=0$, it suffices to test $D$.
On $D$ the radical quotient is trivial over $k$, so the
CM quotient must fix every generator of $I$.
Theorems~\ref{thm-aq-complete-two-coordinate} and
\ref{thm-aq-eighth-three-compatibility} have already dealt
with its exceptional eighth roots.
Lemma~\ref{lem-aq-cm-low-exponent-fields} identifies the
remaining requirements exactly as
$T_g\in N_3(4)^3$ and $W_g\in N_4(4)^2$.

Cubing is bijective on the cubic two-component, which is pro-two,
and Lemma~\ref{lem-aq-wild-three-cube} handles the three-component.
At any $\ell\ge5$, the reduction kernel is pro-$\ell$ and its
norm-one residue group is cyclic of order
$\ell-\chi_{-3}(\ell)$. Its cubes are exactly the kernel
of the power in \eqref{eq-aq-tame-cubic-gate}.
For the harmonic factor, \eqref{eq-aq-harmonic-mod-sixteen}
makes its two-component a square. At three it reduces
to $\{\pm I\}$, the square subgroup of the cyclic order-four
torus. At $\ell\ge5$ the identical local argument gives
\eqref{eq-aq-tame-harmonic-gate}.
Images of powers in these compact products are the products
of their local images, so the local tests impose the full
simultaneous conditions.

The integral cubic comparison on $D$ differs only by
quadratic conjugation, and
Theorem~\ref{thm-aq-harmonic-integral-scalar} gives the harmonic
comparison. Conjugation is inversion in either norm-one torus
and preserves each power test. This proves the final assertion.
\end{proof}

Theorem~\ref{thm-aq-radical-cm-tame-gate} does not establish
the two universal residue identities. It specifies the remaining
map by finite scalar tests and proves the precise equivalence
with the joint factorization in
Proposition~\ref{prop-aq-radical-cm-gate}.

\begin{proposition}\label{prop-aq-harmonic-relative-characters}
For every odd prime $\ell$, let $\theta_{\ell,4}:N\to\F_2$
be the unique quadratic character of the harmonic norm-one
residue torus at $\ell$, evaluated on $W_g$. Then
\[
 \Xi_{\ell,4}(g)=\theta_{\ell,4}(g)+\psi_\ell(g)\qquad(g\in N)
\]
has a unique continuous extension to $G$ which is zero on $H$.
On $D$ it is exactly the square-class test of
$B_{g,\ell}^{\rm ad}(i,-1)$.
\end{proposition}
\begin{proof}
The residue character is invariant under quadratic conjugation.
The full harmonic frame is a matrix representation, and its
conjugation on the Gaussian order is the identity or its
involution. More explicitly its signed relation sends
$S$ to $S^{\lambda_g}$; since $\lambda_g$ is odd, this is
$S$ or $S^{-1}$. Thus $\theta_{\ell,4}$ is $G$-invariant.
The same is already proved for $\psi_\ell$.

The proof of Lemma~\ref{lem-aq-cm-low-exponent-fields}
identifies the arithmetic character of $\ell^{1/4}$
with this local residue character plus a character
supported at two. Equation \eqref{eq-aq-harmonic-mod-sixteen}
kills that two-component on $N\cap H$. The positive
Kummer convention therefore gives
$\theta_{\ell,4}|_{N\cap H}=\rho_\ell/2=\psi_\ell$.
Hence $\Xi_{\ell,4}$ vanishes on $N\cap H$.
The formula $\Xi_{\ell,4}(nh)=\Xi_{\ell,4}(n)$,
using $G=NH$, is well defined and multiplicative by
invariance. Compact descent gives continuity, and the same
factorization gives uniqueness. On $D$, $\psi_\ell=0$;
Theorem~\ref{thm-aq-harmonic-integral-scalar} supplies the
asserted exact beta specialization.
\end{proof}

\section{A full adelic relative character from the order-five frame}
\label{sec-aq-order-five}

The order-five periodic braid gives a second construction of a
cyclotomic scalar, through a normalized symplectic intertwiner.
We compare it with the original cyclic-cover homology action,
including the quadratic twist introduced by normalizing the
first two branch points. All coefficient primes occur in the
comparison.

The earlier explicit arithmetic order-five parameter is
Lochak--Nakamura--Schneps's $k$
\cite[Theorem~1, p.~41; Theorem~A, p.~45]{LNS2004Eigenloci}.
Its underlying periodic braid is related to ours by the
labelled forgetting map
\[
 B_5\longrightarrow\Gamma_{0,6}^{\{\infty\}}
       \longrightarrow\Gamma_{0,[5]},\qquad
 \sigma_j\longmapsto\tau_j,\qquad
 a\longmapsto\vartheta=\tau_1\tau_2\tau_3\tau_4.
\]
The first arrow kills $a^5$ and the second forgets the
fixed point $\infty$ of the rotation. Their chosen
five-cycle is $\vartheta^3$. For multiplier one their
relation (III$'$) is
$f(x_{12},x_{23})=\rho(k)^{-1}k$, with
$\rho=\operatorname{Ad}(\vartheta^3)$; equivalently,
\[
 k^{-1}\vartheta^3k=f(x_{12},x_{23})^{-1}\vartheta^3.
\]
Their Theorem~A computes this arithmetic parameter from
$f$ and specified Kummer cocycles. The construction below
retains the fixed sixth point, lifts its pure conjugator
to $PB_5$ by the coordinate $\ell_{12}$, and applies the
explicit integral symplectic representation. Thus the
forgetting and homology maps in the comparison are fixed.

\subsection{Integral symplectic covariance}

Let $J$ be the alternating $4\times4$ integer matrix with
$J_{i,i+1}=1$, $J_{i+1,i}=-1$ and all other entries zero.
Its determinant is one. For a column vector $v$ put
$t_v=I+vv^{\mathsf t}J$, and write $t_i=t_{e_i}$.
The symplectic form convention is fixed by this formula.

\begin{lemma}\label{lem-aq-five-rigidity}
The assignment $\sigma_i\mapsto t_i$ defines a continuous
homomorphism
$q:\widehat B_5\to\operatorname{Sp}(J,\widehat\Z)$.
For every $h\in M$ there is exactly one
$V_h\in\operatorname{Sp}(J,\widehat\Z)$ with
\[
 V_he_1=e_1,\qquad q\Phi_h=\operatorname{Ad}(V_h)q.
\]
The map $V:M\to\operatorname{Sp}(J,\widehat\Z)$ is a
continuous homomorphism.
\end{lemma}

\begin{proof}
For $c=v^{\mathsf t}Jw$, multiplication gives
\begin{align}
 t_vt_w-t_wt_v
   &=c(vw^{\mathsf t}+wv^{\mathsf t})J,\label{eq-aq-five-transvection-comm}\\
 t_vt_wt_v-t_wt_vt_w
   &=(1-c^2)(vv^{\mathsf t}-ww^{\mathsf t})J.
       \label{eq-aq-five-transvection-braid}
\end{align}
The adjacent pairings of the $e_i$ are one and the distant
pairings are zero. These equations prove all braid relations.
Reduction modulo every positive integer has finite target,
so the discrete representation extends to $\widehat B_5$.

Work first over $\Z_\ell$. The standard GT braid formulas
fix $\sigma_1$ and conjugate each $\sigma_i$ to itself at
multiplier one. They give continuous primitive vectors
$v_i$ with $v_1=e_1$ and
$q_\ell\Phi_h(\sigma_i)=t_{v_i}$.
Over $\Q_\ell$, equation~\eqref{eq-aq-five-transvection-comm}
implies that commuting transvections have pairing zero.
Indeed, a nonzero $c$ would imply
$vw^{\mathsf t}+wv^{\mathsf t}=0$; applying a functional
with value one on $v$ would make $w$ a multiple of $v$,
contradicting $c\ne0$.
Equation~\eqref{eq-aq-five-transvection-braid} says that
adjacent transvections either have $c^2=1$ or are equal.

Equality of one adjacent pair propagates to all four.
A neighboring generator commutes with one member of that
pair and braids with the other; commuting invertible
elements satisfying $aba=bab$ are equal. Repeat to the
right and left. The resulting image would be abelian.
But $\Phi_h$ is an automorphism, so $q_\ell\Phi_h$ has
the same image as $q_\ell$, and $t_1,t_2$ do not commute.
Thus each adjacent pairing $c_i$ equals $1$ or $-1$.

Put $\epsilon_1=1$, $\epsilon_{i+1}=\epsilon_i c_i$,
and $w_i=\epsilon_iv_i$. Their transvections are unchanged.
Their adjacent pairings are one and distant pairings zero.
The matrix $V_\ell$ with columns $w_i$ satisfies
$V_\ell^{\mathsf t}JV_\ell=J$ and fixes $e_1$.
The determinant identity makes it invertible over
$\Z_\ell$, including at $\ell=2,5$.

A matrix centralizing all $t_i$ preserves each line
$\Q_\ell e_i$, since it preserves the image of $t_i-I$.
It is therefore diagonal. Commutation with their nonzero
adjacent entries equates all four diagonal entries.
The simultaneous symplectic centralizer consists of
$\pm I$; fixing $e_1$ chooses $I$. This proves uniqueness.
The continuous formulas above give continuity of
$V_h=(V_\ell)_\ell$. Both $V_{hk}$ and $V_hV_k$ fix
$e_1$ and intertwine $q\Phi_h\Phi_k$ with $q$.
Uniqueness proves the homomorphism law.
\end{proof}

Put $a=\sigma_1\sigma_2\sigma_3\sigma_4$ and $z_5=a^5$.
The matrix $C=q(a)$ is
\begin{equation}\label{eq-aq-five-matrix}
 C=\begin{pmatrix}
 0&0&0&1\\-1&0&0&1\\0&-1&0&1\\0&0&-1&1
 \end{pmatrix},
 \qquad
 C^5=-I,\qquad
 \det(XI-C)=X^4-X^3+X^2-X+1.
\end{equation}
These identities follow by multiplying the four displayed
transvections.

\begin{lemma}\label{lem-aq-five-centralizer}
For every commutative ring $R$, the endomorphism centralizer
of $C$ is $R[C]\cong R[\zeta_5]$, with $\zeta_5\mapsto-C$.
Its symplectic centralizer is
\[
 U_5(R)=\{u\in R[\zeta_5]^\times:u\bar u=1\},
 \qquad\bar\zeta_5=\zeta_5^{-1}.
\]
\end{lemma}

\begin{proof}
The cyclic basis
$(e_1,Ce_1,C^2e_1,C^3e_1)=(e_1,-e_2,e_3,-e_4)$
is a basis over every $R$. A commuting endomorphism is
determined by its value on $e_1$, so is a unique polynomial
of degree at most three in $C$. Its symplectic adjoint
sends $C$ to $C^{-1}$ and is consequently the displayed
involution on this algebra. The symplectic equation is
exactly $\bar u u=1$, which also implies invertibility.
\end{proof}

\subsection{The normalized periodic frame}

Let $L_6$ be the subgroup of the full six-puncture sphere
mapping class group fixing the sixth label. Its completion
is $\widehat B_5/\overline{\langle z_5\rangle}$.
Write $\bar a$ for the image of $a$, and let $P_6$ be
the completed pure group. Normalize the linking coordinate
$\ell_{12}:\widehat{PB}_5\to\widehat\Z$ by
$\ell_{12}(z_5)=1$.

\begin{lemma}\label{lem-aq-five-periodic-frame}
For every $h\in M$ there is a unique
$A_5(h)\in\widehat{PB}_5$ satisfying
\[
 \Phi_h(a)=A_5(h)aA_5(h)^{-1},
 \qquad\ell_{12}(A_5(h))=0.
\]
This map is continuous, and
\[
 A_5(hk)=\Phi_h(A_5(k))A_5(h).
\]
\end{lemma}

\begin{proof}
We first identify the pure centralizer of $\bar a$.
Represent the six marked points by $\mu_5$ and $\infty$,
with $\bar a$ the rotation $z\mapsto\zeta_5z$.
Its quotient orbifold has the puncture coming from $\mu_5$,
the puncture $\infty$, and the cone point coming from $0$.
All three have distinct specified roles. Their pure
mapping class group is trivial: fixing the three points
on the sphere gives a trivial pure three-point group.
The Birman--Hilden descent sequence therefore identifies
the discrete centralizer in the subgroup fixing $\infty$
with the deck group $C_5$.

The finite-prime centralizer theorem identifies the
centralizer of this deck group in the completed ambient
group with the closure of its discrete centralizer
\cite[Theorem~A(iii); \S6.1]{CubicBZ}.
It applies to the present finite-index genus-zero group.
Thus that centralizer is $C_5$. Every nonidentity deck
element permutes the five finite marked points, giving
\[
 C_{P_6}(\bar a)=1.
\]
This argument uses the actual orbifold quotient, including
its unmarked fixed point as a cone point.

Collas's torsion theorem gives
$\Phi_h(\bar a)=g\bar a g^{-1}$
\cite[Theorem~B, p.~608]{Collas2012Torsion}.
The permutation of $g$ centralizes the five-cycle and
therefore fixes its unique sixth label and is a power
of that cycle. Multiplying $g$ on the right by a power
of $\bar a$ gives a pure conjugator $\alpha_5(h)\in P_6$.
The pure centralizer just computed proves uniqueness.
The orbit map from the compact group $P_6$ is injective
and continuous into a Hausdorff group; its inverse on
the image is continuous. Hence $\alpha_5$ is continuous.

The exact central splitting is visible on configurations:
\[
 \operatorname{Conf}_5(\mathbb A^1)
  \cong\mathbb A^1\times\mathbf G_m\times M_{0,6},\qquad
 (v_j)\longmapsto
 \left(v_1,v_2-v_1;
 \frac{v_3-v_1}{v_2-v_1},\ldots,
 \frac{v_5-v_1}{v_2-v_1}\right).
\]
The inverse rescales and translates the last coordinates.
The $\mathbf G_m$ loop is $z_5$ and its winding number is
$\ell_{12}$. Consequently
\[
 \widehat{PB}_5
  =\overline{\langle z_5\rangle}\times\ker\ell_{12},
 \qquad \ker\ell_{12}\xrightarrow{\sim}P_6.
\]
Lift $\alpha_5(h)$ through this isomorphism to $A_5(h)$.
Its frame equation initially has a possible factor $z_5^e$.
Exponent sum sends $a$ to $4$, $z_5$ to $20$, and is
fixed by $\Phi_h$. Thus $20e=0$ in $\widehat\Z$, so $e=0$.
This proves the exact braid equation.

At multiplier one the standard action fixes every pure
linking coordinate: a standard pure generator goes to
a conjugate of the same half-twist square with the same
pair of labels. It follows that
$\Phi_h(A_5(k))A_5(h)$ has zero $\ell_{12}$ and conjugates
$a$ to $\Phi_{hk}(a)$. Uniqueness proves the composition law.
\end{proof}

Define
\begin{equation}\label{eq-aq-five-frame-scalar}
 \mathcal C_5(h)=q(A_5(h))^{-1}V_h\qquad(h\in M).
\end{equation}
The frame equation and covariance show that this matrix
centralizes $C$. It therefore belongs to $U_5(\widehat\Z)$.
Writing $Q_h=q(A_5(h))$, the two composition laws give
\[
 Q_{hk}=V_hQ_kV_h^{-1}Q_h,\qquad
 Q_{hk}^{-1}V_{hk}
   =Q_h^{-1}V_hQ_k^{-1}V_k.
\]
Thus $\mathcal C_5:M\to U_5(\widehat\Z)$ is a continuous
homomorphism.

\subsection{The original cover and the cyclotomic unit}

In $\widehat F(x,y)$ let
$K_{10}=\ker(\widehat F_2\to C_5\times C_2)$, where
$x\mapsto(1,0)$ and $y\mapsto(0,1)$.
Let $N_{10}$ be the closed normal subgroup generated
by $x^5,y^2,(xy)^{10}$.
The quotient $\Pi_5=K_{10}/N_{10}$ is the completed
fundamental group of
\[
 C_5:\quad Y^2=X^5-1,\qquad t=X^5=Y^2+1.
\]
Indeed this map has deck group $C_5\times C_2$, with
ramification orders $5,2,10$ at $0,1,\infty$.
Filling those fibers kills exactly the specified
peripheral powers. Riemann--Hurwitz gives
$2g-2=10(-2+4/5+1/2+9/10)=2$, so $g=2$.

\begin{lemma}\label{lem-aq-five-cover-character}
The induced homology action defines a continuous
homomorphism
$\Omega_5:M\to U_5(\widehat\Z)$.
On $H\cap M$ it is the full adelic Tate action of
$\operatorname{Jac}(C_5)$ in the covering marking.
Every $h$ with $f_h\in\widehat F_2''$ has $\Omega_5(h)=1$.
\end{lemma}

\begin{proof}
Peripheral preservation and the identity action on the
deck quotient preserve $K_{10},N_{10}$, also for the
inverse automorphism. The action commutes with the
order-five deck transformation on homology because
it fixes $x$.

The eight punctures of the open cover are fixed individually:
the two above zero because $x$ is fixed, the five above
one because $f_h\in F'\subset K_{10}$, and the sole
puncture above infinity. Their positive loops have
exponent one. Fill seven punctures and retain the one
above infinity. Its boundary in a free surface basis is
$[a_1,b_1][a_2,b_2]$. In degree two of the lower central
series, preservation of its conjugacy class preserves
$[a_1]\wedge[b_1]+[a_2]\wedge[b_2]$.
This is the integral symplectic equation, valid at every
finite coefficient level.

The order-five deck rotation has characteristic polynomial
$\Phi_5$ on integral homology: its eigenvalues on the two
holomorphic differentials $dX/Y,X\,dX/Y$ are
$\zeta_5,\zeta_5^2$, and the other two are their conjugates.
The integral lattice is therefore a torsion-free rank-one
module over the Dedekind ring $\Z[\zeta_5]$, hence an
invertible ideal. Its endomorphism ring is
$\Z[\zeta_5]$; completion gives the same assertion at
every prime. The symplectic adjoint is complex
conjugation, so the scalar belongs to $U_5(\widehat\Z)$.
Composition and continuity follow from the action.

Use the tangential point at $t=0$ directed toward one,
lifted to $X=0,Y=i$ with leading coefficient one in
$X=t^{1/5}$. All constant choices lie in $\Q^{\rm ab}$.
The standard arithmetic action, the specified algebraic
cover and filling identify the restriction with the
Tate action, by functoriality and complex--étale
comparison. Finally $F''\subset K_{10}'$; for such
$f_h$ the action fixes both $x,y$ in $F/K_{10}'$.
It fixes $K_{10}^{\rm ab}$ and its compact quotient.
\end{proof}

Put $\mathcal K_5=\ker(F\to C_5)$, with Schreier basis
$X=x^5$, $Y_j=x^jyx^{-j}$ for $0\le j<5$.
Let $\kappa_5(h)$ be the coefficient of $Y_1$ in
$f_h\bmod \mathcal K_5'$, reduced modulo two.
The action fixes this abelianization, and the exact
composition rule for $f$ therefore makes
$\kappa_5:M\to\F_2$ a continuous homomorphism.
Its arithmetic restriction is the Kummer character of
$\zeta_5-1$. To check the scalar, use the double cover
$v^2=1-X/\zeta_5$ of the cyclic covering line.
Its sign is one on $Y_1$ and zero on the other basis
elements. The radial path from zero to one lifts from
$v=1$ to $\sqrt{1-\zeta_5^{-1}}$, so evaluation on the
Galois path cocycle gives that Kummer sign.
Inversion of the path cocycle has the same sign.
The ratio $(1-\zeta_5^{-1})/(\zeta_5-1)=\zeta_5^{-1}$
has a square root in $\Q^{\rm ab}$, proving the assertion.

\subsection{The exact arithmetic comparison}

Use the ordered tangential configuration
$b_5=(0,t^4,t^3,t^2,t)$ and the monic family
$Y^2=\prod_{j=1}^5(X-v_j)$.
Choose a path to the ordered CM configuration
$(1,\zeta_5,\zeta_5^2,\zeta_5^3,\zeta_5^4)$ taking its
positive periodic rotation to the standard braid $a$.
Transport the marking of $\Omega_5$ by this path.

\begin{theorem}\label{thm-aq-five-relative-comparison}
With the order-five deck map represented by $-C$,
\[
 \mathcal C_5(\sigma)
       =(-1)^{\kappa_5(\sigma)}\Omega_5(\sigma)
              \qquad(\sigma\in H\cap M).
\]
Consequently
\[
 \mathcal E_5=(-1)^{\kappa_5}\mathcal C_5\Omega_5^{-1}
       :M\longrightarrow U_5(\widehat\Z)
\]
is a continuous homomorphism trivial on $H\cap M$.
\end{theorem}

\begin{proof}
Let $M_\sigma$ be the Tate action of the monic family
at $b_5$. The specified base point gives the standard
arithmetic Drinfeld action
\cite[\S5.4, equation~(5.4.2), p.~452]{Nakamura2013}.
Functoriality gives
$q\Phi_\sigma=\operatorname{Ad}(M_\sigma)q$.
It is symplectic at multiplier one.

It also fixes $e_1$ with its sign. Coalesce the first
two roots, leaving $t^3,t^2,t$.
The unit multiplying the resulting double root has
leading term $-t^6$, with square root $it^3$.
The node is split over $\Q^{\rm ab}((t))$, with its
two branches individually fixed. Its oriented vanishing
cycle is $e_1$, and its annular inertia is
$\widehat\Z(1)$, fixed by $H\cap M$.
Lemma~\ref{lem-aq-five-rigidity} therefore gives
$M_\sigma=V_\sigma$.

The periodic-braid sign is explicit. During positive
rotation of the five branch points through angle
$0\le\theta\le2\pi/5$, the fiber isomorphism is
\[
 (X,Y)\longmapsto(e^{i\theta}X,e^{5i\theta/2}Y).
\]
Its endpoint is $(\zeta_5X,-Y)$, whose action is $C$.
The order-five deck map $(X,Y)\mapsto(\zeta_5X,Y)$
therefore acts by $-C$.
The chosen comparison path identifies the positive
braid with $a$; both have exponent sum four, so a
possible full-twist discrepancy $z_5^e$ has $20e=0$.
There is no remaining central discrepancy.

Normalize the first two branch coordinates to $0,1$.
At $b_5$ their difference is $t^4$, whose fifth power
has the fixed square root $t^{10}$.
This introduces no arithmetic scalar over $\Q^{\rm ab}$.
The normalized CM point has its order-five automorphism
defined over $\Q(\zeta_5)$. Its transported arithmetic
path cocycle is a pure conjugator of $\bar a$.
By Lemma~\ref{lem-aq-five-periodic-frame} it is precisely
$\alpha_5(\sigma)$, and its lift through the normalized
configuration space is $A_5(\sigma)$.
The base-point-change formula for homology thus gives
the normalized CM scalar
$q(A_5(\sigma))^{-1}M_\sigma=\mathcal C_5(\sigma)$.

Finally put $d=\zeta_5-1$ and change coordinates $X=1+dT$.
The exact equation is
\[
 X^5-1=d^5\prod_{j=0}^4
       \left(T-\frac{\zeta_5^j-1}{d}\right).
\]
The normalized monic curve and the original curve are
related by $Y=d^{5/2}Y_0$.
Their Tate actions consequently differ by
$\sigma(\sqrt d)/\sqrt d=(-1)^{\kappa_5(\sigma)}$.
The original action is $\Omega_5(\sigma)$, proving
the asserted equality. All three factors are continuous
homomorphisms into the same commutative torus, which
proves the final assertion.
\end{proof}

The construction specifies a relative character on the
complete multiplier-one group. Its value on the rest
of $M$ remains undetermined. The twist and the marking
$\zeta_5\mapsto-C$ are part of the proved comparison.

\section{The fifth-CM division field and its elliptic intersections}
\label{sec-aq-fifth-cm-intersections}

The order-five comparison has an arithmetic consequence involving
all three CM representations.  We compute the pairwise intersections
of their complete division fields over the maximal abelian field.
The calculation also specifies two finite torsion levels that already
contain the intersections with the fifth-CM field.

Throughout this section put
\[
 k=\Q^{\rm ab},\qquad
 K_3=\Q(\sqrt{-3}),\quad K_4=\Q(i),\quad K_5=\Q(\zeta_5),
\]
and retain the curves
\[
 E_3:y^2=x^3+1,\qquad E_4:y^2=x^3-x,\qquad
 J_5=\operatorname{Jac}(y^2=x^5-1).
\]
Define the complete torsion fields
\[
 L_3=k(E_3[\mathrm{tors}]),\qquad
 L_4=k(E_4[\mathrm{tors}]),\qquad
 L_5=k(J_5[\mathrm{tors}]).
\]
Proposition~\ref{prop-aq-cm-cm-images} gives
$L_3=K_3^{\rm ab}$ and $L_4=K_4^{\rm ab}$.
The integral rank-one CM module in
Lemma~\ref{lem-aq-five-cover-character} gives
\begin{equation}\label{eq-aq-fifth-cm-upper-field}
 L_5\subset K_5^{\rm ab}.
\end{equation}
Indeed the order-five automorphism is defined over $K_5$.
The action over $K_5$ therefore commutes with
$\Z[\zeta_5]$ on every Tate module and belongs to the
commutative group of units of its completed order.
The compositum with $k$, itself abelian over $K_5$, remains
abelian over $K_5$.

Here is the complete field statement.  All fourth roots below
are the positive real choices.

\begin{theorem}\label{thm-aq-fifth-cm-intersections}
Put $D_{35}=\Q(E_3[5])$.
\begin{enumerate}
\item The field $D_{35}$ contains $K_3$, its Galois group over
$K_3$ is the scalar group $\F_{25}^{\times}$, and
\begin{equation}\label{eq-aq-fifth-cm-elliptic-group}
 \Gal(D_{35}/\Q)\simeq C_{24}\rtimes_5 C_2.
\end{equation}
Let $M_{35}$ be the fixed field of the unique order-three
subgroup of $\Gal(D_{35}/K_3)$.  Then
\begin{equation}\label{eq-aq-fifth-cm-sixteen-group}
 \Gal(M_{35}/\Q)
 =\langle r,c:r^8=c^2=1,\ crc^{-1}=r^5\rangle
 \simeq C_8\rtimes_5 C_2.
\end{equation}
\item The pairwise intersections are
\begin{align}
 L_3\cap L_4&=k(3^{1/4}),\label{eq-aq-fifth-cm-pair-34}\\
 L_4\cap L_5&=k(5^{1/4}),\label{eq-aq-fifth-cm-pair-45}\\
 L_3\cap L_5&=kM_{35}.\label{eq-aq-fifth-cm-pair-35}
\end{align}
Each displayed extension of $k$ has degree two.
\item The last two intersections already occur at the finite
levels
\begin{equation}\label{eq-aq-fifth-cm-finite-inclusions}
 k(5^{1/4})\subset k(J_5[8]),\qquad
 kM_{35}\subset k(J_5[3]).
\end{equation}
\item The triple intersection is $k$.  Restriction to the
three quadratic fields gives an isomorphism
\begin{equation}\label{eq-aq-fifth-cm-independent-fields}
 \begin{gathered}
 \Gal\bigl(k(3^{1/4},5^{1/4})M_{35}/k\bigr)
 \\
 \xrightarrow{\ \sim\ }
 \Gal(k(3^{1/4})/k)\times
 \Gal(k(5^{1/4})/k)\times\Gal(kM_{35}/k)
 \simeq C_2^3.
 \end{gathered}
\end{equation}
\end{enumerate}
\end{theorem}

We prove the theorem by determining a common-quotient bound,
the two finite torsion representations, and their inclusions
in the complete fields.

\subsection{A bound on common abelian closures}

\begin{lemma}\label{lem-aq-fifth-cm-common-bound}
For every quadratic extension $K/\Q$ and cyclic quartic
extension $F/\Q$ with $K\cap F=\Q$, one has
\[
 [K^{\rm ab}\cap F^{\rm ab}:k]\leq2.
\]
In particular,
\begin{equation}\label{eq-aq-fifth-cm-gaussian-upper}
 K_4^{\rm ab}\cap K_5^{\rm ab}=k(5^{1/4}).
\end{equation}
\end{lemma}
\begin{proof}
Set $E=K^{\rm ab}\cap F^{\rm ab}$ and
$\mathcal G=\Gal(E/\Q)$.  The field $E$ contains $k$, hence
also $KF$.  The normal subgroups
\[
 A=\Gal(E/K),\qquad B=\Gal(E/F)
\]
are abelian, have indices two and four, and satisfy
$AB=\mathcal G$.  Their intersection $Z$ is central: every
element of $Z$ commutes with $A$ and with $B$.
The restriction map identifies
\[
 \mathcal G/Z=\Gal(KF/\Q)=C_2\times C_4.
\]
Choose $a\in A$ mapping to a generator of $\Gal(F/\Q)$
and $b\in B$ mapping to the nonidentity element of
$\Gal(K/\Q)$.  Then $\mathcal G$ is topologically generated
by $a,b,Z$.  Its closed commutator subgroup is generated by
the central element $[a,b]$.  Since $b^2\in Z$,
\[
 [a,b]^2=[a,b^2]=1.
\]
The maximal abelian subextension of $E/\Q$ is exactly $k$.
Thus $\Gal(E/k)$ is this commutator subgroup and has order
at most two.  The argument applies to the complete
profinite groups, without a finiteness assumption on $E$.

For $K=K_4$ and $F=K_5$, put $a_5=5^{1/4}$.
The extension $K_4(a_5)/K_4$ is cyclic because $i\in K_4$.
Also $\sqrt5\in K_5$, so $K_5(a_5)/K_5$ has degree at
most two and is abelian.  Hence $k(a_5)$ lies in the
intersection.  Its degree over $k$ is two: its square is
in $k$, while $a_5\notin k$ since the real field
$\Q(a_5)$ misses the nonreal conjugate $ia_5$ of its
Eisenstein polynomial $X^4-5$.  Every finite subfield of
the abelian extension $k/\Q$ is Galois over $\Q$.
The bound gives equality.
\end{proof}

\subsection{The exact fifth-division representation of the cubic elliptic curve}

The reduction of $\Z[\zeta_3]$ modulo five is $\F_{25}$,
and $E_3[5]$ is a one-dimensional vector space over it.
An automorphism fixing every point of $E_3[5]$ fixes the
endomorphism $\zeta_3$: replacing it by $\zeta_3^2$ would
make $\zeta_3-\zeta_3^2$ act trivially, whereas its norm
is three and it is invertible modulo five.  Consequently
$K_3\subset D_{35}$ and
\[
 \Gal(D_{35}/K_3)\subset\F_{25}^{\times}.
\]
We determine this scalar group directly by a local valuation.

For a nonzero point $P=(x,y)$ of order five, the addition
law on $y^2=x^3+1$ gives
\begin{equation}\label{eq-aq-fifth-cm-addition-abscissae}
 x(2P)=\frac{x^4-8x}{4(x^3+1)},\qquad
 x(3P)=\frac{x^9-96x^6+48x^3+64}
                   {9x^2(x^3+4)^2}.
\end{equation}
For completeness, the first formula follows by using the
tangent slope $3x^2/(2y)$.  Substitution into the slope
\[
 \frac{y(2P)-y}{x(2P)-x},\qquad
 y(2P)=-y+\frac{3x^2}{2y}\bigl(x-x(2P)\bigr),
\]
gives the second formula.  The denominators are nonzero:
$y=0$ gives order two, while
\[
 x(2P)-x=-\frac{3x(x^3+4)}{4(x^3+1)}
\]
shows that $x=0$ or $x^3+4=0$ gives $2P=-P$ and order
three.  Since $3P=-2P$, the two expressions in
\eqref{eq-aq-fifth-cm-addition-abscissae} are equal.
Writing $v=x^3$, their cross-multiplied numerator is
\[
 \begin{split}
 &9v(v-8)(v+4)^2
       -4(v+1)(v^3-96v^2+48v+64)\\
 &\hspace{25mm}=5v^4+380v^3-240v^2-1600v-256.
 \end{split}
\]
Thus every such abscissa satisfies
\begin{equation}\label{eq-aq-fifth-cm-division-polynomial}
 5x^{12}+380x^9-240x^6-1600x^3-256=0.
\end{equation}

The completion of $K_3$ at five is unramified quadratic
over $\Q_5$.  Normalize its valuation by $v_5(5)=1$.
Put $U=1/x$.  Equation~\eqref{eq-aq-fifth-cm-division-polynomial}
becomes
\[
 5+380U^3-240U^6-1600U^9-256U^{12}=0.
\]
The valuations of the five nonzero coefficients are
$1,1,1,2,0$.  A value $v_5(U)\leq0$ would make the last
term the unique term of smallest valuation.  Therefore
$v_5(U)>0$.  The three middle terms now have valuations
strictly greater than one, so the first and last terms
must have equal valuations.  Hence
\[
 v_5(U)=\frac1{12},\qquad v_5(x)=-\frac1{12},\qquad
 v_5(y)=-\frac18,\qquad
 v_5(-x/y)=\frac1{24}.
\]
The point field over the local field has ramification
degree divisible by $24$.  On the other hand, the global
orbit of $P$ under $G_{K_3}$ has size at most
$|\F_{25}^{\times}|=24$.  Local degree is at most global
degree.  These bounds force the scalar image to have
order $24$.  Complex conjugation has order two and acts
on the CM scalars by fifth powers.  This proves
\eqref{eq-aq-fifth-cm-elliptic-group} with its actual
complex-conjugation splitting.

Quotient the scalar group by its unique subgroup of
order three.  If $r$ is the image of a scalar generator
and $c$ is complex conjugation, the resulting group is
exactly \eqref{eq-aq-fifth-cm-sixteen-group}.  Its derived
subgroup is $\langle r^4\rangle$, of order two.  Therefore
\begin{equation}\label{eq-aq-fifth-cm-m35-degree}
 [kM_{35}:k]=2.
\end{equation}
Indeed $M_{35}\cap k$ is the fixed field of the derived
subgroup in $M_{35}$.

The Weil pairing identifies restriction to $K_5$ with
the determinant on $E_3[5]$.  A scalar generator of
$\F_{25}^{\times}$ has determinant its sixth power,
a generator of $\F_5^{\times}$.  The order-three subgroup
has determinant one, so $K_5\subset M_{35}$.
Writing $t=\det(r)$, one has
\[
 |t|=4,\qquad \det(c)=-1=t^2,
\]
and the determinant kernel is
\begin{equation}\label{eq-aq-fifth-cm-determinant-kernel}
 \{1,r^4,r^2c,r^6c\}
   =\langle r^2c\rangle\simeq C_4,
 \qquad (r^2c)^2=r^4.
\end{equation}
Thus $M_{35}$ is abelian over both $K_3$ and $K_5$.
Lemma~\ref{lem-aq-fifth-cm-common-bound} and
\eqref{eq-aq-fifth-cm-m35-degree} now give
\begin{equation}\label{eq-aq-fifth-cm-cubic-upper}
 K_3^{\rm ab}\cap K_5^{\rm ab}=kM_{35}.
\end{equation}

\subsection{A finite symplectic realization on the three-torsion of the Jacobian}

We next place the field in
\eqref{eq-aq-fifth-cm-cubic-upper} inside the actual
three-division field of $J_5$.  Put
\[
 D_{53}=\Q(J_5[3]),\qquad V=J_5[3].
\]
Since three has order four modulo five,
$\Z[\zeta_5]/3=\F_{81}$, and the integral CM lattice
makes $V$ a one-dimensional $\F_{81}$-space.
The distinct powers of $\zeta_5$ remain distinct in this
field.  An automorphism fixing $V$ must consequently fix
the CM automorphism and its field of definition.  Thus
$K_5\subset D_{53}$.

Choose an $\F_{81}$-basis of $V$ and identify the values
of its Weil pairing with the additive group $\F_3$.
Write $B$ for the resulting nondegenerate alternating
form.  The polarization adjoint of $\zeta_5$ is
$\zeta_5^{-1}=\zeta_5^9$.  It follows that
\begin{equation}\label{eq-aq-fifth-cm-trace-form}
 B(u,v)=\operatorname{Tr}_{\F_{81}/\F_3}(\delta u v^9),
 \qquad \delta\ne0,\quad \delta^9=-\delta.
\end{equation}
Here are the linear algebra details.  The adjoint
identity extends from $\zeta_5$ to every element of
$\F_{81}$.  If $L(u)=B(u,1)$, it gives
$B(u,v)=L(v^9u)$.  The nondegenerate field trace
pairing writes $L(u)=\operatorname{Tr}(\delta u)$
uniquely.  Applying the ninth power under the trace
shows that skew symmetry is precisely
$\delta^9=-\delta$.  In particular,
\begin{equation}\label{eq-aq-fifth-cm-delta-sign}
 \delta^8=-1.
\end{equation}

Let $G_0=\Gal(D_{53}/\Q)$ in this representation and
let $A=\Gal(D_{53}/K_5)$ be its scalar subgroup.
Write $\mu:G_0\to\F_3^{\times}$ for the symplectic
multiplier, which is the cyclotomic character modulo
three.  For a scalar $b$, formula
\eqref{eq-aq-fifth-cm-trace-form} gives
\[
 b^{10}=\mu(b)\in\F_3^{\times}.
\]
Consequently $A$ is a subgroup of the cyclic group
$\mu_{20}\subset\F_{81}^{\times}$.  Since
$K_5$ has unique quadratic subfield $\Q(\sqrt5)$,
one has $K_5\cap\Q(\zeta_3)=\Q$.  The restriction of $\mu$ to
$G_{K_5}$ is onto.  An element of $A$ with
$b^{10}=-1$ has two-primary part of order four.
Hence the two-primary subgroup of $A$ is exactly
$C_4$.  Its odd part
\[
 O=A\cap\mu_5
\]
is characteristic in $A$, and therefore normal in
$G_0$.  The quotient $\overline G_0=G_0/O$ has order
$16$, with scalar subgroup $A/O\simeq C_4$ and quotient
$\Gal(K_5/\Q)\simeq C_4$.

The extension sign is fixed by the polarization.
Choose a lift $S\in G_0$ of
$\zeta_5\mapsto\zeta_5^3$.  It acts in the chosen
basis as
\[
 S(u)=a u^3\qquad(a\in\F_{81}^{\times}).
\]
The similitude equation and invariance of the trace
under the inverse Frobenius, the twenty-seventh power,
give
\[
 (\delta a^{10})^{27}=\mu(S)\delta.
\]
Raising this identity to the third power yields
$a^{10}=\mu(S)\delta^2$.  Therefore
\begin{equation}\label{eq-aq-fifth-cm-semilinear-sign}
 S^4=a^{1+3+9+27}=a^{40}
       =\mu(S)^4\delta^8=-1.
\end{equation}
This equality holds in the original representation.

Choose a generator $u$ of $A/O$.  It satisfies
$u^2=-1$ and $\mu(u)=-1$.  Multiplication of $S$ by
a scalar lift of $u$, when necessary, arranges
$\mu(S)=1$; the calculation
\eqref{eq-aq-fifth-cm-semilinear-sign} still applies.
In $\overline G_0$ set
\[
 r=S,\qquad c=r^{-2}u.
\]
The semilinear action gives $rur^{-1}=u^3=u^{-1}$,
and direct multiplication gives
\[
 r^8=1,\qquad
 c^2=r^{-4}u^2=1,\qquad crc^{-1}=r^5.
\]
These elements generate the group of order $16$;
the inverse change of generators is $u=r^2c$.
This proves the explicit presentation
\eqref{eq-aq-fifth-cm-sixteen-group} for this quotient
as well.  Its multiplier kernel is $\langle r\rangle
\simeq C_8$, while its kernel over the CM field is
$\langle u\rangle\simeq C_4$.

Let $M_{53}=D_{53}^{O}$.  The Weil pairing and the
multiplier kernel identify $\Gal(M_{53}/K_3)$ with
$\langle r\rangle$.  Its group over $K_5$ is
$\langle u\rangle$.  Thus $M_{53}$ is abelian over
both fields.  Its Galois group over $\Q$ has derived
subgroup $\langle r^4\rangle$ of order two, so
\[
 [kM_{53}:k]=2,\qquad
 kM_{53}\subset K_3^{\rm ab}\cap K_5^{\rm ab}=kM_{35}.
\]
Equality of the two degrees proves equality of the
fields in this inclusion.  In particular,
\begin{equation}\label{eq-aq-fifth-cm-three-division-inclusion}
 kM_{35}=kM_{53}\subset k(J_5[3]).
\end{equation}
The field identification is induced by their actual
inclusions in the common abelian closure.  The group
computations establish the degree that turns the
inclusion into an equality.

\subsection{The fourth root of five and the complete intersections}

We use the following precise finite-division input.
For an actual separable polynomial of odd degree
$2g+1$, with $g\geq2$, Yelton's specialization theorem
places
\[
 \sqrt[4]{\prod_{j\ne i}(\alpha_j-\alpha_i)}
\]
in the eight-division field of the Jacobian of
$y^2=\prod_j(x-\alpha_j)$, after adjoining its
two-torsion and the indicated roots of unity
\cite[Corollary~1.2(a), author p.~2]{Yelton2019}.
Apply the stated inclusion over $k$ to $x^5-1$.
All roots and roots of unity lie in $k$.  At
$\alpha_i=\zeta_5^i$, the product in this formula is
\[
 \prod_{j\ne i}(\alpha_j-\alpha_i)
       =5\alpha_i^4.
\]
Its fourth roots differ from $\alpha_i5^{1/4}$ by
elements of $\mu_4\subset k$.  Hence
\begin{equation}\label{eq-aq-fifth-cm-eight-division-inclusion}
 k(5^{1/4})\subset k(J_5[8]).
\end{equation}

Combining \eqref{eq-aq-fifth-cm-upper-field} with
\eqref{eq-aq-fifth-cm-gaussian-upper},
\eqref{eq-aq-fifth-cm-cubic-upper}, and the two finite
inclusions proves
\eqref{eq-aq-fifth-cm-pair-45} and
\eqref{eq-aq-fifth-cm-pair-35}.  The first pairwise
intersection is \eqref{eq-aq-cm-cm-intersection}.

We give an explicit field argument for the triple
intersection and independence.  Let
$D_3=\Q(i,3^{1/4})$.  Its Galois group is dihedral
of order eight: the automorphisms
\[
 a:3^{1/4}\mapsto i3^{1/4},\quad a(i)=i,
 \qquad b:3^{1/4}\mapsto3^{1/4},\quad b(i)=-i
\]
satisfy $a^4=b^2=1$ and $bab^{-1}=a^{-1}$.
Its quadratic subfields are exactly
\[
 \Q(i),\qquad\Q(\sqrt3),\qquad\Q(\sqrt{-3}).
\]
Every abelian quotient of this dihedral group has
exponent two.  Thus $D_3\cap K_5$ cannot be the
cyclic quartic field $K_5$.  It cannot be its
quadratic subfield $\Q(\sqrt5)$ either, by the list
above.  Therefore $D_3\cap K_5=\Q$.
Restriction now gives
\[
 \Gal(D_3K_5/K_5)\simeq\Gal(D_3/\Q),
\]
which is nonabelian.  If $3^{1/4}$ belonged to
$K_5^{\rm ab}$, the element $i$, already in $k$,
would put $D_3K_5$ inside that abelian extension.
This is impossible.  Hence
\[
 3^{1/4}\notin K_5^{\rm ab},\qquad
 L_3\cap L_4\cap L_5=k.
\]

Put
\[
 A_0=k(3^{1/4}),\qquad B_0=k(5^{1/4}),\qquad C_0=kM_{35}.
\]
The fields $A_0,B_0$ are distinct quadratic extensions:
$B_0\subset K_5^{\rm ab}$, whereas
$A_0\not\subset K_5^{\rm ab}$.  Thus $A_0B_0/k$ is
biquadratic and lies in $L_4$.  The field
$C_0\subset L_3\cap L_5$ has trivial intersection
with $L_4$ by the triple-intersection calculation.
It follows that $C_0\not\subset A_0B_0$ and
\[
 [A_0B_0C_0:k]=8.
\]
The restriction map in
\eqref{eq-aq-fifth-cm-independent-fields} is injective,
since the three fields generate its source field,
and both groups have order eight.  It is therefore
the asserted isomorphism.  This completes the proof
of Theorem~\ref{thm-aq-fifth-cm-intersections}.

\subsection{The common elliptic sign and the fifth Tate image}

The field calculation identifies an exact obstruction
for the representations already constructed.  Recall
the multiplicative character
\[
 \kappa(\sigma)=\frac{\sigma(3^{1/4})}{3^{1/4}}
        \qquad(\sigma\in H^{\rm cyc}=G_k).
\]
It is the common elliptic character computed in
Lemma~\ref{lem-aq-cm-cm-entanglement}.

\begin{corollary}\label{cor-aq-fifth-cm-no-factorization}
There is no continuous homomorphism
\[
 \chi:\Omega_5(H^{\rm cyc})\longrightarrow\{1,-1\}
\]
with $\kappa=\chi\circ\Omega_5$ on $H^{\rm cyc}$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem-aq-five-cover-character}, the
restriction of $\Omega_5$ is the complete Tate
representation of $J_5$.  Its kernel in $G_k$ is
exactly $G_{L_5}$, so it induces the topological
isomorphism
\[
 G_k/G_{L_5}=\Gal(L_5/k)
             \xrightarrow{\ \sim\ }\Omega_5(H^{\rm cyc}).
\]
The kernel of $\kappa$ is $G_{A_0}$.
A factorization through the displayed quotient
would imply $G_{L_5}\subset G_{A_0}$, equivalently
$A_0\subset L_5$ by the Galois correspondence.
Theorem~\ref{thm-aq-fifth-cm-intersections} gives
$A_0\cap L_5=k$, whereas $[A_0:k]=2$.
This proves the assertion.
\end{proof}

\section{A finite determinant character from eleventh multiplication}
\label{sec-aq-anderson-signs}

The arithmetic multiplication formula for Ihara's beta
coefficient yields explicit relative quadratic characters.
We construct the family and identify one member with a
finite homology determinant. Its value on full GT remains
undetermined; the formal and linear examples below state
exactly which equations their signs satisfy.

Throughout this section, $B_g$ means the appropriate
coefficient-prime specialization of $B_g^{\rm ad}$.
The full semilinear law is
\eqref{eq-aq-full-alexander-cocycle}.
For $g\in M$, Lemma~\ref{lem-aq-full-alexander-unitarity}
and its boundary calculation give
\[
 B_g(a,b)B_g(a^{-1},b^{-1})=1,\qquad
 B_g(1,b)=B_g(a,1)=B_g(a,a^{-1})=1.
\]
These identities hold at every finite character of order
prime to the coefficient prime.

\subsection{The norm-one signs}

Let $p\equiv5\pmod{12}$ be prime, let $n\ge1$ satisfy
$\gcd(n,3p)=1$, and choose a primitive cube root
$\omega\in\F_{p^2}$.
All evaluations in
\begin{equation}\label{eq-aq-anderson-defect}
 E_{p,n}(g)=
 \frac{\displaystyle\prod_{k=0}^{n-1}B_g(\omega,\omega^k)}
      {\displaystyle\prod_{\xi^n=1}B_g(\xi,\omega)}
\end{equation}
are reduced modulo $p$; the denominator ranges over roots
in $\overline{\F}_p$.

\begin{theorem}\label{thm-aq-anderson-signs}
The expression $E_{p,n}$ takes values in
$\ker(N_{\F_{p^2}/\F_p})$ and satisfies
\[
 E_{p,n}(gh)=E_{p,n}(g)\,
          \sigma_{\lambda_g}(E_{p,n}(h)),
\]
where $\sigma_\lambda$ is the identity for
$\lambda\equiv1\pmod3$ and $p$-Frobenius for
$\lambda\equiv-1\pmod3$.
The rule
\begin{equation}\label{eq-aq-anderson-quadratic-sign}
 (-1)^{\Theta_{p,n}(g)}=E_{p,n}(g)^{(p+1)/2}
\end{equation}
defines a continuous homomorphism
$\Theta_{p,n}:G\to\F_2$ zero on $H$.
It is unchanged by replacing $\omega$ with $\omega^2$.
\end{theorem}

\begin{proof}
The evaluated coefficients are nonzero: they are the
normalized coefficients of invertible semilinear actions.
The geometric-sum factors removed in their normalization
are units, as proved before
\eqref{eq-aq-full-alexander-cocycle}.
The $p^2$-power Frobenius fixes $\omega$ and permutes
the $n$th roots, so \eqref{eq-aq-anderson-defect} belongs
to $\F_{p^2}^\times$.

Apply the semilinear law to each factor. Multiplication
by $\lambda_g$ permutes the $n$th roots. Its remaining
action on the formula is $\omega\mapsto\omega^{\lambda_g}$.
Since $p\equiv-1\pmod3$, this is exactly
$\sigma_{\lambda_g}$. This proves the crossed law.

For $g\in M$, apply the displayed unitarity identity.
Frobenius takes $\omega$ to $\omega^{-1}$ and permutes
the $n$th roots; reindexing them by their inverses gives
$E_{p,n}(g)^p=E_{p,n}(g)^{-1}$.
For arbitrary $g$, choose $h\in H$ with
$\lambda_h=\lambda_g$ and write $g=uh$, $u\in M$.
Proposition~\ref{prop-aq-arithmetic-multiplication-constant} gives
\[
                   E_{p,n}(h)=\omega^{-n\rho_n(h)}\in\mu_3.
\]
That proposition uses Anderson's arithmetic monomial assertion
in the beta formulation of
\cite[\S2.3 and Remark~2.4, p.~101]{Furusho2003},
and computes its exponent from the actual Schreier coordinate
and normalized coefficient. The exponent here is consequently
the proved NS exponent, with its sign retained.
The group $\mu_3$ has norm one in $\F_{p^2}$.
The crossed law now proves the norm-one assertion for
every $g$.

That norm-one group is cyclic of order $p+1$.
Its $(p+1)/2$ power is a sign, and inversion leaves
that sign unchanged. Hence the crossed law gives an
ordinary homomorphism \eqref{eq-aq-anderson-quadratic-sign}.
The exponent $(p+1)/2$ is divisible by three, so the
arithmetic values just displayed have sign one.
Only finitely many finite character evaluations occur,
which proves continuity. Replacing $\omega$ by its
inverse applies Frobenius and gives the same sign.
\end{proof}

Take $p=17,n=11$. On the complete radical kernel $D$
the formula becomes particularly direct.

\begin{corollary}\label{cor-aq-anderson-seventeen}
For $\omega\in\F_{289}$ of order three, put
\[
 (-1)^{\psi_{17,11}(u)}
   =\left(\prod_{\substack{\xi^{11}=1\\\xi\ne1}}
                B_u(\xi,\omega)\right)^9
                 \qquad(u\in D).
\]
This defines an element of $\Hom_{\cts}(B,\F_2)$.
Its unique extension to $G$ zero on $H$ is
$\Theta_{17,11}$. In particular restriction identifies
their vanishing questions exactly.
\end{corollary}

\begin{proof}
Among $0\le k\le10$, four indices are zero modulo three,
four are one and three are two.
The numerator of \eqref{eq-aq-anderson-defect} is therefore
$B_u(\omega,\omega)^4$.
Unitarity gives $B_u(\omega,\omega)^{18}=1$,
so its ninth power contributes one.
The denominator's $\xi=1$ factor is one.
Inversion leaves the resulting sign unchanged, proving
the displayed formula.

It is the restriction of the ordinary character
$\Theta_{17,11}$ and is therefore $G$-invariant and
zero on $D\cap H$.
The complete radical normalization identifies
$B=D/\overline{[G,D](D\cap H)}$ and gives $G=DH$.
These actual maps prove both factorization and uniqueness.
\end{proof}

The finite representation behind this character is the
compact homology of
$u^{11}+v^3=1$ over the $t$-line, $t=u^{11}$.
Its deck group is $C_{11}\times C_3$.
The open cover has three punctures over zero, eleven over
one, and one over infinity, so its compactification has
genus ten. Over $\overline{\F}_{17}$ its twenty homology
lines have characters
\[
 (\xi^a,\omega^b),\qquad
 a\in(\Z/11)^\times,\quad b=1,2.
\]
For a nontrivial deck character the two-loop cellular
complex has differential of rank one, hence one open
homology line. Filling kills exactly the lines trivial
on one of the three peripheral inertia groups.
The above list is therefore the exact compact list.
The ten lines with $b=1$ descend together to a
ten-dimensional space over $\F_{289}$, since
$17^2$-Frobenius permutes them.
Individual lines can require $\F_{17^{10}}$.
The product in the corollary is the determinant on this
entire $\omega$-eigenspace. The ninth power is its
quadratic norm-one sign.

\subsection{An explicit formal sign satisfying duplication}

For a full-GT beta coefficient, Ihara's factorization,
as stated in \cite[\S2.3, p.~101]{Furusho2003}, gives
$B_g(s,t)=\Gamma_g(s)\Gamma_g(t)/\Gamma_g(s+t)$
in additive character notation.
Telescoping the numerator of
\eqref{eq-aq-anderson-defect} gives
\begin{equation}\label{eq-aq-anderson-gamma-expression}
 E_{p,n}(g)=
 \frac{\displaystyle\prod_{c\in\frac1n\Z/\Z}
                     \Gamma_g(\frac13+c)}
      {\displaystyle\Gamma_g(\frac n3)
          \prod_{c\in\frac1n\Z/\Z}\Gamma_g(c)}.
\end{equation}
Multiplying $\Gamma_g$ by a character changes numerator
and denominator by the same factor, so this expression
is independent of that ambiguity.

\begin{proposition}\label{prop-aq-anderson-formal-sign}
There are Frobenius-equivariant integral formal gamma
units at coefficient $17$ whose beta coboundary satisfies
associativity, symmetry, boundary normalization, unitarity
and every dyadic multiplication identity, and whose
eleventh expression in
\eqref{eq-aq-anderson-gamma-expression} equals $-1$.
Their logarithmic derivatives vanish.
\end{proposition}

\begin{proof}
In $(\Z/33)^\times$ put
\[
 S=\langle2\rangle
 =\{1,2,4,8,16,32,31,29,25,17\}.
\]
For prime-to-$17$ torsion $s\in\Q/\Z$, set
$\gamma(s)=1$ precisely when $s=a/33$ for $a\in S$,
and set it to zero elsewhere.
Put $\Gamma(s)=(-1)^{\gamma(s)}$.
For general rational torsion use its prime-to-$17$
component, so the function is constant in the
$17$-primary direction.
The set $S$ is stable under doubling, negation
$-1=2^5$, and Frobenius $17=2^9$.

The exact duplication equation is
\[
 \gamma(s)+\gamma(s+\tfrac12)
       =\gamma(2s)+\gamma(\tfrac12).
\]
The last term is zero.
For an odd-order prime-to-$17$ component, the second
term vanishes and doubling invariance proves the equation.
For a two-primary component of order two, adding
$1/2$ reduces to that case.
For two-primary order at least four, all relevant
arguments have even order and all values are zero.
This proves duplication for all arguments; iteration
gives every dyadic multiplication equation.

The coboundary
$B(s,t)=\Gamma(s)\Gamma(t)/\Gamma(s+t)$
is symmetric and associative, equals one on the axes
and at $s+t=0$, and satisfies
$B(s,t)B(-s,-t)=1$.
For the integral realization, decompose the full
completed coefficient algebra into the unramified
formal power-series factors indexed by Frobenius orbits
of prime-to-$17$ characters.
The specified values are constants $1$ or $-1$ in each
factor and are Frobenius-compatible. They define a unit
of $\Z_{17}[[\widehat\Z]]$; its coboundary defines the
corresponding two-variable unit.
The constants make all logarithmic derivatives zero.

The denominator of
\eqref{eq-aq-anderson-gamma-expression} at $n=11$
is one: $\Gamma(11/3)=\Gamma(2/3)=1$, and $\Gamma(c)=1$
on every eleventh root.
The numerators of $1/3+k/11$ modulo $33$ are $11+3k$.
Their intersection with $S$ is
$\{2,8,17,29,32\}$.
Exactly five factors are negative, so the expression
and its ninth-power sign are both $-1$.
\end{proof}

The proposition gives a formal unit with the stated
equations. A full nonabelian GT realization of that
unit has not been established.

\subsection{The exact rank-one comparison and a linear example}

Let $H_{11}=\ker(F\to C_{11})$ with basis
$X=x^{11}$ and $Y_j=x^jyx^{-j}$.
The distribution map $d_{11}$ sends $X$ to $x$,
$Y_0$ to $y$, and all other $Y_j$ to one.
On $D$, the exact relation is
$d_{11}(f_g)=f_g$
\cite[Theorem~8.1 and Remark~8.6]{Enriquez2007}.
The relevant two character maps have the values
\[
\begin{array}{c|c|c|c}
 &X&Y_0&Y_j\ (j\ne0)\\ \hline
 d_{11}^*(1,\omega)&1&\omega&1\\
 (\xi,\omega)|_{H_{11}},\ \xi^{11}=1&1&\omega&\omega .
\end{array}
\]
The deck group cycles the single nontrivial entry in
the first row and fixes the second row.
Thus these actual pullback and restriction maps give
disjoint deck orbits. Applying $d_{11}$ and then this
rank-one pullback computes the first row; it does not
identify it with the determinant on the second row.
The full distribution relation can still constrain
that determinant through additional equations.

There is an exact linear example on the compact
twenty-dimensional homology.
Put
\[
 A_0=\{1,3,9,5,4\},\qquad A_1=-A_0,\qquad
 \mathcal O=(A_0\times\{1\})\cup(A_1\times\{2\}).
\]
Act by $-1$ on the $\mathcal O$ character lines and
by $+1$ on the others.
Frobenius sends $(a,b)$ to $(6a,-b)$, and
$6A_0=A_1$, $6A_1=A_0$.
The map therefore descends to $\F_{17}$ and commutes
with every deck transformation.
The intersection pairing pairs only inverse character
lines. The set $\mathcal O$ and its complement are
both closed under inversion, so the map preserves
that pairing. Exactly five lines in the $\omega$
eigenspace are negative. Its determinant is $-1$,
and its ninth-power norm-one sign remains $-1$.
This linear construction proves that the indicated
deck commutation and pairing equations admit that sign.
The value of $\Theta_{17,11}$ on full GT remains
the same unresolved relative-character question.

\section{Integral distribution and dyadic multiplication}
\label{sec-aq-full-kummer-distribution}

Enriquez's profinite distribution theorem identifies the
normalized descendant of a GT element along every integer
cyclic cover. Its covering maps also give integral
multiplicativity of the Kummer coordinates. We retain those
maps and then combine them with full duplication to obtain
all dyadic multiplication identities in the fixed convention.

Retain \(F=\widehat F(x,y)\) and the positive Schreier
character \(\ell_n\) defining \(\rho_n(g)=\ell_n(f_g)\).
For \(n\geq1\), put
\[
 H_n=\ker(F\longrightarrow\Z/n),\qquad
                         x\longmapsto1,\quad y\longmapsto0.
\]
Its free profinite basis is
\[
             X_n=x^n,\qquad Y_j=x^jyx^{-j}\quad(0\leq j<n).
\]
Define the continuous surjection
\begin{equation}
\begin{aligned}
 \delta_n:H_n&\longrightarrow F,\\
 X_n&\longmapsto x,&
 Y_0&\longmapsto y,&
 Y_j&\longmapsto1\quad(1\leq j<n).
\end{aligned}
\label{eq-aq-full-kummer-opening}
\end{equation}
These are the maps of fundamental groups obtained from the
power covering \(t\mapsto t^n\) and the open inclusion
of \(\mathbf P^1\setminus(\{0,\infty\}\cup\mu_n)\) into
\(\mathbf P^1\setminus\{0,1,\infty\}\), with the
positive peripheral marking displayed above. In particular
\(\operatorname{exp}_y\delta_n=\ell_n\).

\begin{theorem}
\label{thm-aq-full-kummer-distribution}
For every \(g=(\lambda_g,f_g)\in G\) and every \(n\geq1\),
\begin{equation}
                     \delta_n(f_g)=y^{\rho_n(g)}f_g.
 \label{eq-aq-full-kummer-distribution}
\end{equation}
The normalized descendant is the same full GT element:
\begin{equation}
 D_n(g)=
    \bigl(\lambda_g,y^{-\rho_n(g)}\delta_n(f_g)\bigr)=g.
 \label{eq-aq-full-kummer-descendant}
\end{equation}
For all positive integers \(a,b,n\), the actual integral
cocycles satisfy
\begin{equation}
              \rho_{ab}=\rho_a+\rho_b,\qquad
              \rho_n=\sum_{q\mid n}v_q(n)\rho_q.
 \label{eq-aq-full-kummer-multiplicativity}
\end{equation}
\end{theorem}

\begin{proof}
Equation~\eqref{eq-aq-full-kummer-distribution} is
\cite[Theorem~8.1 and equation~(50)]{Enriquez2007}
with exactly the map
\eqref{eq-aq-full-kummer-opening}.
The theorem applies to full profinite GT.
Its \(c_n\) is \(\operatorname{exp}_y\delta_n\),
so its exponent is \(\ell_n(f_g)=\rho_n(g)\).
The alternative based action sometimes used with this
theorem is the explicit conjugate
\[
 \operatorname{Ad}(f_g)\Phi_g:
 \quad x\longmapsto f_gx^{\lambda_g}f_g^{-1},
 \qquad y\longmapsto y^{\lambda_g}.
\]
The word \(f_g\) in the distribution formula is unchanged.
Since \(f_g\in H_n\), this inner conjugation also acts
trivially on \(H_n^{\rm ab}\).
The sign of the present coordinate is the one fixed in
Lemma~\ref{lem-aq-ihara-cocycle} and its preceding
generator comparison.

The negative-index Schreier marking gives the identical
map. For \(0<j<n\),
\[
             x^{-j}yx^j=X_n^{-1}Y_{n-j}X_n,
\]
whose \(\delta_n\)-image is \(1\).
Index zero still maps to \(y\), and \(X_n\) still maps
to \(x\). Thus this change of Schreier representatives
introduces no change of the coefficient \(\ell_n\).
Multiplication of
\eqref{eq-aq-full-kummer-distribution} on the left by
\(y^{-\rho_n(g)}\) proves
\eqref{eq-aq-full-kummer-descendant}.

We give the covering-map calculation for multiplicativity.
The map \(\delta_b\) sends \(H_{ab}\) into \(H_a\),
because it divides the \(x\)-exponent by \(b\).
On the basis of \(H_{ab}\), it sends
\(x^{ab}\) to \(x^a\), which \(\delta_a\) sends to \(x\).
For \(0\leq j<ab\), write \(j=bq+r\) with
\(0\leq r<b\) and \(0\leq q<a\). Then
\[
                  Y_j=x^{bq}Y_rx^{-bq}.
\]
Its first image is \(1\) if \(r\ne0\), and otherwise
is \(x^qyx^{-q}\). The second map retains this last
element only for \(q=0\). Equality on this free basis
proves the exact identity
\begin{equation}
                    \delta_a\delta_b=\delta_{ab}
                               \quad\text{on }H_{ab}.
 \label{eq-aq-full-kummer-opening-composition}
\end{equation}
Every \(f_g\) belongs to this group. Hence
\[
\begin{aligned}
 y^{\rho_{ab}(g)}f_g
   &=\delta_{ab}(f_g)
     =\delta_a\bigl(\delta_b(f_g)\bigr)\\
   &=\delta_a\bigl(y^{\rho_b(g)}f_g\bigr)
     =y^{\rho_b(g)+\rho_a(g)}f_g.
\end{aligned}
\]
Cancel \(f_g\) on the right and apply the abelian
\(y\)-exponent. This gives
\(\rho_{ab}=\rho_a+\rho_b\) in \(\widehat{\Z}\).
It is the multiplicativity observation of
\cite[Remark~8.6]{Enriquez2007}, with its actual maps
specified here. Since \(\delta_1\) is the identity
and \(f_g\) has zero abelian exponent, \(\rho_1=0\).
Induction on the ordinary prime factorization gives
the second formula in
\eqref{eq-aq-full-kummer-multiplicativity}.
\end{proof}

In particular, the difference
\(\rho_{ab}-\rho_a-\rho_b\) is identically zero
integrally. Every divided mod-two defect formed from
that difference is therefore zero.

\subsection{Composition of multiplication ratios}

For the full beta coefficient already defined, put
\begin{equation}
 E_{n,g}(X)=
   \frac{\displaystyle\prod_{k=0}^{n-1}B_g(X,X^k)}
        {\displaystyle\prod_{\zeta^n=1}B_g(\zeta,X)}.
 \label{eq-aq-full-multiplication-ratio}
\end{equation}
At \(X=\omega\), followed by reduction modulo \(p\),
this is \(E_{p,n}(g)\) in
\eqref{eq-aq-anderson-defect}.
We compute at each coefficient prime after adjoining
the finitely many roots of unity needed in an evaluation.
All the beta factors are units. Equality at all finite
characters also gives equality in the corresponding
completed coefficient algebras: each finite group
algebra embeds in its characteristic-zero splitting
algebra, where the characters separate its elements.

\begin{lemma}
\label{lem-aq-multiplication-composition}
For all \(g,h\in G\) and all positive integers \(n\),
\begin{equation}
 E_{n,gh}(X)=E_{n,g}(X)E_{n,h}(X^{\lambda_g}).
 \label{eq-aq-multiplication-semilinear}
\end{equation}
For positive integers \(m,n\), let \(A\) be a complete
set of representatives of \(\mu_{mn}/\mu_m\).
Then
\begin{equation}
 E_{mn,g}(X)
     =E_{n,g}(X^m)
             \prod_{\alpha\in A}
                  \frac{E_{m,g}(\alpha X)}{E_{m,g}(\alpha)}.
 \label{eq-aq-multiplication-composition}
\end{equation}
\end{lemma}

\begin{proof}
Apply \eqref{eq-aq-full-alexander-cocycle} to the
numerator of \eqref{eq-aq-full-multiplication-ratio}
term by term. In its denominator, raising the
\(n\)-th roots to \(\lambda_g\) permutes them.
The resulting equality is
\eqref{eq-aq-multiplication-semilinear}.

For the second identity, use Ihara's gamma
factorization, in the same multiplicative notation:
\[
                 B_g(X,Y)=
                   \frac{\Gamma_g(X)\Gamma_g(Y)}
                        {\Gamma_g(XY)},\qquad \Gamma_g(1)=1;
\]
see \cite[\S2.3, p.~101]{Furusho2003} and
\eqref{eq-aq-anderson-gamma-expression}.
Telescoping gives
\begin{equation}
 E_{n,g}(X)=
   \frac{\displaystyle\prod_{\zeta\in\mu_n}\Gamma_g(\zeta X)}
        {\displaystyle\Gamma_g(X^n)
                \prod_{\zeta\in\mu_n}\Gamma_g(\zeta)}.
 \label{eq-aq-multiplication-gamma}
\end{equation}
Multiplying \(\Gamma_g\) by a character changes the
numerator and denominator by the same factor.

Using \eqref{eq-aq-multiplication-gamma} twice gives
\[
 \frac{E_{m,g}(\alpha X)}{E_{m,g}(\alpha)}
  =
  \frac{\displaystyle\prod_{\xi\in\mu_m}
                         \Gamma_g(\xi\alpha X)}
       {\displaystyle\prod_{\xi\in\mu_m}
                         \Gamma_g(\xi\alpha)}
       \frac{\Gamma_g(\alpha^m)}
            {\Gamma_g(\alpha^mX^m)}.
\]
As \(\alpha\) runs through \(A\), the pairs
\((\alpha,\xi)\) enumerate \(\mu_{mn}\) once.
The values \(\alpha^m\) enumerate \(\mu_n\) once,
because the kernel of the \(m\)-th power map on
\(\mu_{mn}\) is \(\mu_m\).
Multiply the last display over \(A\), and then
multiply by \(E_{n,g}(X^m)\).
Every intermediate \(\Gamma_g(\alpha^m)\) and
\(\Gamma_g(\alpha^mX^m)\) factor cancels.
The remaining expression is
\[
 \frac{\displaystyle\prod_{\zeta\in\mu_{mn}}
                          \Gamma_g(\zeta X)}
      {\displaystyle\Gamma_g(X^{mn})
                 \prod_{\zeta\in\mu_{mn}}\Gamma_g(\zeta)},
\]
which is \(E_{mn,g}(X)\).
This proves \eqref{eq-aq-multiplication-composition}
for every choice of representatives.
\end{proof}

\begin{corollary}
\label{cor-aq-dyadic-anderson}
Every \(g\in G\) satisfies all dyadic multiplication
identities in the chosen positive Kummer convention:
\begin{equation}
 E_{2^j,g}(X)
       =X^{-2^j\rho_{2^j}(g)}
       =X^{-j2^j\rho_2(g)}
                         \qquad(j\geq1).
 \label{eq-aq-dyadic-anderson}
\end{equation}
These are identities at every finite-character
specialization of the full beta coefficient.
\end{corollary}

\begin{proof}
The initial case is full duplication,
Theorem~\ref{thm-aq-full-duplication}:
\[
 E_{2,g}(X)
     =\frac{B_g(X,X)}{B_g(-1,X)}
     =X^{-2\rho_2(g)}.
\]
Apply \eqref{eq-aq-multiplication-composition} with
\(m=2\) and \(n=2^j\).
At each representative \(\alpha\), the initial case
gives
\[
             \frac{E_{2,g}(\alpha X)}{E_{2,g}(\alpha)}
                         =X^{-2\rho_2(g)}.
\]
There are \(2^j\) such representatives.
The preceding stage of the induction therefore yields
\[
\begin{aligned}
 E_{2^{j+1},g}(X)
  &=(X^2)^{-2^j\rho_{2^j}(g)}
                  X^{-2^{j+1}\rho_2(g)}\\
  &=X^{-2^{j+1}(\rho_{2^j}(g)+\rho_2(g))}
   =X^{-2^{j+1}\rho_{2^{j+1}}(g)}.
\end{aligned}
\]
The last equality is
\eqref{eq-aq-full-kummer-multiplicativity}.
That same formula gives
\(\rho_{2^j}=j\rho_2\), completing both equalities
in \eqref{eq-aq-dyadic-anderson}.
\end{proof}

\section{Primary actions and odd CM factors}
\label{sec-aq-primary-normalization}

Coprime quotients can be removed while preserving the corresponding primary part of the relative abelian group. We first prove the extension map, then apply it to the free pro-prime actions and the odd factors of the two elliptic CM representations.

\begin{lemma}[Coprime relative extension without an intersection assumption]
\label{lem-aq-coprime-relative}
Let \(G=RH\), with \(R\) closed normal and \(H\) closed.
Let \(E\triangleleft G\) be closed and contained in \(R\), and
suppose every finite quotient of \(R/E\) has order prime to \(r\).
For each finite abelian \(r\)-group \(A\), restriction gives a
bijection between continuous characters \(G\to A\) killing \(H\)
and continuous \(G\)-invariant characters \(E\to A\) killing
\(E\cap H\).
\end{lemma}

\begin{proof}
Let \(\chi:E\to A\) be such a character.
The quotient \(L=R/\ker\chi\) has the central finite
\(r\)-subgroup \(Z=E/\ker\chi\cong\chi(E)\), and \(L/Z\)
is pro-\(r'\).
It has a unique pro-\(r'\) complement to \(Z\).

Here is a direct proof of this splitting assertion.
In a finite central extension of a group \(Q\), of order
\(m\) prime to \(r\), by \(Z\), choose a section with normalized
two-cocycle \(c\). Define
\[
 b(q)=m^{-1}\sum_{t\in Q}c(q,t).
\]
The inverse of \(m\) acts on the finite \(r\)-group \(Z\).
Summing the cocycle identity over its last variable gives
\(c(q,t)=b(q)+b(t)-b(qt)\).
Correcting the section by \(-b\) therefore gives a homomorphic
section. Two such sections differ by a homomorphism \(Q\to Z\),
which is zero. The complement is unique.
For \(L\), pass through the cofinal open normal subgroups
\(U\) with \(U\cap Z=1\).
The unique complements in \(L/U\) are compatible and map onto
each other. Their inverse limit gives \(L=Z\times C\).

The \(G\)-action fixes \(Z\) pointwise and preserves its unique
complement. Projection therefore gives a continuous
\(G\)-invariant extension \(\theta:R\to A\).
It is unique, because \(R/E\) has no nonzero character in \(A\).
The restriction of \(\theta\) to \(R\cap H\) factors through
\((R\cap H)/(E\cap H)\), a closed subgroup of \(R/E\), and
hence vanishes.
Now \(\Phi(rh)=\theta(r)\) is well-defined, is a homomorphism
by normality and invariance, and is continuous by compactness.
It kills \(H\), and uniqueness on \(R\) proves uniqueness on
\(G\). The reverse restriction is immediate.
\end{proof}

\begin{theorem}[A prime-specific residual group]
\label{thm-aq-primary-residual}
For a prime \(r\), put
\[
 E_r=R_D\cap\bigcap_{p\ne r}\ker\Phi_p,
 \qquad X_r=H^1(N,\mathbf F_r)^G,
\]
where \(\Phi_p\) is the action on the free pro-\(p\) group.
Then \(E_r\) is closed and normal in \(G\), and
\begin{equation}
 B_{\max r}\cong
 \left(E_r/\overline{[G,E_r](E_r\cap H)}\right)_{\max r}. \label{eq-aq-primary-residual-1}
\end{equation}
For odd \(r\), restriction
\[
 X_r\longrightarrow H^1(E_r,\mathbf F_r)
\]
is injective.
For \(r=2\), its kernel is
\begin{equation}
 \bigoplus_{q\ {\rm odd}}\mathbf F_2\psi_q
                         \oplus\mathbf F_2\eta_3.       \label{eq-aq-primary-residual-2}
\end{equation}
Moreover \(E_r\) has infinite index in \(R_D\).
\end{theorem}

\begin{proof}
The normalized image \(\Phi_p(M)\) is pro-\(p\).
On each finite algebra
\(\mathbf F_p\langle S,T\rangle/(S,T)^d\), its action is
upper unitriangular because it fixes the associated graded.
These finite \(p\)-group actions separate normalized parameters.
Consequently
\[
 R_D/E_r\lhook\joinrel\longrightarrow
                    \prod_{p\ne r}\Phi_p(R_D)
\]
is pro-\(r'\).
Indeed every finite quotient of the closed image factors
through a finite collection of finite \(p\)-group coordinates,
with all \(p\ne r\).
Normality and closedness of \(E_r\) follow from its definition.

Apply Lemma~\ref{lem-aq-coprime-relative} with \(R=R_D\),
using the factorization \(G=R_DH\).
It identifies all finite abelian \(r\)-valued characters of
the two sides of \eqref{eq-aq-primary-residual-1}.
More directly, the natural map from the right side into
\(B_{\max r}\) is injective because these finite characters
separate points and all extend uniquely.
Its cokernel is a pro-\(r\) quotient of \(R_D/E_r\), so is
trivial. Compactness proves \eqref{eq-aq-primary-residual-1}.

A character of \(R_D\) with values in \(\mathbf F_r\) and
trivial on \(E_r\) factors through the pro-\(r'\) quotient
and is zero. Thus
\begin{equation}
 \ker\bigl(X_r\to H^1(E_r,\mathbf F_r)\bigr)
 =
 \ker\bigl(X_r\to H^1(R_D,\mathbf F_r)\bigr).             \label{eq-aq-primary-residual-3}
\end{equation}
For odd \(r\), a character in the latter kernel first vanishes
on \(D\), since \(D/R_D\) is pro-two.
It factors through the rational Kummer quotient \(N/D\).
Complex conjugation acts on this quotient by inversion.
Invariance therefore gives \(\chi=-\chi\), and hence
\(\chi=0\) in odd characteristic.
For \(r=2\), \eqref{eq-aq-primary-residual-3} gives \eqref{eq-aq-primary-residual-2} from Theorem~\ref{thm-aq-joint-radical-saturation}.

It remains to prove infinite index.
Choose an odd prime \(p\ne r\).
Only one nonzero arithmetic degree-three class at \(p\) is
needed. Its existence follows from
\cite[Remark~8.6, p.~151]{HainMatsumoto2003}; the outer-action
filtration is defined there in \S1, equation~(2), p.~120.
Choose an arithmetic representative \(t\in I_p^3H\) whose
degree-three outer class \(v\) is nonzero over \(\mathbf Q_p\).
In particular \(\lambda_p(t)=1\).

Choose \(h\in H\) with \(u=\lambda_p(h)=1+p\), let
\(b=[h,t]\), and let \(\varepsilon_p\in\widehat{\mathbf Z}\)
have \(p\)-component one and all other components zero.
Set
\begin{equation}
 z=b^{\varepsilon_p},\qquad
 w_p=hzh^{-1}z^{-\lambda(h)}.                            \label{eq-aq-primary-residual-4}
\end{equation}
The commutator \(b\) has full multiplier one.
Thus, for every \(\ell\ne p\), its normalized pro-\(\ell\)
image is killed by the power \(\varepsilon_p\).
Both \(z\) and \(w_p\) have trivial \(\ell\)-action for
\(\ell\ne p\).
All rational Kummer coordinates cancel exactly in \eqref{eq-aq-primary-residual-4},
because their conjugation weight on \(M\) is the full
multiplier \(\lambda(h)\). Therefore \(w_p\in E_p\cap H\).

Conjugation by multiplier \(u\) acts on the degree-three
outer class by \(u^3\); this is also immediate from the
linear scaling of a leading derivation.
The class of \eqref{eq-aq-primary-residual-4} is consequently
\begin{equation}
 \operatorname{gr}_{3,p}(w_p)
      =(u^3-u)(u^3-1)v\ne0.                             \label{eq-aq-primary-residual-5}
\end{equation}
Both factors are nonzero, also when \(p=3\).
Working with the outer class suffices to detect a
nontrivial action and avoids any additional signed
parameter comparison.
Its procyclic image has an infinite \(p\)-adic graded
coordinate.
Since \(E_r\subset\ker\Phi_p\), this gives an infinite
image in \(R_D/E_r\), proving infinite index.
\end{proof}

\begin{remark}\label{rem-aq-primary-scope}
The theorem does not assert \(G=E_rH\).
For odd \(r\), it proves injectivity of the indicated
restriction map; it does not compute \(X_r\).
The strictness argument uses one degree-three arithmetic
class and requires no full leading-lattice result at an
odd prime.
\end{remark}

\subsection{Finite cubic conditions and the common normalized subgroup}

Put
\[
 P_D=D\cap\bigcap_p\ker\Phi_p=E_2.
\]
For $\ell\ge5$, write
$\mathcal N_{3,\ell}=\{z\in(\Z_\ell[\omega])^\times:z\bar z=1\}$.
Its quotient by cubes is cyclic of order three: its residue norm-one group has order $\ell-\chi_{-3}(\ell)$, and cubing is an automorphism on its principal pro-$\ell$ subgroup. Define
\[
 d_{(3)}:D\longrightarrow
 \prod_{\ell\ge5}\mathcal N_{3,\ell}/\mathcal N_{3,\ell}^3,
 \qquad d_{(3)}(g)=(T_{g,\ell}\bmod\mathcal N_{3,\ell}^3)_\ell.
\]
This is a continuous homomorphism. Its kernel is $G$-normal: the integral similarity law for $T$ induces an automorphism of its full local norm-one image and preserves cubes. The full local image used here follows from Proposition~\ref{prop-aq-cm-cm-images} and the signed path comparison.

\begin{lemma}[Arithmetic vanishing of the cubic conditions]
\label{lem-aq-arithmetic-cubic-conditions}
The homomorphism $d_{(3)}$ vanishes on $D\cap H$.
\end{lemma}
\begin{proof}
Put $k=\Q^{\rm ab}$, $K_3=\Q(\omega)$ and
$A_3=\Gal(K_3^{\rm ab}/K_3)$. Complex conjugation $c$ acts on $A_3$, and
\[
 B_3^{\rm ar}=(c-1)A_3=\Gal(K_3^{\rm ab}/k).
\]
The equality follows by taking the closed derived subgroup in the semidirect product $A_3\rtimes\langle c\rangle$; the image of $c-1$ is compact. On $B_3^{\rm ar}$, conjugation acts by minus one. Every continuous character $\chi:B_3^{\rm ar}\to\F_3$ therefore extends to $A_3$: the map
\[
 a\longmapsto\chi\bigl((1-c)a/2\bigr)
\]
is defined on the pro-three component and restricts to $\chi$. It is anti-invariant under $c$.

Kummer theory over $K_3$, which contains $\mu_3$, identifies such anti-invariant characters with the invariant part of $K_3^\times/(K_3^\times)^3$. The sign changes because $c$ acts by minus one on $\mu_3$. That invariant part is exactly the image of $\Q^\times/(\Q^\times)^3$. Indeed restriction followed by norm is multiplication by two, while restriction of the norm on an invariant class is also twice that class; multiplication by two is invertible modulo three. Thus the maximal exponent-three subextension of $K_3^{\rm ab}/k$ is
\[
 k(q^{1/3}:q\text{ rational prime}),
\]
which lies in $L_{\rm rad}$.

The signed cubic representation identifies $B_3^{\rm ar}$ with $N_3(4)$: Proposition~\ref{prop-aq-cm-cm-images} gives its full image and equality of its kernel with the untwisted Tate kernel. Since $D\cap H=G_{L_{\rm rad}}$, its image lies in $N_3(4)^3$. Every local cube quotient used in $d_{(3)}$ consequently vanishes on that image.
\end{proof}

Let $T_{\rm odd},W_{\rm odd}$ denote the projections of the abelian adelic targets to their maximal pro-odd factors, and set
\[
 T_D=P_D\cap\ker d_{(3)},\quad
 U_D=T_D\cap\ker W_{\rm odd},\quad
 V_D=U_D\cap\ker T_{\rm odd}.
\]
Here ``pro-odd'' means that every finite quotient has odd order. Each group in the display is closed and $G$-normal. The successive quotients in $R_D\supseteq P_D\supseteq T_D\supseteq V_D$ are pro-odd: the first embeds in a product of the normalized pro-$p$ images for odd $p$, the second has exponent three, and the last embeds in the product of the two abelian pro-odd CM targets. Hence $R_D/V_D$ is pro-odd. Lemma~\ref{lem-aq-coprime-relative} gives an inclusion-induced isomorphism
\begin{equation}
 B(V_D)_{\max2}\xrightarrow{\ \sim\ }B_{\max2}.
 \label{eq-aq-primary-cm-relative}
\end{equation}
The kernel of $X_2$ on $V_D$ remains exactly $\Sigma_0$, because a quadratic character trivial on $V_D$ factors on $R_D$ through its pro-odd quotient.

\section{Tame cubic residue cocycles}
\label{sec-aq-cubic-tame-cocycles}

The tame cubic conditions in
Theorem~\ref{thm-aq-radical-cm-tame-gate} arise from
specified finite homology representations. Their exact
arithmetic values give crossed cocycles on $G$, and
their simultaneous kernels recover the cubic component
of the radical--CM compatibility condition.

For a prime $\ell\ge5$, choose a primitive cube root
$\omega\in\overline{\F}_\ell$ and put
\[
 n_\ell=\frac{\ell-\chi_{-3}(\ell)}3.
\]
The value $B_{g,\ell}(\omega,\omega)$ means the
finite-character specialization of the full beta
coefficient followed by reduction modulo $\ell$.
The coefficient module $\F_3(1)$ has the action
$g\cdot a=\lambda_g a\pmod3$.

\begin{theorem}
\label{thm-aq-cubic-tame-cocycles}
For $g\in N$ the formula
\begin{equation}
       \omega^{c_{\ell,3}(g)}
                  =B_{g,\ell}(\omega,\omega)^{n_\ell}
 \label{eq-aq-cubic-tame-character}
\end{equation}
defines a continuous homomorphism $c_{\ell,3}:N\to\F_3$,
independent of the choice of the primitive cube root.
It satisfies
\[
 c_{\ell,3}(aga^{-1})=\lambda_a c_{\ell,3}(g),\qquad
 c_{\ell,3}(h)=-\ell\rho_\ell(h)\pmod3
                                      \quad(h\in N\cap H).
\]
Consequently
\begin{equation}
          \Xi_{\ell,3}(g)=c_{\ell,3}(g)+\ell\rho_\ell(g)
                                       \pmod3\quad(g\in N)
 \label{eq-aq-cubic-tame-relative}
\end{equation}
extends uniquely to a continuous crossed cocycle
$\Xi_{\ell,3}:G\to\F_3(1)$ which is zero on $H$.
Its exact extension is
\begin{equation}
                     \Xi_{\ell,3}(nh)=\Xi_{\ell,3}(n)
                             \qquad(n\in N,\ h\in H).
 \label{eq-aq-cubic-tame-extension}
\end{equation}
\end{theorem}

\begin{proof}
The scalar $z=B_{g,\ell}(\omega,\omega)$ belongs to
the residue norm-one torus. In the split case this
torus is $\F_\ell^\times$, by projection to one of
the two components; in the inert case it is
$\ker(N:\F_{\ell^2}^\times\to\F_\ell^\times)$.
Its order is respectively $\ell-1$ or $\ell+1$,
equal to $3n_\ell$. Hence $z^{n_\ell}\in\mu_3$
and defines the exponent in
\eqref{eq-aq-cubic-tame-character} uniquely.

The inverse primitive root replaces $z$ by $z^{-1}$
through unitarity, and replaces the base $\omega$ by
$\omega^{-1}$. These two inversions leave the exponent
unchanged. The multiplicative law for $B$ on $N$
proves additivity. All evaluations take place in finite
coefficient rings, so the character is continuous.
The conjugation law following
\eqref{eq-aq-full-alexander-cocycle} is
\[
 B_{aga^{-1}}(X,Y)=B_g(X^{\lambda_a},Y^{\lambda_a})
                                      \quad(g\in N).
\]
At a cube root the substitution is either the identity
or simultaneous inversion. With the chosen base
$\omega$ fixed, this gives the stated equivariance
by $\lambda_a\bmod3$.

For $h\in N\cap H$, apply
Proposition~\ref{prop-aq-arithmetic-multiplication-constant}
with multiplication index $\ell$ and $X=\omega$.
Adjoin the $\ell$th roots of unity to the integral
coefficient ring before reducing. They all reduce to
$1$ in characteristic $\ell$, so every denominator
factor reduces to $B_h(1,\omega)=1$.
In the numerator, the terms with $k\equiv0\pmod3$
are one by boundary normalization; those with
$k\equiv2\pmod3$ are one by the inverse-pair
identity on $N$. The remaining terms are $z$.
Their number among $0\leq k<\ell$ is
$(\ell-1)/3$ for $\ell\equiv1\pmod3$ and
$(\ell+1)/3$ for $\ell\equiv2\pmod3$, exactly
$n_\ell$. Therefore
\[
                  z^{n_\ell}=\omega^{-\ell\rho_\ell(h)},
\]
which proves the arithmetic value with its sign.

Both terms in \eqref{eq-aq-cubic-tame-relative}
are additive on $N$ and equivariant for $\F_3(1)$;
their sum vanishes on $N\cap H$.
Two decompositions $nh=n'h'$ differ by an element
of $N\cap H$, so
\eqref{eq-aq-cubic-tame-extension} is well defined.
The multiplication map $N\times H\to G=NH$ is a
surjection from a compact space to a Hausdorff space
and hence is a quotient map. The extension is
continuous because its pullback is continuous.
Finally
\[
 (nh)(n'h')=n(hn'h^{-1})hh'
\]
and equivariance give
$\Xi_{\ell,3}(gg')=\Xi_{\ell,3}(g)+
\lambda_g\Xi_{\ell,3}(g')$. Restriction to $N$
and vanishing on $H$ force the displayed extension,
so it is unique.
\end{proof}

The character in \eqref{eq-aq-cubic-tame-character}
is realized on the compactification of
$v^3=t(t-1)$, namely $Y^2=4v^3+1$ with $Y=2t-1$.
Its monodromy sends $x,y$ to $1\in C_3$.
At the nontrivial deck character $\omega$, the
cellular boundary map is
$(\omega-1,\omega-1)$ and its kernel is spanned by
$(1,-1)$. The multiplier-one Fox matrix acts on this
line by $B_g(\omega,\omega)$.
The three boundary points are fully ramified and their
puncture homology is deck-invariant. Compactification
therefore leaves this nontrivial character space
unchanged. Reduction modulo $\ell$ is the actual
finite representation used above.

\begin{corollary}[The simultaneous cubic kernel]
\label{cor-aq-cubic-tame-kernel}
For the specified homomorphism $d_{(3)}$ on $D$,
\begin{equation}
 \ker d_{(3)}
       =\bigcap_{\ell\ge5}\ker(c_{\ell,3}|_D)
       =D\cap\bigcap_{\ell\ge5}\ker\Xi_{\ell,3}.
 \label{eq-aq-cubic-tame-kernel}
\end{equation}
This is also the kernel of
$D\to N_3(4)/N_3(4)^3$, $g\mapsto T_g\bmod N_3(4)^3$.
In particular intersecting
\eqref{eq-aq-cubic-tame-kernel} with $R_D$ gives
\[
       R_D\cap\ker d_{(3)}
          =R_D\cap\bigcap_{\ell\ge5}\ker\Xi_{\ell,3}.
\]
\end{corollary}

\begin{proof}
On $D$ the integral cubic comparison identifies $T_g$
with $B_g^{\rm ad}(\omega,\omega)$ or its quadratic
conjugate. The sign is one because $\psi_3|_D=0$.
In the local norm-one torus at $\ell\ge5$, cubing
is bijective on the principal pro-$\ell$ kernel of
reduction. Its residue group is cyclic of order
$3n_\ell$, so a residue is a cube precisely when
its $n_\ell$th power is one. Conjugation is inversion
and preserves this condition. Thus the local kernel
of $d_{(3)}$ is exactly $\ker(c_{\ell,3}|_D)$.

The two-component of $N_3(4)$ is pro-two, so cubing
is an automorphism there. Lemma~\ref{lem-aq-wild-three-cube}
places $T_{g,3}$ in the cube subgroup for every $g\in D$.
An element of a product of abelian groups is a cube
exactly when each component is a cube: choose the
roots component by component. These two components
and the tame conditions therefore give the kernel
of the full product cube quotient. Finally every
$\rho_\ell$ vanishes on $D$, so
$\Xi_{\ell,3}|_D=c_{\ell,3}|_D$. This proves all
displayed equalities as equalities of closed subgroups.
\end{proof}

\section{The exact joint odd CM image on the primary kernel}
\label{sec-aq-exact-joint-odd-cm-image}

We use the groups
\[
 M=\ker\lambda,\qquad
 P_D=D\cap\bigcap_p\ker\Phi_p,\qquad
 T_D=P_D\cap\ker d_{(3)},
\]
\[
 U_D=T_D\cap\ker W_{\rm odd},\qquad
 V_D=U_D\cap\ker T_{\rm odd}.
\]
Here \(D\) is the joint rational Kummer kernel inside \(M\),
\(\Phi_p\) is the free pro-\(p\) action, and
\(T,W\) are the corrected cubic and harmonic CM homomorphisms.
For a set of primes, its primary idempotent in
\(\widehat{\mathbf Z}\) has component one at those primes
and zero at the others; \(\varepsilon_p\) denotes a single
primary idempotent. All profinite powers below are taken
in the closed procyclic subgroup generated by their argument.

For a coefficient prime \(\ell\), write
\[
 \mathcal N_{3,\ell}
  =\{z\in(\mathbf Z_\ell[\omega])^\times:z\bar z=1\},
 \qquad \omega^2+\omega+1=0,
\]
and let \(\mathcal N_{3,\ell,\rm odd}\) be its maximal
pro-odd factor. Put
\begin{equation}\label{eq-aq-exact-joint-odd-1}
\mathcal A_4=N_4(4)_{\rm odd},\qquad
 \mathcal C_3=
 \prod_{\ell\ge5}\bigl(\mathcal N_{3,\ell,\rm odd}\bigr)^3.
\end{equation}
We regard \(\mathcal C_3\) as a subgroup of \(N_3(4)_{\rm odd}\)
by putting the identity at coefficient primes two and three.
At two the level-four subgroup already has trivial odd factor.
The identity at three is an additional restriction.

\begin{theorem}\label{thm-aq-exact-joint-odd-cm-image}
The full and arithmetic joint images on \(T_D\) agree:
\begin{equation}\label{eq-aq-exact-joint-odd-2}
\begin{split}
 (T_{\rm odd},W_{\rm odd})(T_D)
   &=(T_{\rm odd},W_{\rm odd})(T_D\cap H)\\
   &=\mathcal C_3\times\mathcal A_4.
 \end{split}
\end{equation}
Moreover
\begin{equation}\label{eq-aq-exact-joint-odd-3}
T_{\rm odd}(U_D)=T_{\rm odd}(U_D\cap H)=\mathcal C_3.
\end{equation}
Consequently
\begin{equation}\label{eq-aq-exact-joint-odd-4}
T_D/V_D\cong\mathcal C_3\times\mathcal A_4,\qquad
 U_D/V_D\cong\mathcal C_3,
\end{equation}
and
\begin{equation}\label{eq-aq-exact-joint-odd-5}
T_D=V_D(T_D\cap H),\qquad
 U_D=V_D(U_D\cap H).
\end{equation}
These are internal factorizations of the indicated groups.
\end{theorem}

\subsection{The upper bound, including the wild coefficient prime}

\begin{lemma}\label{lem-aq-wild-three-primary-kernel}
For every \(g\in P_D\), the entire coefficient-three cubic
frame is the identity:
\[
                              T_{g,3}=1.
\]
\end{lemma}

\begin{proof}
The action \(\Phi_3(g)\) is the identity.
Hence its beta multiplier in the pro-three metabelian
quotient is the constant series one in
\(\mathbf Z_3[[X-1,Y-1]]\).
Specialization \(X=Y=\omega\) is continuous: in
\(\mathbf Z_3[\omega]\), the element \(\omega-1\) is
topologically nilpotent. Equivalently the corresponding
character of the abelianization has three-power order,
so it factors through the pro-three abelianization.
Thus the coefficient-three value of \(B_g(\omega,\omega)\)
is one.

Apply the integral cubic comparison,
Proposition~\ref{prop-aq-cubic-frame-character}.
It identifies \(T_g\) with \(B_g(\omega,\omega)\) or its
conjugate on \(D\); the sign is one there.
Since \(P_D\subset D\), the asserted identity follows.
This uses the integral comparison at the ramified coefficient
prime, not a reduction modulo three.
\end{proof}

For $g\in T_D$, the definition of $d_{(3)}$ says that $T_{g,\ell}$ is a cube in $\mathcal N_{3,\ell}$ for every $\ell\ge5$. At these primes cubing is an automorphism on the principal
pro-\(\ell\) subgroup; the only condition is on the
three-primary part of the finite residue torus.
Lemma~\ref{lem-aq-wild-three-primary-kernel} supplies the
coefficient-three identity, and the coefficient-two odd
factor is trivial. Therefore
\begin{equation}\label{eq-aq-exact-joint-odd-6}
(T_{\rm odd},W_{\rm odd})(T_D)
        \subset\mathcal C_3\times\mathcal A_4.
\end{equation}

\subsection{Local arithmetic inertia in the cubic CM representation}

We use Tate representations for the arithmetic
constructions below. On \(D\cap H\) the signed path
comparison identifies their odd projections with the
corrected frames. The central two-primary correction in
the cubic comparison has no effect on these projections.

\begin{lemma}\label{lem-aq-local-cubic-cm-inertia}
Let \(\ell\ge5\), let
\(e_\ell=v_3(\ell-\chi_{-3}(\ell))\), and let
\(Z_\ell\) be the cyclic three-Sylow subgroup of
\(\mathcal N_{3,\ell}\), of order \(3^{e_\ell}\).
There exists an arithmetic element
\[
 x_\ell\in M\cap H\cap\bigcap_p\ker\Phi_p
\]
whose uncorrected cubic Tate value is supported only at \(\ell\)
and generates \(Z_\ell\).
\end{lemma}

\begin{proof}
Write \(K=\mathbf Q(\omega)\), \(O=\mathbf Z[\omega]\), and
\(\pi=1-\omega\).
Proposition~\ref{prop-aq-cm-cm-images} gives
\begin{equation}\label{eq-aq-exact-joint-odd-7}
\varrho_3(G_K)=
 \{u\in\widehat O^\times:u\equiv1\pmod{2\pi}\}.
\end{equation}
The reduction of \(\mu_6\) onto
\((O/(2\pi))^\times\) is an isomorphism.
Thus \eqref{eq-aq-exact-joint-odd-7} is the unique set of representatives of
\(\widehat O^\times/\mu_6\).
CM reciprocity
\cite[Theorem~12.27, p.~124]{MilneMF110} identifies the
inertia of a prime \(\mathfrak l\) over \(\ell\) with the
local units supported at \(\mathfrak l\), modulo \(\mu_6\).
Because \(\mathfrak l\nmid6\), those supported units already
satisfy the normalization in \eqref{eq-aq-exact-joint-odd-7}.
Consequently their Tate image is the same supported
unit group, up to inversion and the choice of the CM
embedding. In particular its three-primary finite image
is full.

Choose \(\tau\) in this arithmetic inertia with three-primary
Tate value generating that local three-Sylow group, and
replace it by \(\tau^{\varepsilon_3}\).
If \(\ell\) splits in \(K\), its Tate value is, up to orientation,
\((\zeta,1)\), where \(\zeta\) generates the three-Sylow
subgroup of \(\mathbf Z_\ell^\times\).
If \(\ell\) is inert, its value is a generator of the
three-Sylow subgroup in the unramified quadratic unit group.
This latter subgroup has norm one, since \(3\nmid\ell-1\).

Let \(c\) be complex conjugation and set
\[
                         x_\ell=[c,\tau]^{\varepsilon_3}.
\]
The commutator has full multiplier one.
At every coefficient prime \(p\ne\ell\), its free pro-\(p\)
action is trivial because arithmetic inertia at \(\ell\)
acts trivially there
\cite[\S8.5, p.~151]{HainMatsumoto2003}.
At \(p=\ell\), its normalized image is pro-\(\ell\),
so the subsequent three-primary power kills that image.
Thus \(x_\ell\) has every primary action trivial.

Its cubic Tate value is the ratio \(\bar u/u\) of the
chosen local unit.
At a split prime this is \((\zeta^{-1},\zeta)\).
At an inert prime it is \(u^{-2}\), because the
three-Sylow subgroup has norm one.
In both cases it generates \(Z_\ell\), since two is
prime to three. It is supported only at \(\ell\), and
the power \(\varepsilon_3\) leaves it unchanged.
\end{proof}

\subsection{Realizing every permitted cubic component}

We will repeatedly use two elementary facts.
The image of \(\ker\lambda_p\) under \(\Phi_p\) is pro-\(p\):
it acts trivially on the Frattini quotient of the free
pro-\(p\) group, and the kernel of that finite linear action
on automorphisms is pro-\(p\).
Also, for \(a\in M\), every rational Kummer cocycle satisfies
\[
 \rho_q(hah^{-1})=\lambda(h)\rho_q(a),\qquad
 \rho_q([h,a])=(\lambda(h)-1)\rho_q(a).
\]
Thus complementary primary orders kill the corresponding
normalized free-group actions, and the displayed formulas
give exact cancellation of the full adelic Kummer values.

Choose once and for all an arithmetic pro-two element
\(h_3\) whose full multiplier is \(-1\) at three and one
at every other prime. It fixes \(\mathbf Q(i)\) and
conjugates \(\mathbf Q(\sqrt{-3})\).

First consider a prescribed cubic odd value in the product of the Sylow subgroups for odd primes
different from three.
Proposition~\ref{prop-aq-cm-cm-images} supplies a
multiplier-one lift \(m\).
Take its primary power \(a=m^\varepsilon\), where
\(\varepsilon\) is one at primes other than two and three
and zero at those two primes.
The uncorrected cubic Tate value of \(a\) is the prescribed
value; the central two-primary correction has disappeared.

The commutator \([h_3,a]\) has every primary action trivial.
At two and three use the primary order of \(a\); at all
other primes use that \(h_3\) is pro-two with local
multiplier one.
Its rational Kummer values vanish, since those of \(a\)
are supported where the multiplier of \(h_3\) is one.
It is arithmetic, so its cubic defect vanishes.
Its harmonic CM value is one, because \(h_3\) fixes
\(\mathbf Q(i)\). Its cubic odd value is the inverse
square of the prescribed value.
Since squaring is an automorphism on an odd group, this
realizes the entire part of \(\mathcal C_3\) of primary
order prime to three inside \(U_D\cap H\).

It remains to realize \(Z_\ell^3\) for each \(\ell\ge5\).
Let \(x_\ell\) be as in
Lemma~\ref{lem-aq-local-cubic-cm-inertia}, with cubic value
\(z_\ell\) generating \(Z_\ell\).
Choose \(h_4\in H\) with multiplier four at three and one
at every other prime, and put
\[
 y_\ell=h_4x_\ell h_4^{-1}x_\ell^{-\lambda(h_4)}.
\]
Every primary action remains trivial.
All rational Kummer values cancel by their multiplier-one
conjugation law, so \(y_\ell\in P_D\cap H\).
The element \(h_4\) fixes the cubic CM field, and \(x_\ell\)
has a three-primary Tate value. Therefore
\[
                       \varrho_3(y_\ell)=z_\ell^{-3}.
\]
Now set
\[
                            w_\ell=[h_3,y_\ell].
\]
It still belongs to \(P_D\cap H\), hence to \(T_D\cap H\).
The harmonic value is one because \(h_3\) fixes
\(\mathbf Q(i)\).
The cubic odd value is \(z_\ell^6\), which generates
\(Z_\ell^3\). Thus \(w_\ell\in U_D\cap H\) realizes the
full permitted three-primary subgroup at the single
coefficient prime \(\ell\), with identity at the others.

The image of the compact group \(U_D\cap H\) is closed.
It contains every such finite coordinate axis, their
finite products, and therefore the full product of the
groups \(Z_\ell^3\). Combining this with the preceding
prime-to-three construction gives
\begin{equation}\label{eq-aq-exact-joint-odd-8}
T_{\rm odd}(U_D\cap H)=\mathcal C_3.
\end{equation}
No convergence of an ordered infinite noncommuting product
has been assumed.

\subsection{Separating the harmonic component}

For any \(v\in\mathcal A_4\), the harmonic arithmetic image of Proposition~\ref{prop-aq-cm-cm-images} supplies \(m\in M\cap H\) with that odd
harmonic value.
Take \(a=m^{1-\varepsilon_2}\).
Choose the arithmetic pro-two element \(h_2\) with
multiplier \(-1\) at two and one at every odd prime.
The commutator \([h_2,a]\) belongs to \(T_D\cap H\) by
the following computation:
at coefficient two the odd power kills the normalized action of $a$; at every odd coefficient prime the pro-two element $h_2$ has local multiplier one and hence trivial normalized action. The Kummer values of $a$ have odd primary support, where $\lambda(h_2)=1$, so those of the commutator vanish. Arithmetic vanishing from Lemma~\ref{lem-aq-arithmetic-cubic-conditions} gives its cubic conditions.
It has harmonic odd value \(v^{-2}\).

In addition, \(h_2\) fixes the cubic CM field, since its
multiplier at three is one.
Its uncorrected cubic Tate action therefore commutes with that
of \(a\), and its cubic odd commutator value is one.
It follows that the joint arithmetic image contains
\[
                         \{1\}\times\mathcal A_4.
\]
Together with \eqref{eq-aq-exact-joint-odd-8}, it contains
\(\mathcal C_3\times\mathcal A_4\).
The upper bound \eqref{eq-aq-exact-joint-odd-6} proves \eqref{eq-aq-exact-joint-odd-2} and \eqref{eq-aq-exact-joint-odd-3}.

The kernel of the joint map on \(T_D\) is \(V_D\).
Compactness gives \eqref{eq-aq-exact-joint-odd-4}.
For each element of \(T_D\), choose an arithmetic member
of \(T_D\) with the same pair of odd CM values and divide
by it. This proves the first equality in \eqref{eq-aq-exact-joint-odd-5}.
The same argument on \(U_D\), using \eqref{eq-aq-exact-joint-odd-8}, proves the second.

\begin{remark}[Internal factorization and relative coinvariants]\label{rem-aq-odd-cm-internal-factorization}
The quotients in \eqref{eq-aq-exact-joint-odd-4} are pro-odd, so the inclusion-induced identification \eqref{eq-aq-primary-cm-relative} and the original $X_2$ restriction kernel apply.
The internal factorizations in \eqref{eq-aq-exact-joint-odd-5} do not, by themselves,
identify the full relative coinvariant quotients.

For a precise counterexample, let \(p\) be odd and let
\(G=\langle a,b,c\rangle\) be the order-\(p^3\) Heisenberg
group, with \(c\) central, \([a,b]=c\), and each generator
of order \(p\). Put
\[
 H=\langle b\rangle,\qquad T=\langle b,c\rangle,\qquad
 V=\langle c\rangle.
\]
Both \(T,V\) are \(G\)-normal and \(T=V(T\cap H)\).
Nevertheless
\[
 V/[G,V](V\cap H)\cong C_p,\qquad
 T/[G,T](T\cap H)=1.
\]
The character of \(V\) sending \(c\) to one extends to \(T\)
by sending \(b\) to zero, but this extension is not
\(G\)-invariant: conjugation by \(a\) sends \(b\) to \(bc\).
Thus cross-conjugation of \(T\cap H\) by \(G\) is a real
additional obstruction. No full relative coinvariant
identification is inferred from \eqref{eq-aq-exact-joint-odd-5}.
\end{remark}

\section{Simultaneous quadratic arithmetic normalization}
\label{sec-aq-quadratic-normalization}

The complete arithmetic basis now gives the entire coefficient-two cubic image and permits every lifted quadratic family to be removed at once. The proof uses the comparison of annihilators in Lemma~\ref{lem-aq-relative-normal-factor} and compactness of the arithmetic image.

Let $\mathcal S\subseteq X_2$ be the image of the section in Theorem~\ref{thm-aq-quadratic-section}. Thus
\[
 \mathcal S=\F_2\eta_3\oplus\bigoplus_{p\ {\rm odd}}\F_2\psi_p
 \oplus\bigoplus_{p\ {\rm odd}}\F_2\nu_p
 \oplus\bigoplus_{p<q\ {\rm odd}}\F_2\xi_{p,q},
\]
where all characters are restricted to $N$. Put
\[
 \mathcal I=\{(p,q):p<q\text{ odd primes}\},\qquad
 \mathcal P=\prod_{p\ge5}\F_2\times\prod_{(p,q)\in\mathcal I}\F_2,
\]
\[
 R_{\rm quad}=R_D\cap\ker\mathfrak t_2
          \cap\bigcap_{p\ge5}\ker\nu_p
          \cap\bigcap_{(p,q)\in\mathcal I}\ker\xi_{p,q},
 \qquad V_{\rm quad}=V_D\cap R_{\rm quad}.
\]
All intersections are closed and $G$-normal.

\begin{theorem}[Complete simultaneous normalization]
\label{thm-aq-quadratic-normalization}
The joint map
\[
 (\mathfrak t_2,(\nu_p)_{p\ge5},(\xi_{p,q})_{\mathcal I})
       :R_D\longrightarrow\mathcal U\times\mathcal P
\]
is surjective already on $V_D\cap H$. In particular it is surjective on each of $R_D$, $V_D$ and $R_D\cap H$. Its kernels give inclusion-compatible quotient isomorphisms
\[
 R_D/R_{\rm quad}\cong\mathcal U\times\mathcal P,
 \qquad V_D/V_{\rm quad}\cong\mathcal U\times\mathcal P.
\]
Moreover
\[
 G=R_{\rm quad}H,\qquad
 B(R_{\rm quad})\xrightarrow{\ \sim\ }B,\qquad
 B(V_{\rm quad})_{\max2}\xrightarrow{\ \sim\ }B_{\max2},
\]
where the maps are induced by inclusion. Inclusion also induces an isomorphism
$R_{\rm quad}/V_{\rm quad}\to R_D/V_D$ preserving the arithmetic image. This quotient is pro-odd.

The kernels of restriction of the original $X_2$ to $R_{\rm quad}$ and to $V_{\rm quad}$ are both exactly $\mathcal S$. Their images are, respectively, all continuous $G$-invariant quadratic characters of those groups that vanish on their arithmetic intersections. Each restriction therefore identifies $X_2/\mathcal S$ with the corresponding relative character space. The subgroups $R_{\rm quad}$ and $V_{\rm quad}$ have infinite index in $R_D$ and $V_D$, respectively.
\end{theorem}
\begin{proof}
Write $J=R_D\cap H$. Theorem~\ref{thm-aq-joint-radical-saturation} gives $G=R_DH$ and says that the kernel of $X_2$ on $R_D$ is $\Sigma_0$. Lemma~\ref{lem-aq-relative-normal-factor} identifies its arithmetic image with the annihilator of $J$ in $Y_2$. The basis character $\kappa_{2,3}$ is independent of that image. Hence its restriction to $J$ is nonzero.

On $R_D\subset D$, Proposition~\ref{prop-aq-cubic-frame-character} gives $\tau=\nu_3$, because $\psi_3=0$. Since $\nu_3|_K=\kappa_{2,3}$, some $j\in J$ has $\tau(j)=1$. Lemma~\ref{lem-aq-cubic-logarithmic-character} makes $\mathfrak t_2(j)$ a topological generator of $\mathcal U$. The image of the compact group $J$ is closed, so
\begin{equation}
 \mathfrak t_2(J)=\mathfrak t_2(R_D)=\mathcal U.
 \label{eq-aq-cubic-two-surjectivity}
\end{equation}
In particular $R'=R_D\cap\ker\mathfrak t_2$ satisfies $G=R'H$, by matching a cubic value arithmetically.

A character in $X_2$ vanishing on $R'$ restricts on $R_D$ to a quadratic character of $R_D/R'\cong\mathcal U\cong\Z_2$. Subtracting zero or $\tau$ leaves a character in $\Sigma_0$. Thus the kernel on $R'$ is exactly $\Sigma_0\oplus\F_2\tau$. Its arithmetic image is the span of $\eta_3$, all $\psi_p$, and $\kappa_{2,3}$. The complete basis theorem makes the remaining $\kappa_{2,p}$ for $p\ge5$ and $\kappa_{p,q}$ independent modulo that span. Applying Lemma~\ref{lem-aq-relative-normal-factor} to $R'$ proves that their restrictions to $R'\cap H$ remain independent.

The joint image of $R'\cap H$ in $\mathcal P$ is compact. A proper closed subgroup of this product has a nonzero finite-coordinate linear annihilator: separate a point outside the subgroup by a basic open set, pass to that finite product, and choose a nonzero linear functional on the quotient. Such a functional would contradict the just-proved independence. Therefore $R'\cap H\to\mathcal P$ is onto. Combined with \eqref{eq-aq-cubic-two-surjectivity}, this proves the full joint surjectivity on $J$: first match $\mathcal U$, then correct the remaining coordinates with an element of $R'\cap H$.

The same map is onto on $V_D\cap H$. Its image inside the abelian pro-two group $\mathcal U\times\mathcal P$ is a compact subgroup. The quotient by that image is a quotient of
$J/(V_D\cap H)$, a pro-odd subgroup quotient of $R_D/V_D$. It is also pro-two, so it is trivial. The identical argument gives surjectivity on $V_D$, and compactness identifies the two displayed quotient groups.

Matching all joint coordinates of an element of $R_D$ by an element of $V_D\cap H$ proves
\[
 R_D=R_{\rm quad}(V_D\cap H).
\]
This gives $G=R_{\rm quad}H$ and the isomorphism
$R_{\rm quad}/V_{\rm quad}\to R_D/V_D$. To check the arithmetic image, apply the same matching to an element of $R_D\cap H$; the remainder belongs to $R_{\rm quad}\cap H$. The quotient is pro-odd. Lemmas~\ref{lem-aq-relative-normal-factor} and \ref{lem-aq-coprime-relative} now give the two relative abelian isomorphisms, with their inclusion maps.

A character in $X_2$ killing $R_{\rm quad}$ restricts on $R_D$ to a finite sum of $\tau$, the $\nu_p$ for $p\ge5$, and the $\xi_{p,q}$. Subtracting this sum leaves a member of $\Sigma_0$. Since $\nu_3=\tau+\psi_3$, this space is exactly $\mathcal S$. Conversely each member of $\mathcal S$ kills $R_{\rm quad}$. The equality of kernels on $V_{\rm quad}$ follows because $R_{\rm quad}/V_{\rm quad}$ is pro-odd.

Finally $X_2=\Hom(B,\F_2)\oplus\mathcal S$. The relative summand restricts, through the two inclusion-induced quotient isomorphisms, onto the stated spaces of characters vanishing on the arithmetic intersections. This proves both the image and quotient assertions. The factor $\mathcal U\cong\Z_2$ in each joint image proves infinite index.
\end{proof}

\section{Cyclotomic CM scalars and their arithmetic images}
\label{sec-aq-cm-general}

We retain the closed normal groups $R_{\rm quad}$ and $V_{\rm quad}$
of Theorem~\ref{thm-aq-quadratic-normalization}. In particular,
$G=R_{\rm quad}H$, the quotient $R_{\rm quad}/V_{\rm quad}$ is
pro-odd, and $R_{\rm quad}\subset D$. The cyclotomic CM covers
give further quotients of these groups. We determine their local
arithmetic images integrally, including their finite signs, and
then give an exact global criterion in terms of real units.

Fix a prime $p\geq5$, put $h=(p-1)/2$, and choose a primitive
residue $g$ modulo $p$. Our notation for the coefficient algebra is
\begin{equation}
\begin{gathered}
 K_p=\Q(\zeta_p),\qquad K_p^+=\Q(\zeta_p+\zeta_p^{-1}),\qquad
 \mathcal O_p=\Z[\zeta_p]\otimes\Z_2,\\
 \Gamma_p=\operatorname{Gal}(K_p/\Q)=\langle s\rangle,
 \qquad s(\zeta_p)=\zeta_p^g,\qquad c=s^h,\\
 U_p=1+2\mathcal O_p,\qquad
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad P_p=(s-1)T_p.
\end{gathered}
\label{eq-aq-cm-local-groups}
\end{equation}
An operator $A=\sum n_j s^j$ acts on units by
$A(u)=\prod s^j(u)^{n_j}$; thus $(s-1)u=s(u)/u$.
The notation extends continuously to coefficients in $\Z_2$ on
the abelian pro-$2$ groups in \eqref{eq-aq-cm-local-groups}.

The full compact-homology representation of the cover
\[
 C_p:\quad w^p=t(t-1)
\]
is the representation $\varrho_{p,2}$ constructed in
Theorem~\ref{thm-aq-coefficient-two-cross-cups}. Its deck
generator $\Delta_p$ satisfies
\[
 \varrho_{p,2}(a)\Delta_p\varrho_{p,2}(a)^{-1}
       =\Delta_p^{\lambda(a)\bmod p}.
\]
The nontrivial deck eigencharacters each occur once. Integral
compact homology is free of rank one over $\mathcal O_p$:
each factor of this finite unramified algebra is a discrete
valuation ring, and its summand is torsion-free with rational
rank one. Hence the deck centralizer is $\mathcal O_p$.
On $M=\ker\lambda$ the representation is scalar. Remove its
odd Teichmuller component in every factor and denote the resulting
homomorphism by
\begin{equation}
 h_p:M\longrightarrow U_p.
\label{eq-aq-cm-scalar-definition}
\end{equation}
The polarization and the duplication identity place $h_p(N)$
in $T_p$. For $a\in G$ and $m\in M$ the full representation
gives the exact equivariance
\begin{equation}
 h_p(ama^{-1})=[\lambda(a)\bmod p]\bigl(h_p(m)\bigr).
\label{eq-aq-cm-scalar-equivariance}
\end{equation}
In particular all scalar kernels used below are closed and normal.

\subsection{The reflex operator and the full local torus}

Define the sequence of period $2h$
\[
 \varphi_k=\begin{cases}
 1,&\text{the least positive residue of }g^{-k}\text{ is at most }h,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k.
\]
The index $-1$ is interpreted modulo $2h$. Let
\[
 \Phi_p^*=\sum_{a=1}^{h}[a^{-1}],\qquad
 \mathcal R_p=\Z_2[s]/(s^h+1).
\]

\begin{proposition}
\label{prop-aq-cm-integral-reflex}
The following identities hold integrally:
\begin{equation}
 (s-1)\Phi_p^*=(c-1)Q_p(s)\quad\text{in }\Z[\Gamma_p],
 \qquad Q_p(1)\in\{1,-1\},
 \qquad (s-1)\Phi_p^*(U_p)=Q_pT_p.
\label{eq-aq-cm-integral-reflex}
\end{equation}
The class of $Q_p$ modulo $1+c$ is uniquely determined by the
first identity. The following three conditions are equivalent:
$Q_p$ is a unit of $\mathcal R_p$; $Q_p$ acts invertibly on
$T_p$; and $(s-1)\Phi_p^*(U_p)=T_p$. They are also equivalent to
\begin{equation}
 \gcd(\overline Q_p(X),X^h+1)=1\quad\text{in }\F_2[X].
\label{eq-aq-cm-unit-test}
\end{equation}
When $h=2^v m$ with $m$ odd, $X^h+1$ can be replaced by
$X^m-1$ in this test. In particular every prime $p$ for which
$p-1$ is a power of two satisfies the test.
\end{proposition}

\begin{proof}
The relation $\varphi_{k+h}=1-\varphi_k$ shows that the
coefficients of $(s-1)\Phi_p^*$ in positions $k,k+h$ are
$\varphi_{k-1}-\varphi_k$ and its negative. These are precisely
the coefficients of $(c-1)Q_p$. The kernel of multiplication
by $c-1$ in $\Z[\Gamma_p]$ consists of coefficient pairs
$(a_k,a_k)$ and equals $(1+c)\Z[\Gamma_p]$. This proves
the first identity and its uniqueness. Telescoping gives
\[
 Q_p(1)=\varphi_{h-1}-\varphi_{2h-1}=2\varphi_{h-1}-1.
\]

We next prove $(c-1)U_p=T_p$, retaining all factors of the
coefficient algebra. A pair of factors interchanged by $c$
has norm-one elements $(u,u^{-1})$, and these are quotients
of a principal-unit pair and its conjugate. On a factor fixed
by $c$, the field is an unramified quadratic extension of its
fixed field. Hilbert 90 writes a norm-one element as $c(v)/v$.
One elementary proof of this step chooses $a$ for which
$a+u^{-1}c(a)\ne0$ and applies $c$ to this expression; the
case $u=-1$ is included by choosing an anti-invariant $a$.
Remove a power of $2$ from $v$. Since $c(v)/v$ has residue
one, the residue of $v$ is fixed; dividing by its fixed
Teichmuller lift makes $v$ a principal unit. This proves
the asserted surjection on each orbit of factors. Applying
the group-ring identity proves the last equality in
\eqref{eq-aq-cm-integral-reflex}.

Complex conjugation acts on $T_p$ by inversion, so its
operator action factors through $\mathcal R_p$. A unit of
that ring consequently acts invertibly on $T_p$. Conversely,
the logarithm identifies
\[
 T_p\cap(1+4\mathcal O_p)\simeq4\mathcal O_p^-\,,\qquad
 \mathcal O_p^-:=\{a:c(a)=-a\}.
\]
The elements $\zeta_p^{g^k}$, $0\leq k<2h$, are an integral
basis: replacing $1$ in the usual power basis by
$-\sum_{a=1}^{p-1}\zeta_p^a$ has an integral inverse.
Consequently the differences
$\zeta_p^{g^k}-\zeta_p^{-g^k}$, $0\leq k<h$, identify
$\mathcal O_p^-$ with the signed cyclic module $\mathcal R_p$.
If $Q_p$ is onto $T_p$, its determinant on the torsion-free
quotient is a $2$-adic unit. This determinant is its determinant
on $\mathcal R_p$, since commensurable lattices have the same
determinant in their common rational representation. Therefore
$Q_p$ is a unit of $\mathcal R_p$.

An element of a finite free $\Z_2$-algebra is invertible
exactly when its reduction is invertible: lift an inverse
modulo $2$ and correct it by a convergent geometric series.
This gives \eqref{eq-aq-cm-unit-test}. Finally
$X^h+1=(X^m-1)^{2^v}$ in characteristic two, and
$\overline Q_p(1)=1$.
\end{proof}

\begin{proposition}[Comparison with the cyclotomic signature lattice]
\label{prop-aq-cm-stickelberger-comparison}
In $\Q[\Gamma_p]$ put
\[
 \Theta_p=\frac1p\sum_{a=1}^{p-1}a[a^{-1}],\qquad
 N_{\Gamma_p}=\sum_{\gamma\in\Gamma_p}\gamma,\qquad
 J_p^{\rm St}=\frac{1-s}{2}\Theta_p.
\]
The last expression, interpreted in
$\mathcal R_p\otimes\Q_2$, belongs to $\mathcal R_p$, and
\begin{equation}
 ([2]-2)\Theta_p=\Phi_p^*-N_{\Gamma_p},\qquad
 Q_p=([2]-2)J_p^{\rm St},\qquad
 Q_p\mathcal R_p=J_p^{\rm St}\mathcal R_p.
\label{eq-aq-cm-stickelberger-comparison}
\end{equation}
The first identity is in $\Q[\Gamma_p]$ and the other two
are in the signed ring.

Let $\iota$ be the involution of $\mathcal R_p$ with
$\iota(s)=s^{-1}$, let $V=1+s+\cdots+s^{h-1}$, and put
$v_1=\zeta_p-\zeta_p^{-1}$. In $\mathcal O_p^-$ define
the two lattices
\[
 \begin{split}
 \Omega_{p,2}
   &=\left\{\sum_{k=0}^{h-1}a_k s^kv_1:
                      a_k\in\Z_2,\ a_k\equiv a_j\pmod2\right\},\\
 \mathcal M_{p,2}
   &=\sum_{a=1}^{p-1}\Z_2
                        \frac{\zeta_p^a+1}{\zeta_p^a-1}.
 \end{split}
\]
Then $\mathcal M_{p,2}\subseteq\Omega_{p,2}$, and there is
an explicit isomorphism
\begin{equation}
 \mathcal R_p/Q_p\mathcal R_p
       \xrightarrow{\sim}\Omega_{p,2}/\mathcal M_{p,2},
 \qquad [r]\longmapsto[V\,\iota(r)v_1].
\label{eq-aq-cm-ewing-lattice-map}
\end{equation}
It intertwines multiplication by $s$ on the source with
the action of $s^{-1}$ on the target.
\end{proposition}

\begin{proof}
The coefficient of $[b^{-1}]$ in $([2]-2)\Theta_p$ is
$((2b\bmod p)-2b)/p$. It is zero for $1\leq b\leq h$
and $-1$ otherwise. This proves the first identity in
\eqref{eq-aq-cm-stickelberger-comparison}. Multiplying
by $s-1$ and using \eqref{eq-aq-cm-integral-reflex}
gives the second identity after $c$ is replaced by $-1$.
The operator $[2]-2$ is a unit of $\mathcal R_p$, since
its reduction modulo two is the group element $[2]$.
Thus $J_p^{\rm St}=([2]-2)^{-1}Q_p$ is integral and
the two principal ideals agree.

The map $r\mapsto rv_1$ identifies $\mathcal R_p$ with
$\mathcal O_p^-$, by its signed cyclic basis. The
identity $(s-1)V=-2$ shows that $V\mathcal R_p$
contains $2\mathcal R_p$. Modulo two its image is the
line spanned by $V$, so
$\Omega_{p,2}=V\mathcal R_pv_1$.

The derivative of the geometric sum gives
$\sum_{a=1}^{p-1}a\zeta_p^a=p/(\zeta_p-1)$.
Subtracting its inverse-root version proves
\[
 \iota(\Theta_p)v_1
      =\frac{\zeta_p+1}{\zeta_p-1}.
\]
Consequently
$\mathcal M_{p,2}=\iota(\Theta_p)\mathcal R_pv_1$.
All these fractions are $2$-adically integral, since
$1-\zeta_p$ has odd norm $p$. Moreover
\[
 V\,\iota(J_p^{\rm St})
   =\frac{V(1-s^{-1})}{2}\,\iota(\Theta_p)
   =-s^{-1}\iota(\Theta_p).
\]
This proves the asserted inclusion and gives
$\mathcal M_{p,2}
 =V\,\iota(J_p^{\rm St})\mathcal R_pv_1$.
Multiplication by $V$ is injective, since it is invertible
over $\Q_2$ with inverse $-(s-1)/2$. The map in
\eqref{eq-aq-cm-ewing-lattice-map} is therefore onto,
with kernel $J_p^{\rm St}\mathcal R_p=Q_p\mathcal R_p$.
Its displayed formula proves the inverse twist of the
cyclotomic action.
\end{proof}

The lattices in \eqref{eq-aq-cm-ewing-lattice-map} are the
$2$-adic lattices in Ewing's degree-two signature
cokernel: his integral signature lattice imposes the
common parity condition, and his fixed-point lattice is
generated by the fractions displayed above
\cite[\S\S2--3, pp.~56--60, especially Lemma~3.1]{Ewing1979}.
Thus \eqref{eq-aq-cm-ewing-lattice-map} supplies the
explicit operator and inverse-twist comparison with that
classical cyclotomic calculation.

\begin{proposition}
\label{prop-aq-cm-coinvariants-signs}
There is an isomorphism of compact groups
\begin{equation}
 \Delta_s:\Z_2^\times/(\Z_2^\times)^2\xrightarrow{\sim}T_p/P_p,
 \qquad
 t\longmapsto[s(v)/v],\quad v\in U_p,\quad v\,c(v)=t.
\label{eq-aq-cm-coinvariant-map}
\end{equation}
Thus $T_p^s=\{1,-1\}$ and $T_p/P_p\simeq C_2^2$.
For
\[
 d_p=\operatorname{ord}_p(2),\quad m_p=(p-1)/d_p,\qquad
 e_p=\begin{cases}m_p,&d_p\text{ even},\\m_p/2,&d_p\text{ odd},\end{cases}
\]
the torsion subgroups and ranks are
\begin{equation}
 \operatorname{Tor}(T_p)\simeq C_2^{e_p},\qquad
 \operatorname{Tor}(P_p)=(s-1)\operatorname{Tor}(T_p)
                  \simeq C_2^{e_p-1},\qquad
 \operatorname{rank}_{\Z_2}T_p=\operatorname{rank}_{\Z_2}P_p=h.
\label{eq-aq-cm-torus-signs}
\end{equation}
With the character conventions of
Theorem~\ref{thm-aq-coefficient-two-cross-cups}, the two characters
of $T_p/P_p$ correspond under $\Delta_s$ to
\[
 a(t)=(t^2-1)/8\pmod2,\qquad b(t)=(t-1)/2\pmod2.
\]
Their pullbacks to $N$ are $\nu_p$ and $\psi_p$.
Consequently
\begin{equation}
                       h_p(R_{\rm quad})\subseteq P_p.
\label{eq-aq-cm-upper-bound}
\end{equation}
\end{proposition}

\begin{proof}
The algebra $\mathcal O_p$ is a product of $m_p$ unramified
degree-$d_p$ integer rings, obtained from the orbits of
multiplication by $2$ on $(\Z/p)^\times$. For even $d_p$,
$c$ is the nontrivial automorphism of an internal unramified
quadratic extension in each factor. For odd $d_p$, it exchanges
factors in pairs. In either description the norm $U_p\to U_p^c$
is onto. In the internal case, the norm on residue units is onto;
on successive principal-unit quotients its linear term is the
surjective residue trace. Successive corrections give a unit
of any prescribed norm. Dividing by the Teichmuller lift of its
residue gives a principal-unit preimage of a principal unit.
This proves the existence of $v$ in
\eqref{eq-aq-cm-coinvariant-map}.

Changing a norm lift multiplies $s(v)/v$ by an element of
$(s-1)T_p$. A rational square $t=w^2$ has the lift $v=w$,
so $\Delta_s$ is well defined. To prove surjectivity, apply
cyclic Hilbert 90 to the Galois algebra
$K_p\otimes\Q_2$. This version follows by solving successively
around the cycle of factors and then using field Hilbert 90
in one factor. For completeness, in a cyclic field extension
with generator $s$, a norm-one element $z$ is a coboundary
by applying the nonzero operator
$\sum_{j=0}^{n-1}z\,s(z)\cdots s^{j-1}(z)s^j$ to a suitable
element; independence of the field embeddings makes this
operator nonzero. Its image has the required transformation
law, and replacing $z$ by $z^{-1}$ gives either convention
for $s(v)/v$.

For $z\in T_p$ the full norm is one, since
$1+s+\cdots+s^{2h-1}=(1+s+\cdots+s^{h-1})(1+c)$.
Write $z=s(v)/v$. The valuation vector of $v$ is fixed under
the transitive action on factors. A rational power of $2$
makes every component a unit. The residue of $v$ is then
fixed under $s$, because $z\equiv1\pmod2$. The invariant
residue algebra is $\F_2$, whose only nonzero unit is one;
thus $v\in U_p$. The equation $z\,c(z)=1$ now makes
$v\,c(v)$ a rational unit. This proves surjectivity of
$\Delta_s$. If $s(v)/v=s(u)/u$ with $u\in T_p$, then
$v/u$ is rational and $v\,c(v)=(v/u)^2$. This proves
injectivity. Compactness supplies the topological assertion.
The fixed subgroup is $\{t\in\Z_2^\times:t^2=1\}$.

The logarithm has kernel the componentwise signs: if
$\log u=0$, then $u^2\in1+4\mathcal O_p$ has zero logarithm
and equals one. The norm condition identifies the two signs
in a paired orbit. There are $e_p$ such orbits, and $s$ cycles
them. Its difference on their sign module has image of
dimension $e_p-1$. There is no further torsion in $P_p$.
Indeed, if $(s-1)u$ is torsion, then $(s-1)\log u=0$;
an $s$-fixed vector is rational, while $(1+c)\log u=0$,
so $\log u=0$. The signed cyclic rational representation
has dimension $h$ and no $s$-fixed vector. This proves
\eqref{eq-aq-cm-torus-signs}.

We verify the character identification through the displayed
isomorphism. If $d_p=2f$, the local construction sums the two
norm-one characters over the $m_p$ self-conjugate factors.
Choose factor representatives $1,s,\ldots,s^{m_p-1}$.
On going once around them, the last transition is a power
$\sigma^k$ of local Frobenius, where $(k,d_p)=1$, so $k$
is odd. Use the same norm lift of the rational unit $t$
in each factor. All successive quotients cancel except
$\sigma^k(v)/v$; its local coinvariant is the $k$-th power
of $\Delta_\sigma(t)$, hence has character values $a(t),b(t)$.
If $d_p$ is odd, use the norm lift $(1,t)$ in every paired
orbit. The final transition exchanges reciprocal factors,
possibly with a Frobenius twist. Its norm is $t^{\pm d_p}$,
with the same two character values. Thus these are exactly
the characters used to define $\nu_p$ and
$\widetilde\psi_p$. Theorem~\ref{thm-aq-companion-kummer-equality}
identifies the latter with $\psi_p$. Both vanish on
$R_{\rm quad}$: $\nu_p$ by definition and $\psi_p$ because
$R_{\rm quad}\subset D$. This proves
\eqref{eq-aq-cm-upper-bound}.
\end{proof}

\subsection{Local reciprocity and arithmetic elements on one coordinate}

\begin{lemma}
\label{lem-aq-cm-reflex-inertia}
The Jacobian $J_p=\operatorname{Jac}(C_p)$ has primitive CM
type $\{[1],\ldots,[h]\}$ and reflex field $K_p$. Its reflex
norm is $\Phi_p^*$. For a prime $v\mid2$ of $K_p$, let
$\iota_v$ put a local unit in the $v$-component of
$\mathcal O_p^\times$ and one in every other component.
Then the entire inertia image on its $2$-adic Tate module is
\begin{equation}
 \rho_{J_p,2}(I_v)=\Phi_p^*\bigl(\iota_v\mathcal O_{K_p,v}^\times\bigr).
\label{eq-aq-cm-exact-local-inertia}
\end{equation}
Products of these inertia groups therefore realize
$\Phi_p^*(u)$ for every $u\in U_p$.
\end{lemma}

\begin{proof}
The regular differentials
$w^{j-1}dw/(2t-1)$, $1\leq j\leq h$, have deck
eigenvalues $\zeta_p^j$. The deck action embeds
$\Z[\zeta_p]$ in $\operatorname{End}_{K_p}(J_p)$ and has
degree $2\dim J_p$. This gives the stated CM type. Its
stabilizer is trivial: the sum of its residues is
$h(h+1)/2\equiv-1/8\pmod p$, and multiplication preserving
the type must preserve this nonzero sum. An induced type
from a proper CM subfield would have a nontrivial stabilizer.
The reflex field and inverse-embedding norm now follow from
the definition of the reflex type; see
\cite[Example~1.19, p.~14; Proposition~1.26, p.~17]{MilneCM2020}.

There is a smooth proper model at two. Besides the affine
equation $t^2-t=w^{2h+1}$, use
\[
 u=w^{-1},\qquad v=t u^{h+1},\qquad v^2-u^{h+1}v=u.
\]
These monic quadratic charts give a finite cover of
$\mathbf P^1_{\Z_2}$. The first chart has derivative
$2t-1$ a unit modulo two. In the second, vanishing of the
$v$-derivative forces $u=0$, where the $u$-derivative is
$-1$. Hence the model is proper and smooth, and $J_p$ has
good reduction at two.

For an idele supported on $\mathcal O_{K_p,v}^\times$, CM
reciprocity gives its Tate action as its reflex norm times
a $K_p$-linear quasi-isogeny
\cite[Theorem~9.10, p.~78]{MilneCM2020}. The chosen inertia
element fixes $K_p$ and $J_p$ is defined over $\Q$. At any
auxiliary odd Tate coefficient, good reduction makes its
inertia action one, and the reflex norm of the local-unit
idele has component one. The quasi-isogeny is consequently
the identity, by faithfulness of the Tate realization of
endomorphisms. This proves \eqref{eq-aq-cm-exact-local-inertia}
without a finite correction factor. We use the Artin
convention on p.~76 of the cited reference; reversing that
convention replaces each unit parameter by its inverse and
gives the same image.

Finally $u=\prod_{v\mid2}\iota_v(u_v)$. Choose the corresponding
inertia elements and multiply them. They fix $K_p$, so their
Tate actions are commuting scalars and their product is
$\Phi_p^*(u)$.
\end{proof}

\begin{proposition}
\label{prop-aq-cm-mixed-inertia}
Choose $a\in I_p\subset H$ with $\lambda(a)\bmod p=g$.
For every $b\in G_{K_p}$ define
\begin{equation}
 z=[a,b]^{e_2},\qquad w_p(b)=[a,z],
\label{eq-aq-cm-mixed-word}
\end{equation}
where $e_2\in\Zh$ has component one at two and zero at
every odd prime, and the power is taken in the procyclic
closure. Then
\begin{equation}
 w_p(b)\in V_{\rm quad}\cap H,\qquad
 \chi(w_p(b))=0\quad(\chi\in X_2),\qquad
 h_q(w_p(b))=1\quad(q\geq5, q\ne p).
\label{eq-aq-cm-mixed-membership}
\end{equation}
Writing $\alpha_b=\rho_{J_p,2}(b)$, its remaining scalar is
\begin{equation}
 h_p(w_p(b))=(s-1)^2\operatorname{pr}_{U_p}(\alpha_b).
\label{eq-aq-cm-mixed-value}
\end{equation}
Every element of $Q_pP_p$ occurs in this way, using a product
of the dyadic inertia elements in Lemma~\ref{lem-aq-cm-reflex-inertia}.
\end{proposition}

\begin{proof}
The multiplier of a commutator is one. For the arithmetic
Kummer cocycle of any rational prime $r$ the affine group law
gives
\[
 \rho_r([x,y])=(1-\lambda(y))\rho_r(x)
                         +(\lambda(x)-1)\rho_r(y).
\]
At coefficient two, $\lambda_2(a)=1$ and
$\rho_{2,2}(a)=0$: the cyclotomic and Kummer extensions of
two are unramified at $p$. Thus $\rho_{2,2}([a,b])=0$.
On multiplier-one elements each Kummer cocycle is a
homomorphism; taking $e_2$ removes all odd coefficient
components. Therefore $z\in N\cap H$. Moreover every
$\rho_r(z)$ is supported at two, so
\[
 \rho_r(w_p(b))=(\lambda(a)-1)\rho_r(z)=0.
\]
This proves $w_p(b)\in D\cap H$.

The based pro-$2$ action of $a$ is the identity. Here the
base point is the integral tangent vector $\overrightarrow{01}$:
the action by automorphisms, with this base point, is unramified
outside two \cite[\S8.5, p.~151, with $N=1$]{HainMatsumoto2003}.
Hence $\Phi_2(w_p(b))=1$. At an odd coefficient prime $\ell$,
the image of $z$ lies in the kernel of the action on the
Frattini quotient, because $\lambda(z)=1$. This automorphism
kernel is pro-$\ell$. Indeed, for a finite $\ell$-group the
kernel acts freely on the generating tuples lifting a fixed
basis of its Frattini quotient; that set has $\ell$-power
cardinality. Passing to characteristic finite quotients gives
the pro-$\ell$ assertion. The element $z$ is pro-$2$, so its
image in that kernel is one. Thus every primary based action
kills the outer commutator $w_p(b)$.

The elements $a$ and $z$ fix both $\Q(i)$ and
$\Q(\sqrt{-3})$: these fields are unramified at $p$, and
$z$ has full multiplier one. Their actions on every integral
Tate module of $E_4$ and $E_3$ lie in the corresponding
commutative CM algebras. The Tate action of $[a,z]$ is
therefore one at every coefficient prime. Equation
\eqref{eq-aq-cm-signed-path-comparison} identifies the corrected
harmonic frame with the $E_4$ action and the corrected cubic
frame with $\kappa\rho_{E_3}$, where
$\kappa(\sigma)=\sigma(3^{1/4})/3^{1/4}$.
The factor $\kappa$ is one on $D\cap H$. Hence both complete
corrected frames of $w_p(b)$ are one. The cubic $3$-primary
defect is zero arithmetically on $D$, as in
Lemma~\ref{lem-aq-arithmetic-cubic-conditions}. These calculations verify
the primary and elliptic conditions defining $V_{\rm quad}$.
For every $G$-invariant character $\chi$ on $N$,
\[
 \chi([a,z])=\chi(aza^{-1})-\chi(z)=0.
\]
This verifies all its remaining quadratic conditions, including
the odd-pair family, and proves the first two assertions in
\eqref{eq-aq-cm-mixed-membership}.

For $q\ne p$, both $a$ and $z$ have multiplier one modulo
$q$. Their full degree-$q$ homology actions lie in the
commutative deck centralizer $\mathcal O_q^\times$. They
commute, proving the last assertion of
\eqref{eq-aq-cm-mixed-membership} simultaneously for every $q$.

In degree $p$, conjugation by $a$ acts on scalars as $s$,
so the arithmetic Tate value of $[a,b]$ is $(s-1)\alpha_b$.
The based-cover action and the Jacobian action can differ
by a deck factor in $\mu_p$. To see this precisely, two
lifts of an outer action differ by conjugation in the base
geometric group. Modulo conjugation in the covering subgroup,
which is trivial on compact homology, this leaves its deck
class. On $G_{K_p}$ this discrepancy has values in $\mu_p$,
and on $M$ it is a homomorphism. Its value on the pro-$2$
element $z$ is one. Taking $e_2$ removes the odd Teichmuller
part of the Tate scalar, and the second commutator applies
$s-1$ once more. This proves \eqref{eq-aq-cm-mixed-value}.

For the local elements $b(u)$ given by
Lemma~\ref{lem-aq-cm-reflex-inertia}, the scalar is already
$\Phi_p^*(u)\in U_p$. Their exact image is therefore
\[
 (s-1)^2\Phi_p^*(U_p)
   =(s-1)Q_pT_p=Q_pP_p
\]
by Proposition~\ref{prop-aq-cm-integral-reflex}.
\end{proof}

The range $b\in G_{K_p}$ in this proposition is part of
the statement. For example, at $p=5$ one has $Q_p=-s$,
and the first layer of $P_p$ is nonzero. Restricting $b$
to $G_{K_p(i)}$ would put its first layer in
$\F_2[s]/(s^2-1)$, where $(s-1)^2=0$. All such restricted
words would have zero first layer. We retain the full local
family when determining $Q_pP_p$.

\subsection{An exact test for the first principal-unit layer}

Let
\[
 \mathscr M_p=(\mathcal O_p/2\mathcal O_p)^c,\qquad
 \beta_k=\overline\zeta_p^{\,g^k}
            +\overline\zeta_p^{-g^k}\quad(0\leq k<h).
\]
The $\beta_k$ form a basis, since the nonzero powers of
$\zeta_p$ are a basis and their supports occur in disjoint
pairs. The action of $s$ cycles this basis. Write
\[
 \mathcal D_p=\det(Q_p\mid\mathcal R_p),\qquad
 b_p=\deg\gcd(\overline Q_p,X^h-1),\qquad
 t_p=\deg\gcd(\overline Q_p,X^{e_p}-1).
\]

\begin{proposition}
\label{prop-aq-cm-first-layer-test}
For every prime with $\mathcal D_p\ne0$ one has
\begin{equation}
 [T_p:Q_pT_p]=[P_p:Q_pP_p]=2^{v_2(\mathcal D_p)+t_p},
 \qquad v_2(\mathcal D_p)\geq b_p.
\label{eq-aq-cm-exact-index}
\end{equation}
The map $\theta_p(t)=(t-1)/2\bmod2\mathcal O_p$ induces
a surjection
\begin{equation}
 T_p/Q_pT_p\longrightarrow
 \mathscr M_p/\overline Q_p\mathscr M_p.
\label{eq-aq-cm-first-layer-map}
\end{equation}
It is an isomorphism exactly when $t_p=0$ and
$v_2(\mathcal D_p)=b_p$.
\end{proposition}

\begin{proof}
The logarithm gives an exact sequence
\[
 0\longrightarrow\operatorname{Tor}(T_p)\longrightarrow T_p
       \longrightarrow\log T_p\longrightarrow0,
\]
where $4\mathcal O_p^-\subseteq\log T_p\subseteq2\mathcal O_p^-$.
The signed cyclic basis used above gives determinant
$\mathcal D_p$ on this lattice. Thus the free cokernel has
order $2^{v_2(\mathcal D_p)}$. The sign module is
$\F_2[s]/(s^{e_p}-1)$, on which the cokernel of
$\overline Q_p$ has order $2^{t_p}$. Since $Q_p$ is
injective on the free lattice, the exact sequence of
cokernels multiplies these two orders. This proves the
first index formula. In the Smith form on $\mathcal R_p$,
exactly $b_p$ entries have positive valuation; their sum
is $v_2(\mathcal D_p)$, proving the inequality.

The kernel of $s-1:T_p\to P_p$ is $\{1,-1\}$, on
which $Q_p(1)$ is odd. Applying $s-1$ therefore gives
an isomorphism of the two $Q_p$-cokernels and their equal
indices. We shall also use the isomorphism induced by
\emph{inclusion}:
\begin{equation}
                 P_p/Q_pP_p\xrightarrow{\sim}T_p/Q_pT_p.
\label{eq-aq-cm-inclusion-identification}
\end{equation}
Indeed $Q_p$ acts as the odd scalar $Q_p(1)$ on
$T_p/P_p$. Thus $T_p=P_p+Q_pT_p$, and
$Q_pt\in P_p$ implies $t\in P_p$.

For $t=1+2a\in T_p$, the norm equation gives
$a+c(a)+2a\,c(a)=0$, so $\theta_p(t)\in\mathscr M_p$.
The map is additive and equivariant. For a lift $a$ of a
residue element, the unit $(1+2a)/(1+2c(a))$ has first
layer $a+c(a)$. These traces contain every $\beta_k$,
proving surjectivity. The target in
\eqref{eq-aq-cm-first-layer-map} has order $2^{b_p}$.
Comparing with \eqref{eq-aq-cm-exact-index} proves the last
assertion.
\end{proof}

Define the set of primes
\begin{equation}
 \mathcal A=\{p\geq5:\mathcal D_p\ne0,\quad
                     t_p=0,\quad v_2(\mathcal D_p)=b_p\}.
\label{eq-aq-cm-prime-class}
\end{equation}
For $p\in\mathcal A$ use inclusion
\eqref{eq-aq-cm-inclusion-identification} and then $\theta_p$
to identify
\[
 \mathscr C_p=P_p/Q_pP_p=T_p/Q_pT_p
             =\mathscr M_p/\overline Q_p\mathscr M_p,
 \qquad \pi_p:\mathscr M_p\longrightarrow\mathscr C_p.
\]
These displayed equalities specify the maps used in the
following statements.

\begin{lemma}
\label{lem-aq-cm-residual-operators}
For $p\in\mathcal A$, both $s-1$ and $1+[2]$ are
automorphisms of $\mathscr C_p$. The map
$t\mapsto\log(t)/2\bmod2\mathcal O_p$ gives a second
isomorphism from $T_p/Q_pT_p$ to $\mathscr C_p$, equal to
$(1+[2])\theta_p$.
\end{lemma}

\begin{proof}
The first assertion for $s-1$ follows from
$\overline Q_p(1)=1$ and Bezout's identity. On the residue
algebra, $[2]$ is absolute Frobenius. The map $\theta_p$
identifies the sign subgroup with
$\ker(1+[2]:\mathscr M_p\to\mathscr M_p)$: both consist
of componentwise $\F_2$ entries agreeing on conjugate
factors. The condition $t_p=0$ makes $\overline Q_p$
invertible on this subspace. Apply the Fitting decomposition
for $1+[2]$. On its nilpotent summand, a nonzero vector
in the kernel of $\overline Q_p$ would have a last nonzero
iterate lying in the preceding sign kernel, a contradiction.
Thus this summand contributes nothing to the cokernel of
$\overline Q_p$, and $1+[2]$ is invertible on $\mathscr C_p$.
Finally the logarithm series for $t=1+2a$ gives
\[
 \log(t)/2\equiv a+a^2=(1+[2])\theta_p(t)\pmod2.
\]
All terms of degree at least three vanish after division
by $2$ and reduction modulo $2$.
\end{proof}

\subsection{The global real-unit criterion}

Let $\mathscr E_p=\mathcal O_{K_p^+}^\times$. For
$p\in\mathcal A$ define an $\F_2$-linear map
\begin{equation}
 \mathscr K_p:\mathscr C_p^\vee\longrightarrow
       \mathscr E_p/(\{\pm1\}\mathscr E_p^2),\qquad
 \ell\longmapsto
 \left[\prod_{k=0}^{h-1}
  (\zeta_p^{g^k}+\zeta_p^{-g^k})^{\ell(\pi_p\beta_k)}\right].
\label{eq-aq-cm-real-unit-map}
\end{equation}
Each displayed factor is a real unit, since it is a root
of unity times $1+\zeta_p^{2g^k}$ and $\Phi_p(-1)=1$.
The square classes in \eqref{eq-aq-cm-real-unit-map} use
the entire real unit group. Put
$W_p=(\ker\mathscr K_p)^\perp\subseteq\mathscr C_p$.

\begin{proposition}[The circular-unit comparison]
\label{prop-aq-cm-circular-unit-comparison}
Fix $p\in\mathcal A$. Let $E_p^{\rm circ}$ be the real circular-unit
group, including $-1$, and put
\[
 U_a=\frac{\zeta_p^a-\zeta_p^{-a}}{\zeta_p-\zeta_p^{-1}},\qquad
 \mathscr M_p=\F_2[s]/(s^h-1),\qquad
 I_p=\ker(\operatorname{aug}:\mathscr M_p\to\F_2).
\]
The middle identification sends $s^k$ to $\beta_k$.
There is an equivariant isomorphism
\[
 \mathcal V_p:I_p\xrightarrow{\sim}
       E_p^{\rm circ}/(\{\pm1\}(E_p^{\rm circ})^2),\qquad
 \sum_km_ks^k\longmapsto\left[\prod_kU_{g^k}^{m_k}\right].
\]
It carries $\ker\overline Q_p$ to the classes with constant
signatures. Taking their unique positive representatives modulo
squares gives
\[
 \ker\overline Q_p\xrightarrow{\sim}
       (E_p^{\rm circ})^{++}/(E_p^{\rm circ})^2.
\]
Let $\iota(s)=s^{-1}$ and $\overline Q_p^*=\iota(\overline Q_p)$.
A functional $\ell\in\mathscr C_p^\vee$ has coefficient vector
\[
 m_\ell=\sum_k\ell(\pi_p\beta_k)s^k\in\ker\overline Q_p^*.
\]
Thus $\ell\mapsto\mathcal V_p(\iota(m_\ell))$, with the positive
representative just specified, identifies $\mathscr C_p^\vee$
with the positive circular-unit space. If $j_p$ is induced by
$E_p^{\rm circ}\hookrightarrow\mathscr E_p$, the full-real-unit
map is exactly
\begin{equation}
 \mathscr K_p(\ell)=j_p\mathcal V_p((1+[2])m_\ell).
 \label{eq-aq-cm-circular-full-unit-map}
\end{equation}
\end{proposition}

\begin{proof}
The sine generators $\theta_a=\sin(\pi a/p)/\sin(\pi/p)$ used
for circular units satisfy
\[
 U_a=\theta_{2a}/\theta_2,\qquad
 \theta_2=-(\zeta_p^{(p+1)/2}+\zeta_p^{-(p+1)/2}),\qquad
 \zeta_p^a+\zeta_p^{-a}=U_{2a}/U_a.
\]
Together with $\theta_a=\theta_{p-a}$ and their sign variants,
these equations identify the generated subgroups in both
directions. The $h-1$ nontrivial $U_a$, indexed up to sign,
generate the free rank-$h-1$ group modulo signs; the rank follows
from the finite index of the circular units in the real units
\cite[\S5, p.~64]{Ewing1979}. They are therefore a basis.
The product map on $\mathscr M_p$ has kernel the line spanned
by $1$, and $I_p$ is its complement. Translating all exponents
introduces the denominator $U_{g^j}^{-\sum m_k}$, a square for
$m\in I_p$. This proves equivariance and the first isomorphism.

Let $\epsilon_j$ be zero or one according as the least positive
residue of $g^j$ is at most $h$ or exceeds $h$. Then
$\epsilon_{j+h}=\epsilon_j+1$. The signature of
$\mathcal V_p(m)$ at the embedding $s^j$, modulo global sign,
is represented by $F_j=\sum_km_k\epsilon_{j+k}$. Since
$\overline q_l=\epsilon_{-l}+\epsilon_{1-l}$, one has
\[
                    F_j+F_{j-1}=(\overline Q_pm)_{1-j}.
\]
The signatures are constant exactly when $\overline Q_pm=0$.
This kernel lies in $I_p$ because $\overline Q_p(1)=1$.
Changing a constant negative sign gives the unique positive
class modulo circular squares.

The coefficient pairing identifies the annihilator of
$\overline Q_p\mathscr M_p$ with $\ker\overline Q_p^*$.
Index reversal $\iota$ carries this kernel to
$\ker\overline Q_p$. Finally the identity
$\zeta_p^a+\zeta_p^{-a}=U_{2a}/U_a$ gives
\eqref{eq-aq-cm-circular-full-unit-map} term by term.
\end{proof}

Ewing's positive circular-unit description
\cite[Theorem~5.2 and Corollary~5.3, pp.~65--66]{Ewing1979}
is therefore related to the present full-unit map by the
explicit index reversal above and by
\eqref{eq-aq-cm-circular-full-unit-map}. At $29$ and $113$,
the residual factors of $Q_p$ and $Q_p^*$ are distinct
reciprocal cubics. Their kernels have zero intersection, and
$1+[2]$ preserves $\ker\overline Q_p^*$ and is invertible
there by Lemma~\ref{lem-aq-cm-residual-operators} and duality.
The signature calculation consequently proves
$\mathscr K_p$ injective. At $163$ the residual quadratic
is self-reciprocal. The relevant subspace then consists of
positive circular-unit classes; Ewing's full-real-unit
signature result \cite[Lemma~6.4 and following paragraph,
p.~70]{Ewing1979} makes them squares in the full unit group.
The explicit identities in Section~\ref{sec-aq-cm-examples}
verify this vanishing directly and provide the arithmetic
witnesses and finite certificates used here.

\begin{theorem}
\label{thm-aq-cm-global-image}
For $p\in\mathcal A$ and any set $\Lambda$ of primes
at least five with $p\notin\Lambda$, put
\[
 R_\Lambda=R_{\rm quad}\cap\bigcap_{q\in\Lambda}\ker h_q,
 \qquad V_\Lambda=V_{\rm quad}\cap R_\Lambda.
\]
Their arithmetic images in degree $p$ are exactly
\begin{equation}
 h_p(R_\Lambda\cap H)=h_p(V_\Lambda\cap H)
       =\{u\in P_p:u\bmod Q_pP_p\in W_p\}.
\label{eq-aq-cm-global-image}
\end{equation}
Every value on the right has an arithmetic preimage in
$V_{\rm quad}$ on which every other prime scalar is one
and every character in $X_2$ is zero. In particular,
\[
 [P_p:h_p(R_\Lambda\cap H)]=2^{\dim\ker\mathscr K_p},\qquad
 \dim\bigl(h_p(R_\Lambda\cap H)/Q_pP_p\bigr)
                         =\dim\operatorname{im}\mathscr K_p.
\]
\end{theorem}

The Kummer field in the first-layer calculation has the classical
four-division interpretation. For
\[
 X_p:\ Y^2=X^p+1,\qquad r_i=-\zeta_p^i\quad(i\in\Z/p),
\]
the root-difference formula of Yelton
\cite[Theorem~1.2.2(a), p.~7]{Yelton2015}, in the elementary
form proved by Siksek--Visser
\cite[Lemma~33 and proof, p.~137]{SiksekVisser2025}, gives
\begin{equation}
 \Q(J(X_p)[4])
   =K_p\bigl(\sqrt{1-\zeta_p^a}:a\in(\Z/p)^\times\bigr).
 \label{eq-aq-cm-classical-four-division}
\end{equation}
Indeed $r_i-r_j=\zeta_p^j(1-\zeta_p^{i-j})$ and
$\zeta_p^j=(\zeta_p^{j(p+1)/2})^2$, which proves both field
inclusions. This field contains $i$, since
$(1-\zeta_p^{-a})/(1-\zeta_p^a)=-\zeta_p^{-a}$.

The comparison with $C_p:w^p=t(t-1)$ is also explicit.
Choose $a_p=4^{1/p}$ and let
\[
 \phi_p:C_p\longrightarrow X_p,\qquad
                (t,w)\longmapsto(a_pw,2t-1).
\]
For $\sigma\in G_{K_p}$ put
$\delta_\sigma=\sigma(a_p)/a_p\in\mu_p$ and
$d_\delta(X,Y)=(\delta X,Y)$. Then
$\sigma(\phi_p)=d_{\delta_\sigma}\phi_p$, so the covariant
Tate actions satisfy
\[
 \phi_{p,*}\varrho_{C_p,2}(\sigma)\phi_{p,*}^{-1}
       =d_{\delta_\sigma,*}^{-1}\varrho_{X_p,2}(\sigma).
\]
The deck factor is a scalar in $\mu_p$, and its projection
to the principal pro-two units is one. Thus the principal
scalar used here is exactly the principal scalar of the
classical hyperelliptic model under this transport.
The proof below specifies its individual Kummer coordinates
and their restrictions to the normalized arithmetic subgroup.

\begin{proof}
We first identify precisely the relevant square classes.
A real unit $u$ is a square in $K_p(i)$ exactly when
$u\in\{\pm1\}\mathscr E_p^2$. Indeed $K_p(i)/K_p^+$
is biquadratic, since $K_p$ is unramified at two and does
not contain $i$. The radicand
$(\zeta_p-\zeta_p^{-1})^2$ for $K_p/K_p^+$ has valuation
one at the prime above $p$: $\zeta_p-\zeta_p^{-1}$ has
valuation one in $K_p$, and the ramification index in
$K_p/K_p^+$ is two. Thus the two quadratic subfields
other than $K_p^+(i)$ have radicands of odd valuation at
that prime. A unit square class cannot be either of them.
The possible square classes of $u$ are consequently $1$
and $-1$ in $K_p^+$. Their square roots have valuation
zero everywhere and are units. This proves the assertion.

For $b\in G_{K_p(i)}$ put
\[
 v_b=\bigl(\operatorname{pr}_{U_p}\rho_{J_p,2}(b)-1\bigr)/2
                                     \pmod{2\mathcal O_p}.
\]
The polarization and $\lambda_2(b)\equiv1\pmod4$ imply
$v_b\in\mathscr M_p$. This is an additive continuous
character. Define
\[
 \mathscr D_p(\ell)=
 \left[\prod_{k=0}^{h-1}
       (1-\zeta_p^{g^k})^{\ell(\pi_p\beta_k)}\right]
 \in K_p(i)^\times/(K_p(i)^\times)^2.
\]
We prove the exact character formula
\begin{equation}
          \ell(\pi_pv_b)=\kappa_{\mathscr D_p(\ell)}(b).
\label{eq-aq-cm-jacobi-kummer}
\end{equation}

It suffices by Chebotarev to use arithmetic Frobenius at
primes of $K_p(i)$ away from $2p$. Let $q$ be their full
residue-field cardinality and $m=(q-1)/p$. Then
$q\equiv1\pmod{4p}$ and $m$ is even. Take the residue
character $\chi$ satisfying $\chi(x)\equiv x^m$ at the
chosen prime, and set $\chi(0)=0$. The Fermat map
\[
 (u,v)\longmapsto(t=u^p,w=-uv),\qquad u^p+v^p=1,
\]
is the quotient by $(u,v)\mapsto(\zeta_pu,\zeta_p^{-1}v)$.
At coefficient two, averaging over this odd-order group
identifies integral compact homology of $C_p$ with the
invariants. Its surviving Fermat components are $(a,a)$;
the component $(1,1)$ has deck eigenvalue $\zeta_p$.
The arithmetic Frobenius scalar is therefore
\[
 j=-\sum_{x\in\F_q}\chi(x)\chi(1-x)
\]
by the Jacobi-sum comparison
\cite[Theorem~8.1, Remark~8.3 and Corollary~8.4,
pp.~638--639]{Otsubo2016}. The cited comparison is on homology
with arithmetic Frobenius, fixing the displayed sign and
the choice of the residue character.

Set $y=2x-1$. Pairing $y$ with $-y$ gives
\[
 \chi(4)j=-\sum_{y\in\F_q}\chi(1-y^2)
    =-1-2\sum_{y\in\F_q^\times/\{\pm1\}}\chi(1-y^2).
\]
This is $1$ modulo two, so $\chi(4)^{-1}$ is exactly
the odd Teichmuller part of $j$, in every dyadic factor.
For $a\ne0$, the coefficient of $\zeta_p^a$ in the last
sum counts roots of $z^m=\zeta_p^a$ for which $1-z$ is
a nonzero square. There are $m$ roots, none equals one,
and
\[
                \prod_{z^m=\zeta_p^a}(1-z)=1-\zeta_p^a.
\]
Since $m$ is even, the parity of that count is the
quadratic Kummer value of $1-\zeta_p^a$ on Frobenius.
Opposite exponents have the same parity, because $-1$
and $\zeta_p$ are squares in the residue field. Consequently
\[
 v_{\operatorname{Frob}}
   =\epsilon\cdot1+
       \sum_{k=0}^{h-1}
       \kappa_{1-\zeta_p^{g^k}}(\operatorname{Frob})\,\beta_k
       \quad\text{in }\mathscr M_p.
\]
The scalar $1$ maps to zero under $\pi_p$, since
$\overline Q_p(1)=1$. This proves
\eqref{eq-aq-cm-jacobi-kummer} on Frobenius and hence everywhere.

Write $d=[2]$. The identity of cyclotomic numbers
\[
 \zeta_p^a+\zeta_p^{-a}
     =\zeta_p^{-a}\frac{1-\zeta_p^{4a}}{1-\zeta_p^{2a}}
\]
gives the following identity of square classes in $K_p(i)$:
\begin{equation}
 \mathscr K_p(\ell)=\mathscr D_p\bigl(\ell\circ d^{-2}(1+d)\bigr).
\label{eq-aq-cm-unit-reindexing}
\end{equation}
Here the left side means the natural image of the real
unit square class. The coefficient of $1-\zeta_p^a$ on
the right is
$\ell(\pi_p\beta_{a/4})+\ell(\pi_p\beta_{a/2})$;
this explains the inverse operators. Changing a representative
by its negative changes a factor only by a square in
$K_p(i)$.

The kernel of $\mathscr D_p$ is stable under precomposition
by $s$, since
$\mathscr D_p(\ell\circ s)=s^{-1}\mathscr D_p(\ell)$.
It is therefore stable under polynomials in $s$.
Lemma~\ref{lem-aq-cm-residual-operators} makes both
$d^{-2}(1+d)$ and $s-1$ invertible on $\mathscr C_p$;
their inverses are polynomials in $s$ on this finite module.
They preserve $\ker\mathscr D_p$ bijectively. The real-unit
square-class assertion at the start of the proof and
\eqref{eq-aq-cm-unit-reindexing} thus give
$\ker\mathscr K_p=\ker\mathscr D_p$. Kummer duality applied
to \eqref{eq-aq-cm-jacobi-kummer} yields
\begin{equation}
       \{\pi_pv_b:b\in G_{K_p(i)}\}=W_p.
\label{eq-aq-cm-global-kummer-image}
\end{equation}
The subspace $W_p$ is stable under $s-1$ and its inverse.

Every element of $R_\Lambda\cap H$ fixes $K_p(i)$. Its
principal Tate scalar equals $h_p$: the based comparison
has only an odd deck discrepancy, removed by the principal
projection. Equations \eqref{eq-aq-cm-upper-bound} and
\eqref{eq-aq-cm-global-kummer-image} give the upper bound in
\eqref{eq-aq-cm-global-image}. For the reverse inclusion,
take the words $w_p(b)$ with $b\in G_{K_p(i)}$.
Proposition~\ref{prop-aq-cm-mixed-inertia} puts them in
$V_{\rm quad}\cap H$, kills all other scalar coordinates
and all $X_2$ characters, and gives
\[
        h_p(w_p(b))\bmod Q_pP_p=(s-1)^2\pi_pv_b.
\]
This is the formula under the inclusion identification
\eqref{eq-aq-cm-inclusion-identification}. It realizes all
of $W_p$. The unrestricted local words from the same
proposition realize the entire subgroup $Q_pP_p$.
Multiplying these two families proves every asserted
image equality and the preimage statement, even for an
infinite collection $\Lambda$. The dimension and index
formulas follow by finite-dimensional duality.
\end{proof}

\section{Exact calculations in degrees \texorpdfstring{$29$, $113$, and $163$}{29, 113, and 163}}
\label{sec-aq-cm-examples}

We give integral certificates for three nontrivial local
cokernels and determine their full arithmetic images. The
polynomial identities below prove the orders of the cokernels
directly. The Frobenius and real-unit calculations then determine
the additional global image.

The primes $29,113,163$ and the corresponding $2$-primary
ranks $3,3,2$ occur in Ewing's computation of the
Atiyah--Bott signature cokernels
\cite[\S4, final paragraph, p.~63]{Ewing1979}.
Proposition~\ref{prop-aq-cm-stickelberger-comparison}
gives the exact inverse-twisted lattice map to that
calculation. In the three examples below, the integral
coefficient cokernel is killed by two; reduction and
the first-layer isomorphism identify it with the torus
cokernel through
$s^k\mapsto\overline\zeta_p^{\,g^k}
+\overline\zeta_p^{-g^k}$. Ewing also treats the difference
between circular and full real units at $163$
\cite[Lemma~6.4 and the following paragraph, p.~70]{Ewing1979}.
We retain explicit certificates because the scalar image
theorem uses the specified integral operators and full
real-unit square classes.

\subsection{Polynomial certificates for the finite quotients}

For a finite set $I$ of nonnegative integers write
$E_I(X)=\sum_{j\in I}X^j$. We use the primitive residues
$g=2,3,2$ at $p=29,113,163$, respectively. Their orders are
certified by
\[
\begin{array}{c|c|c|c}
 p&g&g^{(p-1)/2}\bmod p&
                g^{(p-1)/q}\bmod p\text{ for the other prime }q\mid p-1\\\hline
 29&2&-1&2^4=16\quad(q=7)\\
 113&3&-1&3^{16}=49\quad(q=7)\\
 163&2&-1&2^{54}=104\quad(q=3).
\end{array}
\]
These congruences, obtained by successive squaring, exclude
every proper divisor of the indicated orders. At $113$ one
also has $3^{12}=2$ and $2^{14}=-1$; since $2^4=16\ne1$,
the order of $2$ is $28$. The integral polynomials from
Proposition~\ref{prop-aq-cm-integral-reflex} are
\begin{align}
 Q_{29}={}&-X+X^3-X^4+X^5-X^7+X^{10}-X^{11},
 \label{eq-aq-cm-q29}\\
 Q_{113}={}&-X^2+X^5-X^6+X^{13}-X^{15}+X^{16}-X^{19}
              +X^{21}-X^{22}+X^{23}\notag\\
           &-X^{24}+X^{26}-X^{30}+X^{37}-X^{39}
              +X^{45}-X^{47}+X^{52}-X^{53},
 \label{eq-aq-cm-q113}\\
 Q_{163}={}&E_{I_+}(X)-E_{I_-}(X),
 \label{eq-aq-cm-q163}
\end{align}
where
\[
\begin{split}
 I_+={}&\{2,4,9,13,16,18,20,25,27,31,35,42,44,49,
                         52,54,57,67,70,73\},\\
 I_-={}&\{1,3,5,11,15,17,19,22,26,28,32,38,43,47,50,
                         53,56,62,68,71,75\}.
\end{split}
\]
For example these coefficients can be recovered without
discrete logarithms: start with $g^0=1$, successively multiply
by $g^{-1}$ modulo $p$, record whether each residue is at
most $(p-1)/2$, and take the consecutive differences in the
definition of $Q_p$. In all three cases $Q_p(1)=-1$.

\begin{proposition}
\label{prop-aq-cm-three-local-cokernels}
All three primes lie in $\mathcal A$. Their targets and
finite local cokernels are
\begin{equation}
\begin{array}{c|c|c|c}
 p&P_p&P_p/Q_pP_p&s\text{ on the last group}\\\hline
 29&\Z_2^{14}&\F_2[\xi]/(\xi^3+\xi^2+1)&\xi\\
 113&\Z_2^{56}\times C_2^3&\F_2[\xi]/(\xi^3+\xi^2+1)&\xi\\
 163&\Z_2^{81}&\F_2[\xi]/(\xi^2+\xi+1)&\xi.
\end{array}
\label{eq-aq-cm-three-local-cokernels}
\end{equation}
The identifications of the last column are the natural
first-layer maps of Proposition~\ref{prop-aq-cm-first-layer-test}.
The displayed decompositions of $P_p$ as compact groups
are noncanonical.
\end{proposition}

\begin{proof}
Put $F_p(X)=X^{(p-1)/2}+1$, using $F_p(X)$ here only
for this polynomial. Let
\[
 f_{29}=f_{113}=X^3+X^2+1,\qquad f_{163}=X^2+X+1.
\]
The following certificates establish
$\gcd(\overline Q_p,\overline F_p)=f_p$. Each $f_p$
divides both polynomials modulo two, and
\begin{equation}
              E_{J_p}\overline Q_p\equiv f_p\pmod{\overline F_p},
\label{eq-aq-cm-gcd-certificates}
\end{equation}
where
\[
\begin{split}
 J_{29}={}&\{5,9,12\},\\
 J_{113}={}&\{10,11,12,13,18,19,21,23,24,25,26,29,34,35,
                                  37,40,45,48,52\},\\
 J_{163}={}&\{0,1,4,5,7,8,9,10,11,12,14,16,18,19,24,27,
               31,34,41,42,44,45,\\
           &\hspace{12mm}47,48,50,51,54,55,61,62,66,69,74,79,80\}.
\end{split}
\]
All these are identities of polynomials in a finite ring:
expand the displayed sets, multiply by
\eqref{eq-aq-cm-q29}--\eqref{eq-aq-cm-q163}, and replace
$X^h$ by $1$ modulo two. Divisibility by $f_p$ and
\eqref{eq-aq-cm-gcd-certificates} prove both directions of
the asserted greatest common divisor.

We next certify the integral elementary divisors. At $29$,
ordinary multiplication gives
\begin{equation}
 Q_{29}X^2(1+X^2+X^3+X^4)(1+X^7)
                 \equiv-2(1+2X^{13})\pmod{X^{14}+1}.
\label{eq-aq-cm-29-integral-certificate}
\end{equation}
At $113$ define $A=E_{A_+}+2E_{A_2}-E_{A_-}$ by
\[
\begin{split}
 A_+={}&\{1,5,7,12,14,21,22,23,26,28,29,35,36,37,
                                   42,43,47,49,50,51\},\\
 A_2={}&\{3,17,24,39,45,48,52,53,55\},\\
 A_-={}&\{0,2,8,9,15,16,19,30,33,40,44,54\}.
\end{split}
\]
The corresponding identity is
\begin{equation}
                     Q_{113}A\equiv2\pmod{4, X^{56}+1}.
\label{eq-aq-cm-113-integral-certificate}
\end{equation}
These certificates require only signed cyclic convolution:
for polynomials $Q=\sum q_iX^i$, $A=\sum a_jX^j$ of
degree below $h$, the coefficient in position $k$ of their
product modulo $X^h+1$ is
\[
              \sum_{i+j=k}q_i a_j-\sum_{i+j=k+h}q_i a_j.
\]
Thus \eqref{eq-aq-cm-29-integral-certificate} is an equality
over $\Z$, and \eqref{eq-aq-cm-113-integral-certificate}
says that this coefficient is $2$ modulo four for $k=0$
and zero for every $1\leq k<56$.

In either case $2\mathcal R_p\subset Q_p\mathcal R_p$.
For $113$, write the right side before reduction modulo
four as $2(1+2C)$; the element $1+2C$ is invertible in
$\mathcal R_p$. For $29$ use the unit $1+2X^{13}$.
The cokernel of $Q_p$ on $\mathcal R_p$ is therefore
killed by two, and \eqref{eq-aq-cm-gcd-certificates} makes
its dimension three. This proves that the determinant is
nonzero with valuation three, without evaluating it as a
large integer.

At $163$ one has the further integral identity
\begin{equation}
                 Q_{163}(X)\equiv2(X+1)\pmod{X^2-X+1}.
\label{eq-aq-cm-163-integral-certificate}
\end{equation}
The polynomial $X^{81}+1$ is square-free modulo two.
Its factor $X^2-X+1$ is consequently relatively prime
over $\Z_2$ to the complementary factor. The corresponding
decomposition of $\mathcal R_{163}$ has one unramified
quadratic component. On that component $Q_{163}$ is twice
the unit $X+1$ by \eqref{eq-aq-cm-163-integral-certificate};
on the complement it is a unit by
\eqref{eq-aq-cm-gcd-certificates}. Its integral cokernel
is thus $\F_4$, and its determinant has valuation two.

The order calculations at the start of this section give
$e_{29}=e_{163}=1$ and $e_{113}=4$. At the first two
one-factor sign modules $Q_p$ acts as $Q_p(1)=-1$.
On the four signs at $113$,
\begin{equation}
 \overline Q_{113}=1+s^2+s^3\pmod{s^4-1},\qquad
 (1+s^2+s^3)(1+s+s^2)=1\pmod{s^4-1}.
\label{eq-aq-cm-113-sign-inverse}
\end{equation}
Thus $t_p=0$ in all three cases. Proposition
\ref{prop-aq-cm-first-layer-test} proves that the torus
cokernels have orders $8,8,4$ and are exactly their
first layers. Formula \eqref{eq-aq-cm-torus-signs} gives
the displayed ranks and signs of $P_p$. Finally both
$X^3+X^2+1$ and $X^2+X+1$ have no root in $\F_2$;
their respective degrees three and two make them
irreducible. This proves every entry of
\eqref{eq-aq-cm-three-local-cokernels}.
\end{proof}

\subsection{Frobenius calculations at \texorpdfstring{$59$ and $227$}{59 and 227}}

\begin{theorem}
\label{thm-aq-cm-29-113-full-images}
For $p=29$ and $p=113$, the map $\mathscr K_p$ is injective.
After any collection of the other prime scalar kernels,
the degree-$p$ images of $R_{\rm quad}$, $V_{\rm quad}$,
and their arithmetic intersections are all $P_p$.
Every element of $P_p$ has an arithmetic preimage in
$V_{\rm quad}$ which is one in all the other scalar
coordinates and is killed by all characters in $X_2$.
\end{theorem}

\begin{proof}
For $p=29,113$ take $\ell=2p+1=59,227$, respectively.
These are primes by trial division by the primes at most
$\sqrt\ell$. The identities
\[
 2^{29}\equiv-1\pmod{59},\qquad
 2^{113}\equiv-1\pmod{227},\qquad 2^2=4
\]
show that $2$ is primitive in both residue fields. Choose
the prime of $K_p$ at which $\zeta_p$ reduces to $4$.
For the positive residue character $\chi$ one then has
$\chi(2)=\zeta_p$. An arithmetic Frobenius lift
$b\in G_{K_p}$ acts on the relevant Tate component by
\begin{equation}
 J=-\sum_{x\in\F_\ell}\chi(x)\chi(1-x)
                    =-\sum_{j=0}^{p-1}n_j\zeta_p^j,
\label{eq-aq-cm-jacobi-counts}
\end{equation}
with the convention proved in
Theorem~\ref{thm-aq-cm-global-image} from
\cite[Theorem~8.1 and Remark~8.3, pp.~638--639]{Otsubo2016}.

Here is an explicit algebraic specification of every count.
Write $\varepsilon_\ell(u)$ for $0,1,-1$ according as
$u$ is zero, a nonzero square, or a nonsquare in $\F_\ell$.
The two possible values of $x(1-x)$ with character
$\zeta_p^j$ are $2^j$ and $-2^j$. The quadratic formula
therefore gives
\begin{equation}
 n_j=2+\varepsilon_\ell(1-2^{j+2})
           +\varepsilon_\ell(1+2^{j+2}),\qquad
 \varepsilon_\ell(u)\equiv u^p\pmod\ell.
\label{eq-aq-cm-count-formula}
\end{equation}
This computes the counts using powers and signs in a
single finite field. In both cases $n_{p-2}=1$; the
remaining counts are $0,2,4$. The zero and four sets are
as follows; entries outside these sets and $p-2$ have
count two:
\[
\begin{array}{c|l}
 (p,n_j)&j\\\hline
 (29,0)&4,5,9,13,14,24,26\\
 (29,4)&7,10,17,19,22,23,25\\[1mm]
 (113,0)&0,9,15,16,17,21,24,28,38,46,56,57,59,62,70,73,75,77,\\
        &80,82,96,97,98,101,102,107,108,110\\
 (113,4)&3,5,20,25,33,35,42,43,44,45,49,55,58,61,68,69,72,78,\\
        &79,83,86,87,90,91,95,99,103,105.
\end{array}
\]
In particular \eqref{eq-aq-cm-count-formula}, or its
successive-doubling evaluation, gives the complete
integer expression
\begin{equation}
 J=\zeta_p^{p-2}
       +2\sum_{j:n_j=0}\zeta_p^j
       -2\sum_{j:n_j=4}\zeta_p^j.
\label{eq-aq-cm-jacobi-integral}
\end{equation}
This uses only $\sum_{j=0}^{p-1}\zeta_p^j=0$ to subtract
the common coefficient two. Thus
\[
 \delta=\zeta_p^2J=1+2r\in U_p,\qquad
 r=\sum_{j:n_j=0}\zeta_p^{j+2}
              -\sum_{j:n_j=4}\zeta_p^{j+2}.
\]
The root of unity $\zeta_p^{-2}$ is the odd
Teichmuller component of $J$ in all factors. The exact
mixed-word formula is consequently
\begin{equation}
                    h_p(w_p(b))=(s-1)^2\delta.
\label{eq-aq-cm-frobenius-word}
\end{equation}

At $29$, direct reduction of the displayed $r$ modulo
two gives
\[
 \theta_{29}((s-1)^2\delta)
      =r+s^2r=\beta_2+\beta_{11}+\beta_{12}+\beta_{13},
\]
where in this line $\beta_a=\overline\zeta_{29}^{\,a}
+\overline\zeta_{29}^{-a}$ is indexed by residues up to
sign. In the cyclic basis indexed by $2^k$, this is
\[
 A(s)=s+s^4+s^7+s^{11}.
\]
Modulo $s^3+s^2+1$ its remainder is $s+1$. The first
three conjugates of the word by $a$ therefore have
classes
\[
                  \xi+1,\qquad \xi^2+\xi,\qquad1.
\]
They form a basis of the three-dimensional residual
space.

At $113$ use the logarithmic detector
$L(u)=\log(u)/2\bmod2\mathcal O_{113}$. For $u=1+2r$
it is $r+r^2$. The polarization gives
$\delta c(\delta)=227$, and $L$ of a rational odd unit
is zero. Hence $L(\delta)\in\mathscr M_{113}$.
In the cyclic basis
$\beta_k=\overline\zeta_{113}^{\,3^k}
 +\overline\zeta_{113}^{-3^k}$ its support, obtained by
squaring the preceding finite sum for $r$, is
\[
\begin{split}
 \mathcal I=\{&0,1,2,5,7,12,14,15,16,17,18,20,22,24,\,26,28,\\
              &33,34,38,39,40,41,43,45,46,49,50,55\}.
\end{split}
\]
The reduction can also be performed solely with
$\zeta^{113}=1$ and $1+\zeta+\cdots+\zeta^{112}=0$:
replace every exponent in $r$ by its double for $r^2$,
add modulo two, and pair the exponents $a,-a$.
In $\F_2[\xi]/(\xi^3+\xi^2+1)$ this gives
\[
          \pi_{113}L(\delta)=\sum_{k\in\mathcal I}\xi^k
                              =1+\xi+\xi^2.
\]
Here $[2]=s^{12}$. The logarithmic map is an
isomorphism on the residual quotient, since
$1+\xi^{12}\ne0$; indeed $\xi$ has order seven and
$12\not\equiv0\pmod7$. Equation
\eqref{eq-aq-cm-frobenius-word} now gives
\[
 \pi_{113}L(h_{113}(w_{113}(b)))
           =(\xi-1)^2(1+\xi+\xi^2)=1.
\]
The next two conjugates have values $\xi$ and $\xi^2$,
which complete a basis. All finite signs at $113$ are
already in $Q_{113}P_{113}$ by
\eqref{eq-aq-cm-113-sign-inverse}.

To relate these calculations directly to the real-unit
criterion, the Frobenius lift can be adjusted to fix $i$
without changing its residual word. Its $2$-adic multiplier
is $\ell\equiv3\pmod4$. Choose $u\in U_p$ with
$N_{K_p\otimes\Q_2/\Q_2}(u)\equiv3\pmod4$.
Such a unit exists because the trace on an unramified
residue factor is onto $\F_2$: the norm of $1+2x$ is
$1+2\operatorname{Tr}(x)$ modulo four. Let $b(u)$ be the
product of dyadic inertia elements in
Lemma~\ref{lem-aq-cm-reflex-inertia}. Polarization and
$\Phi_p^*+c\Phi_p^*=\sum_{\gamma\in\Gamma_p}\gamma$
give
\[
 \lambda_2(b(u))=
 N_{K_p\otimes\Q_2/\Q_2}(u).
\]
Thus $b'=b\,b(u)^{-1}$ fixes $K_p(i)$. Its mixed-word
scalar differs from that of $b$ by
$(s-1)^2\Phi_p^*(u)^{-1}\in Q_pP_p$. The three residual
basis elements just exhibited are therefore realized
also with $b'\in G_{K_p(i)}$.

The unrestricted local words fill $Q_pP_p$, and the
Frobenius words and their conjugates fill the residual
quotient. Every such word lies in $V_{\rm quad}\cap H$,
kills all $X_2$ characters, and has every other scalar
coordinate one by Proposition~\ref{prop-aq-cm-mixed-inertia}.
Their products therefore realize all of $P_p$, including
the signs. The upper bound \eqref{eq-aq-cm-upper-bound}
proves all four full-image assertions. Finally
Theorem~\ref{thm-aq-cm-global-image} identifies this full
arithmetic image with the annihilator of
$\ker\mathscr K_p$, which must be zero. This proves
the injectivity assertion as well.
\end{proof}

\subsection{Real-unit squares and the arithmetic image at \texorpdfstring{$163$}{163}}

Put $\zeta=\zeta_{163}$ and
\[
 H_0=\langle8\rangle\subset(\Z/163)^\times,\qquad
 \vartheta_i=\sum_{a\in2^iH_0}\zeta^a\quad(i\in\Z/3).
\]
The order computation above gives $|H_0|=54$ and
$-1\in H_0$. Thus the periods are real and their sum
is $-1$.

\begin{lemma}
\label{lem-aq-cm-163-period-squares}
For $i\in\Z/3$ one has the identity of real units
\begin{equation}
 \prod_{j=0}^{26}
  \bigl(\zeta^{2^i8^j}+\zeta^{-2^i8^j}\bigr)
                    =-(5+\vartheta_{i+1})^2.
\label{eq-aq-cm-163-period-square}
\end{equation}
\end{lemma}

\begin{proof}
We give an integer coefficient certificate. The first
$27$ powers of $8$ modulo $163$ are
\[
\begin{gathered}
1,8,64,23,21,5,40,157,115,105,25,37,133,86,\\
36,125,22,13,104,17,136,110,65,31,85,28,61.
\end{gathered}
\]
The remaining $27$ powers are their negatives, because
$8^{27}=2^{81}=-1$. These residues and their doubles
and quadruples give all three cosets explicitly.
Counting sums in these sets gives
\begin{equation}
\begin{aligned}
 \vartheta_0^2&=54+20\vartheta_0+17\vartheta_1+16\vartheta_2,\\
 \vartheta_1^2&=54+16\vartheta_0+20\vartheta_1+17\vartheta_2,\\
 \vartheta_0\vartheta_1&=17\vartheta_0+16\vartheta_1+21\vartheta_2.
\end{aligned}
\label{eq-aq-cm-163-period-table}
\end{equation}
More explicitly, a coefficient of
$(\sum_{a\in H_i}X^a)(\sum_{b\in H_j}X^b)$ at $X^t$
in $\Z[X]/(X^{163}-1)$ is
$\#\{a\in H_i:t-a\in H_j\}$. Multiplication by $H_0$
makes it constant on each of its three nonzero cosets.
For $(i,j)=(0,0),(1,1),(0,1)$ these four coefficients,
at $0,H_0,2H_0,4H_0$, are respectively
\[
 (54,20,17,16),\qquad(54,16,20,17),\qquad(0,17,16,21),
\]
which verifies \eqref{eq-aq-cm-163-period-table} from the
listed residues.

For the product itself, let $c_0(0)=1$ and $c_0(t)=0$
for $t\ne0$ in $\Z/163$. The coefficient recursion is
\begin{equation}
 c_{j+1}(t)=c_j(t-8^j)+c_j(t+8^j),\qquad0\leq j<27.
\label{eq-aq-cm-163-product-recursion}
\end{equation}
It is the multiplication rule for the $27$ displayed
binomials in $\Z[X]/(X^{163}-1)$. Applying it with the
listed powers gives the following coefficient identity
in that integer ring:
\begin{equation}
 \prod_{j=0}^{26}(X^{8^j}+X^{-8^j})
 =823364+823427\sum_{a\in H_0}X^a
       +823413\sum_{a\in2H_0}X^a
       +823426\sum_{a\in4H_0}X^a.
\label{eq-aq-cm-163-product-certificate}
\end{equation}
Equations \eqref{eq-aq-cm-163-product-recursion} and the
explicit exponent list specify every integer operation
in this certificate. As a check on the total coefficient,
$823364+54(823427+823413+823426)=2^{27}$.
Substituting $X=\zeta$ and subtracting the common
coefficient $823426$ times
$1+\vartheta_0+\vartheta_1+\vartheta_2=0$ gives
\[
 \prod_{j=0}^{26}(\zeta^{8^j}+\zeta^{-8^j})
                       =-62+\vartheta_0-13\vartheta_1.
\]
On the other hand, the second line of
\eqref{eq-aq-cm-163-period-table} gives
\[
 -(5+\vartheta_1)^2
 =-25-10\vartheta_1-\vartheta_1^2
 =-62+\vartheta_0-13\vartheta_1.
\]
This proves \eqref{eq-aq-cm-163-period-square} for $i=0$.
Each factor on the left is a unit, since it is a root
of unity times $1+\zeta^{2a}$ and $\Phi_{163}(-1)=1$.
The algebraic integer $5+\vartheta_1$, whose square is
a unit, is a unit. Applying $s$ and $s^2$ proves the
other two identities and their unit assertions.
\end{proof}

\begin{theorem}
\label{thm-aq-cm-163-arithmetic-image}
The real-unit map $\mathscr K_{163}$ is zero on its
two-dimensional domain. After any collection of scalar
kernels of degrees other than $163$, the arithmetic
degree-$163$ images of the resulting $R$- and $V$-groups
are both exactly $Q_{163}P_{163}$, of index four in
$P_{163}\simeq\Z_2^{81}$. Every element of this arithmetic
image has an arithmetic preimage in $V_{\rm quad}$
with all other scalar coordinates one.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop-aq-cm-three-local-cokernels},
$\mathscr C_{163}=\F_2[\xi]/(\xi^2+\xi+1)$ and
$\pi_{163}(\beta_k)=\xi^k$. For a linear form $\ell$
on this space, the exponents $\ell(\xi^k)$ have period
three. Thus its unit in
\eqref{eq-aq-cm-real-unit-map} is
\[
 \prod_{i=0}^2 U_i^{\ell(\xi^i)},\qquad
 U_i=\prod_{j=0}^{26}
       (\zeta^{2^{i+3j}}+\zeta^{-2^{i+3j}}).
\]
Every $U_i$ is a negative square of a real unit by
Lemma~\ref{lem-aq-cm-163-period-squares}. Its class modulo
signs and real unit squares is zero. Hence
$\mathscr K_{163}=0$, and its kernel annihilator is zero.
The exact image formula and the isolated preimages in
Theorem~\ref{thm-aq-cm-global-image} now give the result.
\end{proof}

The corresponding pair of integral lattices has a useful
explicit decomposition.
\begin{proposition}
\label{prop-aq-cm-163-lattice-pair}
There are cyclotomic-stable free $\Z_2$-modules $B_2,L_{79}$
of ranks $2,79$ such that
\[
       P_{163}=B_2\oplus L_{79},\qquad
       Q_{163}P_{163}=2B_2\oplus L_{79}.
\]
\end{proposition}

\begin{proof}
The group $P_{163}$ is torsion-free. On its additive
lattice $s^{81}=-1$, so $t=-s$ has order $81$ and
acts rationally by the regular representation of
$C_{81}$. The ring $\Z_2[C_{81}]$ is a product of
unramified discrete valuation rings: $X^{81}-1$ is
square-free modulo two. Each integral idempotent
component of $P_{163}$ is torsion-free of rank one
over its valuation ring, and hence is free. The
quadratic component corresponding to
$X^2+X+1$ modulo two has rank two over $\Z_2$;
call it $B_2$. Equation
\eqref{eq-aq-cm-163-integral-certificate}, expressed
with $s=-t$, makes $Q_{163}$ twice a unit there.
It is a unit on every other component by
\eqref{eq-aq-cm-gcd-certificates}. Their sum is $L_{79}$,
and the two displayed equalities follow.
\end{proof}

\section{The circular-unit lattice and period fibre at 163}
\label{sec-aq-circular163-units}

The square roots in
Lemma~\ref{lem-aq-cm-163-period-squares} determine an explicit
enlargement of the circular-unit group. They also form one fibre
of a degree-three quotient of the thrice-punctured line.
We describe both maps, retaining the signs of the chosen units.

Put \(p=163\), \(\zeta=\zeta_{163}\), and
\(\mathcal E=O_{K_{163}^+}^{\times}\).
For \(a\in(\Z/163)^\times\), define
\[
 \eta_a=\zeta^{(1-a)/2}\frac{1-\zeta^a}{1-\zeta},
\]
where the exponent \(1/2\) is interpreted in \(\F_{163}\).
Thus \(\eta_1=1\) and \(\eta_{-a}=-\eta_a\).
Let \(C\subset\mathcal E\) be generated by \(-1\) and the
\(\eta_a\), with one representative from each pair \(\{a,-a\}\).
The circular-unit finite-index theorem implies
\(\operatorname{rank}(C/\{\pm1\})=80\);
we use the formulation in \cite[p.~206]{AQDummit2020},
which records the index theorem of Washington.

Retain the periods \(\vartheta_i\) of
Section~\ref{sec-aq-cm-examples}, numbered by multiplication
of their residue cosets by two. Set
\[
 \epsilon_k=\zeta^{2^k}+\zeta^{-2^k}\quad(0\leq k<81),
 \qquad
 U_i=\prod_{j=0}^{26}\epsilon_{i+3j},
 \qquad
 v_i=5+\vartheta_{i+1}\quad(i\in\Z/3).
\]
The indices of \(\epsilon_k\) have period \(81\), since
\(2^{81}=-1\pmod{163}\). Write \(s(\zeta)=\zeta^2\).
The earlier square identity is the exact equality
\[
                         U_i=-v_i^2.
\]
In particular all \(v_i\) are real units.

The order-four defect of circular signatures and the full signature
rank of the real units at this conductor are already established
in \cite[Proposition~2, pp.~209--210]{AQDummit2020};
see also \cite[Lemma~6.4 and its following paragraph,
p.~70]{Ewing1979}. The following proposition identifies the
specified period classes and their square roots through their
actual inclusion in \(\mathcal E\).

\begin{proposition}
\label{prop-aq-circular163-lattice}
Sending the \(k\)-th standard vector to the class of
\(\epsilon_k\) gives an isomorphism
\begin{equation}
 \Z^{81}/\Z(1,\ldots,1)\xrightarrow{\ \sim\ }C/\{\pm1\}.
 \label{eq-aq-circular163-lattice}
\end{equation}
Before passing to signs, the total product is
\begin{equation}
                         \prod_{k=0}^{80}\epsilon_k=-1.
 \label{eq-aq-circular163-total-product}
\end{equation}
The three classes of \(U_0,U_1,U_2\) in
\(C/(\{\pm1\}C^2)\) are the three nonzero vectors of an
irreducible two-dimensional \(\F_2[C_3]\)-module. Their sole
linear relation is their sum, and \(s\) cycles them.

For the subgroup
\[
                  C^*=\langle C,v_0,v_1,v_2\rangle
                          \subset\mathcal E,
\]
the square map gives an \(s\)-equivariant isomorphism
\begin{equation}
 C^*/C\xrightarrow{\ \sim\ }
       \langle[U_0],[U_1],[U_2]\rangle
       \subset C/(\{\pm1\}C^2),\qquad
 wC\longmapsto[w^2].
 \label{eq-aq-circular163-square-map}
\end{equation}
In particular \(C^*/C\simeq\F_2^2\).
\end{proposition}

\begin{proof}
Direct division in the chosen convention gives
\[
 \frac{\eta_{4a}}{\eta_{2a}}
 =\zeta^{-a}\frac{1-\zeta^{4a}}{1-\zeta^{2a}}
 =\zeta^{-a}(1+\zeta^{2a})
 =\zeta^a+\zeta^{-a}.
\]
Consequently
\begin{equation}
                 \epsilon_k
                  =\frac{\eta_{2^{k+2}}}{\eta_{2^{k+1}}}.
 \label{eq-aq-circular163-ratio}
\end{equation}
Since \(\eta_{2^{81}}=-1\) and
\(\eta_{2^{82}}=-\eta_2\), telescoping proves
\eqref{eq-aq-circular163-total-product}.
Also
\[
             \epsilon_{80}
              =\frac{\eta_{-2}}{\eta_{-1}}=\eta_2.
\]
Starting from this equality and using
\eqref{eq-aq-circular163-ratio}, one expresses every
\(\eta_{2^j}\) as a product of the \(\epsilon_k\).
The powers of two enumerate all nonzero residues, with
\(\eta_{-a}=-\eta_a\). Hence the \(\epsilon_k\), together
with \(-1\), generate \(C\).

Let \(e_0,\ldots,e_{80}\) be the standard basis of
\(\Z^{81}\), and put \(t=\sum_ke_k\).
The map to \(C/\{\pm1\}\) is onto and kills \(t\).
Its kernel has rank one because the target is free of
rank \(80\). It contains the primitive subgroup \(\Z t\).
Every kernel vector is therefore a rational multiple of
\(t\); its integral coordinates make that multiple an
integer. This proves \eqref{eq-aq-circular163-lattice}.

Modulo two the presentation becomes
\[
 C/(\{\pm1\}C^2)
        \simeq\F_2^{81}/\F_2t.
\]
Put \(w_i=\sum_{j=0}^{26}e_{i+3j}\).
Its image is \([U_i]\). The supports of the three
\(w_i\) are disjoint and cover all coordinates. Thus
\(\sum_i a_iw_i\) is constant exactly when
\(a_0=a_1=a_2\). This proves the claimed dimension,
the three nonzero classes, and their sole relation.
Since \(s(\epsilon_k)=\epsilon_{k+1}\), the action cycles
the three nonzero vectors. Such a two-dimensional
representation has no nonzero invariant line and is
irreducible.

Each \(v_iC\) has order at most two because
\(v_i^2=-U_i\in C\). Every element of \(C^*\) therefore
has square in \(C\). Changing its representative by an
element of \(C\) changes that square by a square in
\(C\), so the map in
\eqref{eq-aq-circular163-square-map} is well defined.
It sends \(v_iC\) to \([U_i]\).
Furthermore,
\[
 -1=U_0U_1U_2=-(v_0v_1v_2)^2.
\]
The product \(v_0v_1v_2\) is consequently \(1\) or
\(-1\), and belongs to \(C\).
Thus \(C^*/C\) has order at most four, while its
displayed image has order four. The map is an
isomorphism. It commutes with \(s\), since the square
map does and \(s(v_i)=v_{i+1}\).
\end{proof}

\begin{corollary}
\label{cor-aq-circular163-character}
There is a homomorphism \(\ell:C\to\F_2\) such that
\[
 \ell(-1)=0,\qquad
 \ell(\epsilon_0)=\ell(\epsilon_1)=1,\qquad
 \ell(\epsilon_k)=0\quad(2\leq k<81).
\]
It has
\[
                (\ell(U_0),\ell(U_1),\ell(U_2))=(1,1,0)
\]
and has no extension to a homomorphism \(C^*\to\F_2\).
\end{corollary}

\begin{proof}
The functional on \(\Z^{81}\) with the stated values
kills \(t\) modulo two. Hence
\eqref{eq-aq-circular163-lattice} defines \(\ell\).
The three disjoint supports give its values on the
\(U_i\). An extension to \(C^*\) would kill the square
\(v_0^2\), whereas
\[
                    \ell(v_0^2)=\ell(-U_0)=1.
\]
This proves nonextension along the specified inclusion.
\end{proof}

\begin{proposition}
\label{prop-aq-circular163-mobius}
For indices modulo three,
\begin{equation}
             v_iv_{i+1}=v_i-1,\qquad
             v_{i+1}=1-v_i^{-1}.
 \label{eq-aq-circular163-orbit}
\end{equation}
The three units are exactly the roots of
\begin{equation}
                  X^3-14X^2+11X+1,
 \label{eq-aq-circular163-polynomial}
\end{equation}
whose discriminant is \(163^2\).

On \(X=\mathbf P^1_{\Q}\setminus\{0,1,\infty\}\), let
\[
                 T(v)=1-v^{-1},\qquad
                 J(v)=\frac{v^3-3v+1}{v^2-v}.
\]
Then \(T\) has order three, and \(J:X\to\mathbf A^1_{\Q}\)
is its quotient morphism:
\begin{equation}
 \Q[v,v^{-1},(v-1)^{-1}]^{\langle T\rangle}=\Q[J].
 \label{eq-aq-circular163-quotient-ring}
\end{equation}
Its fibre over \(14\in\mathbf A^1(\Q)\) is
\begin{equation}
 J^{-1}(14)
   =\operatorname{Spec}\bigl(\Q[v]/(v^3-14v^2+11v+1)\bigr)
   \simeq\operatorname{Spec}\Q(v_0).
 \label{eq-aq-circular163-rational-fibre}
\end{equation}
Its geometric fibre consists of the three distinct points
\(\{v_0,v_1,v_2\}\), cycled by \(T\).
\end{proposition}

\begin{proof}
The \(s\)-translate of
\eqref{eq-aq-cm-163-period-table} gives
\[
 \vartheta_1\vartheta_2
       =17\vartheta_1+16\vartheta_2+21\vartheta_0.
\]
Using \(\sum_i\vartheta_i=-1\), we obtain
\[
\begin{aligned}
 v_0v_1
 &=25+5(\vartheta_1+\vartheta_2)
                     +\vartheta_1\vartheta_2\\
 &=25+22\vartheta_1+21\vartheta_2+21\vartheta_0\\
 &=4+\vartheta_1=v_0-1.
\end{aligned}
\]
Its conjugates give the other product identities.
Division by the units \(v_i\) gives the second equality
in \eqref{eq-aq-circular163-orbit}.
The elementary symmetric functions are
\[
\begin{aligned}
 \sum_i v_i&=14,\\
 v_0v_1+v_1v_2+v_2v_0&=\sum_i(v_i-1)=11,\\
 v_0v_1v_2&=(v_0-1)v_2=(v_2-1)-v_2=-1.
\end{aligned}
\]
These prove \eqref{eq-aq-circular163-polynomial}.
For a cubic \(X^3+bX^2+cX+d\), its discriminant is
\(b^2c^2-4c^3-4b^3d-27d^2+18bcd\).
Here this gives
\[
 23716-5324+10976-27-2772=26569=163^2.
\]
The roots are therefore distinct. The only possible
rational roots are \(1,-1\), at which the polynomial
takes the values \(-1,-25\). It is irreducible, and
the units generate the specified cubic period field.

Direct composition gives
\[
                  T^2(v)=\frac1{1-v},\qquad T^3(v)=v.
\]
The transformation permutes the three removed points.
For \(w=(v-1)/v\),
\[
 w^3-3w+1=\frac{-v^3+3v-1}{v^3},
 \qquad
 w(w-1)=-\frac{v-1}{v^2}.
\]
Hence \(J(T(v))=J(v)\).
The numerator of \(J\) takes the nonzero values \(1,-1\)
at \(0,1\), so the rational function has degree three.
It follows that \([\Q(v):\Q(J)]=3\).
The fixed field of the faithful order-three action also
has index three. The inclusion
\(\Q(J)\subseteq\Q(v)^{\langle T\rangle}\) is therefore
equality.

To identify the affine quotient as well, put \(t=J(v)\).
Then
\[
                     v^3-tv^2+(t-3)v+1=0,
\]
and this equation gives the exact formulas
\[
 \frac1v=-v^2+tv-(t-3),\qquad
 \frac1{v-1}=v^2+(1-t)v-2.
\]
Thus \(\Q[v,v^{-1},(v-1)^{-1}]\) is finite and integral
over \(\Q[t]\). Its invariant ring has fraction field
\(\Q(t)\) and is integral over the integrally closed
ring \(\Q[t]\). This proves
\eqref{eq-aq-circular163-quotient-ring}.

At \(t=14\) the displayed equation is exactly
\eqref{eq-aq-circular163-polynomial}. Neither \(0\)
nor \(1\) is a root, so its coordinate ring already
inverts \(v(v-1)\). Evaluation \(v\mapsto v_0\)
and irreducibility give
\eqref{eq-aq-circular163-rational-fibre}.
Put \(L=\Q(v_0)\). Equation
\eqref{eq-aq-circular163-orbit} puts all three roots
in \(L\). The nonzero discriminant makes the map
\[
 \bigl(\Q[v]/(v^3-14v^2+11v+1)\bigr)\otimes_{\Q}L
     \longrightarrow L^3,\qquad
 P(v)\otimes a\longmapsto
           \bigl(aP(v_0),aP(v_1),aP(v_2)\bigr)
\]
an isomorphism by the Chinese remainder theorem.
Extending further to \(\overline{\Q}\) identifies
the geometric fibre with the stated three-point
orbit, with its specified order-three action.
\end{proof}

\paragraph{The classical cubic units in these coordinates.}
The two units displayed in \cite[p.~210]{AQDummit2020}
are
\[
 e_1=\alpha+4,\qquad e_2=\alpha^2-4\alpha-34,
 \qquad
 \alpha=\operatorname{Tr}_{K_{163}^+/\Q(v_0)}
                         (\zeta+\zeta^{-1}).
\]
The trace runs through \(H_0/\{\pm1\}\).
Pairing the two exponents in each summand proves
\(\alpha=\vartheta_0=v_2-5\).
Equations~\eqref{eq-aq-circular163-orbit} and
\eqref{eq-aq-circular163-polynomial} then give the
exact change of units
\[
 e_1=v_2-1=-v_1^{-1},\qquad
 e_2=v_2^2-14v_2+11=-v_2^{-1}.
\]
Since \(v_0v_1v_2=-1\), these identities prove
\[
                       \langle C,e_1,e_2\rangle=C^*.
\]
Thus the explicit inclusion studied above is the
same unit subgroup used in that classical signature
calculation, with its generators related by the
displayed formulas.

The polynomial family also has an exact classical
coordinate form. Put \(x=v-1\) and \(t=J-3\).
These translations identify the source open curve
with \(\mathbf P^1\setminus\{-1,0,\infty\}\) and
the quotient line with the \(t\)-line, and give
\[
 v^3-Jv^2+(J-3)v+1
       =x^3-tx^2-(t+3)x-1.
\]
The action becomes
\[
                         x\longmapsto-\frac1{x+1}.
\]
Thus the quotient polynomial is Shanks's simplest-cubic
family~\cite{AQShanks1974,AQKimHwang2000} in these coordinates. The fibre \(J=14\)
corresponds to \(t=11\), and its discriminant is
\[
                  (t^2+3t+9)^2
                     =(11^2+3\cdot11+9)^2=163^2.
\]

\section{Simultaneous CM quotients and relative characters}
\label{sec-aq-cm-products}

For a closed normal subgroup $L\subseteq N$, retain the relative
abelian quotient
\[
 B(L)=L/\overline{[G,L](L\cap H)},\qquad B=B(N).
\]
All comparisons below are induced by inclusion. Their directions
are therefore fixed by the displayed subgroup maps.

\subsection{The primes with complete arithmetic image}

Define
\begin{equation}
 \Pi_{\rm global}=\{p\in\mathcal A:\mathscr K_p
                                      \text{ is injective}\}
\label{eq-aq-cm-global-primes}
\end{equation}
and the closed normal groups
\[
 R_{\rm global}=R_{\rm quad}\cap
                  \bigcap_{p\in\Pi_{\rm global}}\ker h_p,\qquad
 V_{\rm global}=V_{\rm quad}\cap R_{\rm global}.
\]
The unit test \eqref{eq-aq-cm-unit-test} implies membership in
$\Pi_{\rm global}$: the local cokernel is zero, so its first-layer
cokernel and the domain of $\mathscr K_p$ are zero. In particular
$5$ and $7$ belong, since $Q_5=Q_7=-s$; every prime with $p-1$
a power of two belongs as well. Theorems
\ref{thm-aq-cm-29-113-full-images} and
\ref{thm-aq-cm-163-arithmetic-image} give
\[
                  29,113\in\Pi_{\rm global},\qquad
                  163\notin\Pi_{\rm global}.
\]

\begin{theorem}
\label{thm-aq-cm-simultaneous-global}
The joint images of $R_{\rm quad}$, $V_{\rm quad}$,
$R_{\rm quad}\cap H$, and $V_{\rm quad}\cap H$ under
$(h_p)_{p\in\Pi_{\rm global}}$ are all
\[
                         \mathcal P_{\rm global}
                                =\prod_{p\in\Pi_{\rm global}}P_p.
\]
The scalar maps induce isomorphisms
\begin{equation}
 R_{\rm quad}/R_{\rm global}\simeq\mathcal P_{\rm global},\qquad
 V_{\rm quad}/V_{\rm global}\simeq\mathcal P_{\rm global},\qquad
                         G=R_{\rm global}H.
\label{eq-aq-cm-global-factorization}
\end{equation}
The corresponding quotients of the arithmetic intersections are
the same product. Inclusion gives
\begin{equation}
 R_{\rm global}/V_{\rm global}
          \xrightarrow{\sim}R_{\rm quad}/V_{\rm quad},
\label{eq-aq-cm-global-proodd}
\end{equation}
preserving the arithmetic images in this pro-odd quotient, and
\begin{equation}
 B(R_{\rm global})\xrightarrow{\sim}B,\qquad
 B(V_{\rm global})_{\max2}\xrightarrow{\sim}B_{\max2}.
\label{eq-aq-cm-global-relative}
\end{equation}
Restriction of $X_2$ to either new group has kernel $\mathcal S$
and image all its continuous $G$-invariant quadratic characters
vanishing on the arithmetic intersection. Each individual scalar
kernel has infinite index in the intersection of any collection
of the other global kernels, on both the $R$- and the $V$-group
and on their arithmetic intersections.
\end{theorem}

\begin{proof}
Theorem~\ref{thm-aq-cm-global-image} supplies the entire $P_p$-axis
by elements of $V_{\rm quad}\cap H$ whose other prime coordinates
are one. Finite products of these axes are dense in
$\mathcal P_{\rm global}$. The joint image of the compact group
$V_{\rm quad}\cap H$ is closed, and hence is the whole product.
The common upper bound \eqref{eq-aq-cm-upper-bound} gives the four
image equalities, with every finite sign group included.

For $r\in R_{\rm quad}$, match all its scalar coordinates by
$v\in V_{\rm quad}\cap H$. Then $rv^{-1}\in R_{\rm global}$,
so
\begin{equation}
                 R_{\rm quad}=R_{\rm global}(V_{\rm quad}\cap H).
\label{eq-aq-cm-global-matching}
\end{equation}
Together with $G=R_{\rm quad}H$, this proves
\eqref{eq-aq-cm-global-factorization}. Taking the quotient by
$V_{\rm quad}$ proves \eqref{eq-aq-cm-global-proodd}. If
$r\in R_{\rm quad}\cap H$, the same match leaves
$rv^{-1}\in R_{\rm global}\cap H$, with the same class modulo
$V_{\rm quad}$. This proves preservation of the arithmetic images.

We spell out the relative maps. A continuous $G$-invariant
character $f:L\to A$ to a finite abelian group, with
$f(L\cap H)=0$ and $G=LH$, extends uniquely to a character
of $G$ zero on $H$, by $f(lh)=f(l)$. The intersection condition
proves well-definedness, invariance proves the multiplication law,
and descent through the compact quotient map $L\times H\to G$
proves continuity. Apply this to $L=N$ and $L=R_{\rm global}$.
It identifies their finite abelian relative characters through
restriction, proving the first isomorphism in
\eqref{eq-aq-cm-global-relative}. This is
Lemma~\ref{lem-aq-relative-normal-factor}.

For a pro-odd quotient $L/Z$, restriction identifies characters
of $L$ with invariant characters of $Z$ when the target is a finite
abelian $2$-group: the groups $H^1(L/Z,A)$ and $H^2(L/Z,A)$
vanish by averaging over finite odd quotients. The extension is
unique. A $G$-invariant character on $Z$ therefore has a
$G$-invariant extension. If it is zero on $Z\cap H$, the extended
character on $L\cap H$ factors through the pro-odd group
$(L\cap H)/(Z\cap H)$ and is zero. Apply this step of
Lemma~\ref{lem-aq-coprime-relative} with $L=R_{\rm global}$ and
$Z=V_{\rm global}$ to obtain the second isomorphism in
\eqref{eq-aq-cm-global-relative}.

All the arithmetic elements filling the axes are killed by every
character in $X_2$. A character vanishing on $R_{\rm global}$
factors, on $R_{\rm quad}$, through $\mathcal P_{\rm global}$.
It is zero on each axis, hence on the dense finite-support
subgroup and then on the whole product. Its restriction to
$R_{\rm quad}$ is zero, so it belongs to $\mathcal S$ by
Theorem~\ref{thm-aq-quadratic-normalization}. The same argument
on $V_{\rm quad}$ gives the other kernel. The decomposition
of $X_2$ in Theorem~\ref{thm-aq-quadratic-section}, together with
\eqref{eq-aq-cm-global-relative}, identifies each complete
restricted image with the asserted relative character space.
Finally $P_p$ has rank $(p-1)/2$ by \eqref{eq-aq-cm-torus-signs}.
Its isolated arithmetic preimages survive every other scalar
kernel and still fill $P_p$. Imposing this one kernel therefore
gives precisely that positive-rank quotient in each stated group.
\end{proof}

\subsection{Exact products for an arbitrary collection of degrees}

Fix a set $\mathcal I$ of primes at least five and put
$R_0=R_{\rm quad}$, $V_0=V_{\rm quad}$. Define the full
and arithmetic scalar images by
\begin{equation}
\begin{aligned}
 \mathcal C_p&=h_p(R_0),&
 \mathcal C_p^{\rm ar}&=h_p(R_0\cap H),\\
 \mathcal C&=(h_p)_{p\in\mathcal I}(R_0),&
 \mathcal C^{\rm ar}&=(h_p)_{p\in\mathcal I}(R_0\cap H).
\end{aligned}
\label{eq-aq-cm-actual-images}
\end{equation}
They are compact abelian pro-$2$ groups. The arithmetic images
are $H$-stable. Conjugation by $R_0$ is trivial on the abelian
scalar image, so $G=R_0H$ makes them $G$-stable too.

\begin{theorem}
\label{thm-aq-cm-exact-products}
For every $\mathcal I$ the scalar maps give
\begin{equation}
 \mathcal C=\prod_{p\in\mathcal I}\mathcal C_p,\qquad
 \mathcal C^{\rm ar}=\prod_{p\in\mathcal I}\mathcal C_p^{\rm ar},\qquad
 \mathcal C/\mathcal C^{\rm ar}
             \simeq\prod_{p\in\mathcal I}
                           \mathcal C_p/\mathcal C_p^{\rm ar}.
\label{eq-aq-cm-exact-products}
\end{equation}
These are also the full and arithmetic images of $V_0$.
Moreover,
\begin{equation}
 \prod_{p\in\mathcal I}Q_pP_p\subseteq\mathcal C^{\rm ar},
 \qquad
 \mathcal C=\mathcal C^{\rm ar}+\overline{[G,\mathcal C]}.
\label{eq-aq-cm-arithmetic-coinvariants}
\end{equation}
The last formula uses additive notation and the conjugation
action \eqref{eq-aq-cm-scalar-equivariance}.
\end{theorem}

\begin{proof}
Proposition~\ref{prop-aq-cm-mixed-inertia} realizes every
$Q_pP_p$-axis inside $h(V_0\cap H)$. Compactness gives their
full product there. Write $i_p$ for the single-coordinate
inclusion in $\prod_{q\in\mathcal I}P_q$. Choose a primitive
arithmetic inertia element at $p$. Its operator $S_p$ is $s_p$
on coordinate $p$ and the identity on the others. Set
$\varepsilon_p=Q_p(1)\in\{1,-1\}$ and divide
\begin{equation}
 Q_p(X)=\varepsilon_p+(X-1)F_p^{\rm op}(X),\qquad
                                      F_p^{\rm op}\in\Z[X].
\label{eq-aq-cm-augmentation-division}
\end{equation}
For $x=(x_q)_q\in\mathcal C$ the following is an identity
in the whole product:
\begin{equation}
 \varepsilon_p i_p(x_p)
      =i_p(Q_px_p)-(S_p-1)F_p^{\rm op}(S_p)x.
\label{eq-aq-cm-coordinate-projection}
\end{equation}
The first term belongs to the isolated arithmetic $Q_pP_p$-axis,
since $x_p\in P_p$. The second belongs to $[G,\mathcal C]$.
Thus $i_p(x_p)\in\mathcal C$. For $x\in\mathcal C^{\rm ar}$
both terms belong to $\mathcal C^{\rm ar}$, and $i_p(x_p)$
belongs there. Finite sums of coordinate projections are dense
in the corresponding products, and the images are compact and
closed. This proves the first two product equalities. Their
quotient map gives the third as a continuous bijection between
compact Hausdorff groups.

The sum $\mathcal C^{\rm ar}+\overline{[G,\mathcal C]}$ is
compact and closed. Equation \eqref{eq-aq-cm-coordinate-projection}
puts all the coordinate projections of $\mathcal C$ in it.
Their density proves \eqref{eq-aq-cm-arithmetic-coinvariants}.
The quotient of the images of $R_0$ and $V_0$ is both pro-$2$
and a quotient of the pro-odd group $R_0/V_0$, so it is trivial.
The same argument on the arithmetic intersections uses the
pro-odd group $(R_0\cap H)/(V_0\cap H)$, which embeds in
$R_0/V_0$. This gives the remaining image assertions.
\end{proof}

\subsection{Restriction after all scalar coordinates are killed}

Put
\[
 R_{\rm all}=R_0\cap\bigcap_{p\geq5}\ker h_p,\qquad
 V_{\rm all}=V_0\cap R_{\rm all}.
\]

\begin{theorem}
\label{thm-aq-cm-all-prime-relative}
The original restriction kernels are
\begin{equation}
 \ker\bigl(X_2\longrightarrow H^1(R_{\rm all},\F_2)^G\bigr)
 =\ker\bigl(X_2\longrightarrow H^1(V_{\rm all},\F_2)^G\bigr)
 =\mathcal S.
\label{eq-aq-cm-all-prime-restriction}
\end{equation}
Inclusion induces canonical maps
\begin{equation}
 B(V_{\rm all})_{\max2}\xrightarrow{\sim}
 B(R_{\rm all})_{\max2}\twoheadrightarrow B_{\max2}.
\label{eq-aq-cm-all-prime-relative-maps}
\end{equation}
It also induces an isomorphism
$R_{\rm all}/V_{\rm all}\simeq R_0/V_0$ preserving the
image of the arithmetic intersections.
\end{theorem}

\begin{proof}
Use Theorem~\ref{thm-aq-cm-exact-products} with all primes
at least five. Equality of the full images on $R_0$ and
$V_0$ allows a scalar value in $R_0$ to be matched by an
element of $V_0$. Thus $R_0=R_{\rm all}V_0$, and the
intersection $R_{\rm all}\cap V_0=V_{\rm all}$ gives the
quotient isomorphism. Equality of the arithmetic images
allows the same matching inside $H$ and proves preservation
of those images. The quotient is pro-odd.

We apply the invariant-extension step explicitly. For a finite
abelian $2$-group $A$, a $G$-invariant character
$V_{\rm all}\to A$ extends uniquely to $R_{\rm all}$, since
the first two positive cohomology groups of the pro-odd
quotient vanish by averaging. Uniqueness makes the extension
$G$-invariant. If the original character is zero on
$V_{\rm all}\cap H$, its extension on $R_{\rm all}\cap H$
factors through a pro-odd quotient and is zero. This argument
takes place inside $R_{\rm all}$ and requires no factorization
of $G$ by $R_{\rm all}$ and $H$. It proves the first isomorphism
in \eqref{eq-aq-cm-all-prime-relative-maps}.

Write $X_2=\operatorname{Hom}_{\cts}(B,\F_2)\oplus\mathcal S$
as in Theorem~\ref{thm-aq-quadratic-section}. The summand
$\mathcal S$ vanishes on $R_0$. A relative character $\chi$
vanishing on $R_{\rm all}$ factors, on $R_0$, through
$\mathcal C$. It is $G$-invariant and zero on
$\mathcal C^{\rm ar}$. Equation
\eqref{eq-aq-cm-arithmetic-coinvariants} forces the factored
character to be zero. The known factorization $G=R_0H$
then makes $\chi$ zero as an original relative character.
This proves the first kernel equality. On $V_0$ the same
proof uses its identical joint image and its original
relative restriction isomorphism from
Theorem~\ref{thm-aq-quadratic-normalization}.

The canonical image of $B(R_{\rm all})_{\max2}$ in
$B_{\max2}$ is closed. A proper image would leave a
nonzero compact abelian pro-$2$ quotient, which has a
nonzero continuous character to $\F_2$. Its pullback
would be an original relative character zero on
$R_{\rm all}$. The kernel equality puts it in $\mathcal S$,
whose intersection with the relative summand is zero.
This contradiction proves the final surjection.
\end{proof}

\subsection{The continuous conjugation module}

Retain an arbitrary collection $\mathcal I$ and the
images \eqref{eq-aq-cm-actual-images}. Set
\[
 \Gamma_0=G/R_0,\qquad
 E_p=\mathcal C_p/\mathcal C_p^{\rm ar},\qquad
 \mathscr U_p=\operatorname{Hom}_{\cts}(E_p,\F_2),\qquad
 \mathscr U=\operatorname{Hom}_{\cts}
                      (\mathcal C/\mathcal C^{\rm ar},\F_2).
\]
The character groups have the discrete topology and the left
action $(g\chi)(x)=\chi(g^{-1}xg)$.

\begin{lemma}
\label{lem-aq-cm-conjugation-cohomology}
There is an equivariant identification
$\mathscr U=\bigoplus_{p\in\mathcal I}\mathscr U_p$.
Each $\mathscr U_p$ is finite and $s_p-1$ is invertible
on it. The discrete module $\mathscr U$ is continuous, and
\begin{equation}
               H^j_{\cts}(\Gamma_0,\mathscr U)=0
                                      \qquad(j\geq0).
\label{eq-aq-cm-conjugation-cohomology}
\end{equation}
\end{lemma}

\begin{proof}
The group $1+2\mathcal O_p$ has a finite-index subgroup
identified by the logarithm with $4\mathcal O_p$. Its closed
subgroups are finitely generated abelian pro-$2$ groups:
intersection with the logarithmic subgroup is a closed submodule
of a finite free $\Z_2$-module, and the remaining quotient is
finite. This applies to $\mathcal C_p$ and then to $E_p$,
so $\mathscr U_p$ is finite. The isolated arithmetic axes give
$Q_p\mathcal C_p\subseteq\mathcal C_p^{\rm ar}$. Therefore
$Q_p$ annihilates $E_p$, and
\eqref{eq-aq-cm-augmentation-division} gives an explicit inverse:
\[
              (s_p-1)(-\varepsilon_pF_p^{\rm op}(s_p))=1
                                      \quad\text{on }E_p.
\]
The dual operator is $s_p^{-1}-1=-s_p^{-1}(s_p-1)$,
also invertible. This proves the assertion on $\mathscr U_p$.
The product theorem gives the direct sum description, because a
continuous character on a product with finite target has finite
coordinate support. Its action on each summand factors through
$(\Z/p)^\times$, so the discrete module is continuous.

We prove the cohomology assertion first for a single $p$.
Let
\[
                         L_0=D\cap\ker\Phi_2\cap\ker\mathfrak t_2.
\]
These identity fibres are $G$-normal, for the cubic frame by
\eqref{eq-aq-cm-cubic-kernel-conjugation}. The definition of
$R_0$ gives
\begin{equation}
 R_0=L_0\cap\bigcap_{q\geq5}\ker\nu_q
               \cap\bigcap_{\ell<q,\ \ell,q\ {\rm odd}}\ker\xi_{\ell,q}.
\label{eq-aq-cm-central-intermediate}
\end{equation}
The characters in this display are $G$-invariant, so $L_0/R_0$
is a central pro-$2$ subgroup of $\Gamma_0$.

Write $p-1=2^a m$ with $m$ odd. In $\Zh^\times$, let $Z_p$
be the finite order-$m$ subgroup in the $p$-component, with
all other components one. Arithmetic inertia at $p$ maps
onto $\Z_p^\times$ and is trivial at every other cyclotomic
coefficient. Choose an inertia lift of a generator of $Z_p$
and take its pro-odd part in its procyclic closure, obtaining
$u$. Its closure is pro-odd, and $\lambda(u)$ still generates
$Z_p$.

The fixed space $\mathscr U_p^u$ is zero. On it the residual
action of $s_p$ has $2$-power order dividing $2^a$, and in
characteristic two $(s_p-1)^{2^a}=0$. Invertibility of $s_p-1$
forces that fixed space to vanish. When $m=1$ the same
argument gives $\mathscr U_p=0$.

Let $\mathscr N_H$ be the closed normal closure of $u$ in
$H$. We verify
\begin{equation}
                         \mathscr N_H\cap D\subseteq L_0.
\label{eq-aq-cm-odd-inertia-intersection}
\end{equation}
The full based group $\Phi_2(G)$ is pro-$2$. Its peripheral
formulas act trivially on the mod-$2$ Frattini quotient, and
the finite-group argument in
Proposition~\ref{prop-aq-cm-mixed-inertia} makes the resulting
automorphism kernel pro-$2$. Hence $\Phi_2(u)=1$ and
$\Phi_2(\mathscr N_H)=1$. The curve $E_3:y^2=x^3+1$ has
discriminant $-432$, so its $2$-adic Tate action is unramified
at $p\geq5$. The field $\Q(\mu_4,3^{1/4})$ is also unramified
there, since the discriminant of $X^4-3$ is supported at $2,3$.
Both arithmetic kernels contain $\mathscr N_H$. For
$\sigma\in\mathscr N_H\cap D$, the signed comparison
\eqref{eq-aq-cm-signed-path-comparison} gives
\[
 \mathfrak t_2(\sigma)
       =\frac{\sigma(3^{1/4})}{3^{1/4}}\rho_{E_3,2}(\sigma)=1.
\]
This proves \eqref{eq-aq-cm-odd-inertia-intersection}.

We also control the normal closure in the full affine radical
quotient. Lemma~\ref{lem-aq-joint-rational-kummer} identifies
$G/D$ with
\[
 A_{\rm rad}=\{(v,(t_r)_r):v\in\Zh^\times,\quad
      t_r\in\Zh,\quad t_r\bmod2=\epsilon_r(v)\},\qquad
 (v,t)(w,z)=(vw,t+vz).
\]
Its subgroup
\[
 \mathscr O_p=\{(v,t):v\in Z_p,\quad t_{r,2}=0
                                  \text{ for every rational prime }r\}
\]
is closed, normal and pro-odd. Every quadratic $\epsilon_r$
vanishes on $Z_p$, so it is the semidirect product of $Z_p$
with $\prod_r\prod_{\ell\ {\rm odd}}\Z_\ell$. Conjugation
by $(w,z)$ sends $(v,t)$ to $(v,wt+(1-v)z)$; all dyadic
translations remain zero because $v_2=1$. The image of $u$
belongs to $\mathscr O_p$: its multiplier does, and each
dyadic Kummer coordinate on its pro-odd closure is a
homomorphism to $\Z_2$, hence zero. It follows that
$\mathscr N_H/(\mathscr N_H\cap D)$ is pro-odd.

Since $G=R_0H=L_0H$, the normal closure of $u$ in $G/L_0$
is the image of $\mathscr N_H$. Equation
\eqref{eq-aq-cm-odd-inertia-intersection} and $L_0\subseteq D$
identify its kernel with $\mathscr N_H\cap D$, so that
normal closure is pro-odd.

The normal closure $\mathscr N$ of $u$ in $\Gamma_0$ is
pro-odd as well. To lift the preceding assertion across the
central pro-$2$ group $L_0/R_0$, use the following finite
calculation. A central extension of a finite odd group $A$
by a finite $2$-group $Z$ has a unique odd complement.
For its central cocycle $f$, put
\[
                       b(x)=|A|^{-1}\sum_{y\in A}f(x,y).
\]
Summing the cocycle identity gives
$f(x,y)=b(x)+b(y)-b(xy)$. The extension splits, and two
splittings differ by a homomorphism $A\to Z$, necessarily
zero. Its odd complement is unique and characteristic.
In each finite quotient of $\Gamma_0$, take the preimage
of the odd normal closure in the quotient by the central
$2$-group. Its unique odd complement is normal in that
finite quotient and contains the image of $u$, which
has odd order. It contains every conjugate of that image.
Thus every finite image of $\mathscr N$ has odd order,
proving the claim.

Averaging over finite odd quotients gives
$H^j_{\cts}(\mathscr N,\mathscr U_p)=0$ for $j>0$, while
$\mathscr U_p^{\mathscr N}\subseteq\mathscr U_p^u=0$.
Every row of the continuous Hochschild--Serre spectral
sequence therefore vanishes, and
$H^j_{\cts}(\Gamma_0,\mathscr U_p)=0$ for all $j$.
The continuous version follows from the finite-quotient
cochain construction of that spectral sequence; compare
\cite[Chapter~III, Theorem~2, pp.~129--130]{HochschildSerre1953}.

Finally a continuous cochain $\Gamma_0^n\to\mathscr U$ has
finite image, since its domain is compact and its target
discrete. The union of the supports of those values is
finite. Its cochain complex is therefore the filtered union
of the complexes for finite direct sums of the
$\mathscr U_p$. A cocycle is a coboundary in that finite
summand complex; in degree zero its invariant space is
zero. This proves \eqref{eq-aq-cm-conjugation-cohomology}.
\end{proof}

\subsection{The remaining relative central classes}

Let
\[
 J=R_0\cap\bigcap_{p\in\mathcal I}\ker h_p,\qquad H_0=R_0\cap H,
\]
and let $\mathscr X(J)$ consist of continuous $G$-invariant
characters $\kappa:J\to\F_2$ zero on $J\cap H$. Write $k=\F_2$.
For a profinite pair $(C,D)$ with $D$ closed, continuous
relative cohomology with trivial coefficients $k$ is computed
here by the kernel of restriction of cochains from $C^n$ to
$D^n$. Restriction of these finite-valued cochains is onto:
a finite clopen partition of a closed subset of a profinite
space extends to a finite clopen partition of the whole space.

\begin{theorem}
\label{thm-aq-cm-central-obstruction}
There is a canonical linear map
\begin{equation}
 o_2:\mathscr X(J)\longrightarrow
       H^2_{\cts}(\mathcal C,\mathcal C^{\rm ar};k)^G
\label{eq-aq-cm-central-obstruction}
\end{equation}
and an exact sequence
\begin{equation}
 0\longrightarrow\operatorname{Hom}_{\cts}(B,k)
   \xrightarrow{\mathrm{res}}\mathscr X(J)
   \xrightarrow{o_2}
      H^2_{\cts}(\mathcal C,\mathcal C^{\rm ar};k)^G.
\label{eq-aq-cm-central-exact-sequence}
\end{equation}
For nonzero $\kappa$, its class is represented by the central
extension $R_0/\ker\kappa\to\mathcal C$ and its prescribed
arithmetic splitting over $\mathcal C^{\rm ar}$; set $o_2(0)=0$.
A character in $\mathscr X(J)$ extends to a character of $G$
zero on $H$ precisely when this class is zero. The extension
is unique. These assertions also apply to relative characters
of $V_0\cap J$, through their unique coprime extension to $J$.
\end{theorem}

\begin{proof}
For nonzero $\kappa$, invariance makes its kernel normal
in $G$ and gives a central extension
\[
 1\longrightarrow k\longrightarrow E:=R_0/\ker\kappa
                   \longrightarrow\mathcal C\longrightarrow1.
\]
The image of $H_0$ maps isomorphically to $\mathcal C^{\rm ar}$:
its kernel arises from $J\cap H$, where $\kappa$ is zero.
Compactness makes this arithmetic splitting continuous.

A finite-kernel profinite extension has a continuous
set-theoretic section. Choose an open normal subgroup of
$E$ meeting the finite kernel trivially; it maps
homeomorphically to its open image, and finitely many
coset representatives give a section over $\mathcal C$.
Its discrepancy from the prescribed section over
$\mathcal C^{\rm ar}$ is a continuous $k$-valued function.
Clopen extension of this function adjusts the section to
agree there. Its cocycle $s(x)s(y)s(xy)^{-1}$ is then zero
on $\mathcal C^{\rm ar}\times\mathcal C^{\rm ar}$. Changing
such a section changes the cocycle by the coboundary of a
cochain zero on $\mathcal C^{\rm ar}$. This constructs
$o_2(\kappa)$. Pushout by addition of the central kernels
and Baer sum, retaining the arithmetic splittings, identify
the class for $\kappa+\kappa'$ with the sum of the classes.
Thus $o_2$ is linear.

The class is zero exactly when there is a continuous
homomorphic splitting over $\mathcal C$ agreeing with the
arithmetic splitting. Projection onto the central factor
then gives a character $\ell:R_0\to k$ extending $\kappa$
and zero on $H_0$. Conversely the kernel of such a
character in $E$ gives the compatible splitting. For
$\kappa=0$ the zero character supplies it.

When these characters $\ell$ exist, they form a torsor
under $\mathscr U=\operatorname{Hom}_{\cts}
(\mathcal C/\mathcal C^{\rm ar},k)$. Conjugation by $H$
preserves $H_0$ and the stipulated character on $J$,
while inner conjugation by $R_0$ acts trivially on
characters of $R_0$. Hence $G=R_0H$ acts on this torsor
through $\Gamma_0$. The action is continuous: choose
an open normal $W\triangleleft G$ with
$W\cap R_0\subseteq\ker\ell$. The containment
$[W,R_0]\subseteq W\cap R_0$ makes $W$ stabilize $\ell$,
giving an open stabilizer.

Choose one extension $\ell_0$. The differences
$\gamma\ell_0-\ell_0$ form a continuous $\mathscr U$-valued
one-cocycle on $\Gamma_0$. Lemma
\ref{lem-aq-cm-conjugation-cohomology} makes it a coboundary.
Subtracting a member of $\mathscr U$ therefore gives a
$G$-invariant extension $\ell$, unique by the same lemma
in degree zero. Define $\chi(rh)=\ell(r)$ on $G=R_0H$.
The intersection condition, invariance and compact descent
prove that this is a continuous character zero on $H$,
as in Theorem~\ref{thm-aq-cm-simultaneous-global}.
It extends $\kappa$. Conversely any such character
gives a compatible splitting, so its obstruction is
zero. Uniqueness on $R_0$, together with vanishing on
$H$, gives uniqueness on $G$.

The class is $G$-invariant. Conjugation by $H$ preserves
its arithmetic splitting and acts trivially on its central
kernel. It supplies the same action on $\mathcal C$ as
$G$, since $G=R_0H$ and $R_0$ acts trivially there.
Characters of $G$ zero on $H$ identify with the relative
characters of $B$ through $G=NH$. The existence and
uniqueness just proved give
\eqref{eq-aq-cm-central-exact-sequence}, including
injectivity of the first arrow.

Finally equality of the full scalar images of $R_0,V_0$
gives $J/(J\cap V_0)\simeq R_0/V_0$. This quotient is
pro-odd. The same averaging argument used inside
$R_{\rm all}$ in Theorem~\ref{thm-aq-cm-all-prime-relative}
extends a $G$-invariant character uniquely from $V_0\cap J$
to $J$ and preserves its zero arithmetic restriction.
\end{proof}

\subsection{Separation of the individual prime obstructions}

For each coordinate put
\[
 W_p=\operatorname{Hom}_{\cts}(\mathcal C_p,k),\qquad
 A_p=\operatorname{Hom}_{\cts}(\mathcal C_p^{\rm ar},k),\qquad
 U_p^{\rm rel}=\ker(W_p\longrightarrow A_p)=\mathscr U_p,
\]
and, for $p<q$ in $\mathcal I$, put
\[
 K_{pq}=\ker(W_p\otimes_k W_q\longrightarrow A_p\otimes_k A_q)
       =U_p^{\rm rel}\otimes W_q+W_p\otimes U_q^{\rm rel}.
\]
The last equality follows by factoring the restriction maps
through their images and tensoring over $k$; it requires no
surjectivity of restriction. These tensors identify with
continuous bilinear functions on $\mathcal C_p\times\mathcal C_q$
zero on $\mathcal C_p^{\rm ar}\times\mathcal C_q^{\rm ar}$.

\begin{proposition}
\label{prop-aq-cm-relative-product-cohomology}
There is a natural equivariant isomorphism
\begin{equation}
 H^2_{\cts}(\mathcal C,\mathcal C^{\rm ar};k)
 \simeq
 \bigoplus_{p\in\mathcal I}
       H^2_{\cts}(\mathcal C_p,\mathcal C_p^{\rm ar};k)
       \ \oplus\!\!\bigoplus_{p<q}K_{pq}.
\label{eq-aq-cm-relative-product-cohomology}
\end{equation}
The individual coordinates are restrictions to the indicated
pairs. A mixed coordinate is the commutator pairing between
lifts of the corresponding coordinate groups in a relative
central extension. Every class has finite coordinate support.
\end{proposition}

\begin{proof}
First take finitely many coordinates. The preceding proof
describes relative degree-two classes by central extensions
with a specified homomorphic splitting on the arithmetic
subgroup. Because the quotient is abelian, a commutator of
lifts is independent of the lifts and is a continuous
bilinear function. The arithmetic splitting makes it zero
on the arithmetic pairs, giving the mixed coordinate.

An individual relative extension pulls back along its
coordinate projection and contributes only that individual
class. For $b\in K_{pq}$, the continuous normalized cocycle
\[
                              f_b(x,y)=b(x_p,y_q)
\]
is zero on the arithmetic product. Its individual
restrictions are zero and its only mixed commutator pairing
is $b$. Baer sums prove surjectivity of
\eqref{eq-aq-cm-relative-product-cohomology}. For injectivity,
take an extension with every coordinate zero. Its
restrictions have homomorphic sections on each coordinate
agreeing with the arithmetic sections. Vanishing of the
mixed commutators makes their images commute. Their finite
product is a homomorphic section on the whole product
with the specified arithmetic restriction, so the class
is zero. These constructions commute with coordinatewise
actions, proving equivariance.

For infinitely many coordinates, a continuous finite-valued
cochain on $\mathcal C^n$ depends on a finite coordinate set:
choose cylinder neighborhoods on which it is constant,
take a finite subcover, and collect their coordinate sets.
If it is zero on $(\mathcal C^{\rm ar})^n$, the induced
cochain on that finite product is zero on its arithmetic
subproduct. The relative complex is therefore the filtered
union of the finite-coordinate complexes. Filtered unions
of vector spaces are exact. Coordinate pullback is
injective on cohomology, since coordinate inclusion is a
retraction of pairs. The finite calculation now gives the
algebraic direct sums and finite support in the statement.
\end{proof}

\begin{theorem}
\label{thm-aq-cm-individual-central-obstructions}
Restriction induces an isomorphism
\begin{equation}
 H^2_{\cts}(\mathcal C,\mathcal C^{\rm ar};k)^G
 \xrightarrow{\sim}
 \bigoplus_{p\in\mathcal I}
     H^2_{\cts}(\mathcal C_p,\mathcal C_p^{\rm ar};k)^G.
\label{eq-aq-cm-individual-central-obstructions}
\end{equation}
Thus $o_2$ has finitely many individual-prime components
on every intrinsic character and no mixed component.
Its kernel is $\operatorname{Hom}_{\cts}(B,k)$ through
restriction. Extension of an intrinsic relative character
is equivalent to vanishing of these individual-prime
relative central classes, and the extension is unique.
\end{theorem}

\begin{proof}
Choose primitive arithmetic $p$-inertia, with operator
$S_p$ acting only at $p$. Write $p-1=2^{a_p}m_p$ with
$m_p$ odd, and set $T_p^{\rm op}=S_p^{2^{a_p}}$.
Its coordinate action has odd order dividing $m_p$.
On the dual module $U_p^{\rm rel}$, Lemma
\ref{lem-aq-cm-conjugation-cohomology} and characteristic
two give
\[
              T_p^{\rm op}-1=(S_p-1)^{2^{a_p}}
                                      \quad\text{invertible}.
\]
The averaging operator
\[
                   N_p^{\rm av}=\sum_{j=0}^{m_p-1}(T_p^{\rm op})^j
\]
projects onto its fixed space, which is zero on
$U_p^{\rm rel}$. On every other coordinate it is the
identity, since $m_p$ is odd.

For an invariant mixed class $b\in K_{pq}^G$, invariance
gives $N_p^{\rm av}N_q^{\rm av}b=b$. But
$K_{pq}=U_p^{\rm rel}\otimes W_q+W_p\otimes U_q^{\rm rel}$.
The product of the averaging operators kills the first
summand by its $p$ factor and the second by its $q$ factor.
Hence $b=0$. Taking invariants in the equivariant,
finite-support decomposition
\eqref{eq-aq-cm-relative-product-cohomology} proves
\eqref{eq-aq-cm-individual-central-obstructions}.
The central classes in
Theorem~\ref{thm-aq-cm-central-obstruction} are invariant,
so its exact sequence and uniqueness prove the rest.
\end{proof}

For all primes, these theorems give the inclusion-induced
maps \eqref{eq-aq-cm-all-prime-relative-maps} and the exact
obstruction to extending an intrinsic quadratic character.
For the subcollection $\Pi_{\rm global}$, the arithmetic
image equals the full scalar target and
\eqref{eq-aq-cm-global-relative} gives the relative
isomorphisms. At degree $163$ the arithmetic image entering
the individual relative pair is the explicit subgroup
$Q_{163}P_{163}$ computed in
Theorem~\ref{thm-aq-cm-163-arithmetic-image}.

\section{A finite conductor-\texorpdfstring{$163$}{163} detector}
\label{sec-aq-finite-detection}

The arithmetic subgroup in degree $163$ has now been identified as
$Q_{163}P_{163}$, of index four in $P_{163}$. We first give the exact
trace coordinate on this quotient. We then construct a finite
Grothendieck--Teichm\"uller shadow whose scalar has nonzero trace.
All the finite groups, the word representing the shadow, and the maps
to the scalar quotient will be specified.

Fake and arithmetical GT-shadows and their consequences are developed in
\cite[Theorems A--F]{Shadows2026}. The preceding arithmetic calculation
supplies the exact map of the conductor-$163$ construction below to the
relative CM quotient.

\subsection{Characters of actual finite images}

For clarity, the following elementary criterion keeps track of the
finite images of a profinite group. It applies to the relative
character groups considered in this paper, and in particular to
$\Hom_{\cts}(B,\F_\ell)$.

\begin{proposition}
\label{prop-aq-finite-image-detection}
Let $\mathscr G$ be a profinite group, $\mathscr H$ a closed subgroup,
and $\ell$ a prime. For every open normal subgroup $U$ put
\[
 Q_U=\mathscr G/U,\qquad H_U=\mathscr H U/U,\qquad
 V_U=Q_U/\langle H_U,[Q_U,Q_U],q^\ell:q\in Q_U\rangle.
\]
Then $V_U$ is a finite $\F_\ell$-vector space, and inflation gives
\[
 \Hom_{\cts}(\mathscr G,\F_\ell)_{\mathscr H=0}
   =\underset{U}{\operatorname{colim}}\,
       \Hom(V_U,\F_\ell).
\]
This character space vanishes exactly when every $V_U$ is trivial.
\end{proposition}

\begin{proof}
The subgroup in the denominator contains $[Q_U,Q_U]$ and is therefore
normal. Its quotient is abelian of exponent dividing $\ell$.
A continuous character of $\mathscr G$ has an open normal kernel
$U$. When it vanishes on $\mathscr H$, its character on $Q_U$
kills every displayed generator of the denominator and hence factors
through $V_U$. Conversely, each character of $V_U$ inflates to such a
character of $\mathscr G$. Replacing $U$ by a smaller open normal
subgroup gives precisely the transition by inflation. Finally every
nonzero finite $\F_\ell$-vector space has a nonzero linear functional.
\end{proof}

\subsection{An explicit coefficient over the unramified ring modulo four}

Throughout this section set $p=163$ and
\[
 \mathcal O_4=(\Z/4\Z)[Z]/(1+Z+\cdots+Z^{162}),\qquad
 \zeta=Z,\qquad k=\mathcal O_4/2\mathcal O_4.
\]
The equalities $2^{81}=-1$ and $2^{54}=104\ne1$ modulo $163$
prove that $2$ has order $162$: a proper divisor of
$162=2\cdot3^4$ divides either $81$ or $54$.
Consequently $k=\F_{2^{162}}$, and $\mathcal O_4$ is the unramified
extension of $\Z/4\Z$ of that degree. Write $s(\zeta)=\zeta^2$.
For $v\in k$, the expression $2v\in2\mathcal O_4$ means twice any
lift; multiplication by two gives the additive isomorphism
$k\simeq2\mathcal O_4$.

Choose $\xi\in\F_8\subset k$ with $\xi^3+\xi+1=0$. Define
\begin{equation}
 \begin{aligned}
 c_0(0)&=0,&c_0(2^j)&=\xi^{2^j}\quad(j\in\Z/162\Z),\\
 \gamma_0(u)&=1+2c_0(u),&
 \beta(u,v)&=c_0(u)+c_0(v)+c_0(u+v),\\
 b(u,v)&=1+2\beta(u,v).&&
 \end{aligned}
\label{eq-aq-finite-formal-data}
\end{equation}
The function $c_0$ is well defined since $3\mid162$. For $uv\ne0$
put
\begin{equation}
 a(u,v)=
 \frac{2\beta(u,v)}{(\zeta^u-1)(\zeta^v-1)}\in2\mathcal O_4,
 \qquad a(u,0)=a(0,v)=0.
\label{eq-aq-finite-a-coefficient}
\end{equation}
The denominators are units: their reductions are nonzero in $k$.

\begin{proposition}
\label{prop-aq-finite-formal-identities}
The functions in \eqref{eq-aq-finite-formal-data} satisfy
\[
 \gamma_0(0)=1,\qquad
 \gamma_0(2u)=s\gamma_0(u),\qquad
 \gamma_0(-u)=\gamma_0(u)^{-1},
\]
\[
 b(u,v)=\frac{\gamma_0(u)\gamma_0(v)}{\gamma_0(u+v)}
       =1+(\zeta^u-1)(\zeta^v-1)a(u,v).
\]
They are Frobenius equivariant, with
$a(2u,2v)=s(a(u,v))$, and
\[
 \begin{gathered}
 b(u,0)=b(0,v)=1,\qquad b(u,v)=b(v,u),\\
 b(-u,-v)=b(u,v)^{-1},\\
 b(u,v)b(u+v,w)=b(v,w)b(u,v+w).
 \end{gathered}
\]
The coefficient $a$ is symmetric and satisfies
\begin{equation}
 a(u,v)+\zeta^{-v}a(-u-v,u)
            +\zeta^{-u-v}a(v,-u-v)=0.
\label{eq-aq-finite-three-cycle-coefficient}
\end{equation}
Moreover,
\begin{equation}
 \begin{split}
 b(1,1)&=1+2\xi^2
       =\frac{s(1+2\xi^4)}{1+2\xi^4},\\
 (1+2\xi^4)s^{81}(1+2\xi^4)&=1,\qquad
 \sum_{j=0}^{26}s^{3j}\bigl((b(1,1)-1)/2\bigr)=\xi^2\ne0.
 \end{split}
\label{eq-aq-finite-formal-trace}
\end{equation}
\end{proposition}

\begin{proof}
The defining cubic gives
$\xi^4=\xi^2+\xi$, $\xi^8=\xi$, and
$\xi+\xi^2+\xi^4=0$. Hence
$c_0(2u)=c_0(u)^2$ and $c_0(-u)=c_0(u)$, using
$-1=2^{81}$ and $3\mid81$.
Multiplication in $1+2\mathcal O_4$ adds the residue coefficients,
and every element of this group has square one. The coboundary,
symmetry, and inversion identities follow. In the cocycle identity,
both products have residue coefficient
$c_0(u)+c_0(v)+c_0(w)+c_0(u+v+w)$.

For \eqref{eq-aq-finite-three-cycle-coefficient} put $w=-u-v$.
When one of $u,v,w$ vanishes, every possibly nonzero numerator is
$2(c_0(u)+c_0(v)+c_0(w))=0$. Otherwise all three numerators are this
same element. Multiplying by the product of the three unit
denominators leaves that element times
\[
 (\zeta^w-1)+\zeta^{-v}(\zeta^v-1)
                    +\zeta^w(\zeta^u-1)=0.
\]
The equality follows from $u+v+w=0$.
Finally $\beta(1,1)=c_0(2)=\xi^2$.
Each $s^{3j}$ fixes $\xi^2$, and $27$ is odd.
The first ratio in \eqref{eq-aq-finite-formal-trace} has coefficient
$\xi+\xi^4=\xi^2$; the norm assertion follows because $s^{81}$
fixes $\F_8$ and $(1+2\xi^4)^2=1$.
\end{proof}

\subsection{The trace coordinate on the arithmetic CM quotient}

Return briefly to the integral CM groups already defined for
$p=163$. Thus
\[
 \mathcal O=\Z_2[\zeta_{163}],\qquad
 T=T_{163},\qquad P=P_{163}=(s-1)T,\qquad Q=Q_{163}.
\]
We identify $\mathcal O/4\mathcal O$ with $\mathcal O_4$ by
$\zeta_{163}\mapsto\zeta$. The involution is $c=s^{81}$,
and $k_0=k^c=\F_{2^{81}}$. Let
\[
 \F_8^0=\ker\bigl(\operatorname{Tr}_{\F_8/\F_2}:\F_8\to\F_2\bigr).
\]

\begin{proposition}
\label{prop-aq-finite-trace-cm-isomorphism}
The homomorphism
\begin{equation}
 \mathfrak d_{163}:P\longrightarrow\F_8^0,\qquad
 u\longmapsto
 \sum_{j=0}^{26}s^{3j}\bigl((u-1)/2\bmod2\mathcal O\bigr)
\label{eq-aq-finite-trace-map}
\end{equation}
has kernel $QP$ and induces an $s$-equivariant isomorphism
\[
                 P/QP\xrightarrow{\ \sim\ }\F_8^0.
\]
In particular it vanishes on the arithmetic scalar image computed
in Theorem~\ref{thm-aq-cm-163-arithmetic-image}.
The element $b(1,1)$ has a lift to $P$, and every such lift has
$\mathfrak d_{163}$-value $\xi^2$.
\end{proposition}

\begin{proof}
Let $\theta(u)=(u-1)/2\bmod2\mathcal O$.
The norm equation puts $\theta(T)$ in $k_0$, and $\theta$ is an
equivariant homomorphism. It is onto $k_0$: for a lift $v\in\mathcal O$
of a residue element, the unit
$(1+2v)/(1+2c(v))\in T$ has first coefficient $v+c(v)$.
The relative trace $k\to k_0$ is onto. Indeed its kernel is the
fixed field $k_0$, so its image has $\F_2$-dimension $81$ and is
contained in $k_0$.

Here is an explicit cyclic basis for the remaining linear algebra:
\[
 \beta_j=\zeta^{2^j}+\zeta^{-2^j},\qquad 0\leq j<81.
\]
The unordered pairs $\{\pm2^j\}$ partition $\F_{163}^{\times}$.
A linear relation among the $\beta_j$ would therefore give a
polynomial of degree at most $162$, with zero constant coefficient,
vanishing at $\zeta$. Such a polynomial is a scalar multiple of
$\Phi_{163}$; its constant coefficient makes that scalar zero.
Thus the $\beta_j$ are a basis of $k_0$, cyclically permuted by $s$.
This proves the explicit identification
$k_0\simeq\F_2[X]/(X^{81}-1)$, with $X$ acting as $s$.
In particular,
\[
 \theta(P)=(s-1)k_0
      =\ker\operatorname{Tr}_{k_0/\F_2}.
\]
For example the trace of each $\beta_j$ is
$\sum_{a=1}^{162}\zeta^a=1$, so the last equality is also the
augmentation-kernel equality in this basis.

Set $\Pi=1+s^3+\cdots+s^{78}$.
The polynomial $X^{81}-1$ is squarefree in characteristic two,
since its derivative is $X^{80}$.
On the factor $X^3-1$, $\Pi$ is multiplication by $27=1$;
on every other factor it is zero, by
$(s^3-1)\Pi=s^{81}-1$.
Thus $\Pi$ is the projection $k_0\to\F_8$.
Its restriction to $(s-1)k_0$ is onto $\F_8^0$:
the eigenvalue-one summand is absent, and the other two dimensions
in $\ker(s^3-1)$ are exactly the trace-zero subspace.

The calculations \eqref{eq-aq-cm-gcd-certificates} and
\eqref{eq-aq-cm-163-integral-certificate} give
\[
 \gcd(\overline Q,X^{81}-1)=X^2+X+1,\qquad [P:QP]=4.
\]
Consequently $\Pi\overline Q$ vanishes on $(s-1)k_0$.
The map $\Pi\theta$ therefore kills $QP$ and induces a surjection
from $P/QP$ onto the four-element group $\F_8^0$.
The index formula proves that this is an isomorphism.

Choose $v\in T$ with $\theta(v)=\xi^4$, using the surjectivity
just proved. Then $s(v)/v\in P$ has first coefficient
$\xi+\xi^4=\xi^2$, so it reduces to $b(1,1)$ modulo four.
Every lift of that same reduction has the same value of
$\Pi\theta$, namely $\Pi(\xi^2)=\xi^2$.
\end{proof}

\subsection{The exact word and the finite quotients}

Let $F_2=\langle x,y\rangle$ be the ordinary free group, with
$[x,y]=xyx^{-1}y^{-1}$. In this section $P_4$ denotes the pure braid
group, with generators $A_{ij}$ for $1\leq i<j\leq4$. Put
\[
 L=\ker(F_2\to(\Z/163\Z)^2),\qquad
 \mathcal K_4=\ker(P_4\to(\Z/163\Z)^6),
\]
where the maps are abelianization modulo $163$.
For $r=1,2,3$ define
\begin{equation}
 Q_2^{(r)}=F_2/\gamma_{r+1}(L)L^4,\qquad
 Q_4^{(r)}=P_4/\gamma_{r+1}(\mathcal K_4)\mathcal K_4^4,
 \qquad q_r:F_2\to Q_2^{(r)}.
\label{eq-aq-finite-quotients}
\end{equation}
Here $J^4$ is the subgroup generated by fourth powers in $J$,
and $\gamma_j(J)$ is its lower central series.
Write $Q_2=Q_2^{(1)}$ and $Q_4=Q_4^{(1)}$.

All these quotients are finite. The subgroups $L,\mathcal K_4$ have finite
index in finitely generated groups, and are finitely generated.
In a nilpotent quotient of fixed class, its final nonzero lower
central subgroup is generated by finitely many basic commutators.
The exponent-four relation makes that subgroup finite.
Induction on the class makes the entire kernel finite; the abelian
quotients of orders $163^2$ and $163^6$ are finite as well.

Define Fourier coefficients
\begin{equation}
 \epsilon_{ij}=163^{-2}\sum_{u,v\in\F_{163}}
              a(u,v)\zeta^{-iu-jv}\in\mathcal O_4
              \qquad(0\leq i,j<163).
\label{eq-aq-finite-fourier-coefficients}
\end{equation}
They lie in $2\mathcal O_4$. Applying $s$ and replacing $(u,v)$
by $(2u,2v)$ proves that each is fixed by $s$.
The fixed ring of $s$ is $\Z/4\Z$: a fixed residue is in $\F_2$;
after subtracting its representative $0$ or $1$, the same argument
in $2\mathcal O_4\simeq k$ finishes the assertion.
Hence every $\epsilon_{ij}$ is $0$ or $2$.
Use those integer representatives to define the ordinary word
\begin{equation}
 f=\prod_{i=0}^{162}\prod_{j=0}^{162}
       \left(x^iy^j[x,y]y^{-j}x^{-i}\right)^{\epsilon_{ij}},
\label{eq-aq-finite-canonical-word}
\end{equation}
in the displayed order. This particular ordered product will also
be used in the higher nilpotent quotients.
Let
\[
 A(U,V)=\sum_{i,j}\epsilon_{ij}U^iV^j\in\Z[U,V],
 \qquad
 B_0(U,V)=\sum_{i,j}(\epsilon_{ij}/2)U^iV^j\in\F_2[U,V].
\]
Finite Fourier inversion is valid since $163$ is a unit.
It gives
\begin{equation}
 A(\zeta^u,\zeta^v)=a(u,v)\quad\hbox{in }\mathcal O_4.
\label{eq-aq-finite-fourier-evaluation}
\end{equation}
The Fox coefficient of the word $f$ is exactly $R_f(U,V)=A(U,V)$.
Indeed the abelianized Fox derivatives of $[x,y]$ are $1-V,U-1$;
conjugation by $x^iy^j$ multiplies them by $U^iV^j$; and the
derivatives add when multiplying words with trivial abelianization.
Consequently the scalar formula
\eqref{eq-aq-beta-fox-coordinate} gives
\begin{equation}
 B_f(\zeta,\zeta)
     =1+(\zeta-1)^2R_f(\zeta,\zeta)
     =b(1,1)\quad\hbox{in }\mathcal O_4.
\label{eq-aq-finite-fox-cm-scalar}
\end{equation}
This is the promised map from the exact word to the CM trace
coordinate. More explicitly, on the character $U=V=\zeta$ the
cellular matrix of $x\mapsto x,\ y\mapsto f^{-1}yf$ is
\[
 \begin{pmatrix}
  1&(V-1)f_x\\
  0&1+(V-1)f_y
 \end{pmatrix},
 \qquad f_x=(1-V)R_f,\quad f_y=(U-1)R_f.
\]
It sends the cycle vector $(1,-1)$ to
$B_f(\zeta,\zeta)(1,-1)$, with the same scalar direction as
\eqref{eq-aq-companion-kummer-31}.

\subsection{The complete metabelian pentagon}

For a word $g\in[F_2,F_2]$ put $z=(xy)^{-1}$.
The two cycle equations at multiplier one are
\begin{equation}
 g(y,x)g(x,y)=1,\qquad
 g(z,x)g(y,z)g(x,y)=1.
\label{eq-aq-finite-cycle-equations}
\end{equation}
The pure-braid pentagon is
\begin{equation}
 \begin{split}
 &g(A_{23},A_{34})\,
  g(A_{12}A_{13},A_{24}A_{34})\,g(A_{12},A_{23})\\
 &\hspace{15mm}
       =g(A_{12},A_{23}A_{24})\,g(A_{13}A_{23},A_{34}).
 \end{split}
\label{eq-aq-finite-pentagon-equation}
\end{equation}

\begin{lemma}
\label{lem-aq-finite-affine-separation}
Let $E$ be a finite group with an abelian normal subgroup $M$
of exponent dividing four and quotient an elementary abelian
$163$-group $A$. Homomorphisms
$E\to(\mathcal O_4)_{\rm add}\rtimes\langle\zeta\rangle$
separate the elements of $M$.
\end{lemma}

\begin{proof}
First the extension splits. For an additive two-cocycle
$c:A^2\to M$, set $t(a)=|A|^{-1}\sum_{b\in A}c(a,b)$.
Summing the cocycle equation in its last variable gives
$c(a,b)=a\,t(b)-t(ab)+t(a)$. Subtracting $t$ from a section
therefore gives a homomorphic section. The inverse of $|A|$
exists on $M$ because $|A|$ is odd.

Write $E=M\rtimes A$. For $0\ne m\in M$ choose a
$\Z/4\Z$-linear functional $\phi:M\to\Z/4\Z$ with
$\phi(m)\ne0$, using the decomposition into cyclic groups of
orders two and four. An order-two summand is detected in
$2\Z/4\Z$. For every character $\chi:A\to\langle\zeta\rangle$
put
\[
 \phi_\chi(v)=|A|^{-1}\sum_{a\in A}
                   \chi(a)^{-1}\phi(av)\in\mathcal O_4.
\]
Then $\phi_\chi(av)=\chi(a)\phi_\chi(v)$.
Character orthogonality gives $\sum_\chi\phi_\chi(v)=\phi(v)$,
so some $\phi_\chi(m)$ is nonzero.
The map $(v,a)\mapsto(\phi_\chi(v),\chi(a))$ is the required
homomorphism.
\end{proof}

We use the following precise rank-one calculation of
Matei--Suciu \cite[Example 9.1]{MateiSuciu2002}.
For a field $K$ and a nontrivial character
$\chi:P_4\to K^\times$, set $t_{ij}=\chi(A_{ij})$.
The space $H^1(P_4,K_\chi)$ is nonzero exactly on five subtori:
the four triple subtori, on which the three edge coordinates of
one triple have product one and the other coordinates are one,
and the subtorus
\begin{equation}
 t_{12}=t_{34},\qquad t_{13}=t_{24},\qquad
 t_{14}=t_{23},\qquad t_{12}t_{13}t_{23}=1.
\label{eq-aq-finite-nonlocal-torus}
\end{equation}
These subtori meet pairwise only at the identity.
At each of their nonidentity points $H^1$ has dimension one.
The statement holds in characteristic two as well.

\begin{lemma}
\label{lem-aq-finite-affine-pentagon}
In every homomorphism
$P_4\to(\mathcal O_4)_{\rm add}\rtimes\langle\zeta\rangle$,
the word $f$ satisfies \eqref{eq-aq-finite-pentagon-equation}.
\end{lemma}

\begin{proof}
For affine elements $X,Y$ with dilation coordinates
$\zeta^u,\zeta^v$, the translation of $f(X,Y)$ is
$a(u,v)[X,Y]_{\rm add}$ by
\eqref{eq-aq-finite-fourier-evaluation}.
Since $a$ is even, this value depends only on the translation
coordinates modulo two. It is therefore enough to study a
homomorphism to $k_{\rm add}\rtimes\langle\zeta\rangle$.
Such a homomorphism consists of a character $\chi$ and a cocycle
$z(gh)=z(g)+\chi(g)z(h)$.

If $\chi=1$, all commutators vanish. If its cohomology class is
zero, $z(g)=t(\chi(g)-1)$ and conjugation by a translation
makes every image a pure dilation, again killing commutators.
In the remaining case use the preceding rank-one calculation.

For a triple subtorus, forget the complementary strand and then
pass from $P_3$ to $P_3/Z(P_3)\simeq F_2$.
For \eqref{eq-aq-finite-nonlocal-torus} use the following explicit
surjection to a free group with generators $X,Y$:
\begin{equation}
 \begin{gathered}
 A_{12},A_{34}\longmapsto X,\qquad A_{13}\longmapsto Y,\\
 A_{14},A_{23}\longmapsto Z=(XY)^{-1},\qquad
 A_{24}\longmapsto Z^{-1}YZ.
 \end{gathered}
\label{eq-aq-finite-folding-map}
\end{equation}
This is a homomorphism by the Burau presentation
\cite[\S3, p.~52]{CohenSuciu1995}.
For each triple, the three cyclic products
$A_{ik}A_{jk}A_{ij}$, $A_{ij}A_{ik}A_{jk}$,
$A_{jk}A_{ij}A_{ik}$ map to one.
The three remaining relations are
\[
 [A_{12},A_{34}]=[A_{14},A_{23}]
       =[A_{24},A_{23}^{-1}A_{13}A_{23}]=1;
 \]
under \eqref{eq-aq-finite-folding-map} their two entries are equal.
The images of $A_{12},A_{13}$ show surjectivity.

In each case the character factors through the indicated free
group. Pullback on $H^1$ is injective: a pulled-back cocycle
which is principal is already principal on the surjective image.
The free group has one-dimensional $H^1$ for every nontrivial
one-dimensional character. The dimension statement for $P_4$
therefore makes pullback an isomorphism. Principal cocycles
factor through the same map, so the entire affine homomorphism
factors through it.

For the four forgetting maps the pentagon cancels term by term;
the surviving terms are respectively the terms on the triples
$123,124,134,234$ on both sides.
Under \eqref{eq-aq-finite-folding-map} it becomes
\[
 f(Z,X)f(XY,XY)f(X,Z)
       =f(X,X^{-1})f(X^{-1},X).
\]
A commutator word vanishes on commuting pairs.
The two remaining factors cancel: symmetry of $a$ and
$[Y,X]_{\rm add}=-[X,Y]_{\rm add}$ give
$f(Y,X)f(X,Y)=1$ in every affine group under consideration.
This proves the entire affine pentagon.
\end{proof}

\begin{theorem}
\label{thm-aq-finite-metabelian-pentagon}
The word $f$ of \eqref{eq-aq-finite-canonical-word} satisfies both
cycle equations in $Q_2$ and the complete pentagon in $Q_4$.
Its image belongs to $2[Q_2,Q_2]$.
The substitution
\[
          \varphi_f:x\longmapsto x,\qquad
                    y\longmapsto f^{-1}yf
\]
is an involutive automorphism of $Q_2$, fixes $f$, and has the
following nonzero detector. Put
\[
 \mathscr D=(\mathcal O_4)_{\rm add}\rtimes C_{163},
 \qquad tvt^{-1}=\zeta v,\qquad d=\zeta-1,
 \qquad X=(0,t),\quad Y=(d^{-1},t).
\]
Then
\begin{equation}
 \prod_{j=0}^{26}f(X^{2^{3j}},Y^{2^{3j}})
                   =(2d^{-2}\xi^2,1)\ne1.
\label{eq-aq-finite-affine-detector}
\end{equation}
The conjugator of the odd iterate $\varphi_f^{\,2^{81}+1}$
has the same value.
\end{theorem}

\begin{proof}
In $Q_2$ the kernel $L/[L,L]L^4$ is abelian of exponent four.
The image of the word is the even group-ring coefficient
$A(U,V)$ applied to $[x,y]$, so it lies in $2[Q_2,Q_2]$
and has square one.

Every affine evaluation of its two-cycle is zero by symmetry.
For the three-cycle, if $X,Y$ have dilation exponents $u,v$ and
$Z=(XY)^{-1}$, the commutator translations are
\[
 [Z,X]_{\rm add}=\zeta^{-v}[X,Y]_{\rm add},\qquad
 [Y,Z]_{\rm add}=\zeta^{-u-v}[X,Y]_{\rm add}.
\]
Thus \eqref{eq-aq-finite-three-cycle-coefficient} kills that cycle.
Both cycle defects lie in the abelian exponent-four kernel.
Lemma~\ref{lem-aq-finite-affine-separation} proves their vanishing
in $Q_2$. The pentagon defect likewise belongs to the kernel
of $Q_4\to(\Z/163\Z)^6$.
Lemmas~\ref{lem-aq-finite-affine-pentagon}
and~\ref{lem-aq-finite-affine-separation} prove its vanishing.

The substitution preserves $L$ and the defining subgroup
$[L,L]L^4$, so it induces an endomorphism of $Q_2$.
It is the identity modulo $2L$, since $f\in2L$.
Consequently it is the identity on $L/2L$ and fixes $2L$
pointwise: if $\varphi_f(v)-v\in2L$, then
$\varphi_f(2v)=2v$ in this exponent-four abelian group.
It fixes $f$. As $f^2=1$, applying the substitution twice
fixes both $x$ and $y$. This proves its involutive automorphism
property.

Direct multiplication in $\mathscr D$ gives
\[
 Y^e=(d^{-2}(\zeta^e-1),t^e),\qquad
 [X^e,Y^e]=(d^{-2}(\zeta^e-1)^2,1).
\]
Conjugation by $(X^e)^i(Y^e)^j$ multiplies a translation by
$\zeta^{e(i+j)}$. Fourier inversion gives
\[
 f(X^e,Y^e)
      =(2d^{-2}\beta(e,e),1)
      =(2d^{-2}c_0(2e),1).
\]
For $e=2^{3j}$ this is $(2d^{-2}\xi^2,1)$.
The product of $27$ equal translations has the value
\eqref{eq-aq-finite-affine-detector}; it is nonzero because
$d$ is a unit and $k\to2\mathcal O_4$ is injective.
The representation $F_2\to\mathscr D$ factors through $Q_2$,
because $L$ maps to an abelian group of exponent four.

Under composition the conjugator of $\varphi_f^m$ is
$f\,\varphi_f(f)\cdots\varphi_f^{m-1}(f)=f^m$.
It equals $f$ for odd $m$, proving the last assertion.
\end{proof}

\begin{corollary}
\label{cor-aq-finite-metabelian-shadow}
Let $N^{(1)}=[\mathcal K_4,\mathcal K_4]\mathcal K_4^4$. The pair $(m,f)=(0,f)$ is a
charming GT-shadow with source and target $N^{(1)}$ in the
sense of Dolgushev--Le--Lorenz. Every shadow with this target
has this same source; thus the target is isolated.
\end{corollary}

\begin{proof}
We give the induced subgroups and the maps needed to apply the
published criterion
\cite[Definitions 2.9 and 2.19, Proposition 2.10]{DLL2024}.
For an arbitrary group $J$ put
\[
 K(J)=[J,J]J^{163},\qquad
 W(J)=[K(J),K(J)]K(J)^4.
\]
These constructions are preserved by homomorphisms and commute
with surjections, because their commutator and power generators
lift along a surjection. Since the pure braid abelianization has
the linking-number basis, $N^{(1)}=W(P_4)$.
It is characteristic in $P_4$ and normal in the full braid group.

The subgroup induced in arity three is the intersection of the
preimages of $W(P_4)$ under the five insertion and cabling maps.
Functoriality includes $W(P_3)$ in each preimage.
One insertion has a strand-forgetting retraction; applying it
proves that this particular preimage is contained in $W(P_3)$.
Thus the intersection equals $W(P_3)$.
The same argument in arity two gives
$W(P_2)=\langle A_{12}^{652}\rangle$.
With $P_3=F_2(x,y)\times\langle c_3\rangle$, where $c_3$
is the central full twist,
\[
 K(P_3)=L\times\langle c_3^{163}\rangle,\qquad
 W(P_3)=[L,L]L^4\times\langle c_3^{652}\rangle.
\]
The free-group quotient induced by this target is therefore
exactly $Q_2$, and the arity-three quotient is $Q_2\times C_{652}$.

For completeness, the cycle equations give the required braid
hexagons with these conventions. Let $\alpha,\beta$ be conjugation
by $\sigma_1^{-1},\sigma_2^{-1}$ in $B_3$.
Modulo the central factor their actions are
\[
 \alpha(x)=x,\quad\alpha(y)=w=x^{-1}y^{-1},\qquad
 \beta(x)=z=(xy)^{-1},\quad\beta(y)=y.
\]
These identities follow by substitution in the braid relation.
They give $\beta\alpha(x,y)=(z,x)$ and
$\alpha\beta(x,y)=(y,w)$. Central factors do not affect a
commutator word. At $m=0$ the two hexagon defects are
\[
 f(z,x)f(z,y)^{-1}f(x,y),\qquad
 f(x,y)^{-1}f(y,w)^{-1}f(x,w).
\]
The two-cycle changes these to cyclic permutations of the
three-cycle products for $(x,y,z)$ and $(x,w,y)$.
They vanish by Theorem~\ref{thm-aq-finite-metabelian-pentagon},
as does the pentagon in $P_4/N^{(1)}$.

The arity-two map is the identity, and the arity-three map is
$\varphi_f\times\operatorname{id}_{C_{652}}$.
Both are onto. The cited proposition gives surjectivity in
arity four, hence a shadow; it is charming because $f$ is a
commutator word and $\varphi_f$ is onto.

Finally every homomorphism $P_4\to P_4/W(P_4)$ kills $W(P_4)$:
functoriality puts its image in $W(P_4/W(P_4))=1$.
A surjective such map therefore induces a surjective
endomorphism of the finite group $P_4/W(P_4)$, and is an
automorphism on that quotient. Its kernel is exactly $W(P_4)$.
The source of a shadow is this kernel, proving isolation.
\end{proof}

\subsection{The same finite detector on every normalized element}

The finite group in
Theorem~\ref{thm-aq-finite-metabelian-pentagon} also evaluates the
arithmetic trace coordinate of every element of $R_{\rm quad}$.
The exponent in the next statement is a power in $\GT$, so its
conjugator includes the automorphisms in the group law.

\begin{theorem}
\label{thm-aq-finite-actual-power-detector}
The elements $X,Y$ generate $\mathscr D$, which has order
$163\cdot4^{162}$. Put $n=2^{81}+1$, and let $a_j$ be the
least positive residue of $2^{3j}$ modulo $163$.
For every $r\in R_{\rm quad}$, let $f_{r^n}$ be the conjugator
of the group power $r^n$ in $\GT$. Then
\begin{equation}
 \prod_{j=0}^{26}f_{r^n}(X^{a_j},Y^{a_j})
     =\bigl(2d^{-2}\mathfrak d_{163}(h_{163}(r)),1\bigr)
       \quad\hbox{in }\mathscr D.
\label{eq-aq-finite-actual-power-detector}
\end{equation}
In particular this value is one exactly when
$h_{163}(r)\in Q_{163}P_{163}$.
All these values belong to the additive subgroup
$2d^{-2}\F_8^0$, of order four.
\end{theorem}

\begin{proof}
Direct multiplication gives $[X,Y]=(1,1)$, with additive
coordinate one. Its conjugates by powers of $X$ have
coordinates $\zeta^j$; these span $\mathcal O_4$ over
$\Z/4\Z$. The element $X$ generates the quotient $C_{163}$.
Thus $X,Y$ generate $\mathscr D$, of the asserted order.

Let $b_r\in\mathcal O^\times$ be the full compact-homology
scalar of $r$, before removing the odd Teichmuller component
in \eqref{eq-aq-cm-scalar-definition}.
The exact Fox comparison gives
\[
 b_r=1+(\zeta_{163}-1)^2R_{f_r}(\zeta_{163},\zeta_{163}).
\]
Its norm for $c=s^{81}$ is one, by the polarization and
$\lambda(r)=1$. Its principal component is $h_{163}(r)$,
which belongs to $P_{163}$ by
Proposition~\ref{prop-aq-cm-coinvariants-signs}.

For $a\in\F_{163}^{\times}$ write $d_a=\zeta^a-1$ and
$\sigma_a(\zeta)=\zeta^a$. Evaluation of a commutator word
in the metabelian affine group gives
\[
 f_r(X^a,Y^a)
   =\bigl(d^{-2}d_a^2R_{f_r}(\zeta^a,\zeta^a),1\bigr)
   =\bigl(d^{-2}(b_a-1),1\bigr),
 \qquad b_a=\sigma_a(b_r)\bmod4.
\]
These evaluations use one fixed finite quotient. Explicitly
\[
 \beta_a(v,t^i)
       =\bigl(d_a^2d^{-2}\sigma_a(v),t^{ai}\bigr)
\]
is an automorphism of $\mathscr D$ carrying $X,Y$ to
$X^a,Y^a$, and $\beta_a\beta_b=\beta_{ab}$.
The equality follows from
$\sigma_a(d_b)=d_{ab}$ and $\sigma_a(d)=d_a$.

The substitution $\varphi_r$ fixes $x$ and sends
$y$ to $f_r^{-1}yf_r$.
After evaluation at $X^a,Y^a$, it multiplies every translation
in $\mathscr D$ by $b_a$. Indeed the translation coordinate
of $Y^a$ is $d^{-2}d_a$, and conjugation by the evaluated
$f_r$ changes it to
\[
 d^{-2}d_a+d_a d^{-2}(b_a-1)=d^{-2}d_a b_a.
\]
It fixes $X^a$, and these two elements generate $\mathscr D$.
The exact conjugator of the group power is
$f_r\varphi_r(f_r)\cdots\varphi_r^{n-1}(f_r)$.
Its evaluation is consequently
\[
 \left(d^{-2}(b_a-1)\sum_{j=0}^{n-1}b_a^j,1\right)
                    =\bigl(d^{-2}(b_a^n-1),1\bigr).
\]
This is the polynomial geometric-sum identity, with no division
by $b_a-1$.

The odd Teichmuller component of $b_r$ has order dividing
$2^{81}+1$, since $c$ acts on its residue as the
$2^{81}$-power map and its norm is one.
Therefore
\[
 b_r^n=h_{163}(r)^n
       \equiv h_{163}(r)\pmod{4\mathcal O};
\]
the last equality uses that $n$ is odd and
$(1+2v)^2=1$ modulo four.
All the evaluated conjugators are translations. Their product
has additive coordinate
\[
 d^{-2}\sum_{j=0}^{26}s^{3j}(b_r^n-1)
   =2d^{-2}\sum_{j=0}^{26}s^{3j}
          \bigl((h_{163}(r)-1)/2\bmod2\mathcal O\bigr).
\]
This is \eqref{eq-aq-finite-actual-power-detector}.
Multiplication by two here is the injection
$k\to2\mathcal O_4$ already specified, and $d$ is a unit.
Proposition~\ref{prop-aq-finite-trace-cm-isomorphism} therefore
proves the asserted equivalence and the range.
\end{proof}

\subsection{A cup-product calculation for the complete class-two pentagon}

We now prove the pentagon in the whole quotient $Q_4^{(2)}$.
The calculation below includes all character specializations. Its
linear algebra consists of four explicit braid-relator equations.

For this calculation abbreviate the generators of $P_4$ as
\[
 (A,B,C,D,E,F)=(A_{12},A_{13},A_{14},A_{23},A_{24},A_{34}).
\]
Put $\mu=\langle\zeta\rangle\subset k^\times$.
The following five surjections $\pi_i:P_4\to F_2(x,y)$ will be used:
\begin{equation}
\begin{array}{c|cccccc}
 i&A&B&C&D&E&F\\ \hline
 1&1&1&1&x&x^{-1}y^{-1}&y\\
 2&1&x&x^{-1}y^{-1}&1&1&y\\
 3&x&1&x^{-1}y^{-1}&1&y&1\\
 4&x&x^{-1}y^{-1}&1&y&1&1\\
 5&x&x^{-1}y^{-1}&y&y&y^{-1}x^{-1}&x
\end{array}
\label{eq-aq-finite-five-free-quotients}
\end{equation}
The first four forget a strand and kill the center.
The fifth is \eqref{eq-aq-finite-folding-map} followed by the
free-group isomorphism $X\mapsto x,\ Y\mapsto x^{-1}y^{-1}$;
its inverse sends $x$ to $X$ and $y$ to $(XY)^{-1}$.

A character trivial on the full twist has additive exponents
$\theta_{ij}\in\F_{163}$ with $\sum_{i<j\leq4}\theta_{ij}=0$.
Extend them to the ten edges of the complete graph on five vertices by
\begin{equation}
 \theta_{i5}=-\sum_{\substack{j\leq4\\j\ne i}}\theta_{ij}.
 \label{eq-aq-finite-balanced-edges}
\end{equation}
Every vertex sum is zero. This space has dimension five:
the signless vertex-edge incidence matrix has rank five in odd
characteristic, since a relation among its rows would give
$a_i+a_j=0$ on every edge, and a triangle then gives every $a_i=0$.
Let $L_i$ be the two-dimensional subspace where every edge incident
to $i$ is zero. These are precisely the five character planes
of \eqref{eq-aq-finite-five-free-quotients}.
They are the five rank-one cohomology components used above.

The intersection $L_i\cap L_j$ is zero. Indeed its support is in the
triangle on the other three vertices, whose vertex equations force
all three entries to vanish in odd characteristic. Thus
\begin{equation}
 L_i+L_j=\{\theta:\theta_{ij}=0\}.
 \label{eq-aq-finite-component-sums}
\end{equation}
Both sides have dimension four. In particular a total character on
this hyperplane has a unique decomposition into the two indicated
component characters.

\begin{lemma}
\label{lem-aq-finite-dominating-cup}
Let $\theta\ne0$ be a balanced character lying on none of the $L_i$,
and let $Z(\theta)$ be its set of zero edges.
For $e=\{i,j\}\in Z(\theta)$ write
$\theta=\chi_e+\psi_e$ with $\chi_e\in L_i$, $\psi_e\in L_j$,
and choose nonzero classes
$u_e\in H^1(P_4,k_{\chi_e})$, $v_e\in H^1(P_4,k_{\psi_e})$.
In a relation
\[
           \sum_{e\in Z(\theta)}t_e[u_e\cup v_e]=0
                    \quad\hbox{in }H^2(P_4,k_\theta),
\]
the coefficient $t_e$ is zero for every edge $e$ meeting all edges
of $Z(\theta)$.
The convention is
$(u\cup v)(g,h)=u(g)\psi(g)v(h)$.
\end{lemma}

\begin{proof}
First the possible zero-edge configurations are elementary.
Three zero edges at one vertex force the fourth to be zero by
balance, putting $\theta$ on a component. Thus the zero graph
has degree at most two at every vertex.
If a zero edge $e$ meets all zero edges, there can be at most one
additional zero edge at each endpoint of $e$.
If those two edges meet the same third vertex, a triangle is zero.
Summing the three vertex equations on that triangle shows that
the sum of its six crossing edges is zero; the equations at the
remaining two vertices then make their joining edge zero, since
$2$ is invertible in $\F_{163}$. That edge is disjoint from $e$.
We have proved that the exact zero set is a singleton, two
adjacent edges, or a three-edge path with $e$ its middle edge.

We may permute the five vertices in this cup calculation.
Here is the geometric map establishing that assertion.
The ordered configuration space of four points in $\mathbf C$
has the product decomposition
\[
 (z_1,z_2,z_3,z_4)\longmapsto
 \left(z_1,z_2-z_1,
       \frac{z_3-z_1}{z_2-z_1},
       \frac{z_4-z_1}{z_2-z_1}\right)
 \in\mathbf C\times\mathbf C^\times\times M_{0,5}.
\]
The five points in the last factor are $0,1,u,v,\infty$.
Consequently $P_4=\Z\langle c_4\rangle\times\pi_1(M_{0,5})$,
where $c_4$ is the full twist.
Permuting marked points and restoring three of them to
$0,1,\infty$ gives actual automorphisms of $M_{0,5}$.
For example its adjacent transpositions are represented in
$(u,v)$ coordinates by
\[
 (1-u,1-v),\quad (1/u,v/u),\quad (v,u),\quad
 \left(\frac{u(1-v)}{u-v},1-v\right).
\]
A small collision loop for the pair $ij$, $i,j\leq4$, has
character exponent $\theta_{ij}$. For the pair $i5$ it is the
full twist on the complementary three finite labels, with
exponent $-\sum_{j\ne i}\theta_{ij}$ when the full twist has
exponent zero. Thus these automorphisms permute exactly the
ten coordinates \eqref{eq-aq-finite-balanced-edges}.
Their pullbacks on group cohomology preserve cup products.
A nontrivial-character cocycle kills the center: apply its
cocycle equation to $gc_4=c_4g$ and choose $g$ with
$\chi(g)\ne1$. It therefore descends to $\pi_1(M_{0,5})$.
The projection to that factor has a section, so pullback of its
$H^2$ is injective. This proves the claimed permutation
invariance of cup relations. Each nontrivial $H^1$ line is
one-dimensional, so changing a nonzero basis only rescales its
cup column by a nonzero scalar.

For a singleton zero edge, move it to $34$.
The two characters are on $L_4,L_3$.
Write their free parameters as $(a,b),(c,d)$ and put
$p_0=(ab)^{-1},q_0=(cd)^{-1}$.
The other nine edges are nonzero, giving
\[
             a,b,ab,c,d,cd,ac,bd,abcd\ne1.
\]
Use the cocycles with free-generator values $(0,1)$.
Their translations and heads are
\[
\begin{array}{c|cccccc}
 &A&B&C&D&E&F\\ \hline
 u&0&p_0&0&1&0&0\\
 v&0&0&q_0&0&1&0\\
 \chi&a&p_0&1&b&1&1\\
 \psi&c&1&q_0&1&d&1 .
\end{array}
\]
A zero cup class gives a lift with multiplication law
\begin{equation}
\begin{split}
 &(v,w,z;\alpha,\beta)(V,W,Z;\alpha',\beta')\\
 &\quad=(v+\alpha V,w+\beta W,\,
 z+\alpha\beta Z+\beta vW;\alpha\alpha',\beta\beta').
\end{split}
\label{eq-aq-finite-heisenberg-law}
\end{equation}
Indeed a central cochain solving the cup coboundary equation
is exactly the missing coordinate of this homomorphism.
Let $z_A,\ldots,z_F$ be its central generator coordinates.
Conjugation by a central translation permits $z_D=0$, since
$b\ne1$. The product $BDA$ has translations zero, heads
$(1,c)$, and a central coordinate $Z_1$.
Its commutation with $D$ gives $(1+b)Z_1=0$.
Commutation with $A$ then gives $(1+c)z_A=0$.
Thus $Z_1=z_A=0$, and its product formula gives $z_B=0$.
The relation $[C,D]=1$ now yields
\[
                    (1+b)z_C=q_0,
\]
so $z_C\ne0$. The triple product $CEA$ has translations zero,
heads $(a,1)$, and central coordinate $Z_2=z_C+q_0z_E$.
Its commutation with $C,A$ gives
\[
       (1+a)z_C=(1+q_0)Z_2,\qquad (1+ac)Z_2=0.
\]
The first makes $Z_2\ne0$, contradicting the second.
Hence the sole cup is nonzero.

For two adjacent zero edges, move them to $12,23$.
The total heads are
\[
       \theta=(1,a,b,1,c,(abc)^{-1}),\qquad
                  a,b,c,ab,bc,abc\ne1.
\]
There are exactly two cross-component cups, for edges $23,12$.
Give them coefficients $t,u$, respectively.
Choose the following nonzero cocycle representatives:
\begin{equation}
\begin{array}{c|cccccc}
 &A&B&C&D&E&F\\ \hline
 u_{23}&1&0&1&0&0&0\\
 \chi_{23}&1&1&c^{-1}&1&c&1\\
 v_{23}&0&0&bc&0&0&1\\
 \psi_{23}&1&a&bc&1&1&(abc)^{-1}\\ \hline
 u_{12}&0&0&b&0&0&1\\
 \chi_{12}&1&a&b&1&1&(ab)^{-1}\\
 v_{12}&0&0&0&1&1&0\\
 \psi_{12}&1&1&1&1&c&c^{-1}.
\end{array}
\label{eq-aq-finite-adjacent-cocycle-table}
\end{equation}
They are pullbacks under $\pi_3,\pi_2$ for the first pair and
$\pi_2,\pi_1$ for the second; their free commutator values are
nonzero because $a,c\ne1$.
For a central lift of the sum of cups, let $R_1,R_2,R_3,R_7$
be the central values of the relators
\[
 BDA(ABD)^{-1},\quad BDA(DAB)^{-1},\quad
 CEA(ACE)^{-1},\quad EFD(DEF)^{-1}.
\]
Using \eqref{eq-aq-finite-heisenberg-law} with the sum of the
two cross terms gives the complete formulas
\begin{equation}
\begin{aligned}
 R_1&=(1+a)z_A,\\
 R_2&=(1+a)(z_A+z_D),\\
 R_3&=(1+bc)z_A+bc\,t,\\
 R_7&=(1+(ab)^{-1})z_D+u.
\end{aligned}
\label{eq-aq-finite-four-relator-identities}
\end{equation}
For an explicit verification, the linear central terms of
$BDA$ are $z_B+az_D+az_A$, whereas those of $ABD,DAB$
are $z_A+z_B+az_D$ and $z_D+z_A+z_B$.
Their cup terms are zero.
The central linear terms of $CEA,ACE$ differ by
$(1+bc)z_A$; the first cup contributes $bc\,t$ and the
second contributes zero to their difference.
Finally those of $EFD,DEF$ differ by
$(1+(ab)^{-1})z_D$; the second cup contributes $u$ and the
first contributes zero. This checks every term of
\eqref{eq-aq-finite-four-relator-identities}.
Their vanishing forces $z_A=z_D=0$ and then $t=u=0$.

For a three-edge path, move its middle edge to $12$ and its
other edges to $14,23$. This is the specialization $b=1$:
\[
          \theta=(1,a,1,1,c,(ac)^{-1}),\qquad a,c,ac\ne1.
\]
There is one additional cup, for edge $14$, with coefficient $v$:
\[
\begin{array}{c|cccccc}
 &A&B&C&D&E&F\\ \hline
 u_{14}&1&1&0&0&0&0\\
 \chi_{14}&1&a&1&a^{-1}&1&1\\
 v_{14}&0&0&0&0&c&1\\
 \psi_{14}&1&1&1&a&c&(ac)^{-1}.
\end{array}
\]
Its contributions to $R_1,R_2,R_7$ are zero, as the same
product formula shows. The fourth formula becomes
$R_7=(1+a^{-1})z_D+u$, while the first two are unchanged.
Thus their vanishing still gives $u=0$, the middle-edge
coefficient. The unused third equation is
$R_3=(1+c)z_A+c(t+v)$.
The three configurations prove the lemma.
\end{proof}

\begin{lemma}
\label{lem-aq-finite-uniform-cup-cancellation}
Let $\mathcal K:\mu^2\to k$ be symmetric and satisfy
$\mathcal K(1,v)=\mathcal K(u,1)=\mathcal K(u,u^{-1})=0$.
For a cocycle $u$ of weight $\chi$ put
\[
 \kappa_u(U,V)=(1+\chi(V))u(U)+(1+\chi(U))u(V).
\]
Fix a total character $\theta:P_4\to\mu$.
For cocycles $u_i,v_i$ of weights $\chi_i,\psi_i$ with
$\chi_i\psi_i=\theta$, set
\[
 \mathcal D_{\mathcal K}(u_i,v_i)=
 \sum_{(U,V)\in\mathcal P}
 \mathcal K(\theta(U),\theta(V))
       \kappa_{u_i}(U,V)\kappa_{v_i}(U,V),
\]
where
$\mathcal P=((D,F),(AB,EF),(A,D),(A,DE),(BD,F))$.
Every relation $\sum_i t_i[u_i\cup v_i]=0$ satisfies
$\sum_i t_i\mathcal D_{\mathcal K}(u_i,v_i)=0$.
\end{lemma}

\begin{proof}
Principal cocycles have $\kappa=0$, so the defect depends only
on cohomology classes. The rank-one calculation reduces every
nontrivial class to one of the five quotients
\eqref{eq-aq-finite-five-free-quotients}.
Classes on the same component factor through one common free
group. Their cup is zero because $H^2(F_2,-)=0$, and their
defect is zero because the two surviving pentagon terms have
identical or exchanged argument pairs.
Swapping $u,v$ changes the cup by the coboundary of
$g\mapsto u(g)v(g)$ and leaves the defect unchanged.
Thus unordered cross-component pairs suffice.

Here is the whole remaining defect calculation.
For the five quotients, the affine commutator coefficients
in the five pairs of $\mathcal P$, relative to the free
commutator, are
\begin{equation}
\begin{array}{c|ccccc}
 i&1&2&3&4&5\\ \hline
 1&1&0&0&0&1\\
 2&0&1&0&0&1\\
 3&0&1&0&1&0\\
 4&0&0&1&1&0\\
 5&1&0&1&0&0 .
\end{array}
\label{eq-aq-finite-pentagon-commutator-table}
\end{equation}
This follows by applying
\eqref{eq-aq-finite-five-free-quotients}: each nonzero pair is
$(x,y)$ or $(y,x)$, and every zero pair commutes.
In characteristic two the two commutator coefficients agree.
Two different rows overlap only for the edges
$12,23,34,45,15$. Their sole $\mathcal K$-argument pairs,
written as balanced additive exponents, are respectively
\begin{equation}
 (\theta_{45},\theta_{34}),\quad
 (\theta_{45},\theta_{15}),\quad
 (\theta_{12},\theta_{15}),\quad
 (\theta_{12},\theta_{23}),\quad
 (\theta_{23},\theta_{34}).
\label{eq-aq-finite-complementary-triangles}
\end{equation}
For example, on $\theta_{34}=0$, the fourth pentagon pair
has exponents $\theta_{12},\theta_{23}+\theta_{24}$.
Balance makes the second equal to $\theta_{15}$.
The other four equalities follow from the corresponding vertex
equations in the same way. In each pair of
\eqref{eq-aq-finite-complementary-triangles}, the entries are
two edges of the triangle complementary to the cross-component
edge. The three entries of that triangle sum to zero.
Thus any zero edge disjoint from the cross-component edge makes
an argument zero or makes the two arguments negatives.
The hypotheses on $\mathcal K$ then give zero defect.

We finish all exceptional cases explicitly.
For $\theta=1$, every coefficient is $\mathcal K(1,1)=0$.
A nonprincipal nontrivial-character cocycle has character
trivial on the full twist. This follows either from the
five components or directly from the cocycle equation on
commuting pairs: a nontrivial central character makes every
cocycle principal. Thus a total character nontrivial on the
full twist also gives zero defect.
A trivial-character cocycle has $\kappa=0$.
If $\theta$ lies on $L_i$, every cross-component decomposition
involving $L_i$ has a trivial factor, by
\eqref{eq-aq-finite-component-sums}.
Every other eligible edge is disjoint from one of the four
zero edges incident to $i$, and its defect is zero by the
preceding paragraph. Hence all defects vanish in this case too.

It remains that $\theta\ne0$ lies on no component.
There is no nonzero trivial-factor cup, because
$H^1(P_4,k_\theta)=0$.
The unique decomposition
\eqref{eq-aq-finite-component-sums} and the one-dimensional
$H^1$ spaces reduce the given relation to the relation of
Lemma~\ref{lem-aq-finite-dominating-cup}.
Every possible nonzero defect is on an edge meeting all zero
edges, and that lemma makes its coefficient zero.
This proves the assertion in every case.
\end{proof}

\begin{lemma}
\label{lem-aq-finite-quadratic-separation}
Let $F$ be a finite group of class at most two and exponent
dividing four, acted on by an abelian group $A_0$ of
exponent $163$. Put $C=F^2$ and $V=F/C$.
Then $C$ is central elementary abelian, and equivariant
maps $C\to k_\theta$ separate its elements.
For any such map, the pushout extension of $V$ by $k_\theta$
is equivariantly represented by a sum of bilinear cocycles
\[
             \sum_i t_i\ell_i(v)m_i(w),\qquad
                   \chi_i\psi_i=\theta,
\]
where $\ell_i,m_i$ are linear forms of weights
$\chi_i,\psi_i$. Its square map is
$q(v)=\sum_i t_i\ell_i(v)m_i(v)$.
\end{lemma}

\begin{proof}
In a class-two exponent-four group the fourth-power formula
gives $[a,b]^2=1$. Hence squares are central, and
$(ab)^2=a^2b^2[b,a]$ expresses every commutator as a product
of squares. Thus $C$ is central elementary abelian and
$V$ is elementary abelian.
Following \cite[tag 01cl]{TomeIIIA}, first take the image
$\Gamma_F$ of $A_0$ in $\operatorname{Aut}(F)$. It is a finite
abelian group of exponent dividing $163$. Its action on
$C\otimes_{\mathbb F_2} k$ is a sum of characters, since the
commuting operators satisfy $X^{163}-1$, which splits with distinct
roots in $k$. Projecting to a nonzero coordinate in a character
space separates any given nonzero element of $C$.

For a fixed equivariant map $C\to k_\theta$ take
\[
 \Gamma=\operatorname{im}\bigl(A_0\longrightarrow
       \operatorname{Aut}(F)\times\mu_{163}\bigr),
 \qquad a\longmapsto(a|_F,\theta(a)).
\]
This finite group of odd order acts on both factors of
$F\times k_\theta$ and preserves the relations defining the pushout
by equivariance. Keeping $\theta$ also covers the zero map, when
the character need not factor through $\Gamma_F$.
The square of a lift of $v$ is a quadratic map $q:V\to k$,
whose polarization is the commutator.
Such a map determines the extension: choose a basis of $V$
and lifts of its basis elements. Their squares and pairwise
commutators determine every product of the ordered lifts.
Conversely these square and commutator values define the
bilinear multiplication in those coordinates.

Extend this homogeneous quadratic polynomial to $V\otimes k$
and choose an eigenbasis of the dual space.
Equivariance permits exactly the monomials $\ell_i m_i$
whose weights multiply to $\theta$, including repeated
factors. The displayed bilinear cocycle has that square map,
and hence defines an isomorphic extension.
Both actions factor through $\Gamma$, since the action on the
bilinear model uses only $V$ and $k_\theta$. Their discrepancy under
the extension isomorphism is a one-cocycle on $\Gamma$
with values in $\Hom_{\F_2}(V,k_\theta)$.
For a one-cocycle $d$, put
$v=|\Gamma|^{-1}\sum_{a\in\Gamma}d(a)$.
Summing $d(ab)=d(a)+a\,d(b)$ gives $d(a)=v-a\,v$.
Adjusting the isomorphism by $v$ therefore makes it equivariant.
\end{proof}

\begin{theorem}
\label{thm-aq-finite-class-two-pentagon}
The exact word \eqref{eq-aq-finite-canonical-word} satisfies
both cycle equations in $Q_2^{(2)}$ and the full pentagon in
$Q_4^{(2)}$. Its conjugating substitution is an involutive
automorphism of $Q_2^{(2)}$ fixing its class.
For
\[
                    N^{(2)}=\gamma_3(\mathcal K_4)\mathcal K_4^4
\]
the pair $(0,f)$ is a charming shadow with source and target
$N^{(2)}$, and every shadow with this target has this source.
Its metabelian image and nonzero detector are those of
Theorem~\ref{thm-aq-finite-metabelian-pentagon}.
\end{theorem}

\begin{proof}
Let $F$ be the image of $\mathcal K_4$ in $Q_4^{(2)}$ and put
$C=F^2$, $V=F/C$. The extension of the odd abelian deck group
$A_0=(\Z/163\Z)^6$ by $F$ splits.
The explicit two-cocycle averaging formula in the proof of
Lemma~\ref{lem-aq-finite-affine-separation} first splits the
quotient by $C$. The preimage of that complement is an extension
of $A_0$ by $C$, and the same formula splits it.
Thus $Q_4^{(2)}=F\rtimes A_0$.

Each factor of the defining word $f$ is a square of an element
of the odd-conductor kernel. Every pentagon value therefore
belongs to $C$. Apply an equivariant functional $C\to k_\theta$
and Lemma~\ref{lem-aq-finite-quadratic-separation}.
The projection $P_4\to V\rtimes A_0$ gives cocycles $u_i,v_i$,
and the existing lift to the pushed-out extension gives
\[
                         \sum_i t_i[u_i\cup v_i]=0.
\]
A squared commutator evaluates under its square map as
$\sum_i t_i\kappa_{u_i}(U,V)\kappa_{v_i}(U,V)$.
Conjugating it by $U^jV^k$ multiplies that coordinate by
$\theta(U)^j\theta(V)^k$.
Thus the value of $f(U,V)$ under the functional is
\[
 B_0(\theta(U),\theta(V))
        \sum_i t_i\kappa_{u_i}(U,V)\kappa_{v_i}(U,V).
\]
There are no cross terms between the factors, since they all
belong to $C$.
The Fourier construction gives
\[
 B_0(U,V)=B_0(V,U),\qquad
 B_0(1,V)=B_0(U,1)=B_0(U,U^{-1})=0
                      \quad(U,V\in\mu).
\]
The last equality uses $c_0(-u)=c_0(u)$ in the definition
of $\beta(u,-u)$.
Lemma~\ref{lem-aq-finite-uniform-cup-cancellation} kills the
pentagon under every functional.
These functionals separate $C$, proving the complete pentagon.

The same square-map calculation applies to the two cycles.
Symmetry of $B_0$ gives the two-cycle.
For $XYZ=1$, the affine commutator coordinates obey
\[
 \kappa_u(Z,X)=\chi(Y)^{-1}\kappa_u(X,Y),\qquad
 \kappa_u(Y,Z)=(\chi(X)\chi(Y))^{-1}\kappa_u(X,Y).
\]
The two factors in each quadratic monomial multiply these
weights to the corresponding total-character weights.
The three-cycle is therefore exactly
\[
 B_0(U,V)+V^{-1}B_0((UV)^{-1},U)
            +(UV)^{-1}B_0(V,(UV)^{-1})=0,
\]
which is
\eqref{eq-aq-finite-three-cycle-coefficient} under
$2\mathcal O_4\simeq k$.
This includes the trivial total character, where $B_0(1,1)=0$.

For the substitution on $Q_2^{(2)}$, use the corresponding
class-two kernel and its square subgroup $C$.
The word $f$ belongs to $C$ and has square one; its conjugating
substitution induces the identity modulo $C$.
Squares generate $C$ and depend only
on the image in $F/C$, so the substitution fixes $C$.
It fixes $f$, and applying it twice fixes both free generators.
Thus it is an involutive automorphism.

For the shadow assertion replace $W(J)$ in the proof of
Corollary~\ref{cor-aq-finite-metabelian-shadow} by
\[
          W_2(J)=\gamma_3([J,J]J^{163})([J,J]J^{163})^4.
\]
The same functoriality and the actual strand-forgetting
retractions give
\[
 (N^{(2)})_{P_3}
    =\gamma_3(L)L^4\times\langle c_3^{652}\rangle,
 \qquad
 (N^{(2)})_{P_2}=\langle A_{12}^{652}\rangle.
\]
The two braid hexagons are the two cycles already proved,
under the explicit conjugation formulas in that corollary.
The arity-three map is the proved automorphism times the
identity on $C_{652}$, and the arity-two map is the identity.
The published surjectivity criterion gives a charming shadow.
Every map $P_4\to P_4/W_2(P_4)$ kills $W_2(P_4)$ by
functoriality; an onto map is an automorphism of that finite
quotient. Its source is therefore $W_2(P_4)$, proving isolation.
The maps $Q_2^{(2)}\to Q_2\to\mathscr D$ preserve the
previously computed scalar and detector.
\end{proof}

\subsection{Simultaneous distribution in the fixed class-two target}

The next assertion uses the specific word
\eqref{eq-aq-finite-canonical-word} and the finite group
$Q=Q_2^{(2)}$, but its proof does not require the class-two
pentagon. Write $q=q_2$ and $\alpha=q(f)$.
For $n\geq2$, let
\[
 K_n=\ker(F_2\to\Z/n\Z),\qquad x\mapsto1,\quad y\mapsto0.
\]
Its free basis is $x^n$ and
$y_j=x^jyx^{-j}$ for $0\leq j<n$.
Following \cite[\S8, equation (50)]{Enriquez2007}, define
\[
 \delta_n(x^n)=x,\qquad \delta_n(y_0)=y,\qquad
 \delta_n(y_j)=1\ (j>0),\qquad
 c_n=\operatorname{exp}_y\circ\delta_n.
\]
The commutator subgroup $F_2'$ is contained in every $K_n$.

\begin{theorem}
\label{thm-aq-finite-simultaneous-distribution}
For every finite set $\mathcal S$ of integers $n\geq2$ there is
an ordinary word $w\in F_2'$ such that
\[
 q(w)=\alpha,\qquad q\delta_n(w)=\alpha,\qquad
                  c_n(w)=0\ \hbox{in }\Z\quad(n\in\mathcal S).
\]
There is a single
$w\in\overline{[\widehat F_2,\widehat F_2]}$ satisfying
\[
 q(w)=\alpha,\qquad q\delta_n(w)=\alpha,\qquad
                  c_n(w)=0\ \hbox{in }\Zh\quad(n\geq2).
\]
In particular $q\delta_n(w)=q(y^{c_n(w)}w)$ for every $n$.
\end{theorem}

\begin{proof}
Let $Y_j=x^jyx^{-j}$ for $j\in\Z$.
The kernel $F_\infty$ of $\operatorname{exp}_x:F_2\to\Z$
is the free group on these elements.
Put $A=q(F_\infty)$. Its image in $(\Z/163\Z)^2$ is the
$y$-axis, so it is an extension of $C_{163}$ by a normal
two-group. Choose a Sylow $163$ subgroup $O\subset A$ and let
$C$ be the normal closure in $A$ of $[A,O]$.
All choices of $O$ are conjugate, so they give the same $C$.
Every automorphism of $A$ permutes these Sylow subgroups;
hence $C$ is characteristic in $A$.

In $A/C$ the image of $O$ is central and maps isomorphically
to $C_{163}$. Thus $A/C$ is the direct product of this cyclic
group and its normal two-group. Conjugation by $x$ preserves
$A$ and $C$ and is the identity on the quotient $C_{163}$.
The odd component of every $Y_j$ in $A/C$ is consequently the
same element $o$. Write $Y_j=o v_j$ in that group.
Each $v_j$ is in the image of $L$, since its exponent vector
modulo $163$ is zero.

The image of $L$ has class at most two and exponent dividing
four. In any such group commutators have order at most two:
the formula $(ab)^4=a^4b^4[b,a]^6$ gives $[a,b]^2=1$.
It follows that squares are central. Therefore the square of
\[
 x^iy^j[x,y]y^{-j}x^{-i}
              =Y_i^j(Y_{i+1}Y_i^{-1})Y_i^{-j}
\]
in $A/C$ is $(v_{i+1}v_i^{-1})^2$, independent of $j$.
On the other hand Fourier inversion on the axis gives
\begin{equation}
 \sum_{j=0}^{162}\epsilon_{ij}
       =163^{-1}\sum_{u\in\F_{163}}a(u,0)\zeta^{-iu}
       =0\quad\hbox{in }\Z/4\Z.
\label{eq-aq-finite-fourier-row-sums}
\end{equation}
Each row of \eqref{eq-aq-finite-canonical-word} therefore maps
to one in $A/C$, proving $\alpha\in C$.

Adjoin $1$ to the finite set $\mathcal S$.
On $F_\infty$ define
\[
 T_n(Y_j)=
 \begin{cases}
  Y_{j/n},&n\mid j,\\
  1,&n\nmid j.
 \end{cases}
\]
For $n\geq2$ this is the restriction of $\delta_n$ by Schreier
rewriting, and $T_1$ is the identity.
Let $J$ be the image of the joint map
$(qT_n)_{n\in\mathcal S}:F_\infty\to A^{\mathcal S}$.
It projects onto every factor, since $T_n(Y_{nk})=Y_k$.
It also maps onto $C_{163}^{\mathcal S}$.
Indeed the generators $Y_m$ with $m\in\mathcal S$, in increasing
order, have exponent matrix
$(\mathbf1_{n\mid m})_{n,m\in\mathcal S}$.
It is triangular with diagonal entries one and is invertible
over $\F_{163}$.

The kernel of $J\to C_{163}^{\mathcal S}$ is a two-group.
A Sylow $163$ subgroup of $J$ therefore maps isomorphically
onto $C_{163}^{\mathcal S}$. For each coordinate $n$, take the
preimage of a generator of its single coordinate axis.
It has order $163$. Its other coordinates lie in two-groups,
and hence are one. Its $n$th coordinate generates a Sylow
$163$ subgroup of $A$. Commuting this element with $J$, whose
$n$th projection is all of $A$, and then conjugating by $J$,
puts the whole $n$th $C$-axis in $[J,J]$. Thus
\[
                         C^{\mathcal S}\subseteq[J,J].
\]
In particular the constant tuple $(\alpha)_{n\in\mathcal S}$
is the image of an ordinary word in $[F_\infty,F_\infty]$.
Choose such a word $w$.
The coordinate $n=1$ gives $q(w)=\alpha$, and the others give
$q\delta_n(w)=\alpha$. Each $\delta_n(w)$ is a product of
commutators, so $c_n(w)=0$ as an ordinary integer.

For the assertion involving all $n$, work in the compact group
$\overline{[\widehat F_2,\widehat F_2]}$.
The maps $\delta_n$ extend continuously from the finite-index
free subgroups $K_n$ to their profinite completions, which are
the corresponding open subgroups of $\widehat F_2$.
Each condition $q(w)=\alpha$, $q\delta_n(w)=\alpha$,
$c_n(w)=0$ is closed. The finite-family construction proves
the finite intersection property. Compactness supplies a word
satisfying them all.
\end{proof}

Every cycle or pentagon substitution carries $L$ into the
corresponding odd-conductor kernel: its effect on exponent vectors
modulo $163$ is linear. It therefore carries
$\gamma_3(L)L^4$ into $\gamma_3(L)L^4$ for the cycle substitutions
and into $\gamma_3(\mathcal K_4)\mathcal K_4^4$ for the pentagon substitutions.
Consequently the cycle and pentagon values of every word in
Theorem~\ref{thm-aq-finite-simultaneous-distribution}
coincide with those of $f$ in the corresponding quotients.
Their scalar \eqref{eq-aq-finite-fox-cm-scalar} and detector
\eqref{eq-aq-finite-affine-detector} are likewise unchanged,
because those representations already factor through $Q_2$.

\subsection{An obstruction on the entire class-two fibre}

The next theorem concerns all representatives of the fixed class
$q_2(f)$, including profinite representatives. Its proof uses a
finite quotient of a free product and a truncated Magnus algebra.
In particular, it supplies the exact quotient map detecting the
obstruction.

\begin{theorem}
\label{thm-aq-finite-class-three-obstruction}
For every $w\in\widehat F_2$ with $q_2(w)=q_2(f)$ one has
\[
                 w(y,x)w(x,y)\ne1\quad\hbox{in }Q_2^{(3)}.
\]
Consequently no element of $\GT$, at any multiplier, has conjugator
class $q_2(f)$ in $Q_2^{(2)}$.
\end{theorem}

\begin{proof}
Put $e_{ij}=\epsilon_{ij}/2\in\F_2$ and define
\[
 b_k=\sum_{\substack{0\leq i,j<163\\i+j=k\ {\rm mod}\ 163}}e_{ij},
 \qquad B(T)=\sum_{k=0}^{162}b_kT^k.
\]
Thus $B$ is the reduction of $B_0(T,T)$ modulo $T^{163}-1$.
Fourier inversion gives
\begin{equation}
 B(1)=0,\qquad
 B(\zeta^u)=\frac{c_0(2u)}{(\zeta^u-1)^2}\quad(u\ne0).
\label{eq-aq-finite-diagonal-half-polynomial}
\end{equation}
Here division of the even Fourier values by two means the
specified isomorphism $2\mathcal O_4\simeq k$.
In particular $B(\zeta)=\xi^2/(\zeta-1)^2\ne0$.
The support of $B$ cannot be contained in $\{0,161\}$.
Indeed $B(1)=0$ would make it either zero or $1+T^{161}$.
The second possibility would give
\[
 \xi^2=(1+\zeta^{-2})(\zeta-1)^2
       =(\zeta+\zeta^{-1})^2.
\]
Injectivity of Frobenius would imply
$\xi=\zeta+\zeta^{-1}$, so $\zeta$ would satisfy
$T^2+\xi T+1=0$ over $\F_8$.
It would belong to $\F_{64}$, whose multiplicative group has
order $63$, contrary to its order $163$.
We have proved
\begin{equation}
          b_k=1\quad\hbox{for some }k\notin\{0,161\}.
\label{eq-aq-finite-nonexceptional-coefficient}
\end{equation}

Let
\[
 \mathscr E=C_{163}*C_{163}
       =\langle a,b:a^{163}=b^{163}=1\rangle,
 \qquad
 \mathscr F=\ker(\mathscr E\to C_{163}),
\]
where both generators have the same image in $C_{163}$.
The group $\mathscr F$ is free on
\[
 z_i=a^ib^{-i}\quad(1\leq i<163),\qquad z_0=z_{163}=1.
\]
To see this explicitly, Schreier generators for the transversal
$1,b,\ldots,b^{162}$ are
$g_i=b^iab^{-i-1}$, with the single relation
$g_0\cdots g_{162}=1$.
Their successive products are $g_0\cdots g_{i-1}=z_i$,
which gives the stated free basis.

Let $\mathfrak J$ be the augmentation ideal of
\[
 \mathscr A=
 \F_2\langle X_1,\ldots,X_{162}\rangle/
       (\hbox{all monomials of degree at least }4),
\]
and let $\mathscr P\subset1+\mathfrak J$ be generated by $1+X_i$.
This is finite, of class at most three and exponent dividing four:
\[
 [1+\mathfrak J^r,1+\mathfrak J^s]
       \subset1+\mathfrak J^{r+s},\qquad
 (1+v)^4=1+v^4=1.
\]
The kernel of the Magnus map $\mathscr F\to\mathscr P$,
$z_i\mapsto1+X_i$, is characteristic.
A free-group automorphism substitutes augmentation series with
zero constant term for the $X_i$, preserving all terms of degree
at least four; its inverse does the same.
Hence this kernel is normal in $\mathscr E$.
The resulting finite quotient
\[
 \mathscr Q=\mathscr E/\ker(\mathscr F\to\mathscr P)
\]
is an extension of $\mathscr P$ by $C_{163}$, split by $a$.
The map $F_2\to\mathscr Q$, $x\mapsto a,\ y\mapsto b$,
sends $L$ into $\mathscr P$. It therefore induces the
surjective morphism
\begin{equation}
             Q_2^{(3)}\longrightarrow\mathscr Q.
\label{eq-aq-finite-magnus-quotient}
\end{equation}

Let $\tau$ interchange $a,b$. It preserves $\mathscr F$,
descends to $\mathscr Q$, and has the exact formulas
\[
 \tau(z_i)=z_i^{-1},\qquad
 \tau(X_i)=X_i+X_i^2+X_i^3.
\]
Every $t\in\gamma_3(\mathscr P)$ has the form $1+T_3$,
with $T_3$ homogeneous of degree three.
It is central in $\mathscr P$, has square one, and is fixed
by $\tau$. If $q_2(w)=q_2(f)$, the image of $f^{-1}w$ in
$\mathscr Q$ lies in $\gamma_3(\mathscr P)$, since the finite
map kills fourth powers. This remains true for profinite $w$
by continuity. Thus
\begin{equation}
                  \tau(w)w=\tau(f)f\quad\hbox{in }\mathscr Q.
\label{eq-aq-finite-whole-fibre-invariance}
\end{equation}

It remains to compute the right side. Conjugation by $a$ satisfies
$a z_i a^{-1}=z_{i+1}z_1^{-1}$. On the first Magnus layer,
conjugation by either $a$ or $b=z_1^{-1}a$ therefore sends
$X_i$ to $X_{i+1}+X_1$. Its $k$th iterate sends
$X_i$ to $X_{i+k}+X_k$, with indices modulo $163$ and $X_0=0$.
Also
$[a,b]=z_1z_2^{-1}z_1$ has linear term $X_2$.
The linear term of
$a^ib^j[a,b]b^{-j}a^{-i}$ is consequently
$X_{i+j+2}+X_{i+j}$.

For a Magnus series $h=1+l+q+r$ with terms of degrees
one, two, three, its square is
$h^2=1+l^2+lq+ql$ in $\mathscr A$.
Every nontrivial factor of the exact word $f$ is such a square.
Products of positive-degree terms from different factors have
degree at least four and vanish. Hence its image is
\[
 f=1+\mathcal F_2+\mathcal F_3,\qquad
 \mathcal F_2=\sum_{k=0}^{162}b_k(X_{k+2}+X_k)^2.
\]
The term $\mathcal F_3$ is its actual homogeneous cubic part.
Let $\partial$ be the derivation of the free associative algebra
specified by $\partial(X_i)=X_i^2$.
The displayed swap substitution gives
$\tau(\mathcal F_2)=\mathcal F_2+\partial(\mathcal F_2)$ and
$\tau(\mathcal F_3)=\mathcal F_3$,
so multiplication gives the exact equality
\[
                         \tau(f)f=1+\partial(\mathcal F_2).
\]
For distinct nonzero indices $i,j$,
\[
 \partial((X_i+X_j)^2)
   =X_i^2X_j+X_iX_j^2+X_j^2X_i+X_jX_i^2.
\]
For an index zero this expression vanishes, since $X_0=0$ and
$\partial(X_i^2)=0$.
The unordered pairs $\{k,k+2\}$ are distinct as $k$ varies:
an equality with reversed orientation would force
$4=0$ modulo $163$.
Thus the displayed cubic monomials for different
$k\notin\{0,161\}$ cannot cancel.
Equation~\eqref{eq-aq-finite-nonexceptional-coefficient}
proves $\partial(\mathcal F_2)\ne0$.
Together with
\eqref{eq-aq-finite-magnus-quotient}
and~\eqref{eq-aq-finite-whole-fibre-invariance}, this proves the
theorem. The two-cycle relation in $\GT$ holds for every
multiplier, which proves the final assertion.
\end{proof}

\begin{lemma}
\label{lem-aq-finite-free-subgroup-intersection}
Embed $F_2$ in $P_4$ by $x=A_{12},y=A_{23}$.
For every $m\geq2$,
\[
 F_2\cap\gamma_m(\mathcal K_4)\mathcal K_4^4=\gamma_m(L)L^4.
\]
\end{lemma}

\begin{proof}
Forgetting the fourth strand and then killing the center of $P_3$
gives a retraction $r:P_4\to F_2$ with
\[
 r(A_{12})=x,\quad r(A_{23})=y,\quad
 r(A_{13})=x^{-1}y^{-1},\quad r(A_{i4})=1.
\]
The three cyclic products in the $P_3$ presentation map to one,
so this specifies the asserted retraction.
The inclusion sends $L$ into $\mathcal K_4$, and $r$ sends $\mathcal K_4$ into $L$,
as their exponent vectors modulo $163$ show.
The inclusion proves one containment in the desired equality;
applying $r$ proves the other, since homomorphisms preserve
commutators and fourth powers.
\end{proof}

\begin{corollary}
\label{cor-aq-finite-shadow-nonsurjectivity}
Put $N^{(3)}=\gamma_4(\mathcal K_4)\mathcal K_4^4$.
Reduction of charming shadows gives a map
\[
 \operatorname{GT}^{\heartsuit}(N^{(3)})
       \longrightarrow\operatorname{GT}^{\heartsuit}(N^{(2)})
\]
whose image does not contain $(0,f)$.
In particular the charming isolated shadow of
Theorem~\ref{thm-aq-finite-class-two-pentagon} is nongenuine.
Every word furnished by
Theorem~\ref{thm-aq-finite-simultaneous-distribution}
has the same excluded class in $Q_2^{(2)}$.
\end{corollary}

\begin{proof}
For $j=2,3$ the subgroup
$N^{(j)}=\gamma_{j+1}(\mathcal K_4)\mathcal K_4^4$ is finite-index and normal
in $B_4$: braid conjugation permutes linking-number coordinates,
and preserves its lower-central and power subgroups.
The insertion and strand-forgetting retractions used above give
the exact induced free-group subgroups
\[
                  (N^{(j)})_{F_2}=\gamma_{j+1}(L)L^4.
\]
Equivalently, the required intersection is
Lemma~\ref{lem-aq-finite-free-subgroup-intersection};
the insertion-preimage intersection is forced to the same
subgroup by a forgetting retraction.

The folding map \eqref{eq-aq-finite-folding-map} sends $\mathcal K_4$
into the abelianization kernel modulo $163$ in its free target.
It therefore gives a map
$P_4/N^{(3)}\to Q_2^{(3)}$.
For a charming shadow at $N^{(3)}$ choose a commutator-word
representative $g$ of its conjugator.
Under folding its pentagon becomes
\[
 g(Z,X)g(XY,XY)g(X,Z)
       =g(X,X^{-1})g(X^{-1},X),\qquad Z=(XY)^{-1}.
\]
The terms on commuting arguments are one.
The free-group isomorphism
$X\mapsto x,\ Y\mapsto x^{-1}y^{-1}$ sends $Z$ to $y$,
preserves the verbal odd-conductor quotients, and makes the
remaining equation $g(y,x)g(x,y)=1$ in $Q_2^{(3)}$.
Reduction to $(0,f)$ would give $q_2(g)=q_2(f)$ by the
displayed subgroup identification, contradicting
Theorem~\ref{thm-aq-finite-class-three-obstruction}.
The pentagon used here contains no multiplier, so the argument
applies to every possible lift.
The final assertion follows from $q_2(w)=q_2(f)$ in the
distribution theorem.
\end{proof}

\subsection{A correction with a complete class-three two-cycle}

The conductor-$163$ scalar also occurs on a second class-two
shadow with a complete two-cycle one step higher.
We construct its class-two correction by character coordinates,
and then solve the remaining equation in the entire third
lower-central layer.

\begin{theorem}
\label{thm-aq-finite-corrected-two-cycle}
There are ordinary words
\[
 \delta\in\gamma_2(L),\qquad \varepsilon\in\gamma_3(L)
\]
such that, for $w=f\delta\varepsilon$,
\[
                 w(y,x)w(x,y)=1\quad\hbox{in }Q_2^{(3)}.
\]
The class of $w$ in $Q_2^{(2)}$ satisfies both cycle equations,
its pentagon is one in $Q_4^{(2)}$, and $(0,w)$ is a charming
shadow at the isolated target $N^{(2)}$.
Its image in $Q_2$ equals that of $f$, and therefore has the
same nonzero conductor-$163$ detector.
Its class in $Q_2^{(2)}$ differs from that of $f$.
\end{theorem}

We first describe the correction, including the coordinates
used to specify it. Write
\[
 V_L=L/[L,L]L^2,\qquad
 W_L=\gamma_2(L)/(\gamma_2(L)\cap\gamma_3(L)L^4).
\]
There is a natural isomorphism
\begin{equation}
                      W_L=\bigwedge\nolimits^2_{\F_2} V_L.
\label{eq-aq-finite-second-lie-layer}
\end{equation}
Indeed, in an exponent-four class-two group commutators have
order two and are alternating bilinear functions of the
abelianization modulo two. This gives a surjection from the
displayed exterior square. For a free basis of $L$, send its
generators to $1+X_i$ in the noncommutative tensor algebra
over $\F_2$ truncated above degree two. Its group of units
$1+I$ has exponent four and class at most two, and sends
$[X_i,X_j]$ to $X_iX_j+X_jX_i$.
These tensors are independent for $i<j$, which proves
injectivity and naturality.

The deck group $A_0=(\Z/163\Z)^2$ acts on $V_L$.
Over $k$, each nontrivial character $(a,b)\in\F_{163}^2$
occurs once, and the trivial character occurs twice.
This follows directly from the cellular complex of the
$A_0$-cover of the bouquet of two circles:
\[
 0\longrightarrow V_L\otimes k
 \longrightarrow k[A_0]^2
 \xrightarrow{(x-1,\;y-1)}k[A_0]
 \longrightarrow k\longrightarrow0.
\]
On a nontrivial character the middle map has rank one;
on the trivial character it is zero.
For $a\ne0$, let $u_{(a,b)}$ be the crossed homomorphism
on $F_2$ with character $(\zeta^a,\zeta^b)$ and
\[
                   u_{(a,b)}(x)=0,\qquad u_{(a,b)}(y)=1.
\]
Its restriction to $L$ is the corresponding nonzero linear
coordinate of $V_L$. Coordinates with $a=0$, and two
coordinates on the trivial summand, complete these to a basis.
For two characters $\alpha,\beta$, the alternating coordinate
of an element of $W_L\otimes k$ is specified on generators by
\[
 [l,m]\longmapsto
 u_\alpha(l)u_\beta(m)+u_\alpha(m)u_\beta(l).
\]
We use the same terminology for a pair of the two trivial
coordinates.

Put, in $k$,
\[
 d_r=1+\zeta^r,\qquad
 \mathcal B(r)=B_0(\zeta^r,\zeta^r),\qquad
 \mathcal H(r)=d_r^2\mathcal B(r)=c_0(2r),
\]
and set $\mathcal B(0)=\mathcal H(0)=0$.
The identity with $c_0$ follows from the diagonal specialization
of the Fourier formula.
In particular $\mathcal H(-r)=\mathcal H(r)$.
For nonzero $r,s$ define
\begin{equation}
 \begin{split}
 \mathcal T(r,s)
   &=\mathcal H(r)+\mathcal H(s)
       +(\zeta^{2r}+\zeta^{2s})\mathcal B(r+s),\\
 \mathcal R(r,s)&=\frac{\mathcal T(r,s)}{d_rd_s}.
 \end{split}
\label{eq-aq-finite-correction-function}
\end{equation}
This function is symmetric and Frobenius equivariant, and
vanishes when $r=s$ or $r+s=0$.

For each unordered pair with
$r,s,r+s\ne0$ and $r\ne s$, prescribe the following
alternating coordinates of $\delta_*\in W_L\otimes k$:
\begin{equation}
\begin{array}{c|c}
 \{\alpha,\beta\}&\hbox{coordinate of }\delta_*\\ \hline
 \{(r,r),(s,s)\}&\mathcal R(r,s)\\
 \{(r,-2r),(s,-2s)\}
      &\mathcal R(r,s)\zeta^{2(r+s)}/d_{r+s}\\
 \{(-2r,r),(-2s,s)\}
      &\mathcal R(r,s)d_rd_s/d_{r+s}.
\end{array}
\label{eq-aq-finite-correction-table}
\end{equation}
Every other coordinate, including every coordinate involving
a trivial-character direction, is zero.
The three support lines have no nonzero intersection.
The coordinates transform by squaring under
$(r,s)\mapsto(2r,2s)$; hence this element is fixed by the
semilinear Frobenius action. It descends to an element of
$W_L$ over $\F_2$ and has an ordinary representative
$\delta\in\gamma_2(L)$.

\begin{lemma}
\label{lem-aq-finite-correction-cycles}
The word $f\delta$ satisfies both cycles in $Q_2^{(2)}$ and
the full pentagon in $Q_4^{(2)}$.
Its conjugating substitution is an involutive automorphism of
$Q_2^{(2)}$ fixing its class, and $(0,f\delta)$ is a charming
shadow at $N^{(2)}$.
\end{lemma}

\begin{proof}
The element $\delta_*$ lies in the central commutator subgroup
of the exponent-four class-two quotient of $L$.
Its two cycle equations are therefore linear.

Let $\tau(x)=y,\tau(y)=x$ and
$\sigma(x)=y,\sigma(y)=(xy)^{-1}$.
Subtracting the principal cocycle that makes the value at $x$
zero gives, on $L$,
\begin{equation}
 \begin{split}
 u_{(a,b)}\circ\tau
     &=\frac{d_a}{d_b}\,u_{(b,a)},\\
 u_{(a,b)}\circ\sigma
     &=\zeta^{-a-b}\frac{d_a}{d_b}\,
                       u_{(b,-a-b)}.
 \end{split}
\label{eq-aq-finite-correction-cycle-action}
\end{equation}
These formulas follow by evaluating both sides on the two
free generators before subtracting the principal cocycle;
that cocycle vanishes on $L$.
All the denominators used on the support of
\eqref{eq-aq-finite-correction-table} are nonzero.

Write $h=r+s$ and denote the three table entries by
$\mathcal R,\mathcal R_1,\mathcal R_2$.
The exact equality
$d_{-2r}=\zeta^{-2r}d_r^2$ shows that the swap equation is
\[
             \mathcal R_1+
               \frac{\zeta^{2h}}{d_rd_s}\mathcal R_2=0.
\]
The diagonal entries are fixed.
The three support lines are permuted by $\sigma$.
Their pair-coordinate factors, in the order of the table, are
\[
       \zeta^{-2h},\qquad
       \frac{\zeta^{3h}}{d_rd_s},\qquad
       \zeta^{-h}d_rd_s.
\]
Consequently one coordinate of the three-cycle equation is
\[
 \mathcal R+\zeta^{-2h}\mathcal R_1
                 +\frac{\zeta^h}{d_rd_s}\mathcal R_2
   =\mathcal R\left(1+\frac1{d_h}
                         +\frac{\zeta^h}{d_h}\right)=0.
\]
The other coordinates are its $\sigma$-translates.
All unused character orbits remain zero.
This proves both cycles for $\delta_*$, and then for
$f\delta$ by Theorem~\ref{thm-aq-finite-class-two-pentagon}.

We give all the character-support data for the pentagon.
As in the preceding cup calculation, write
$(A,B,C,D,E,F)=(A_{12},A_{13},A_{14},A_{23},A_{24},A_{34})$,
and put $z=(xy)^{-1}$.
The five free maps may equivalently be written
\[
\begin{array}{c|rrrrrr}
 &A&B&C&D&E&F\\ \hline
 T_{123}&x&y&1&z&1&1\\
 T_{124}&x&1&y&1&z&1\\
 T_{134}&1&x&y&1&1&z\\
 T_{234}&1&1&1&x&y&z\\
 T_{\rm opp}&x&y&z&z&z^{-1}yz&x.
\end{array}
\]
The first four are strand-forgetting maps followed by
quotienting the central full twist.
The last is the folding map
\eqref{eq-aq-finite-folding-map}, in these free coordinates.
For the five pentagon pairs
\[
             (D,F),\ (AB,EF),\ (A,D),\ (A,DE),\ (BD,F)
\]
the only pairs of maps with noncommuting images are,
respectively,
\[
 (T_{234},T_{\rm opp}),\quad
 (T_{124},T_{134}),\quad
 (T_{123},T_{\rm opp}),\quad
 (T_{123},T_{124}),\quad
 (T_{134},T_{234}).
\]
This follows by replacing the six generators by their entries
in the displayed table and reducing the resulting free words.

Here are the exact balanced-edge exponents for these five
rows and the three support directions.
The first indicated component receives parameter $r$ and the
second parameter $s$; put $h=r+s$.
The direction labels $a,b,c$ mean $(1,1),(1,-2),(-2,1)$.
Interchanging the components interchanges $r,s$ in the table,
so the table also specifies the other fifteen ordered cases.
\begin{equation}
\setlength{\arraycolsep}{3pt}
\begin{array}{cc|rrrrrrrrrr}
 \text{row}&\text{direction}
 &12&13&14&23&24&34&15&25&35&45\\ \hline
 1&a&s&-2s&s&h&-2h&h&0&r&-2r&r\\
 1&b&-2s&s&s&h&h&-2h&0&-2r&r&r\\
 1&c&s&s&-2s&-2h&h&h&0&r&r&-2r\\
 2&a&r&s&-2h&0&r&s&h&-2r&-2s&h\\
 2&b&r&s&h&0&-2r&-2s&-2h&r&s&h\\
 2&c&-2r&-2s&h&0&r&s&h&r&s&-2h\\
 3&a&h&-2h&s&h&-2s&s&r&-2r&r&0\\
 3&b&h&h&-2s&-2h&s&s&-2r&r&r&0\\
 3&c&-2h&h&s&h&s&-2s&r&r&-2r&0\\
 4&a&h&-2r&-2s&r&s&0&h&-2h&r&s\\
 4&b&h&r&s&-2r&-2s&0&-2h&h&r&s\\
 4&c&-2h&r&s&r&s&0&h&h&-2r&-2s\\
 5&a&0&r&-2r&s&-2s&h&r&s&-2h&h\\
 5&b&0&r&r&s&s&-2h&-2r&-2s&h&h\\
 5&c&0&-2r&r&-2s&s&h&r&s&h&-2h
\end{array}
\label{eq-aq-finite-correction-support}
\end{equation}
For completeness, each row is obtained by the following
explicit linear substitution.
Abelianize the two free words $(U,V)$ under its chosen map,
giving a matrix
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$.
Its determinant is $1$ or $-1$.
For a direction $(q,t)$, the character on that map's free
generators is
\[
             \frac{(dq-bt,\,-cq+at)}{ad-bc}.
\]
Multiply by $r$ or $s$, evaluate the six entries of the free-map
table, and adjoin the four entries prescribed by
\eqref{eq-aq-finite-balanced-edges}.
This gives precisely
\eqref{eq-aq-finite-correction-support}.
Its sole zero edges are $15,23,45,34,12$ in the five rows.
Every other entry is one of
\[
       -2h,\ -2r,\ -2s,\ r,\ r,\ s,\ s,\ h,\ h,
\]
and is nonzero under the restrictions in the correction table.

We now apply quadratic separation to the actual pentagon value.
In the notation of
Lemma~\ref{lem-aq-finite-quadratic-separation}, that value lies
in $C$, since each $\delta(U,V)$ is a commutator in the
odd-conductor kernel.
An equivariant functional on $C$ gives a sum of bilinear
extension cocycles whose pullback is zero on $P_4$:
\[
                       \sum_i t_i[u_i\cup v_i]=0.
\]
On a commutator the functional is the polarization of the
quadratic polynomial. Thus its value on $\delta(U,V)$
is the alternating-coordinate evaluation determined by that
same sum.

The pullback coefficient is exact. If $u$ has free character
$(\zeta^a,\zeta^b)$ on the pair $(U,V)$ and $a\ne0$, subtracting
the principal cocycle that kills its value on $U$ gives
\[
 u|_{\ker(F_2\to C_{163}^2)}
       =\frac{\kappa_u(U,V)}{d_a}\,u_{(a,b)}.
\]
Hence a paired coordinate of $\delta(U,V)$ is its entry in
\eqref{eq-aq-finite-correction-table} multiplied by
\[
             \frac{\kappa_u(U,V)\kappa_v(U,V)}
                         {d_a d_c},
\]
where $c$ is the first exponent of the second character.
A principal cocycle has zero restriction, and a
trivial-character factor has zero coordinate by definition.

For two classes from the same component, evaluate the entire
correction pentagon under that component's free map.
The four forgetting maps cancel matching words.
The folding map leaves the two-cycle and evaluations on
commuting pairs; the latter are one because $\delta$ is a
commutator word. Thus the same-component contribution is zero.

For two distinct components, a nonzero contribution must occur
in \eqref{eq-aq-finite-correction-support}.
Its total character has exactly one zero balanced edge.
The five component decomposition and the one-dimensional
nontrivial cohomology on each component identify the
corresponding cup column uniquely up to scalar.
Lemma~\ref{lem-aq-finite-dominating-cup} makes the coefficient
of that column zero in every cup relation.
This kills every possible cross-component contribution.
If the total character is trivial, two inverse nontrivial
characters belong to the same component and have already been
treated. If one factor is trivial, its correction coordinate
is zero. These observations exhaust all cases.
Every equivariant functional on $C$ therefore kills the
pentagon, and quadratic separation proves the full equality.

Finally $f\delta\in C$ has square one.
Its conjugating substitution is the identity modulo $C$ and
fixes $C$, because squares generate $C$ and their values
depend only on $F/C$. Applying the substitution twice gives
the identity on both free generators.
The arity-two and arity-three maps, their exact induced
subgroups, and the arity-four surjectivity criterion are
therefore the same as in the final paragraph of
Theorem~\ref{thm-aq-finite-class-two-pentagon}.
They give the asserted charming shadow at the same isolated
target.
\end{proof}

We will use the complete third layer, with all fourth-power
relations included.

\begin{lemma}
\label{lem-aq-finite-third-lie-layer}
For a free group $J$ of finite rank, put
$V_J=J/[J,J]J^2$.
Triple commutators give a natural, automorphism-equivariant
isomorphism
\[
 \operatorname{Lie}_3(V_J)
   \ \xrightarrow{\ \sim\ }\
 \gamma_3(J)/(\gamma_3(J)\cap\gamma_4(J)J^4).
\]
Here $\operatorname{Lie}_3(V_J)\subset V_J^{\otimes3}$
is the span of the associative Lie tensors $[[a,b],c]$
over $\F_2$.
\end{lemma}

\begin{proof}
Let $\overline J=J/\gamma_4(J)J^4$.
Its class-two quotient has exponent four.
The class-two collection formula
\[
                  (ab)^4=a^4b^4[b,a]^6
\]
shows that every commutator has square one in that quotient.
Thus $[a,b]^2\in\gamma_3(\overline J)$ is central in
$\overline J$. Since $[[a,b],c]$ is central,
\[
              [[a,b],c]^2=[[a,b]^2,c]=1.
\]
Triple commutators generate the central group
$\gamma_3(\overline J)$, so it has exponent two.
Multilinearity, antisymmetry, and the central Hall--Witt
identity now give a surjection from
$\operatorname{Lie}_3(V_J)$ onto this layer.

These are precisely the relations in degree three.
For a basis $e_1,\ldots,e_d$, they reduce every bracket to
\[
 [[e_j,e_i],e_i],\quad [[e_j,e_i],e_j]\quad(i<j),
\]
and
\[
 [[e_j,e_i],e_k],\quad [[e_k,e_i],e_j]\quad(i<j<k).
\]
Their tensor expansions are independent on each multiset
of indices. For three distinct indices, the words
$e_ie_je_k$ and $e_ie_ke_j$ distinguish the two displayed
brackets; for a repeated index the assertion is immediate
from its two monomials.

To exclude additional fourth-power relations, map the free
generators of $J$ to $1+e_i$ in the noncommutative tensor
algebra truncated above degree three.
Its augmentation ideal $I$ satisfies $I^4=0$.
Thus $1+I$ has class at most three and exponent four, since
$(1+u)^4=1+u^4=1$.
A triple commutator maps to exactly its degree-three Lie
tensor. The composite of the preceding surjection with this
map is the defining inclusion in $V_J^{\otimes3}$.
It is injective, proving the claimed isomorphism.
The construction by commutators commutes with every
automorphism of $J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-aq-finite-corrected-two-cycle}]
Choose an ordinary representative $\delta$ of the prescribed
class and put $g=f\delta$.
By Lemma~\ref{lem-aq-finite-correction-cycles}, its two-cycle
defect in $Q_2^{(3)}$ belongs to
\[
 T_L=\gamma_3(L)/(\gamma_3(L)\cap\gamma_4(L)L^4)
          =\operatorname{Lie}_3(V_L).
\]
Write it additively as $h=\tau(g)g$.
This layer is central in the image of $L$.
Since $g\in L$, we have
$\tau(h)=g\tau(g)=h$.
Replacing $g$ by $g\varepsilon$, for $\varepsilon\in T_L$,
changes the defect to
\begin{equation}
                            h+(1+\tau)\varepsilon.
\label{eq-aq-finite-full-norm-equation}
\end{equation}

We first prove that its diagonal-character projection is zero,
using an actual quotient of $L$.
Let
\[
 \mathscr E=C_{163}*C_{163}=\langle a,b\mid a^{163}=b^{163}=1\rangle,
\]
\[
 \mathscr F=\ker(\mathscr E\to C_{163}),\quad a,b\mapsto t,
 \qquad
 \mathscr F_0=\ker(\mathscr E\to C_{163}^2).
\]
The map $F_2\to\mathscr E$, $x\mapsto a,y\mapsto b$,
maps $L$ onto $\mathscr F_0$.
Moreover $[\mathscr F:\mathscr F_0]=163$.
The homology map
\[
       H_1(\mathscr F_0,\F_2)\longrightarrow
       H_1(\mathscr F,\F_2)
\]
is onto: its composite with transfer in the opposite direction
is multiplication by the odd index, hence the identity.
Thus
\begin{equation}
 V_L\longrightarrow H_1(\mathscr F,\F_2)
\label{eq-aq-finite-diagonal-projection-map}
\end{equation}
is onto.

The free basis $z_i=a^ib^{-i}$, $1\le i<163$, used in the proof
of Theorem~\ref{thm-aq-finite-class-three-obstruction}, shows
that the target has dimension $162$.
Its deck action factors through the diagonal cyclic quotient.
It has exactly the $162$ nontrivial diagonal characters:
the functions
\[
                   u_r(z_i)=\frac{1+\zeta^{ri}}{d_r},
                         \qquad r\ne0,
\]
are independent, as follows from Fourier inversion on
$C_{163}$ after adjoining $z_0=1$.
Indeed a relation among the numerators would make a linear
combination of the $162$ nontrivial characters constant on
all $163$ indices, and all its coefficients would be zero.
Consequently
\eqref{eq-aq-finite-diagonal-projection-map} is exactly the
projection onto the direct sum $M$ of the nontrivial diagonal
character lines in $V_L\otimes k$.

Apply the degree-three truncated Magnus algebra of
$\mathscr F$, with variables $X_i=z_i-1$ and $X_0=0$.
As proved above,
\[
 \tau(X_i)=X_i+X_i^2+X_i^3,\qquad
 \mathcal F_2=\sum_{j=0}^{162}b_j(X_{j+2}+X_j)^2
\]
is the quadratic part of the image of $f$.
For any element with zero linear term and quadratic part $Q$,
the cubic term of its two-cycle is $\partial Q$, where
$\partial(X_i)=X_i^2$.
All indices in the following sums are modulo $163$.

Let $c_i=b_i+b_{i-2}$.
The diagonal-square part of $\mathcal F_2$ is
$\sum_i c_iX_i^2$, and
\[
 \sum_i c_i=0,\qquad
 \sum_i c_i\zeta^{ri}=d_r^2\mathcal B(r)=\mathcal H(r).
\]
The tensor coordinate $u_r\otimes u_s$ of $\mathcal F_2$
is
\[
                           d_rd_s\mathcal B(r+s).
\]
The same coordinate of its diagonal-square part is
\[
            \frac{\mathcal H(r)+\mathcal H(s)
                         +\mathcal H(r+s)}{d_rd_s}.
\]
The difference, which equals the sum in characteristic two,
is therefore $\mathcal R(r,s)$, because
\[
             d_r^2d_s^2+d_{r+s}^2
                         =\zeta^{2r}+\zeta^{2s}.
\]
These equalities also hold for $r=s$ or $r+s=0$;
the off-diagonal coordinate is zero in those cases.

The first line of
\eqref{eq-aq-finite-correction-table} is exactly this alternating
tensor, and its other two lines vanish under the projection
\eqref{eq-aq-finite-diagonal-projection-map}.
Thus the quadratic part of the image of $g=f\delta$ is
$\sum_i c_iX_i^2$.
Since
\[
                        \partial(X_i^2)=0,
\]
its two-cycle has zero cubic Magnus term.
The injective tensor realization in
Lemma~\ref{lem-aq-finite-third-lie-layer} proves that the
projection of $h$ to $\operatorname{Lie}_3(M)$ is zero.
This calculation retains every ordered diagonal triple,
including repeated indices and zero partial or total sums.

It remains to identify exactly the norm obstruction on the
other character spaces.
The first formula in
\eqref{eq-aq-finite-correction-cycle-action} shows that $\tau$
acts as the identity on every nontrivial diagonal character
line. It pairs the off-diagonal character lines; after
rescaling one basis vector, each pair is a free
$k[C_2]$-module.
On the trivial deck-character component, use the deck-averages
of the classes of $x^{163}$ and $y^{163}$.
Transfer for the odd deck cover identifies this component
with $H_1(F_2,\F_2)\otimes k$, and the two averaged classes
form a basis exchanged by $\tau$.
Consequently
\[
                   V_L\otimes k=M\oplus P,
\]
where $\tau$ is the identity on $M$ and $P$ is free over
$k[C_2]$.

For clarity, the degree-three tensor argument gives the
complete norm criterion.
The Dynkin operator
\[
       \mathcal D(a\otimes b\otimes c)=[[a,b],c]
\]
has image $\operatorname{Lie}_3(V_L\otimes k)$ and satisfies
$\mathcal D^2=3\mathcal D=\mathcal D$ in characteristic two.
The identity follows by expanding the four words of the
bracket and using the Jacobi identity.
It is an equivariant projection and preserves the decomposition
into $M^{\otimes3}$ and the sum of tensor summands containing
at least one $P$ factor.
Every such latter summand is free over $k[C_2]$.
Explicitly, on a factor $k[C_2]\otimes Z$, the map
\[
                 a\otimes z\longmapsto a\otimes a^{-1}z
                      \qquad(a\in C_2)
\]
changes the diagonal action to the regular action on the
first factor.
The image of $\mathcal D$ on this sum is therefore a direct
summand of a free $k[C_2]$-module.
On a free module the kernel and image of $1+\tau$ coincide,
and the equality passes to direct summands.
We obtain
\[
 T_L\otimes k=\operatorname{Lie}_3(M)\oplus P_3,
 \qquad
 \ker(1+\tau)|_{P_3}=\operatorname{im}(1+\tau)|_{P_3}.
\]
Since $\tau$ is the identity on $\operatorname{Lie}_3(M)$,
its norm is zero there.
An invariant element of $T_L\otimes k$ is consequently a norm
exactly when its projection to $\operatorname{Lie}_3(M)$ is
zero.

The element $h$ is invariant and its projection has just been
proved zero. Hence the linear equation
$(1+\tau)\varepsilon=h$ is solvable after extension to $k$.
It is an equation between finite-dimensional $\F_2$-spaces;
row reduction over $\F_2$, or faithful exact scalar extension,
shows that it already has a solution in $T_L$.
Choose an ordinary representative
$\varepsilon\in\gamma_3(L)$.
Equation~\eqref{eq-aq-finite-full-norm-equation} gives the
complete two-cycle of $w=f\delta\varepsilon$ in $Q_2^{(3)}$.

The third-layer adjustment leaves its class in $Q_2^{(2)}$
unchanged, so Lemma~\ref{lem-aq-finite-correction-cycles}
supplies both class-two cycles, the class-two pentagon,
and the charming shadow.
Both corrections are killed in $Q_2$, which preserves the
scalar and detector.
Finally, equality of its class-two class with that of $f$
would contradict
Theorem~\ref{thm-aq-finite-class-three-obstruction}.
This proves every assertion.
\end{proof}

The theorem establishes the entire class-three two-cycle.
Its other cycle and pentagon conclusions are the stated
equalities in the class-two quotients.

\section{A mixed beta value at conductor \texorpdfstring{$163$}{163}}
\label{sec-aq-mixed-beta-163}

The conductor-$163$ quotient also detects a mixed beta ratio.
We identify its image through the actual principal-unit map,
and then remove its odd Teichmuller component by a specified
power. Retain
\[
\begin{gathered}
 \mathcal O=\Z_2[\zeta_{163}],\quad s(\zeta)=\zeta^2,
 \quad c=s^{81},\\
 T=\{u\in1+2\mathcal O:u\,c(u)=1\},\quad
 P=(s-1)T,\quad Q=Q_{163}.
\end{gathered}
\]
For a unit $z\in\mathcal O^\times$, write $z^+$ for
its principal component under the canonical product
$\mathcal O^\times=\mu_{2^{162}-1}\times(1+2\mathcal O)$.
This projection is a homomorphism commuting with every
coefficient automorphism.

\begin{lemma}[The principal finite gamma function]
\label{lem-aq-principal-finite-gamma}
Let $p$ be odd and let
$b:\F_p\times\F_p\to1+2\mathcal O$ be a normalized
two-cocycle for the additive group $\F_p$ with trivial
action on its coefficient group. There is a unique function
$\gamma:\F_p\to1+2\mathcal O$, with $\gamma(0)=1$,
such that
\begin{equation}
 b(a,b)=\frac{\gamma(a)\gamma(b)}{\gamma(a+b)}.
 \label{eq-aq-principal-finite-gamma}
\end{equation}
Its value is
\[
                \gamma(a)=
                     \left(\prod_{d\in\F_p}b(a,d)\right)^{1/p},
\]
where $1/p\in\Z_2$ acts by the inverse of the
$p$th-power automorphism on this abelian pro-two group.
\end{lemma}

\begin{proof}
Put $P_b(a)=\prod_db(a,d)$. Multiplying
$b(a,b)b(a+b,d)=b(b,d)b(a,b+d)$ over $d$ gives
\[
                  b(a,b)^pP_b(a+b)=P_b(a)P_b(b).
\]
The $p$th-power map is an automorphism of every finite
abelian two-group and hence of $1+2\mathcal O$.
Taking its unique inverse gives
\eqref{eq-aq-principal-finite-gamma} and normalization.
Two such functions differ by a homomorphism from
$\F_p$ to a pro-two group, which is trivial. This
proves uniqueness, including on the sign subgroup.
\end{proof}

\begin{theorem}
\label{thm-aq-mixed-beta-163}
For $r\in R_{\rm quad}$ set
\[
        k_r=\frac{B_r(\zeta,\zeta)}{B_r(\zeta^2,\zeta)},
                   \qquad n=2^{81}+1.
\]
Then $k_r^+\in P$, $k_r^n\in P$, and in the actual
quotient $P/QP$ one has
\begin{equation}
          k_r^+\bmod QP=k_r^n\bmod QP
                         =h_{163}(r)\bmod QP.
 \label{eq-aq-mixed-beta-163-residual}
\end{equation}
Equivalently, the finite detector of
\eqref{eq-aq-finite-trace-map} satisfies
\[
                 \mathfrak d_{163}(k_r^n)
                        =\mathfrak d_{163}(h_{163}(r)).
\]
These equalities retain the same scalar on
$R_{\rm global}\subset R_{\rm quad}$ under the actual
inclusion of those subgroups.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem-aq-principal-finite-gamma} to
\[
                     b_r(a,b)=B_r(\zeta^a,\zeta^b)^+.
\]
The beta cocycle and boundary normalization give its
hypotheses. Uniqueness makes its gamma function
coefficient-equivariant:
$\gamma_r(ta)=[t]\gamma_r(a)$ for
$t\in\F_{163}^\times$, since both sides give the
same coboundary after that coefficient automorphism.
The inverse-pair identity gives
$\gamma_r(-a)=\gamma_r(a)^{-1}$.
In particular $u_r=\gamma_r(1)$ belongs to $T$.
The compact-homology scalar is exactly
$B_r(\zeta,\zeta)$ by the Fox calculation in
Theorem~\ref{thm-aq-companion-kummer-equality}; its
principal component is the defining $h_{163}(r)$.
Writing operator actions additively on this abelian
group, the exact gamma quotients give
\begin{equation}
 \begin{aligned}
 h_{163}(r)&=(2-s)u_r,\\
 k_r^+&=(1+[3]-2s)u_r.
 \end{aligned}
 \label{eq-aq-mixed-beta-163-operators}
\end{equation}
For the second identity, divide
$\gamma_r(1)^2/\gamma_r(2)$ by
$\gamma_r(2)\gamma_r(1)/\gamma_r(3)$.

The proved bound \eqref{eq-aq-cm-upper-bound} says
$h_{163}(R_{\rm quad})\subset P$. On $T/P$ the
operator $s$ is the identity, so $2-s$ is the identity
there. The first equation in
\eqref{eq-aq-mixed-beta-163-operators} therefore implies
$u_r\in P$. The second then gives $k_r^+\in P$.

The residue quotient $E=P/QP$ has characteristic two,
and its Frobenius satisfies $s^2+s+1=0$, by
Proposition~\ref{prop-aq-finite-trace-cm-isomorphism}.
The exact congruence $2^{101}=3\pmod{163}$ can be
checked from
\[
 2^{16}=10,\quad2^{32}=100,\quad2^{64}=57,
 \quad2^{96}=-5,\quad2^{101}=3\pmod{163}.
\]
Thus $[3]=s^{101}$, and the two operators on $E$ are
\[
                  2-s=s,
       \qquad1+[3]-2s=1+s^{101}=1+s^2=s.
\]
This proves equality of $k_r^+$ and $h_{163}(r)$ in
the specified quotient.

The full unit $k_r$ is norm one. Indeed coefficient
conjugation sends both variables of each beta factor
to their inverses, and
Lemma~\ref{lem-aq-full-alexander-unitarity} applies
because $r\in M$. Its Teichmuller component therefore
has order dividing $2^{81}+1=n$: on the residue
field, $c$ is the $2^{81}$st-power Frobenius.
Hence $k_r^n=(k_r^+)^n\in P$. The integer $n$ is odd
and $E$ has exponent two, so $k_r^n$ and $k_r^+$
have the same image in $E$. Applying the isomorphism
$\mathfrak d_{163}:E\to\F_8^0$ proves the final
display.

The convention change is also explicit. Under
$\iota(g)=CgC$, equation
\eqref{eq-aq-multiplication-involution} evaluates
each beta factor at the inverse pair of characters.
Unitarity sends $k_r$ and $h_{163}(r)$ to their
inverses. Inversion induces the identity on the
exponent-two quotient $P/QP$. Thus the residual
equality is carried to the same equality by this
actual quotient map.
\end{proof}

\section{The relative crossed character of conductor 163}
\label{sec-aq-relative163}

The arithmetic scalar in degree $163$ has image of index four.
Its quotient retains the cyclotomic action, which is an action
of order three. The exact product $G=R_{\rm quad}H$ extends
this scalar quotient to a crossed character on $G$, with a
canonical arithmetic normalization. We determine its possible
finite images and its evaluation by the preceding finite word.

In this section put
\[
 R=R_{\rm quad},\qquad P=P_{163},\qquad
 A=Q_{163}P_{163},\qquad \mathcal E=P/A.
\]
The inclusion \eqref{eq-aq-cm-upper-bound} gives
$h_{163}(R)\subseteq P$.
Theorem~\ref{thm-aq-cm-163-arithmetic-image} and
Proposition~\ref{prop-aq-finite-trace-cm-isomorphism} give
\begin{equation}
 h_{163}(R\cap H)=A,\qquad
 \mathfrak d_{163}:\mathcal E\xrightarrow{\ \sim\ }
 \F_8^0:=\ker\bigl(\operatorname{Tr}_{\F_8/\F_2}\bigr).
 \label{eq-aq-relative163-arithmetic-quotient}
\end{equation}
We use additive notation for this quotient, via the displayed
isomorphism. The element $s=[2]$ acts on $\F_8^0$ by
$v\mapsto v^2$. Since $2$ generates $(\Z/163\Z)^\times$,
the cyclotomic action on $\mathcal E$ is precisely
\begin{equation}
 \bar\lambda_{163}:G\longrightarrow
 (\Z/163\Z)^\times/\langle8\rangle=C_3,
 \qquad \overline{2}\cdot v=v^2.
 \label{eq-aq-relative163-action}
\end{equation}
Here $C_3$ denotes this specified cyclic quotient, with generator
$\overline2$. Thus the action on the coefficient module is fixed
by an explicit quotient of the multiplier.

\begin{theorem}
\label{thm-aq-relative163-crossed-character}
There is a unique continuous crossed character
\[
 z_{163}:G\longrightarrow\mathcal E=\F_8^0
\]
such that
\begin{equation}
 z_{163}|_H=0,\qquad
 z_{163}(r)=\mathfrak d_{163}(h_{163}(r))\quad(r\in R),
 \qquad
 z_{163}(gg')=z_{163}(g)+\bar\lambda_{163}(g)z_{163}(g').
 \label{eq-aq-relative163-character}
\end{equation}
Its cohomology class belongs to
\[
 \ker\bigl(H^1_{\cts}(G,\mathcal E)
                 \longrightarrow H^1_{\cts}(H,\mathcal E)\bigr).
\]
Every class in this kernel has exactly one representative
which is zero on $H$. In particular, $[z_{163}]=0$ is
equivalent to $z_{163}=0$.

The continuous homomorphism
\begin{equation}
 \Psi_{163}:G\longrightarrow\mathcal E\rtimes C_3,
 \qquad g\longmapsto(z_{163}(g),\bar\lambda_{163}(g))
 \label{eq-aq-relative163-semidir}
\end{equation}
has exactly one of the following two images:
\[
\begin{array}{c|c|c}
 \operatorname{im}\Psi_{163}&h_{163}(R)&[z_{163}]\\ \hline
 \{0\}\rtimes C_3&A&0\\
 \mathcal E\rtimes C_3&P&\ne0.
\end{array}
\]
The second target is explicitly isomorphic to $\mathfrak A_4$.
For $\xi^3+\xi+1=0$ in $\F_8$, the isomorphism sends
\begin{equation}
 \xi\longmapsto(12)(34),\qquad
 \xi^2\longmapsto(14)(23),\qquad
 \xi^4\longmapsto(13)(24),\qquad
 \overline2\longmapsto(123).
 \label{eq-aq-relative163-permutations}
\end{equation}
Permutations are composed from right to left.
\end{theorem}

\begin{proof}
Theorem~\ref{thm-aq-quadratic-normalization} gives $G=RH$
and $\lambda(R)=1$. Define
\[
 \phi:R\longrightarrow\mathcal E,\qquad
 \phi(r)=\mathfrak d_{163}(h_{163}(r)).
\]
This is a continuous homomorphism. It is zero on $R\cap H$
by \eqref{eq-aq-relative163-arithmetic-quotient}, and
\eqref{eq-aq-cm-scalar-equivariance} gives
\[
 \phi(ara^{-1})=\bar\lambda_{163}(a)\phi(r)
                    \quad(a\in G,\ r\in R).
\]
For $g=rh$ with $r\in R$ and $h\in H$, set
\begin{equation}
                         z_{163}(rh)=\phi(r).
 \label{eq-aq-relative163-descent}
\end{equation}
If $rh=r'h'$, then $r'^{-1}r=h'h^{-1}\in R\cap H$,
so $\phi(r)=\phi(r')$. This proves well-definedness.
Multiplication $R\times H\to G$ is a continuous surjection
from a compact space to a Hausdorff space and is consequently
a quotient map. The continuous function $(r,h)\mapsto\phi(r)$
is constant on its fibres. The descended function is therefore
continuous.

For $g=rh$ and $g'=r'h'$ the product decomposition
\[
 gg'=r(hr'h^{-1})hh'
\]
gives
\[
 z_{163}(gg')=\phi(r)+\bar\lambda_{163}(h)\phi(r')
             =z_{163}(g)+\bar\lambda_{163}(g)z_{163}(g').
\]
The last equality uses $\lambda(R)=1$.
Both prescribed restrictions hold by construction, and they
force \eqref{eq-aq-relative163-descent}; this proves uniqueness.

The cyclotomic character of $H$ is onto, so its action on
$\mathcal E$ contains Frobenius. A Frobenius-fixed element
of $\F_8$ lies in $\F_2$, and the trace of such an element
in the degree-three extension is the element itself. Hence
\begin{equation}
                              \mathcal E^H=0.
 \label{eq-aq-relative163-fixed-vectors}
\end{equation}
A cohomology class restricting to zero on $H$ has a representative
whose restriction is the principal cocycle $h\mapsto h\cdot e-e$
for some $e\in\mathcal E$. Subtract that same principal cocycle
on $G$ to obtain a representative zero on $H$. Two such
representatives differ by a principal cocycle coming from an
$H$-fixed element, which is zero by
\eqref{eq-aq-relative163-fixed-vectors}. This proves the claimed
normalization and the equivalence $[z_{163}]=0\iff z_{163}=0$.

The crossed law proves that \eqref{eq-aq-relative163-semidir}
is a homomorphism. Its arithmetic image is exactly
$\{0\}\rtimes C_3$. Put $W=\phi(R)$. This is an additive
$\F_2$-subspace of $\mathcal E$, stable under $C_3$.
The two-dimensional module $\mathcal E$ is irreducible:
a proper nonzero invariant subspace would be a line, whose
unique nonzero vector would be fixed by $C_3$, contradicting
\eqref{eq-aq-relative163-fixed-vectors}.
Thus $W=0$ or $W=\mathcal E$.
Since $G=RH$, its complete image is exactly $W\rtimes C_3$.

The scalar image $J=h_{163}(R)$ contains $A$ by its arithmetic
image, and its image in $P/A$ is $W$. Therefore $W=0$ gives
$J=A$. For $W=\mathcal E$, every $p\in P$ has the same coset
as some $j\in J$, and $pj^{-1}\in A\subset J$, so $J=P$.
These implications also give the reverse statements in the
table. The cohomology column follows from the preceding
normalization and the equality $z_{163}(RH)=\phi(R)$.

Finally $\xi^4=\xi^2+\xi$, so the three elements
$\xi,\xi^2,\xi^4$ are the nonzero vectors of $\F_8^0$.
The three indicated double transpositions have order two,
and the product of any two distinct ones is the third.
They therefore give an isomorphism of its additive group
with the Klein four subgroup of $\mathfrak A_4$.
Conjugation by $(123)$ cycles them in the displayed order,
which is exactly $\xi\mapsto\xi^2\mapsto\xi^4\mapsto\xi$.
Thus \eqref{eq-aq-relative163-permutations} extends to a
homomorphism of semidirect products. Its kernel is zero,
and its image has $4\cdot3=12$ elements, proving the asserted
isomorphism.
\end{proof}

\begin{corollary}
\label{cor-aq-relative163-finite-evaluation}
The restriction of $z_{163}$ to $R_{\rm quad}$ is recovered by
the finite word of Theorem~\ref{thm-aq-finite-actual-power-detector}.
More precisely, retain its group $\mathscr D$, elements $X,Y$,
$d=\zeta-1$, $n=2^{81}+1$, and residues
$a_j=2^{3j}\bmod163$. For every $r\in R_{\rm quad}$,
\[
 \prod_{j=0}^{26}
 f_{r^n}\bigl(X^{a_j},Y^{a_j}\bigr)
       =\bigl(2d^{-2}z_{163}(r),1\bigr)
                     \quad\text{in }\mathscr D.
\]
\end{corollary}
\begin{proof}
The value in that theorem is
$2d^{-2}\mathfrak d_{163}(h_{163}(r))$ in the translation
coordinate. Substitution of
\eqref{eq-aq-relative163-character} gives the displayed equality.
The factor $2$ identifies the residue value with the even
part of the ring modulo four, so it is independent of its lift.
\end{proof}

The theorems determine the canonical crossed character and its
two possible finite images. Which image occurs for full $G$
remains undetermined.

\section{The conductor-\texorpdfstring{$163$}{163} central class and its binary lift}
\label{sec-aq-relative163-cohomology}

The preceding crossed character has a further exact interpretation
in the extension problem of
Theorem~\ref{thm-aq-cm-central-obstruction}.
We compute the entire relative degree-two group of the integral
pair at $163$, including its cyclotomic action and prescribed
arithmetic splitting. Its invariant part is one quaternion class.
We then identify a nonzero value of the central obstruction with
a specified binary tetrahedral lift of the actual finite map.

Retain
\[
 P=P_{163},\qquad A=Q_{163}P_{163},\qquad E=P/A,
 \qquad s=[2],\quad c=s^{81}.
\]
We write the torsion-free pro-two group $P$ additively: addition
means multiplication of units and $\Z_2$-multiplication means
continuous exponentiation. Proposition~\ref{prop-aq-cm-163-lattice-pair}
gives the cyclotomic-stable pair
\begin{equation}\label{eq-aq-relative163-stable-pair}
 P=B_2\oplus L_{79},\qquad A=2B_2\oplus L_{79},
 \qquad \operatorname{rank}_{\Z_2}B_2=2,
 \quad\operatorname{rank}_{\Z_2}L_{79}=79.
\end{equation}
Put $U=E^\vee=\Hom(E,\F_2)$ and $W=L_{79}/2L_{79}$.
All duals carry the contragredient action.

\subsection{The integral regular representation}

We record explicitly the module structure underlying
\eqref{eq-aq-relative163-stable-pair}.

\begin{lemma}\label{lem-aq-relative163-regular-lattice}
For $t=-s$ on the additive lattice $P$, there are module
isomorphisms
\[
 P\simeq\Z_2[C_{81}],\qquad
 P/2P\simeq\F_2[C_{81}].
\]
The summand $B_2/2B_2=E$ is the unique simple constituent
on which $t$ has order three. The complement $W$ has no
constituent isomorphic to $E$.
\end{lemma}
\begin{proof}
Let $F=\Q_2(\zeta_{163})$ and $\mathcal O=\Z_2[\zeta_{163}]$.
The order of two modulo $163$ is $162$, so $F/\Q_2$ is the
unramified cyclic extension of degree $162$, with generator $s$.
Its $162$ elements $\zeta_{163}^a$, $1\leq a\leq162$, are
a $\Q_2$-basis. Indeed a linear relation would give a
multiple of $\Phi_{163}(X)$ of degree at most $162$ with
zero constant term, and that multiple must be zero.
The $s$-orbit of $\zeta_{163}$ is exactly this basis.

Logarithm and exponential are mutually inverse between
$1+4\mathcal O$ and $4\mathcal O$. The norm-one condition
becomes $c(v)=-v$ after logarithm. Thus the rational span of
the norm-one principal units is
$F^-=\ker(1+c:F\to F)$.
On this space $s-1$ is invertible: an $s$-fixed vector is
$c$-fixed, while $c$ acts as minus one.
Consequently logarithm identifies $P\otimes_{\Z_2}\Q_2$
with $F^-$, equivariantly.

Set $e^-=(1-s^{81})/2$. For $0\leq j\leq80$ the vectors
\begin{equation}\label{eq-aq-relative163-rational-basis}
 t^je^-\zeta_{163}
  =\frac{(-1)^j}{2}
       \bigl(\zeta_{163}^{2^j}-\zeta_{163}^{-2^j}\bigr)
\end{equation}
are a basis of $F^-$. This follows by pairing the independent
basis vectors with exponents $a,-a$.
Also $t^{81}=1$ on this space. The assignment
$t^j\mapsto t^je^-\zeta_{163}$ is therefore an explicit
isomorphism from $\Q_2[C_{81}]$ to $F^-$.

The integral group ring
$\mathcal R_0=\Z_2[t]/(t^{81}-1)$ is a product of
unramified discrete valuation rings: the reduction of
$t^{81}-1$ is square-free, and its coprime factors lift
by Hensel's lemma. Each integral idempotent summand of
$P$ is finite and torsion-free over its valuation ring.
Its generic rank is one by
\eqref{eq-aq-relative163-rational-basis}; it is consequently
free of rank one. Choosing one generator in each summand
and summing these finitely many maps gives
$P\simeq\mathcal R_0$.
Reduction gives the second isomorphism.

The factor $t^2+t+1$ occurs once in $t^{81}-1$ modulo two.
It is the simple order-three factor. The integral
decomposition in \eqref{eq-aq-relative163-stable-pair}
selects exactly this factor as $B_2$, with all other
factors in $L_{79}$, proving the last assertions.
\end{proof}

\subsection{Relative cohomology and the quaternion form}

We use the continuous relative cochain complex specified in
Section~\ref{sec-aq-cm-products}: it is the kernel of restriction
from cochains on the first group to cochains on the closed
second group, with trivial coefficients $\F_2$.
Degree two classifies central extensions by $\F_2$ together
with a specified continuous homomorphic splitting over
the second group. Equivalences fix the kernel and quotient
and preserve that splitting.

Let $\operatorname{Quad}(E,\F_2)$ denote the functions
$q:E\to\F_2$ with $q(0)=0$ and bilinear polarization
$q(v+w)+q(v)+q(w)$. This space includes the linear forms.
Let $\operatorname{Bil}(E\times W,\F_2)$ be the space of
bilinear forms on the displayed product.

The trace coordinate of
Proposition~\ref{prop-aq-finite-trace-cm-isomorphism}
identifies $E$ with $\F_8^0$, and $s$ acts by squaring.
Choose $\xi^3+\xi+1=0$ in $\F_8$ and
$\omega^2+\omega+1=0$ in $\F_4$. Fix
\begin{equation}\label{eq-aq-relative163-four-eight-map}
 \iota:\F_4\xrightarrow{\sim}\F_8^0,
 \qquad \iota(a+b\omega)=a\xi+b\xi^2
 \quad(a,b\in\F_2).
\end{equation}
The identity $\xi^4=\xi+\xi^2$ shows that this map
intertwines multiplication by $\omega$ and squaring.
Define the invariant quadratic form
\begin{equation}\label{eq-aq-relative163-quaternion-form}
 q_0(\iota(v))=v^3,
 \qquad
 q_0(z)=\operatorname{Tr}_{\F_8/\F_2}(z^3)
                   \quad(z\in\F_8^0).
\end{equation}
These are equal descriptions. Both vanish at zero;
on the three nonzero vectors the first is one, and
$\operatorname{Tr}(\xi^3)=\operatorname{Tr}(\xi+1)=1$,
as for its two Frobenius conjugates.
In $\F_4$ coordinates the polarization is
\begin{equation}\label{eq-aq-relative163-polarization}
 b_0(\iota(v),\iota(w))=vw^2+v^2w.
\end{equation}
It is a nondegenerate alternating form and identifies
$E$ with $E^\vee$ equivariantly.

Use the quaternion presentation
\[
 Q_8=\langle i,j,\epsilon:\epsilon^2=1,
 \ \epsilon\text{ central},\ i^2=j^2=\epsilon,
 \ ij=\epsilon ji\rangle.
\]
Identify its quotient by $\langle\epsilon\rangle$ with
$E$ by
\[
 i\longmapsto\xi,\qquad j\longmapsto\xi^2,
 \qquad ij\longmapsto\xi^4.
\]
Let $\mathfrak q$ be the relative class of
\begin{equation}\label{eq-aq-relative163-quaternion-pullback}
 P\times_E Q_8\longrightarrow P,
 \qquad a\longmapsto(a,1)\quad(a\in A),
\end{equation}
where $\epsilon$ is identified with $1\in\F_2$.

\begin{theorem}\label{thm-aq-relative163-cohomology}
Relative to \eqref{eq-aq-relative163-stable-pair}, there
are linear isomorphisms
\begin{align}
 H^1_{\cts}(P,A;\F_2)&=E^\vee,\label{eq-aq-relative163-relative-h1}\\
 H^2_{\cts}(P,A;\F_2)&\simeq
 \operatorname{Quad}(E,\F_2)
 \oplus\operatorname{Bil}(E\times W,\F_2).
 \label{eq-aq-relative163-relative-forms}
\end{align}
The second space has dimension $161$; inversion acts
trivially. Its cyclotomic-invariant subspace is
\begin{equation}\label{eq-aq-relative163-quaternion-line}
 H^2_{\cts}(P,A;\F_2)^{C_{162}}
                  =\F_2\mathfrak q.
\end{equation}
The nonzero class $\mathfrak q$ is fixed by every
continuous automorphism of the pair $(P,A)$.

Put $\overline{\mathcal R}=\F_2[C_{81}]$ and let
$\overline{\mathcal I}$ be its augmentation summand.
The entire cyclotomic module has a noncanonical
isomorphism
\begin{equation}\label{eq-aq-relative163-full-module}
 H^2_{\cts}(P,A;\F_2)
        \simeq\overline{\mathcal R}\oplus\overline{\mathcal I},
\end{equation}
where $t=-s$ gives the $C_{81}$ action and the
inversion factor acts trivially.
\end{theorem}
\begin{proof}
In degree one, relative cohomology consists of the continuous
characters of $P$ vanishing on $A$, which proves
\eqref{eq-aq-relative163-relative-h1}.

Consider a central extension $\widetilde P$ with specified
splitting $\sigma:A\to\widetilde P$. Its commutators are
central of exponent at most two. For $b\in B_2$, choose
a lift $\widetilde b$ and define
\begin{equation}\label{eq-aq-relative163-extension-coordinates}
 q(\bar b)=\widetilde b^{2}\sigma(2b)^{-1},\qquad
 m(\bar b,\bar\ell)=[\widetilde b,\sigma(\ell)]
                  \quad(\ell\in L_{79}).
\end{equation}
The expressions on the right belong to the central kernel,
identified with $\F_2$.
Changing a lift multiplies it by a central element whose
square is one. Also $\sigma(2b')$ differs centrally from
$\widetilde b'^{2}$ and therefore commutes with every lift.
Its square is $\sigma(4b')$. These identities prove that
$q$ is unchanged on replacing $b$ by $b+2b'$.
The square of a product shows that its polarization is
the commutator pairing on $B_2$.
The same centrality argument and
$[\widetilde b,\sigma(2\ell')]=1$ show that $m$ factors
through $E\times W$. Commutator multiplication proves
its bilinearity. Baer sum adds both coordinates.

We construct the inverse coordinate map. Choose a basis
$e_1,e_2$ of $E$. For $v=ae_1+be_2$ and
$v'=a'e_1+b'e_2$ put
\[
 c_q(v,v')=q(e_1)aa'+q(e_2)bb'
             +\operatorname{pol}(q)(e_1,e_2)ba'.
\]
This bilinear cocycle has diagonal $q$.
For $p=b_0+\ell_0$ and $p'=b_1+\ell_1$ in the
decomposition \eqref{eq-aq-relative163-stable-pair}, define
\begin{equation}\label{eq-aq-relative163-coordinate-cocycle}
 c_{q,m}(p,p')=c_q(\bar b_0,\bar b_1)
                         +m(\bar b_0,\bar\ell_1).
\end{equation}
It is continuous, bilinear, and zero on $A\times A$.
The product
\[
 (p,z)(p',z')=(p+p',z+z'+c_{q,m}(p,p'))
\]
on $P\times\F_2$ is a central profinite extension,
with specified splitting $a\mapsto(a,0)$ on $A$.
Squaring and commuting recover exactly the coordinates
$q,m$ of \eqref{eq-aq-relative163-extension-coordinates}.

For injectivity, take an extension with $q=m=0$.
The polarization and the mixed form vanish, and the
image of $A$ under $\sigma$ is abelian. Hence all
commutators in $\widetilde P$ vanish.
Choose lifts $\widetilde b_1,\widetilde b_2$ of a
$\Z_2$-basis of $B_2$.
Their squares are $\sigma(2b_1),\sigma(2b_2)$.
Since $\widetilde P$ is pro-two, the closed cyclic
subgroups of these lifts admit continuous $\Z_2$-powers.
The map
\[
 n_1b_1+n_2b_2+\ell\longmapsto
 \widetilde b_1^{n_1}\widetilde b_2^{n_2}\sigma(\ell)
\]
is a continuous homomorphic splitting of $P$ and
extends $\sigma$ on $A$. This proves injectivity.
Together with the construction it proves
\eqref{eq-aq-relative163-relative-forms}.
The defining formulas commute with automorphisms preserving
$B_2$ and $L_{79}$, so this isomorphism is cyclotomic-equivariant.
Its dimension is $3+2\cdot79=161$.
The cocycles \eqref{eq-aq-relative163-coordinate-cocycle}
factor through $P/2P$. Pullback by inversion leaves
them unchanged and preserves their specified splitting.
Thus inversion acts trivially on relative cohomology.

By Lemma~\ref{lem-aq-relative163-regular-lattice}, $W$
has no simple constituent isomorphic to the self-dual
module $E$. Therefore
\[
 \operatorname{Bil}(E\times W,\F_2)^{C_{81}}=0.
\]
The order-three quotient acts transitively on the three
nonzero vectors of $E$. Quadratic forms on the
two-dimensional space $E$ are exactly the functions on
those three vectors, with value zero at zero.
Their invariant subspace is consequently spanned by
$q_0$. In $\F_4$ coordinates $v=a+b\omega$, this form is
$a+b+ab$; its cocycle $aa'+bb'+ba'$ gives $Q_8$.
Indeed its two coordinate lifts square to the central
nonidentity element and have that element as commutator.
The relative pullback in
\eqref{eq-aq-relative163-quaternion-pullback} has
coordinates $(q_0,0)$. It is nonzero and proves
\eqref{eq-aq-relative163-quaternion-line}.

Let $\alpha$ be any automorphism of $(P,A)$.
It induces $\bar\alpha\in\operatorname{GL}(E)$.
Any ordered pair of independent nonzero vectors in $E$
has quaternion lifts $i',j'$ with
\[
 (i')^2=(j')^2=\epsilon,\qquad [i',j']=\epsilon.
\]
The presentation gives an automorphism $\widetilde\alpha$
of $Q_8$ inducing $\bar\alpha$ and fixing its center.
The fiber-product map
\[
 (p,q)\longmapsto(\alpha(p),\widetilde\alpha(q))
\]
is an equivalence over $\alpha$ and takes the splitting
$(a,1)$ to $(\alpha(a),1)$. It proves invariance of
$\mathfrak q$ under every pair automorphism, including
those mixing the chosen summands.

It remains to identify the entire module.
The polarization of any quadratic form on $E$ is a
scalar multiple of $b_0$. Subtracting that multiple
of $q_0$ leaves a linear form. Hence
\[
 \operatorname{Quad}(E,\F_2)=E^\vee\oplus\F_2q_0
                          \simeq E\oplus\F_2.
\]
The invariant coefficient pairing
$\langle\sum a_gg,\sum b_gg\rangle=\sum a_gb_g$ on
$\overline{\mathcal R}$ is nondegenerate. The idempotent
of the self-dual summand $E$ is fixed by inversion, so
the restricted pairing on its complement is also
nondegenerate. It identifies $W^\vee$ with that complement
in the regular module.
For the diagonal group action the map
\begin{equation}\label{eq-aq-relative163-regular-tensor-map}
 E\otimes\overline{\mathcal R}\longrightarrow
     \overline{\mathcal R}\otimes E_{\rm triv},
 \qquad v\otimes g\longmapsto g\otimes g^{-1}v
\end{equation}
is an equivariant isomorphism. The target is two regular
copies.
The pairing $b_0$ identifies $E\otimes E$ with
$\operatorname{End}_{\F_2}(E)$ by
$u\otimes v\mapsto(w\mapsto u b_0(v,w))$.
In the $\F_4$ model each endomorphism is uniquely
$x\mapsto ax+bx^2$. Conjugation by multiplication
by $\omega$ fixes the two-dimensional multiplication
subspace and acts on the Frobenius coefficient by
$b\mapsto\omega^{-1}b$. Thus
\[
 E\otimes E\simeq\F_2^2\oplus E.
\]
These maps and the direct-sum decomposition of the regular
module show that the simple multiplicities in
\eqref{eq-aq-relative163-relative-forms} are one trivial
constituent and twice each nontrivial constituent of
$\overline{\mathcal R}$.

Here is an explicit choice of the resulting isomorphism.
Decompose $\overline{\mathcal R}$ by its primitive
idempotents $e_f$, indexed by irreducible factors $f$
of $X^{81}-1$. On the trivial factor, send the basis
vector $\mathfrak q$ to the trivial factor in the first
$\overline{\mathcal R}$. For each other $f$, choose an
ordered basis over its residue field of the corresponding
relative-cohomology summand, whose rank is two by the
calculation above. Send the first coordinate to
$e_f\overline{\mathcal R}$ and the second to
$e_f\overline{\mathcal I}$. The sum of these finitely
many maps is an invertible $C_{81}$-equivariant map.
It proves \eqref{eq-aq-relative163-full-module}, with
the already computed trivial inversion action.
\end{proof}

\subsection{The marked binary tetrahedral quotient}

Let $\theta$ be the order-three automorphism of $Q_8$
given by $i\mapsto j\mapsto ij\mapsto i$ and
$\epsilon\mapsto\epsilon$. Define
\begin{equation}\label{eq-aq-relative163-binary-group}
 \widetilde A_4=Q_8\rtimes_\theta\langle\tau\rangle,
 \qquad \tau^3=1,
 \qquad p:\widetilde A_4\longrightarrow E\rtimes C_3,
\end{equation}
where $p$ uses the specified quaternion quotient and
sends $\tau$ to the Frobenius generator of $C_3$.
The subgroup $\langle\tau\rangle$ is part of the marking.

This is the following concrete matrix quotient.
Over $\F_3$ put
\begin{equation}\label{eq-aq-relative163-binary-matrices}
 I_q=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 J_q=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 T_q=\begin{pmatrix}0&1\\-1&-1\end{pmatrix}.
\end{equation}
Writing $K_q=I_qJ_q$, direct multiplication gives
\[
 I_q^2=J_q^2=K_q^2=-I,\qquad I_qJ_q=-J_qI_q,
\]
\[
 T_q^3=I,\qquad
 T_qI_qT_q^{-1}=J_q,\quad
 T_qJ_qT_q^{-1}=K_q,\quad T_qK_qT_q^{-1}=I_q.
\]
All three determinants are one. The quaternion subgroup
has order eight, and its intersection with
$\langle T_q\rangle$ is trivial. These relations give
an injective homomorphism of their semidirect product,
of order $24$, into $\operatorname{SL}_2(\F_3)$.
The latter has $8\cdot3=24$ elements: there are eight
choices of nonzero first column and three choices of
second column with determinant one. Thus
\begin{equation}\label{eq-aq-relative163-binary-matrix-isomorphism}
 \widetilde A_4\xrightarrow{\sim}\operatorname{SL}_2(\F_3),
 \qquad i\mapsto I_q,\quad j\mapsto J_q,\quad
 \epsilon\mapsto-I,\quad\tau\mapsto T_q.
\end{equation}
The quotient map sends the classes of $I_q,J_q,K_q$
to $\xi,\xi^2,\xi^4$, and $T_q$ to their cyclic
Frobenius permutation. Together with
\eqref{eq-aq-relative163-permutations}, this specifies
the map to $\mathfrak A_4$.

Retain the actual groups and maps
\[
 R=R_{\rm quad},\quad h=h_{163}|_R,\quad
 C=h(R),\quad J=\ker h,\quad\Gamma=G/R,
 \qquad\gamma=\bar\lambda_{163}.
\]
Let $\pi=\Psi_{163}=(z_{163},\gamma)$ from
\eqref{eq-aq-relative163-semidir}. Its actual scalar
image $C$ is either $A$ or $P$.
Define the space of intrinsic relative characters
\[
 \mathscr X(J)=\{\kappa\in\Hom_{\cts}(J,\F_2)^G:
                                     \kappa(J\cap H)=0\}.
\]
Theorem~\ref{thm-aq-cm-central-obstruction} gives the
linear map and exact sequence
\begin{equation}\label{eq-aq-relative163-actual-obstruction}
 \begin{gathered}
 o_2:\mathscr X(J)\longrightarrow H^2_{\cts}(C,A;\F_2)^G,\\
 0\longrightarrow\Hom_{\cts}(B,\F_2)
 \longrightarrow\mathscr X(J)\xrightarrow{o_2}
                H^2_{\cts}(C,A;\F_2)^G.
 \end{gathered}
\end{equation}
For $\kappa\ne0$, its class is represented by
$R/\ker\kappa\to C$, with the splitting supplied
by the image of $R\cap H$; set $o_2(0)=0$.
For $C=A$ the target is zero. For $C=P$ the preceding
theorem identifies it with $\F_2\mathfrak q$.

Let $\mathscr L$ be the set of continuous homomorphisms
$\widetilde\pi:G\to\widetilde A_4$ satisfying
\begin{equation}\label{eq-aq-relative163-normalized-lifts}
 p\widetilde\pi=\pi,\qquad
 \widetilde\pi(a)=\tau^{\gamma(a)}\quad(a\in H),
\end{equation}
where the exponent identifies the marked $C_3$ with
$\Z/3\Z$. The pullback
\begin{equation}\label{eq-aq-relative163-binary-pullback}
 \widetilde G_\pi=
 \{(g,v)\in G\times\widetilde A_4:\pi(g)=p(v)\}
       \longrightarrow G
\end{equation}
has central kernel $\F_2$ and the specified splitting
$a\mapsto(a,\tau^{\gamma(a)})$ on $H$.
Write $\delta_\pi\in H^2_{\cts}(G,H;\F_2)$ for this
relative class.

\begin{theorem}\label{thm-aq-relative163-binary-lift}
For the actual groups and maps above, the following
three properties are equivalent:
\begin{enumerate}
\item The linear map $o_2$ in
\eqref{eq-aq-relative163-actual-obstruction} has nonzero image.
\item The set $\mathscr L$ contains a surjective
homomorphism to $\widetilde A_4\simeq\operatorname{SL}_2(\F_3)$.
\item The map $\pi$ is surjective and $\delta_\pi=0$.
\end{enumerate}
The set $\mathscr L$ is nonempty exactly when
$\delta_\pi=0$. Every nonempty $\mathscr L$ is a torsor
under $\Hom_{\cts}(B,\F_2)$, acting by central pointwise
multiplication; each of its members maps $H$ onto the
marked $C_3$.

The two actual scalar-image alternatives have the
following precise consequences. For $C=P$, every
member of $\mathscr L$ is surjective. For $C=A$, the
map $g\mapsto\tau^{\gamma(g)}$ belongs to $\mathscr L$,
and the members have image either the marked $C_3$
or its product with the central $C_2$.
\end{theorem}
\begin{proof}
Let $K=R\cap H$. We have $G=RH$, $h(K)=A$, and
$H/K\simeq\Gamma$ by
Theorem~\ref{thm-aq-quadratic-normalization}.
Take a character $\kappa\in\mathscr X(J)$ with nonzero
obstruction. Then $C=P$, and
Theorem~\ref{thm-aq-relative163-cohomology} identifies
its class with $\mathfrak q$.
The relative extension equivalence gives
\begin{equation}\label{eq-aq-relative163-source-quaternion-map}
 R/\ker\kappa\xrightarrow{\sim}P\times_E Q_8
\end{equation}
over $P$, preserving the central kernel and the
specified splitting on $A$.
Projection onto $Q_8$ defines a continuous homomorphism
$\ell:R\to Q_8$ with
\[
 \ell(K)=1,\qquad
 \ell(j)=\epsilon^{\kappa(j)}\ (j\in J),\qquad
 \ell(r)\bmod\langle\epsilon\rangle=h(r)\bmod A.
\]

We make this homomorphism equivariant with its exact
marking. Write $\bar h:R\to E$ for $h$ modulo $A$.
For $a\in H$, define an action on such homomorphisms by
\[
 (a\star\ell)(r)=\theta^{\gamma(a)}\bigl(\ell(a^{-1}ra)\bigr).
\]
Both $a\star\ell$ and $\ell$ lift $\bar h$.
Their pointwise ratio is central and is a character
of $R$. On $J$ it is trivial because $\kappa$ is
$G$-invariant. On $K$ it is trivial because $K$ is
stable under $H$ and $\ell(K)=1$.
It therefore defines a unique $d_a\in E^\vee$ by
\begin{equation}\label{eq-aq-relative163-lift-action-cocycle}
 (a\star\ell)(r)=
      \epsilon^{d_a(\bar h(r))}\ell(r).
\end{equation}
For the contragredient action on $E^\vee$, composition
of these equations gives
\[
 d_{ab}=d_a+a\cdot d_b.
\]
The cocycle is continuous: its values on two fixed
preimages of a basis of $E$ are continuous.
It vanishes for $a\in K$, since such an $a$ has
trivial $\gamma$-value and $\ell(a)=1$.
It consequently descends to a continuous cocycle on
$\Gamma=H/K$.

In the current case $C/A=E$, so
Lemma~\ref{lem-aq-cm-conjugation-cohomology} gives
$H^1_{\cts}(\Gamma,E^\vee)=0$ at its stated actual-image
scope. There is $u\in E^\vee$ with
$d_a=a\cdot u-u$.
Replace $\ell(r)$ by
$\epsilon^{u(\bar h(r))}\ell(r)$.
Equation~\eqref{eq-aq-relative163-lift-action-cocycle}
now has zero right-hand exponent. This replacement
preserves $\ell(K)=1$, its value on $J$, and its
quotient $\bar h$. It gives exactly
\begin{equation}\label{eq-aq-relative163-adjusted-equivariance}
 \ell(ara^{-1})=
      \theta^{\gamma(a)}(\ell(r))
                         \quad(a\in H,\ r\in R).
\end{equation}

Define
\begin{equation}\label{eq-aq-relative163-lift-formula}
 \widetilde\pi(ra)=\ell(r)\tau^{\gamma(a)}
                         \quad(r\in R,\ a\in H).
\end{equation}
Two decompositions differ by an element of $K$,
on which the prescribed values agree with the identity.
Thus the formula is well defined.
Equation~\eqref{eq-aq-relative163-adjusted-equivariance}
proves its homomorphism law.
The continuous map on the compact product $R\times H$
descends along its compact quotient onto $G$, so it
is continuous. It satisfies
\eqref{eq-aq-relative163-normalized-lifts}.
The image $\ell(R)$ maps onto $E$; lifts of any two
independent quotient vectors have commutator $\epsilon$,
so this image contains all eight quaternion elements.
The image of $H$ is the whole marked $C_3$ because
the arithmetic cyclotomic character is onto.
This proves surjectivity and the implication from
the first property to the second.

Conversely, consider a normalized lift with surjective
quotient $\pi$. The preceding section's image theorem
gives $C=P$. Its restriction $\ell$ to $R$ has image
in $Q_8$ and projects onto $E$; the same commutator
argument shows that $\ell(R)=Q_8$.
Every $j\in J$ has central image. Define
\[
 \ell(j)=\epsilon^{\kappa(j)}.
\]
This character is continuous, $G$-invariant, and zero
on $J\cap H$, since the marked $C_3$ meets the central
$C_2$ trivially. It is nonzero: a commutator of two
elements of $R$ with independent images in $E$ lies
in $J$ and maps to $\epsilon$.
The homomorphism
\[
 R\longrightarrow P\times_E Q_8,
 \qquad r\longmapsto(h(r),\ell(r))
\]
is onto. It is onto $P$, and one can adjust the
central sign over any point of $P$ by an element
of $J$ on which $\kappa$ is one.
Its kernel is $\ker\kappa$, and the arithmetic
intersection maps to $(a,1)$ over $a\in A$.
It is therefore the relative extension
\eqref{eq-aq-relative163-quaternion-pullback}.
Thus $o_2(\kappa)=\mathfrak q\ne0$.

The class $\delta_\pi$ vanishes exactly when its
relative extension has a continuous homomorphic
section agreeing with the prescribed one on $H$.
Such a section has the form
$g\mapsto(g,\widetilde\pi(g))$ and gives exactly
\eqref{eq-aq-relative163-normalized-lifts}.
This proves the assertion about nonemptiness.
A surjective normalized binary lift has surjective
quotient $\pi$. Conversely every normalized lift of
a surjective $\pi$ is surjective, by the calculation
of $\ell(R)$ and its arithmetic complement above.
Together these statements prove the three equivalences.

For two normalized lifts, their pointwise quotient
lies in the common central kernel. The homomorphism
laws make this quotient a continuous character
$G\to\F_2$, and the normalizations make it zero on
$H$. Conversely multiplication by any such character
gives another lift. Proposition~\ref{prop-aq-main-structural}
identifies this character space with
$\Hom_{\cts}(B,\F_2)$, proving the torsor assertion.

Finally, for $C=A$ the crossed character $z_{163}$
is zero, and $g\mapsto\tau^{\gamma(g)}$ is a normalized
lift. Every normalized lift differs from it by a
central character zero on $H$. A zero character gives
image $C_3$. For a nonzero character, choose an
element with value one and multiply it by an arithmetic
element to make its $\gamma$-value trivial. Its image
is then the central nonidentity element. Together with
the image of $H$, this gives $C_2\times C_3$.
This proves the final assertions.
\end{proof}

\subsection{The commutator coordinate and an explicit realization}

\begin{corollary}\label{cor-aq-relative163-commutator-obstruction}
For every $\kappa\in\mathscr X(J)$ and every
$r_1,r_2\in R$ whose images $z_{163}(r_1),z_{163}(r_2)$
form an $\F_2$-basis of $E$, one has
\begin{equation}\label{eq-aq-relative163-commutator-obstruction}
 o_2(\kappa)=\kappa([r_1,r_2])\,\mathfrak q.
\end{equation}
In particular, nonzero image of $o_2$ is equivalent
to the existence of such a character and such a pair
with $\kappa([r_1,r_2])=1$.
\end{corollary}
\begin{proof}
For $\kappa=0$ both sides vanish. Take $\kappa\ne0$.
The basis property gives $C=P$.
The commutator belongs to $J$ because $h$ has abelian
target. In the relative extension $R/\ker\kappa$, its
central value is the polarization of the quadratic
coordinate in
\eqref{eq-aq-relative163-extension-coordinates}.
The invariant class is either zero or $\mathfrak q$,
and the polarization $b_0$ of $\mathfrak q$ is one
on every $\F_2$-basis of $E$.
This proves \eqref{eq-aq-relative163-commutator-obstruction},
also for the zero character. A nonzero obstruction
forces $C=P$, so such pairs exist; the converse is
the displayed identity.
\end{proof}

The same class has a concrete profinite realization.
This supplies an explicit example for the relative
extension calculation with all maps fixed.

\begin{example}\label{ex-aq-relative163-quaternion-model}
Put
\[
 \widetilde P=P\times_E Q_8,\qquad
 G_{\rm mod}=\widetilde P\rtimes C_{162},\qquad
 H_{\rm mod}=\{(a,1):a\in A\}\rtimes C_{162}.
\]
The generator $s$ acts on $P$ by its given cyclotomic
action and on $Q_8$ by $\theta$.
These actions induce the same action on $E$, so they
define an action on the fiber product. The order-two
element $s^{81}$ acts by inversion on $P$ and trivially
on $Q_8$.
Let $R_{\rm mod}=\widetilde P$ and let its scalar map
be projection onto $P$. Then
\[
 G_{\rm mod}=R_{\rm mod}H_{\rm mod},\qquad
 h_{\rm mod}(R_{\rm mod}\cap H_{\rm mod})=A,
 \qquad J_{\rm mod}=\ker h_{\rm mod}=\langle\epsilon\rangle.
\]
The identity character $J_{\rm mod}\to\F_2$ is
$G_{\rm mod}$-invariant and zero on
$J_{\rm mod}\cap H_{\rm mod}$. Its relative central
extension is exactly
\eqref{eq-aq-relative163-quaternion-pullback}, with
class $\mathfrak q\ne0$.
It cannot extend to an abelian character of
$R_{\rm mod}$: lifts of two basis vectors of $E$
have commutator $\epsilon$, while every abelian
character kills that commutator.
\end{example}

For the actual group $G$, the preceding theorem and
commutator formula identify the precise finite lift
and evaluation that correspond to a nonzero central
obstruction. The value of that obstruction, the selected
scalar image $A$ or $P$, and the relative abelian
quotient $B$ remain undetermined.

\section{The remaining relative question}
\label{sec-aq-open-relative-question}

The remaining abelianization question is the vanishing of
\[
 B=N/\overline{[G,N]K}.
\]
The exact sequence of Theorem~\ref{thm-aq-quadratic-section} shows that the entire arithmetic target has been accounted for at coefficient two. To settle the relative question at that prime one must determine $\Hom(B,\F_2)$ itself. The characters $\Delta_{p,q}$ in Proposition~\ref{prop-aq-reversed-cover-character} are explicit members of that space; their values on full GT are still undetermined.

At an odd coefficient prime, Theorem~\ref{thm-aq-odd-full-galois-target} computes the complete target. The witnesses of Theorem~\ref{thm-aq-odd-target-common-kernel} detect every basis coordinate after all rational Kummer, based pro-prime, complete elliptic and abelian-cover homology actions have been killed. Proposition~\ref{prop-aq-transgression-comparison} describes the exact remaining extension problem: determine which corrected cup classes have zero inflation to $H^2(G,\F_p)$. Its kernel term is again $\Hom(B,\F_p)$. These statements give both the obstruction maps and explicit tests for constructions of lifts.

The normalization theorems make the coefficient-two
question accessible on subgroups with explicitly trivial
radical, primary and CM actions. On $R_{\rm quad}$ the
relative quotient is still $B$, and on $V_{\rm quad}$
its maximal pro-two quotient is still $B_{\max2}$.
After imposing every higher cyclic-cover scalar kernel,
the original invariant characters have restriction kernel
exactly $\mathcal S$. An intrinsic character on that
smaller group has the additional extension obstruction
of Theorem~\ref{thm-aq-cm-individual-central-obstructions}:
a finite family of relative central classes, with the
arithmetic splittings included. Their vanishing is
necessary and sufficient, and the extension is unique.
Determining those individual classes is the remaining
step beyond the simultaneous image and cohomology
calculations proved here.

The complete elliptic pair and the radical quotient also have the
explicit common field $I$ of
Theorem~\ref{thm-aq-radical-cm-intersection}.
Their crossed difference $d$ has zero coordinate at two and
zero modulo-four coordinate at three. The two tame residue
tests of Theorem~\ref{thm-aq-radical-cm-tame-gate} describe
exactly the remaining joint factorization question.
For its cubic component,
Theorem~\ref{thm-aq-cubic-tame-cocycles} defines the normalized
crossed characters $\Xi_{\ell,3}=c_{\ell,3}+\ell\rho_\ell$,
and Corollary~\ref{cor-aq-cubic-tame-kernel} identifies their
common kernel on $D$ with $\ker d_{(3)}$. Determining their
values on $D$ is the corresponding remaining cubic condition.
The signed order-five comparison defines a further relative
norm-one character. Its arithmetic quadratic twist is fixed,
and the three CM field intersections are proved through their
actual division-field maps.

Two finite targets make additional relative questions explicit.
The determinant character $\Theta_{17,11}$ vanishes on $H$;
its value on full GT has not been determined. The crossed
character $z_{163}$ also vanishes on $H$, with a unique such
representative. Its finite homomorphism has one of the two
images $C_3$ and $\mathfrak A_4$, and the exact power-word
formula evaluates its restriction to $R_{\rm quad}$.
The invariant relative degree-two group at this conductor is
the quaternion line. By
Theorem~\ref{thm-aq-relative163-binary-lift}, nonzero image of
the intrinsic central obstruction is equivalent to a surjective
lift to $\operatorname{SL}_2(\F_3)$ with the specified arithmetic
$C_3$ section. The alternative relative pullback class on
$(G,H)$ specifies the obstruction to that normalized lift.
The scalar image and these obstruction values remain undetermined.
The Fourier shadow with nonzero conductor-$163$ trace has
no preimage under the stated class-three reduction map.
The corrected shadow lies in a different class-two fibre and
has the same metabelian detector together with a full
class-three two-cycle. These explicit quotient maps identify
what each finite construction proves; the class-three
pentagon and full-GT realization of the corrected class are
unsettled.

\section*{Authorship and license}

GPT-6 Astra (OpenAI), ChatGPT Pro mode, found the results of this paper and their proofs and wrote the text, on 2--3 December 2026. Separate instances of the same model reconstructed the main statements from the statements alone before reading the proofs, read the whole text again, and did the finite computations by program. Claude Opus~5.5 (Anthropic) at effort max edited the text on 16 December 2026: it wrote this section, the citation of Ihara's papers in Section~\ref{sec-aq-introduction} and the sentences that compare formulas with those of Furusho and of Nakamura and Tsunogai in Sections~\ref{sec-aq-normalized-duplication} and~\ref{sec-aq-full-duplication}; it checked every bibliographic entry and, in the sources available to it, the places cited, read every statement and proof, and recomputed by program the explicit finite calculations of Sections~\ref{sec-aq-harmonic-comparison}, \ref{sec-aq-radical-cm-compatibility}--\ref{sec-aq-anderson-signs}, \ref{sec-aq-cm-general}, \ref{sec-aq-cm-examples} and~\ref{sec-aq-finite-detection} (Python~3.13.1, SymPy~1.13.3). GPT-6.3 Astra (OpenAI Codex, effort max) wrote the abstract and took the range of the signed frames in Section~\ref{sec-aq-cm-cm-frames} and the finite group in Lemma~\ref{lem-aq-finite-quadratic-separation} from Book~III, Tome~A \cite{TomeIIIA}. Claude Opus~5.5 (Anthropic) at effort max checked both passages on 20 December 2026 and wrote the description of the frames. The text is dedicated to the public domain under CC0~1.0.

\end{document}